\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{bm}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype,needspace}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm,headheight=14pt]{geometry}
\usepackage{enumitem,graphicx,longtable,tabularx}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
 bookmarksnumbered=true,bookmarksdepth=2,pdflang={en},
 pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\setlist{nosep,leftmargin=6mm}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbf P}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\rd}{\operatorname{rd}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Nm}{\mathrm N}
\newcommand{\pfr}{\mathfrak p}
\newcommand{\fcond}{\mathfrak f}
\newcommand{\primes}{\mathcal P_E}
\newcommand{\sfcount}{\pi^{\mathrm{sf}}_E}
\newcommand{\lineset}{\mathscr L}
\newcommand{\av}[1]{\left\langle #1\right\rangle}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\hypersetup{pdftitle={Squarefree values and prime divisors of Frobenius traces of non-CM elliptic curves}}
\newcommand{\step}[2]{\par\smallskip\noindent\textit{Step #1. #2.}\enspace\ignorespaces}
\newcommand{\fix}{\operatorname{fix}}
\newcommand{\sref}[1]{\hyperref[#1]{\S\ref*{#1}}}

\DeclareMathSizes{8.8}{9}{6}{5}

\begin{document}
\title[Squarefree values and prime divisors of Frobenius traces]{Squarefree values and prime divisors of Frobenius traces of non-CM elliptic curves}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}
\date{December 13, 2026}

\begin{abstract}
Let $E/\mathbb Q$ be a fixed elliptic curve without complex multiplication,
let $a_p=p+1-\#E(\mathbb F_p)$ at each prime of good reduction, and let
$\pi(x)$ count the primes up to $x$. We prove the trace case of the squarefree-values conjecture of Akhtari, David,
Hahn and Thompson under the extended Riemann hypothesis for Dedekind zeta
functions. The error is $O_E(x^{31/32}(\log x)^{-7/16})$ for primes
$p\le x$, uniformly even when one prescribes an arbitrary set of values
for the largest positive $d$ with $d^2\mid a_p$, counting nonzero traces. Unconditionally, we prove that
the predicted density is positive, improve the upper bound, and give an
exact criterion for the matching lower bound. It suffices, and is
necessary, that $o(\pi(x))$ primes have a nonzero trace for which the
least prime $\ell$ with $\ell^2\mid a_p$ lies between
$c_E\sqrt{\log x/\log\log x}$ and $(x/\log x)^{1/4}$, for a suitable
$c_E>0$.

A split prime divisor of the trace helps control the upper endpoint
and leads to a second question about factorization. Recording valuations
and splitting types at primes through $z$ changes the discrepancy
of the full square-part law by $o(1)$ unconditionally when
$\log z=o(\log\log x)$. Assuming a zero-free half-plane with boundary
$0.8749$ for Dedekind zeta functions, the counts of split and nonsplit prime divisors outside a fixed exceptional set,
without a size cutoff, obey a joint Erd\H{o}s--Kac law with independent
normal limits and optimal uniform error of order $(\log\log x)^{-1/2}$.
Under this hypothesis, joint approximation with the square part truncated
at $x^{1/24}$ holds in total variation exactly when $\log z=o(\log x)$.
Under the extended Riemann hypothesis this comparison includes the full square part.
\end{abstract}

\maketitle
\markboth{S. PINEDA MONTOYA}{SQUAREFREE VALUES AND PRIME DIVISORS OF FROBENIUS TRACES}

{\small\tableofcontents}

\section{Introduction}\label{sec:intro}
Let $E/\Q$ be a fixed elliptic curve with $\operatorname{End}_{\overline{\Q}}E=\Z$, that is, without complex multiplication (non-CM).
For a prime $p$ of good reduction let $\F_p$ be the field with
$p$ elements and put $a_p=p+1-\#E(\F_p)$. How much of the
factorization of $a_p$ can be recovered from the reductions of
the Frobenius polynomial $T^2-a_pT+p$? The coefficient of $T$
detects divisibility of $a_p$ by $\ell^2$ upon reduction modulo $\ell^2$. If an odd prime $\ell\ne p$ divides
$a_p$, the polynomial itself reduces to $T^2+p$. Its two
possible splitting types distinguish prime divisors that would
otherwise make identical contributions to a count of factors.

Let $\primes$ be the set of good primes. A nonzero integer is
squarefree if no prime square divides it, so $1$ and $-1$ are
included. With natural logarithms and $x\ge3$, write
\[
 \sfcount(x)=\#\{p\in\primes:p\le x,\ a_p\ne0,\ |a_p|\text{ squarefree}\},
 \qquad \Li(x)=\int_2^x\frac{\dd t}{\log t}.
\]
Write $\pi(x)$ for the number of rational primes through $x$.
Akhtari, David, Hahn and Thompson (ADHT)
\cite[Conjecture~2.2]{ADHT} predict an asymptotic for squarefree
values of a polynomial $f(a_p,p)$. We prove their prediction for
$f(X,Y)=X$ under the extended Riemann hypothesis for Dedekind zeta
functions (ERH). Each fixed non-CM curve then has a positive
density of squarefree traces. In fact, the resulting prime count
is uniform over all sets of possible values of the largest $d$
whose square divides $a_p$.

At any fixed set of primes, Chebotarev's theorem computes the
densities of all the square conditions. Even convergence of the
sum of the local densities leaves open the possibility that a
positive proportion of traces have a square divisor whose prime
root grows with $x$. A finite sieve counts all squarefree traces
together with the traces having such an undetected divisor. For
$f=X$ the fixed-curve upper bound of \cite[Theorem~2.1]{ADHT}
has relative error $O_{E,\epsilon}((\log\log x)^{-1+\epsilon})$.
We obtain $O_E((\log x)^{-1/4}(\log\log x)^{-3/4})$ and locate
the possible loss from the lower bound in a single moving interval.
To obtain the matching lower bound it suffices, and is necessary,
to show that the proportion of primes lost in this interval tends
to zero. We do not prove that decay unconditionally.

Throughout this paper, \emph{unconditional} refers to arguments
independent of ERH and of the fixed zero-free half-planes discussed
below. We state these analytic inputs explicitly, including those
proposed in recent preprints, so the conclusions can be read as
implications without relying on the status of those proofs.

The same distinction between fixed and moving primes governs what
one can observe about the splitting types. Up to a short growing
cutoff, observing all local valuations and signs introduces only a
vanishing error beyond the discrepancy of the square part alone
(Theorem~\ref{thm:G}). With uniform estimates for residue classes
at moduli up to a fixed power of $x$, one can determine the exact range of this comparison and count
all split and nonsplit prime divisors (Theorems~\ref{thm:tv-six}
and~\ref{thm:normal-six}). This gives an Erd\H{o}s--Kac theorem
for both counts simultaneously, including their joint law with
a prescribed square part under the hypotheses stated below.

\subsection{Conventions and division fields}
Write $\N=\{1,2,\ldots\}$ and use $p,q,\ell$ for rational primes unless specified otherwise.
The letter $r$ denotes an integer, prime when so specified.
In coprimality conditions $(u,v)$ denotes a greatest common divisor.
An empty sum is zero. We write $\one_B$ for the indicator of a condition $B$ and
$v_\ell$ for the valuation with $v_\ell(\ell)=1$ and $v_\ell(0)=\infty$.
For any prime power $q$ write $\F_q$ for a field of $q$ elements.
We use $\Re s$ and $\Im s$ for the real and imaginary parts of a complex number $s$.
For an odd prime $\ell$ the character $\lambda_\ell$ takes the
values $1$ and $-1$ on nonzero squares and nonsquares of $\F_\ell$,
respectively. Put $\lambda_\ell(0)=0$ and evaluate the character
on integers by reduction. In products $\ell^k\parallel m$ ranges over primes with $k=v_\ell(m)\ge1$. We use $\mu$ for the M\"obius function, $\varphi$ for Euler's
totient, and $\tau(n),\omega(n)$ for the numbers of positive divisors
and distinct prime divisors of $n$, respectively. Empty products
equal one. The symbol $\ll$ denotes a big-$O$ bound, $\gg$ its reverse and $\asymp$ both bounds.
Constants may depend on $E$ and on the fixed analytic exponents
whenever those are in use. Uniformity in any other parameters is
indicated in the statements.

For a commutative ring $R$, $\GL_2(R)$ denotes the group
of invertible two by two matrices and $\mathrm{SL}_2(R)$
its subgroup of determinant one. For a finite Galois extension
$L/K$, $\Gal(L/K)$ is its group of $K$-automorphisms.
Let $\widehat\Z=\prod_\ell\Z_\ell$, where $\Z_\ell$ is the ring of
$\ell$-adic integers. Fix an algebraic closure $\overline{\Q}$ of $\Q$. After choosing compatible bases of the torsion
modules $E[m]=\{P\in E(\overline{\Q}):mP=0\}$, denote the image of the absolute Galois group of
$\Q$ on all torsion by $\Gamma\le\mathcal G=\GL_2(\widehat\Z)$.
For $m\ge1$, adjoining the coordinates of $E[m]$ gives the
division field. We identify its Galois group with the image
modulo $m$ by the faithful action on those coordinates.
Write
\[
 L_m=\Q(E[m]),\quad G_m=\GL_2(\Z/m\Z),\quad
 \Gamma_m=\Gamma\bmod m=\Gal(L_m/\Q).
\]
At $m=1$ the field is $\Q$ and the groups are trivial.
By Serre's open image theorem \cite{Serre}, $\Gamma$ is open.
An open subgroup contains a neighborhood of the identity,
and the kernels of reduction modulo positive integers form a
neighborhood basis there. Let $M_E$ be the least positive integer
for which this kernel lies in $\Gamma$. Fix $S$ to consist of
$2$, the bad primes and the prime divisors of $M_E$.
Put $B_S=\prod_{\ell\in S}\ell^2$. We use $\tr$ and $\det$ for matrix trace and determinant and $I$ for the identity matrix. For $g\in\mathcal G$, $g_\ell$
denotes its $\ell$-adic component. We use arithmetic Frobenius,
acting by $p$th powers on residue fields over $\F_p$. For $p\in\primes$,
$p\nmid m$, its conjugacy class $g_{m,p}$ in $\Gamma_m$ is defined
since $L_m$ is unramified at $p$. Good reduction and the Hasse
bound \cite{Sil} give
\begin{equation}\label{eq:frob}
 \det(TI-g_{m,p})\equiv T^2-a_pT+p\pmod m,\qquad |a_p|<2\sqrt p .
\end{equation}
Strictness follows because $p$
is not a square. We evaluate class functions at any representative
of a conjugacy class.

\subsection{Division fields for the square sieve}\label{sec:hyp}
For $u\ge1$ let $Z_u$ be the subgroup of scalar matrices in $G_u$ and
$Z_u^{(2)}=\{z^2 I:z\in(\Z/u\Z)^\times\}$.
Let $P_m=L_m^{\Gamma_m\cap Z_m}$, where a superscript denotes
a fixed field. Given a finite set $Q$ of distinct primes
outside $S$ prime to $m$, put $M=m\prod_{q\in Q}q$. In the Chinese
remainder coordinates define
\begin{equation}\label{eq:fields}
 \mathscr C_{m,Q}=\Gamma_M\cap
 \left(Z_m\times\prod_{q\in Q}Z_q^{(2)}\right),\qquad
 P_{m,Q}=L_M^{\mathscr C_{m,Q}}.
\end{equation}
For the empty set take $\mathscr C_{m,\varnothing}=\Gamma_m\cap Z_m$ and $P_{m,\varnothing}=P_m$. These are Galois fields since
the subgroups are central. The projective field $P_m$ sees
trace divisibility. The extra coordinates in \eqref{eq:fields}
retain quadratic characters of a trace, which can change under a
nonsquare scalar.

For a number field $K$ let $\zeta_K$ be its Dedekind zeta
function. For a real $\sigma\in[1/2,1)$ write $\mathcal Z(K,\sigma)$ for the assertion
$\zeta_K(s)\ne0$ whenever $\sigma<\Re s<1$. For
$1/2\le\beta\le\gamma<1$ we consider
\begin{equation*}\tag{H}\label{eq:H}
 \begin{aligned}
 &\mathcal Z(P_m,\beta) &&(m\ge1),\\
 &\mathcal Z(P_{m,Q},\gamma) &&(m\ge1,\ 1\le |Q|\le2,\ Q\text{ as above}).
 \end{aligned}
\end{equation*}
The first line alone will be called the projective hypothesis.
Both conditions concern Dedekind zeta functions. Define
\[
 \kappa=\frac{12+4\beta+3\gamma}{16}.
\]
The range $4\beta+3\gamma<4$ is precisely $\kappa<1$.
It includes a common exponent $\beta=\gamma<4/7$ and also
$\beta=1/2$ with $\gamma<2/3$.

\subsection{Squarefree traces and the law of the square part}
For $m\in\N$ write $\nu(m)=|\{g\in\Gamma_m:\tr g=0\}|/|\Gamma_m|$,
with $\nu(1)=1$. For $\ell$ prime set $b_\ell=1-1/(\ell^2-1)$.
For the trace polynomial the predicted coefficient in
\cite[(2.3)]{ADHT} is
\[
 C^{\mathrm{SF}}_{E,X}=
 \left(\sum_{n\mid M_E}\mu(n)\nu(n^2)\right)
 \prod_{\ell\nmid M_E} b_\ell .
\]
Define $\delta_E$ to be the Haar probability in $\Gamma$ that
$\ell^2\nmid\tr g_\ell$ for every prime $\ell$. Here the
Haar probability is the translation invariant probability
measure on the compact group $\Gamma$. The finite factor below
retains the relations between the exceptional primes.

\begin{mainthm}[Squarefree traces]\label{thm:A}
Assume \eqref{eq:H} and $4\beta+3\gamma<4$. Then
\begin{equation}\label{eq:A}
 \sfcount(x)=\delta_E\Li(x)+O_E\big(x^\kappa(\log x)^{-1/4}\big),
\end{equation}
where, unconditionally,
\begin{equation}\label{eq:constant}
 \delta_E=
 \frac{\#\{g\in\Gamma_{B_S}:\tr g\not\equiv0\pmod{\ell^2}
                       \text{ for all }\ell\in S\}}{|\Gamma_{B_S}|}
 \prod_{\ell\notin S}b_\ell=C^{\mathrm{SF}}_{E,X}>0 .
\end{equation}
In particular $\sfcount(x)\sim C^{\mathrm{SF}}_{E,X}\pi(x)$
under these hypotheses. For $\beta=\gamma=1/2$ the error in
\eqref{eq:A} is $O_E(x^{31/32}(\log x)^{-1/4})$.
Theorem~\ref{thm:F} improves the logarithmic exponent under ERH.
\end{mainthm}

For $m\in\N$, $c\in\Z\setminus\{0\}$ and $Z\ge1$ put
\begin{align*}
 A(m)&=(1+v_2(m))\prod_{\ell\mid m}\frac{\ell+1}{\ell-1},\qquad
 D^\sharp(m)=\prod_{q\mid m}(1+1/q),\\
 N_c(x)&=\#\{p\in\primes:p\le x,\ a_p=cd^2\text{ for some }d\in\N\},\\
 T_E(x,Z)&=\sum_{\substack{p\in\primes,\ p\le x\\a_p\ne0}}
             \sum_{\substack{d\in\N,\ d>Z\\d^2\mid a_p}}1 .
\end{align*}
The cofactor $c$ need not be squarefree. Every nonzero rational
square class, i.e., a coset of $(\Q^\times)^2$ in $\Q^\times$,
has a unique signed squarefree integer representative $c_0$,
obtained by reducing the prime exponents modulo two. Its integer
members are exactly $c_0d^2$, $d\in\N$, since every valuation
of an integer is nonnegative. We count every large
square divisor of every nonzero trace with its own cofactor.

\begin{mainthm}[Cofactors and large square divisors]\label{thm:B}
Assume \eqref{eq:H}. For $0<\epsilon<(1-\gamma)/2$,
\begin{equation}\label{eq:cofactor}
 N_c(x)\ll_{E,\epsilon}
   x^{(3+\gamma)/4}\frac{A(|c|)}{\sqrt{|c|}}
   \qquad(1\le |c|\le x^{(1-\gamma)/2-\epsilon}).
\end{equation}
If also $4\beta+3\gamma<4$, then uniformly for $Z\ge1$,
\begin{equation}\label{eq:tail}
 T_E(x,Z)\ll_E \frac{x}{Z\log x}+\frac{x^\kappa}{(\log x)^{1/4}} .
\end{equation}
\end{mainthm}

For a nonzero integer $n$ put
$D(n)=\prod_\ell\ell^{\lfloor v_\ell(n)/2\rfloor}$.
Then $d^2\mid n$ if and only if $d\mid D(n)$. For an adelic integer $z=(z_\ell)_\ell\in\widehat\Z$ use $v_\ell(z_\ell)$ in the product
and put $D(z)=\infty$ if any exponent is infinite or infinitely
many are positive. Write $\Pr_\Gamma$ for Haar probability on $\Gamma$ and $\E_\Gamma$ for expectation. Set
$D_\Gamma(g)=D(\tr g)$ and $\rho_E(d)=\Pr_\Gamma(D_\Gamma=d)$.
Proposition~\ref{prop:haar} proves $\sum_d\rho_E(d)=1$. The definition of $D_\Gamma$ gives $\rho_E(1)=\delta_E$ unconditionally.
For example, $D(a_p)=2$ means that $v_2(a_p)$ is two or three
and that no odd prime square divides $a_p$. Thus prescribing one
atom already imposes conditions at infinitely many primes.

\begin{mainthm}[The entire distribution]\label{thm:C}
Assume \eqref{eq:H} and $4\beta+3\gamma<4$. Uniformly over all
functions $F:\N\to\C$ with $|F|\le1$, even depending on $x$,
\begin{equation}\label{eq:C}
 \sum_{\substack{p\in\primes,\ p\le x\\a_p\ne0}} F(D(a_p))
 =\Li(x)\sum_{d\ge1}F(d)\rho_E(d)+O_E\big(x^\kappa(\log x)^{-1/4}\big).
\end{equation}
\end{mainthm}

Let $M_d(x)$ count the good primes up to $x$ with $a_p\ne0$
and $D(a_p)=d$, and $M_*(x)=\sum_{d\ge1}M_d(x)$.
For $M_*(x)>0$ let $\Pr_x^*$ and $\E_x^*$ denote uniform
probability and expectation on these good primes with nonzero trace.
The law of $D(a_p)$ on this space is $\mathbb P_x(d)=M_d(x)/M_*(x)$.
For $y\ge1$ put
\[
 D_y(n)=\prod_{\ell\le y}\ell^{\lfloor v_\ell(n)/2\rfloor}.
\]
For adelic arguments use the corresponding components and set
$D_y=\infty$ if a retained component vanishes. Denote the laws
of $D_y(a_p)$ and $D_y(\tr g)$ by $\mathbb P_{x,y}$ and $\rho_{E,y}$,
respectively. For any law $u$ on $\N$ put
$u(A)=\sum_{d\in A}u(d)$ for $A\subseteq\N$.
The total variation distance of two probability laws $u,v$ on $\N$
is $d_{\rm TV}(u,v)=\frac12\sum_d|u(d)-v(d)|$. It equals
$\sup_{A\subseteq\N}|u(A)-v(A)|$ since the signed difference
has total mass zero and the positive part is attained on
$\{d:u(d)\ge v(d)\}$.
The following criterion separates the remaining uniformity
question from all zero hypotheses.

\begin{mainthm}[An unconditional criterion]\label{thm:D}
One has $M_*(x)\sim\pi(x)$. The convergence
$d_{\rm TV}(\mathbb P_x,\rho_E)\to0$ holds if and only if
\begin{equation}\label{eq:escape}
 \lim_{y\to\infty}\limsup_{x\to\infty}
 \frac{\#\{p\in\primes:p\le x,\ a_p\ne0,\
         \ell^2\mid a_p\text{ for some prime }\ell>y\}}{\pi(x)}=0.
\end{equation}
For the assertion $\sfcount(x)\sim\delta_E\pi(x)$ alone, a
necessary and sufficient condition is \eqref{eq:escape} with
the added restriction $q^2\nmid a_p$ for every prime $q\le y$.
\end{mainthm}

\subsection{A quantitative unconditional reduction}
For $x$ sufficiently large write $\mathcal L_x=\log x$ and
$\mathcal H_x=\log\log x$. Choose $c_E>0$ small enough for both Proposition~\ref{prop:cart}
and Step~1 in the proof of Corollary~\ref{cor:normal}, and fix $0<a<1/4$.
Suppressing the dependence on $a$, put
\begin{equation}\label{eq:cuts}
 Y_-(x)=c_E(\mathcal L_x/\mathcal H_x)^{1/2},\quad
 Y_+(x)=x^{1/4}\mathcal L_x^{-a},\quad
 e_x=\frac{1}{\mathcal L_x^{1/4}\mathcal H_x^{3/4}}
     +\frac{\mathcal H_x^2}{\mathcal L_x^{1/2-2a}}.
\end{equation}
On the prime space with probability $\Pr_x^*$ define the events
\begin{align*}
 \mathscr W_x&=\{p:\ell^2\mid a_p\text{ for some prime } Y_-(x)<\ell\le Y_+(x)\},\\
 \mathscr A_x&=\{p:q^2\nmid a_p\text{ for all primes }q\le Y_-(x)\}.
\end{align*}

\begin{mainthm}[Discrepancy on a moving interval]\label{thm:E}
Unconditionally, as $x\to\infty$,
\begin{align}
 d_{\rm TV}(\mathbb P_x,\rho_E)
   &=\Pr_x^*(\mathscr W_x)+O_E(e_x),\label{eq:windowtv}\\
 \delta_E-\frac{\sfcount(x)}{\pi(x)}
   &=\Pr_x^*(\mathscr W_x\cap\mathscr A_x)+O_E(e_x).
   \label{eq:windowsf}
\end{align}
In particular, convergence of the full law is equivalent to
$\Pr_x^*(\mathscr W_x)\to0$, and the squarefree asymptotic is
equivalent to $\Pr_x^*(\mathscr W_x\cap\mathscr A_x)\to0$.
\end{mainthm}

For any fixed $a<1/8$ in this range the errors are
$O_E(\mathcal L_x^{-1/4}\mathcal H_x^{-3/4})$ for both the law
and squarefreeness.
Taking $a$ closer to $1/4$ shortens the remaining interval at the
expense of a slower decay of the error.
At the lower endpoint, an abelian quotient detects the second
digit of the trace modulo a prime square. The upper one comes from an unconditional
bound for the frequency of a single cofactor, uniform in that
cofactor. Corollary~\ref{cor:mass} evaluates the two probabilities
under ERH. Proposition~\ref{prop:witness} shortens the same interval without a
zero hypothesis. Put $L=\log x$, $H=\log L$. For any $0\le b\le H/100$
one may use $Z_b^*(x)=x^{1/4}L^{-1/4}e^{-b}$ as the upper endpoint,
with error $O_E(\sqrt{(\log H+b)/H})$ in both comparisons. This
error tends to zero for $b=o(H)$. The saving comes from a prime
divisor of $a_p$ at which the Frobenius polynomial splits.

\subsection{The squarefree asymptotic under ERH}
The full zero hypothesis used for the sharp counting error is
\begin{equation*}\tag{ERH}\label{eq:ERH}
 \text{For every number field }K,\quad
 \zeta_K(s)=0,\quad 0<\Re s<1
 \quad\Longrightarrow\quad \Re s=1/2 .
\end{equation*}
We use \eqref{eq:ERH} as a hypothesis. For the corresponding
statement about the classical Dedekind zeta function see the preprint
\cite[Theorem~1.1]{OAI}. Equation \eqref{eq:ERH} supplies both lines
of \eqref{eq:H} at $\beta=\gamma=1/2$ and allows arbitrarily many
auxiliary primes in one term of the second moment.

\begin{mainthm}[An unconditional upper bound and an asymptotic under ERH]\label{thm:F}
Without any zero hypothesis, for $x$ sufficiently large,
\begin{equation}\label{eq:upper4}
 \sfcount(x)\le \delta_E\pi(x)
       +O_E\left(\frac{\pi(x)}{\mathcal L_x^{1/4}\mathcal H_x^{3/4}}\right).
\end{equation}
Under \eqref{eq:ERH}, uniformly for $Z\ge1$ and for all
$F:\N\to\C$ with $|F|\le1$, one has
\begin{align}
 T_E(x,Z)&\ll_E \frac{x}{Z\log x}
            +\frac{x^{31/32}}{(\log x)^{7/16}},\label{eq:alltail}\\
 \sum_{\substack{p\in\primes,\ p\le x\\ a_p\ne0}} F(D(a_p))
 &=\Li(x)\sum_{d\ge1}F(d)\rho_E(d)
       +O_E\left(\frac{x^{31/32}}{(\log x)^{7/16}}\right).
       \label{eq:alllaw}
\end{align}
In particular, under \eqref{eq:ERH},
\[
 \sfcount(x)=\delta_E\Li(x)+O_E(x^{31/32}(\log x)^{-7/16}),
 \qquad
 d_{\rm TV}(\mathbb P_x,\rho_E)\ll_E x^{-1/32}(\log x)^{9/16}.
\]
\end{mainthm}

\subsection{Valuations and splitting types}\label{sec:observed}
Keep $L=\log x$ and $H=\log L$. First take $y=Y_-(x)$ and
$2\le z\le y$. For a prime in the probability space of
Theorem~\ref{thm:D}, let $X_\ell=0$ if $\ell\nmid a_p$ and otherwise set
\[
 X_\ell=(v_\ell(a_p),\lambda_\ell(-p))
 \qquad(\ell\text{ odd},\ \ell\ne p).
\]
For $\ell=2$ or $\ell=p$ use sign $+1$ when $\ell\mid a_p$.
The signs $+1$ and $-1$ at an odd $\ell\ne p$ dividing the trace
correspond respectively to two distinct linear factors and an
irreducible quadratic modulo $\ell$. Define $X_\ell^\Gamma$ by the
same rules with $\tr g_\ell$ and $\det g_\ell$ in place of $a_p$
and $p$, using sign $+1$ at two. The infinite valuations form a
Haar-null set by Proposition~\ref{prop:haar}. Write $\mathbf X_z$
and $\mathbf X_z^\Gamma$ for the vectors of these coordinates
at primes $\ell\le z$ and $\operatorname{Law}$ for a distribution.
We use the half-sum definition of total variation on every
countable state space.

\begin{center}
\begin{minipage}{.97\linewidth}
\centering
{\small\scshape Square divisors and local observations}\par\medskip
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,
 box/.style={draw=black!52,rounded corners=2pt,fill=black!3,
  inner xsep=8pt,inner ysep=6pt,align=center},
 arr/.style={->,line width=.55pt,draw=black!74}]
 \node[box] (both) at (0,0) {$(D(a_p),\mathbf X_z)$};
 \node[box] (full) at (7.1,0) {$D(a_p)$};
 \node[box] (cutboth) at (0,-1.65) {$(D_y(a_p),\mathbf X_z)$};
 \node[box] (cut) at (7.1,-1.65) {$D_y(a_p)$};
 \draw[arr] (both)--node[above]{forget the local observations}(full);
 \draw[arr] (cutboth)--node[below]{forget the local observations}(cut);
 \draw[arr] (both)--node[right]{truncate at $y$}(cutboth);
 \draw[arr] (full)--node[right]{truncate at $y$}(cut);
\end{tikzpicture}
\end{minipage}
\end{center}
On the right, a trace can pass the test $D_y(a_p)=1$ and still have a
square divisor with prime root above $y$. Theorem~\ref{thm:E} locates
this loss. Along the top row, Theorem~\ref{thm:G} compares the discrepancy
between the prime and Haar laws before and after forgetting $\mathbf X_z$.

Let $h:\N\to[0,1]$ satisfy $h(d')\le h(d)$ whenever $d\mid d'$.
For a vector value $\mathbf v$ define the signed mass
\[
 m_h(\mathbf v)=
 \E_\Gamma[h(D_\Gamma)\one_{\mathbf X_z^\Gamma=\mathbf v}]
 -\E_x^*[h(D(a_p))\one_{\mathbf X_z=\mathbf v}].
\]
Put $u=H/\log z$ and $\varepsilon_c=\exp(-c\min(H,u\log(2u)))$.

\begin{mainthm}[A one-sided law for all local tests]\label{thm:G}
For some $c>0$, uniformly in $z$ and $h$, unconditionally,
\begin{align}
 \sum_{\mathbf v}|m_h(\mathbf v)|
  &=\E_\Gamma h(D_\Gamma)-\E_x^* h(D(a_p))+O_E(\varepsilon_c),
       \label{eq:mono}\\
 d_{\rm TV}\big(\operatorname{Law}(D(a_p),\mathbf X_z),
       \operatorname{Law}(D_\Gamma,\mathbf X_z^\Gamma)\big)
  &= d_{\rm TV}(\mathbb P_x,\rho_E)+O_E(\varepsilon_c).
       \label{eq:jointfull}
\end{align}
\end{mainthm}
Theorem~\ref{thm:joint} gives the comparison with $D_y(a_p)$
needed in the proof of Theorem~\ref{thm:G} in \sref{sec:joint}.
In particular, take $h=\one_{\{1\}}$ and $\log z=o(H)$. Then the
discrepancy in the entire subdistribution of signs and valuations
among squarefree traces tends to zero if and only if
$\sfcount(x)/\pi(x)\to\delta_E$. For every event $B$ of observed
vectors, the proof also gives
\[
 \Pr_x^*(D(a_p)=1,\ \mathbf X_z\in B)
 \le \Pr_\Gamma(D_\Gamma=1,\ \mathbf X_z^\Gamma\in B)
             +O_E(\varepsilon_c).
\]
The bound is an absolute error, uniform over sets $B$ varying with
$x$. Taking $h(d)=\one_{d\le w}$ gives the same assertion for
$D\le w$ for all $w\ge1$.

There are two further distributional questions. For the first,
let $2\le z\le x$ and compare $(D_b(a_p),\mathbf X_z)$ with
$(D_\Gamma,\mathbf X_z^\Gamma)$, where $D_\infty=D$.
Theorem~\ref{thm:tv-six} gives convergence in total variation
exactly when $\log z=o(\log x)$. For $b=x^{1/24}$ the sufficient
direction uses $\mathcal Z(K,0.8749)$ for all number fields $K$,
the input recorded in \cite[Theorem~17.1 and Corollary~19.2(1)]{Liu}.
For $b=\infty$ it uses \eqref{eq:ERH} or one of the two
alternatives in Lemma~\ref{lem:joint-input}. The necessary direction
in both cases already follows from Hasse's bound and the support
of the Haar law. Under the same hypothesis at $0.8749$,
Corollary~\ref{cor:squarefree-signs} characterizes convergence for the
subdistribution restricted to squarefree traces by the two conditions
$\log z=o(\log x)$ and $\sfcount(x)/\pi(x)\to\delta_E$.

For the second question, let $C_+(p)$ and $C_-(p)$ count the
distinct prime divisors $\ell\notin S$, $\ell\ne p$ of $a_p$
at which $T^2+p$ splits or is irreducible, respectively. We also consider the analogous counts for $c_p=a_p/D(a_p)^2$, retaining
only odd valuations. Under $\mathcal Z(K,0.8749)$ for all number
fields $K$, with $m_x=\frac12\log\log x$, the two counts
centered at $m_x$ and divided by $\sqrt{m_x}$ converge jointly to
independent standard normal variables. Under the same respective
inputs for $b=x^{1/24}$ and $b=\infty$, Theorem~\ref{thm:normal-six}
proves an error of optimal order $O_E(m_x^{-1/2})$, uniformly over
rectangles with sides parallel to the axes and all events $D_b(a_p)\in A$. Taking $A=\N$ gives the
normal approximation for the unrestricted counts already under the
input at $0.8749$. Under the stronger input for $b=\infty$, taking $A=\{1\}$ gives
the normal approximation conditional on a squarefree trace. Indeed,
the squarefree asymptotic under this input bounds the conditioning
probability away from zero for large $x$. Unconditionally, Corollary~\ref{cor:normal}
gives independent normal limits when one counts divisors through
$Y_-(x)$, including for traces that pass the small-square sieve.

\subsection{Relation to earlier work}
The fixed-curve question is different in scope from the averages
for $X^2-4Y$ and $Y+1-X$ in \cite[Theorems~2.3--2.4]{ADHT}.
For a fixed squarefree $c\ne0$, Corollary~\ref{cor:poly} also
determines the density for $cX$ and $cXY$ as soon as the squarefree asymptotic for $X$ holds.
The full law is unnecessary for this implication. In the companion article \cite[Theorem~A]{Family}, one curve is chosen for each integral
non-CM $j$ with $|j|\le J$. As $x\to\infty$ and $J/x\to\infty$, the
squarefree proportions approach their individual predicted densities in
mean square, unconditionally. Here the quantifier is a prescribed
$E/\Q$, including a curve of nonintegral $j$. The proofs below start
with the division fields of that curve. ADHT for general polynomials,
Lang--Trotter for a prescribed trace, and Koblitz for prime group
orders ask for further information.

Zywina's thin-set sieve \cite[Theorem~1.6 and \S1.5]{LS}
covers the maps $(u,v)\mapsto(cu^2,v)$ for fixed $c\ne0$.
The images are Zariski dense, since a polynomial vanishing on
one such image must have all its coefficients in the second
variable vanishing at every $cu^2$. For squares, his bound under
the generalized Riemann hypothesis for Dedekind zeta functions
is $O_E(x^{21/22}/(\log x)^{9/11})$, including trace zero.
Under \eqref{eq:H} at $\beta=\gamma=1/2$, \eqref{eq:cofactor} and
Corollary~\ref{lem:zero} give $O_E(x^{7/8})$. The factor
$A(|c|)/\sqrt{|c|}$ permits summation as $c$ varies.
Zywina \cite[Theorem~1.2]{Zyw} obtains a stronger estimate
for the zero trace itself.

Cojocaru and Meyer \cite[Propositions~6--7 and Lemma~8]{CM}
use the projective field to test trace divisibility and count the
corresponding matrices at odd primes and their squares.
Our cofactor estimate uses the square-sieve principle of
Heath-Brown \cite{HB}, its application to Frobenius fields by
Cojocaru, Fouvry and Murty \cite{CFM}, and abelian extensions
over fields of lines as in \cite{Zyw}. Cojocaru and Fitzpatrick
\cite[(11)--(12)]{CF} sum a tail over the squarefree cofactors
of $4p-a_p^2$. Here, for $a_p=cd^2$, we keep the condition
$|c|\mid a_p$ in the second moment. At each auxiliary prime the
test detects a quadratic character incompatible with that identity.
Centering the test makes its value positive on every target prime,
including when the Frobenius matrix has no rational eigenline
at the auxiliary prime. For centered local functions in this
setting compare Bella\"iche \cite[\S4.3.3]{Bell}. The correction
to the independent Euler factors at exceptional primes follows
the entanglement method of \cite{Brau}.

Cojocaru, Davis, Silverberg and Stange \cite[Theorem~3]{CDSS}
prove a normal limit for the number of distinct prime divisors
of the full trace under the generalized Riemann hypothesis. The
Kubilius model of Gorodetsky \cite{Gor} compares small prime
factors of sequences with positive level of distribution in total
variation. Here the sign at each prime records splitting in a
polynomial that varies with $p$. The joint approximation keeps this
sign, the valuation and the global square part, and accounts for
dependence among the exceptional coordinates.

\subsection{Proof routes and their hypotheses}\label{sec:proof-routes}
{\interlinepenalty=10000 An arrow points from an input to the proof that uses it. Where arrows meet, the indicated inputs are used together unless the box says \emph{either}. Darker boxes designate starting points. A dashed outline marks an assumed hypothesis. At a fork the branches can be read separately after their common inputs. Each caption links directly to the corresponding proofs.\par}
\begingroup
\tikzset{
 fr/.style={draw=black!65,rounded corners=1.5pt,fill=black!4,align=center,font=\fontsize{8.8}{10.5}\selectfont,inner xsep=3pt,inner ysep=3pt,minimum height=.94cm,text width=4.04cm},
 fs/.style={fr,fill=black!17},fh/.style={fs,densely dashed,line width=.6pt},
 ff/.style={draw=black!55,rounded corners=4pt,line width=.5pt},
 ft/.style={fill=white,inner sep=2pt,font=\small\bfseries},
 fa/.style={-{Stealth[length=1.6mm,width=1.2mm]},line width=.5pt,draw=black!85},
 fhalf/.style={text width=6.50cm},flong/.style={text width=13.36cm}}
\begin{figure}[!ht]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[ff] (0,0) rectangle (14.8,-9.1);
\node[ft] at (7.4,0) {From division fields to squarefree traces};
\node[fh,flong] (h) at (7.4,-0.93) {Assume \eqref{eq:H} on the fields of \sref{sec:hyp}. For the tail and the limiting laws additionally require $4\beta+3\gamma<4$.};
\node[fr,fhalf] (small) at (3.85,-2.48) {Prime sums in \sref{sec:prime}, Appendix~\ref{app:explicit}\\ Projective hypothesis only, Proposition~\ref{prop:sharp}};
\node[fr,fhalf] (mixed) at (10.95,-2.48) {Pairs of lines and centered tests in \sref{sec:perm}--\sref{sec:mixed}\\ Mixed moment, Proposition~\ref{prop:mixed}};
\node[fr,fhalf] (weights) at (3.85,-4.05) {Projective case of the moment, Corollary~\ref{lem:zero}\\ Weight averages, Lemma~\ref{lem:averages}};
\node[fr,fhalf] (cof) at (10.95,-4.05) {Theorem~\ref{thm:B}, cofactor estimate \eqref{eq:cofactor}\\ Keep $|c|\mid a_p$ in the second moment};
\node[fr,flong] (tail) at (7.4,-5.6) {Theorem~\ref{thm:B}, tail \eqref{eq:tail}. Lemmas~\ref{lem:medium} and~\ref{lem:gain} combine the cofactor estimate with divisibility bounds.};
\node[fr,flong] (full) at (7.4,-7.05) {Theorem~\ref{thm:C}. Use the tail, small-modulus counts and the Haar law of Proposition~\ref{prop:haar} in the inversion and transfer of Lemma~\ref{lem:short} and Corollary~\ref{cor:loggain}.};
\node[fr,flong] (atom) at (7.4,-8.43) {Theorem~\ref{thm:A}. Test at $D=1$. Local matrix counts (Lemma~\ref{lem:density}) give $\rho_E(1)=\delta_E>0$ in Proposition~\ref{prop:haar} unconditionally.};
\draw[fa] (h.south -| small.north)--(small.north);
\draw[fa] (h.south -| mixed.north)--(mixed.north);
\draw[fa] (mixed)--(cof);
\draw[fa] (mixed.south west)--(weights.north east);
\draw[fa] (weights.south)--(weights.south |- tail.north);
\draw[fa] (cof.south)--(cof.south |- tail.north);
\draw[fa] (tail)--(full);
\draw[fa] (small.west)--(.23,-2.48) |- (full.west);
\draw[fa] (full)--(atom);
\draw[ff] (0,-9.87) rectangle (14.8,-13.36);
\node[ft] at (7.4,-9.87) {How the stronger counting error enters};
\node[fh,fhalf] (erh) at (3.85,-10.92) {Assume Dedekind \eqref{eq:ERH}. Small-modulus bounds then hold at $\beta=\gamma=1/2$.};
\node[fr,fhalf] (amp) at (10.95,-10.92) {Proposition~\ref{prop:amp}. Products of auxiliary tests improve the cofactor bound.};
\node[fr,flong] (strong) at (7.4,-12.53) {Theorem~\ref{thm:F}, conditional part. Lemma~\ref{lem:gain} and Corollary~\ref{cor:loggain} transfer the amplified bound to the tail and the law, with counting error $O_E(x^{31/32}(\log x)^{-7/16})$.};
\draw[fa] (erh)--(amp);
\draw[fa] (erh.south)--(erh.south |- strong.north);
\draw[fa] (amp.south)--(amp.south |- strong.north);
\end{tikzpicture}
\caption{Proofs of \hyperref[pf:B1]{B (cofactors)}, \hyperref[pf:B2]{B (tail)},
\hyperref[pf:C]{C}, \hyperref[pf:A]{A}, and \hyperref[pf:F2]{F under ERH}. Corollary~\ref{cor:alt} gives an alternative with main term in $\pi(x)$ under its relative hypotheses. The two relative conditions \eqref{eq:shortprojective} and \eqref{eq:shortmixed} of Theorem~\ref{thm:shortstrip} give a logarithmic error.}\label{fig:route-count}
\end{figure}
\begin{figure}[!ht]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[ff] (0,0) rectangle (14.8,-6.05);
\node[ft] at (7.4,0) {Unconditional criteria and the direct upper bound};
\node[fs] (local) at (2.6,-1.0) {Haar law and fixed-level Chebotarev\\ Proposition~\ref{prop:haar}, Lemma~\ref{lem:finite}};
\node[fs] (squares) at (7.4,-1.0) {Prime and composite square levels\\ Propositions~\ref{prop:cart}, \ref{prop:cartlift}};
\node[fs] (upper) at (12.2,-1.0) {Small cofactors for squares with root $>Y_+(x)$\\ Proposition~\ref{prop:log}};
\node[fr] (d) at (2.6,-2.65) {Theorem~\ref{thm:D}\\ Compare at fixed $y$ and let $y\to\infty$ after $x\to\infty$.};
\node[fr] (trunc) at (7.4,-2.65) {Lemma~\ref{lem:growing}\\ Compare truncated laws at $y=Y_-(x)$.};
\node[fr] (e) at (12.2,-4.52) {Theorem~\ref{thm:E}\\ Express the two discrepancies as probabilities on a moving interval.};
\node[fr,fhalf] (f) at (4.55,-4.52) {Theorem~\ref{thm:F}, unconditional part\\ Use $\{D=1\}\subseteq\{D_y=1\}$ and bound the omitted Haar mass by Lemma~\ref{lem:density}.};
\draw[fa] (local)--(d);
\draw[fa] (squares)--(trunc);
\draw[fa] (upper)--(e);
\draw[fa] (trunc.south east)--(e.north west);
\draw[fa] (trunc.south)--(f.north east);
\draw[ff] (0,-6.85) rectangle (14.8,-15.5);
\node[ft] at (7.4,-6.85) {The shorter interval and the remaining estimate};
\node[fs] (split) at (2.6,-7.93) {One split prime divisor in the cofactor estimate\\ Proposition~\ref{prop:branch}};
\node[fs] (missing) at (7.4,-7.93) {Bound traces without a split witness\\ Lemmas~\ref{lem:witcheb}, \ref{lem:witnone}};
\node[fs] (comp) at (12.2,-7.93) {Bound repeated factors at composite square levels\\ Proposition~\ref{prop:cartlift}};
\node[fr,flong] (wit) at (7.4,-9.58) {Proposition~\ref{prop:witness}. Keep multiplicities and bound the tail above $Z_b^*(x)=x^{1/4}(\log x)^{-1/4}e^{-b}$.};
\node[fr,fhalf] (profile) at (3.85,-11.2) {Corollary~\ref{cor:profile}. Combine the tail with Lemma~\ref{lem:growing} to measure the loss at each atom.};
\node[fr,fhalf] (partition) at (10.95,-11.2) {At $d=1$, partition by the least failing prime in \eqref{eq:first-failure-bound}. Use \eqref{eq:growing} and Lemma~\ref{lem:descent4} for the small sieve.};
\node[fr,fhalf] (all) at (3.85,-13.0) {The full law is equivalent to vanishing of the total loss across all atoms in \eqref{eq:profile}.};
\node[fr,fhalf] (iff) at (10.95,-13.0) {At $b=0$, the sum in \eqref{eq:last} is $o(\pi(x))$ if and only if the squarefree asymptotic holds.};
\node[fr,flong] (open) at (7.4,-14.67) {\textbf{Open estimate.} Prove that the sum in \eqref{eq:last} is $o(\pi(x))$ for the given curve. Each prime failing the sieve in the interval is counted once.};
\draw[fa] (split.south)--(split.south |- wit.north);
\draw[fa] (missing.south)--(missing.south |- wit.north);
\draw[fa] (comp.south)--(comp.south |- wit.north);
\draw[fa] (wit.south -| profile.north)--(profile.north);
\draw[fa] (wit.south -| partition.north)--(partition.north);
\draw[fa] (profile)--(all);
\draw[fa] (partition)--(iff);
\end{tikzpicture}
\caption{Proofs of \hyperref[pf:D]{D}, \hyperref[pf:E]{E}, the
\hyperref[pf:F1]{unconditional upper bound in F}, and the
\hyperref[eq:first-failure-bound]{disjoint counting criterion}. The moving lower cutoff already gives the upper bound in Theorem~\ref{thm:F}. A bound for small cofactors controls the tail above the upper endpoint. The signed version of Corollary~\ref{cor:profile} additionally uses Theorem~\ref{thm:joint}.}\label{fig:route-unconditional}
\end{figure}
\begin{figure}[!ht]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[ff] (0,0) rectangle (14.8,-5.27);
\node[ft] at (7.4,0) {Short observations without a zero hypothesis};
\node[fs,fhalf] (arith) at (3.85,-1.02) {Haar factors and small-level Chebotarev\\ Lemmas~\ref{lem:density} and~\ref{lem:witcheb}};
\node[fs,fhalf] (cut) at (10.95,-1.02) {Prime-square estimates and truncated inversion\\ Proposition~\ref{prop:cart} and Lemma~\ref{lem:growing}};
\node[fr,flong] (joint) at (7.4,-2.57) {Theorem~\ref{thm:joint}. Compare $D_{Y_-}(a_p)$ and its signed observations with the joint Haar model.};
\node[fr,fhalf] (g) at (3.85,-4.16) {Theorem~\ref{thm:G}. For $\log z=o(\log\log x)$ adjoining signs and valuations changes the discrepancy of the full square-part law by $o(1)$.};
\node[fr,fhalf] (normalcut) at (10.95,-4.16) {Corollary~\ref{cor:normal}. Extend the short signed counts to $Y_-(x)$ and obtain two independent normal limits.};
\draw[fa] (arith.south)--(arith.south |- joint.north);
\draw[fa] (cut.south)--(cut.south |- joint.north);
\draw[fa] (joint.south -| g.north)--(g.north);
\draw[fa] (joint.south -| normalcut.north)--(normalcut.north);
\draw[ff] (0,-6.02) rectangle (14.8,-16.5);
\node[ft] at (7.4,-6.02) {The observation threshold and unrestricted prime-divisor counts};
\node[fh,fhalf] (zh) at (3.85,-7.12) {For $b=x^{1/24}$, assume $\mathcal Z(K,0.8749)$ for every number field $K$.};
\node[fh,fhalf] (fh) at (10.95,-7.12) {For $b=\infty$, assume \emph{either} \eqref{eq:ERH} or one of the two alternatives in Lemma~\ref{lem:joint-input}.};
\node[fr,fhalf] (zcut) at (3.85,-8.77) {Use the congruence estimate \eqref{eq:powerclasses} and the truncated law \eqref{eq:powerlocal} from Theorem~\ref{thm:stripnew}.};
\node[fr,fhalf] (ftail) at (10.95,-8.77) {Use projective congruence counts and the full tail from Theorem~\ref{thm:B} or Corollary~\ref{cor:alt}.};
\draw[fa] (zh)--(zcut);
\draw[fa] (fh)--(ftail);
\node[fr,fhalf] (inputy) at (3.85,-10.39) {Lemma~\ref{lem:joint-input} for $D_{x^{1/24}}$\\ Congruence estimates and truncated tail};
\node[fr,fhalf] (inputf) at (10.95,-10.39) {Lemma~\ref{lem:joint-input} for $D_\infty=D$\\ Congruence estimates and full tail};
\draw[fa] (zcut)--(inputy);
\draw[fa] (ftail)--(inputf);
\node[fr,flong] (choose) at (7.4,-11.85) {Fix \emph{either} choice of $b$ and use the corresponding estimates of Lemma~\ref{lem:joint-input} throughout.};
\draw[fa] (inputy.south)--(inputy.south |- choose.north);
\draw[fa] (inputf.south)--(inputf.south |- choose.north);
\node[fr,fhalf] (threshold) at (3.85,-13.55) {Block comparison in Theorem~\ref{thm:tv-six} gives sufficiency when $\log z=o(\log x)$. Hasse and Haar support give necessity unconditionally.};
\node[fr,fhalf] (point) at (10.95,-13.55) {Lemma~\ref{lem:anti-six}. Bound the probability of a single count value with a prescribed divisor.};
\draw[fa] (choose.south -| threshold.north)--(threshold.north);
\draw[fa] (choose.south -| point.north)--(point.north);
\node[fr,flong] (normal) at (7.4,-15.54) {Theorem~\ref{thm:normal-six}. Use the block comparison from the threshold proof and the point bound to include all prime divisors. The two normals are independent, with optimal uniform error of order $(\log\log x)^{-1/2}$.};
\draw[fa] (threshold.south)--(threshold.south |- normal.north);
\draw[fa] (point.south)--(point.south |- normal.north);
\end{tikzpicture}
\caption{Proofs of \hyperref[pf:G]{G},
\hyperref[pf:threshold]{the observation threshold}, and
\hyperref[pf:normal]{the bivariate normal law}. In the lower panel $b$ specifies the square part in the joint law. Taking $A=\N$ in \eqref{eq:normal-all} counts prime divisors outside $S$ without a size cutoff under the $0.8749$ hypothesis.}\label{fig:route-signs}
\end{figure}
\endgroup

\subsection{How the two factorization questions meet}
For a nonzero trace, write $a_p=cD(a_p)^2$. Local densities determine a
candidate law for $D(a_p)$, including its squarefree atom $D(a_p)=1$.
To pass to prime counts one must bound the traces lost on removing a
cutoff on the square divisors. In the conditional argument the
cofactor estimate of Theorem~\ref{thm:B} bounds that loss with
multiplicity. Inversion gives the full law in Theorem~\ref{thm:C}.
Taking its atom at one proves Theorem~\ref{thm:A}. The positivity of
that atom is a consequence of Proposition~\ref{prop:haar}.

For the unconditional argument a finite sieve gives an upper bound.
A prime that passes this sieve can still have a square divisor with
prime root above the cutoff. Theorem~\ref{thm:E} localizes the possible
loss. Proposition~\ref{prop:witness} shortens the interval by counting
traces with a split prime divisor. Counting each lost prime by its
\emph{first} square obstruction then gives the exact outstanding
estimate \eqref{eq:last}. For a prescribed value of $D$, the corresponding
argument gives the separate deficits in \sref{sec:last}.

The splitting type used to detect large squares is itself an observable
of $T^2-a_pT+p$. In \sref{sec:joint} we retain its value at every
observed prime and ask what this adds to the discrepancy of the square
part. Theorem~\ref{thm:G} answers the short-range question without a
zero hypothesis. For longer observations, the size of the product of the
observed divisors limits what can occur. This yields the necessary range
in Theorem~\ref{thm:tv-six}. A quantitative comparison of small prime
factors and a point-probability estimate at the boundary of a rectangle
give the two normal counts in Theorem~\ref{thm:normal-six}.

For the explicit evaluation for Serre curves (curves with $[\mathcal G:\Gamma]=2$) one may pass directly from
Proposition~\ref{prop:haar} to Appendix~\ref{sec:serre}.
Appendix~\ref{app:explicit} supplies the analytic estimates used in the
conditional sieve. Appendices~\ref{sec:relative} and \ref{sec:shortstrip}
give alternative analytic inputs. Appendix~\ref{sec:toros6} proves an
unconditional relative prime-count estimate at two congruence levels.
Appendix~\ref{sec:barrera6} determines the least subgroup index needed
to detect the second trace digit by induction from abelian quotients. Appendix~\ref{sec:highpowers} treats
higher powers of trace divisors. Appendices~\ref{app:collision-models}
and \ref{sec:ventanas6} examine the information about trace multiplicities
needed to go beyond local counts.

\subsection{Which estimates give a squarefree asymptotic?}\label{sec:inputs-guide}
The table separates the assumptions for the fixed curve. The
parameters $\mathcal L_x,\mathcal H_x$ are as in \eqref{eq:cuts}.
The counting estimates in the final two rows are uniform over all complex tests bounded by one in absolute value, including the squarefree indicator.
\par\smallskip
\begingroup\small
\renewcommand{\arraystretch}{1.28}
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.275\linewidth}>{\raggedright\arraybackslash}p{.205\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Assumption & Reference & Conclusion \\
\midrule
None beyond the assumptions on $E$
 & Proposition~\ref{prop:haar}, Theorems~\ref{thm:D} and~\ref{thm:E}, and \eqref{eq:upper4}
 & $\delta_E>0$, the upper bound \eqref{eq:upper4}, and exact criteria for the lower bound and the full law. \\
$\mathcal Z(K,0.8749)$ for all $K$
 & Theorem~\ref{thm:stripnew}
 & The loss is confined to $(x^{1/24},x^{7/32}]$ up to a power saving. The loss itself still has to be bounded. \\
Relative nonvanishing as in Corollary~\ref{cor:alt}
 & Corollary~\ref{cor:alt}
 & A power-saving asymptotic relative to $\pi(x)$ under its stated exponent condition. \\
Two relative conditions at height at most one
 & Theorem~\ref{thm:shortstrip}
 & The full law and the squarefree proportion have error
 $O_E(\mathcal L_x^{-1/4}\mathcal H_x^{-3/4})$. \\
\eqref{eq:H} with $4\beta+3\gamma<4$
 & Theorems~\ref{thm:A}--\ref{thm:C}
 & The counting error is $O_E(x^\kappa\mathcal L_x^{-1/4})$. \\
\eqref{eq:ERH}
 & Theorem~\ref{thm:F}
 & The counting error improves to $O_E(x^{31/32}\mathcal L_x^{-7/16})$. \\
\bottomrule
\end{tabularx}
\endgroup
\par\smallskip
The rows give separate implications. In particular the relative
conditions of Appendix~\ref{sec:shortstrip} are a sufficient
alternative to a global zero hypothesis. Section~\ref{sec:last}
formulates the remaining estimate entirely in terms of the traces.

\subsection{Notation for the main comparisons}\label{sec:notation-guide}
The same trace gives rise to different counts when several squares
divide it.
\par\medskip
\begingroup\small
\renewcommand{\arraystretch}{1.32}
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Symbols & Meaning \\
\midrule
$G_m,\ \Gamma_m,\ P_m$ & Full finite matrix group, actual image,
and the field cut out by the projective representation. \\
$\nu(m),\ \rho_E(d),\ \delta_E$ & Haar probabilities of trace divisibility
by $m$, square part $d$, and squarefree trace, respectively. \\
$D(n),\ D_y(n)$ & Largest positive integer whose square divides $n$
and its largest divisor supported on primes through $y$. \\
$M_d(x),\ M_*(x)$ & Counts of good primes with nonzero trace, with
square part $d$ and with any square part, respectively. \\
$\mathbb P_x,\ \Pr_x^*$ & Law of $D(a_p)$ and the underlying uniform
probability on the $M_*(x)$ primes. \\
$N_c(x),\ T_E(x,Z)$ & Primes with trace $cd^2$ for fixed $c$,
and pairs $(p,d)$ with $d>Z$ and $d^2\mid a_p\ne0$. \\
$\mathscr A_x,\ \mathscr W_x$ & Passing the lower sieve, and having
at least one prime square divisor with root in the remaining interval. \\
$\mathbf X_z,\ \mathbf X_z^\Gamma$ & Signed valuations through $z$
on the prime and Haar spaces. \\
\bottomrule
\end{tabularx}
\endgroup
\par\medskip
For example, a trace $5^2\,7^2$ contributes one prime to $M_{35}(x)$
and three pairs to $T_E(x,3)$, with $d=5,7,35$. Its least prime
square divisor is $5^2$. Only this first failure matters for the
squarefree count.

\part{The local law and the squarefree constant}

\section{Division fields and the local distribution}\label{sec:local}
We first compute the distribution under Haar probability.
This calculation uses no prime-counting estimate. We then apply
Chebotarev's theorem one fixed modulus at a time to identify
the precise tail conditions in Theorem~\ref{thm:D}.

\subsection{Independence outside a finite set}
Write $\mathcal G_\ell=\GL_2(\Z_\ell)$, so
$\mathcal G=\prod_\ell\mathcal G_\ell$. The group $G_\ell$ without
calligraphic type is the finite reduction $\GL_2(\F_\ell)$.
For a finite set $T$ of primes, write $\operatorname{pr}_T$ for
projection to the components in $T$. Let $S_0$ be the set of
prime divisors of $M_E$. If $T\supseteq S_0$, any element of
$\mathcal G$ that is the identity at all primes in $T$ reduces
to the identity modulo $M_E$. It therefore belongs to $\Gamma$.
Given $g\in\Gamma$, multiply it by the element with components
$I$ on $T$ and $g_\ell^{-1}$ off $T$. This realizes
$\operatorname{pr}_T(g)$ in $\Gamma$ with identity components
off $T$. Multiplying again by arbitrary components off $T$
proves the direct product decomposition for $T$. In particular
\begin{equation}\label{eq:indep}
 \Gamma=\operatorname{pr}_S(\Gamma)
              \times\prod_{\ell\notin S}\mathcal G_\ell .
\end{equation}
Normalized Haar measure is the product measure here, since
the latter is translation invariant and has total mass one.
In particular, if $(m,u)=1$ and no prime dividing $u$ lies in $S$,
the Chinese remainder identification gives
\[
 \Gamma_{mu}=\Gamma_m\times G_u
    =\Gamma_m\times\prod_{q^j\parallel u}G_{q^j}.
\]
Indeed, each invertible matrix modulo $q^j$ lifts entry by
entry to one in $\mathcal G_q$, independently of the components
at the primes dividing $m$. Each fibre of the reduction on $\Gamma$
is a coset of its kernel. Thus the induced probability is uniform
on the displayed product, with no restriction on the number of
prime factors of $u$.

Put $I_E=[\mathcal G:\Gamma]$. This index is finite because
$\Gamma$ contains the kernel of a map to a finite group.
The same lifting argument at all prime divisors of $m$ shows
that $\mathcal G\to G_m$ is surjective. The induced map of left coset
sets $\mathcal G/\Gamma\to G_m/\Gamma_m$ is therefore surjective,
so $[G_m:\Gamma_m]\le I_E$. Throughout, $\zeta(2)=\zeta_{\Q}(2)=\sum_{n\ge1}n^{-2}$.

\begin{lemma}\label{lem:density}
For $m\ge1$ the proportion of matrices in $G_m$ with trace
zero modulo $m$ is
\begin{equation}\label{eq:full}
 \frac1m\prod_{\ell\mid m}(1-\ell^{-2})^{-1}.
\end{equation}
Consequently $\nu(m)\le I_E\zeta(2)/m$.
\end{lemma}
\begin{proof}
\step{1}{Count over the residue field}
A matrix of trace zero over $\F_\ell$ has the form
$\left(\begin{smallmatrix}a&b\\c&-a\end{smallmatrix}\right)$,
so there are $\ell^3$ choices before imposing invertibility.
The determinant vanishes if $bc=-a^2$. For $a=0$ either
$b=0$ or $c=0$, giving $2\ell-1$ pairs after removing the double
count at $(0,0)$. For each of the $\ell-1$ nonzero values of $a$
one may choose $b\ne0$ freely and then $c$ is forced. There are
$2\ell-1+(\ell-1)^2=\ell^2$ singular matrices. The first column
of a basis matrix is nonzero and its second column avoids the
span of the first. The desired proportion is
\[
 \frac{\ell^3-\ell^2}{(\ell^2-1)(\ell^2-\ell)}
 =\frac{\ell}{\ell^2-1}.
\]
This also applies at $\ell=2$.

\step{2}{Lift through prime powers}
For $j\ge1$ fix an integral representative $A_0$ of an invertible
matrix modulo $\ell^j$. Its lifts modulo $\ell^{j+1}$ are
$A_0+\ell^j H$ with $H$ running over the $\ell^4$ two-by-two
matrices over $\F_\ell$. Every lift stays invertible. Only a
matrix of trace zero modulo $\ell^j$ can lift to one of trace
zero modulo $\ell^{j+1}$. In this case the condition is
\[
 \tr H\equiv-\frac{\tr A_0}{\ell^j}\pmod\ell .
\]
The two off-diagonal entries and one diagonal entry can be
chosen freely. The remaining entry is forced, giving $\ell^3$ lifts. Hence at $\ell^k$ the
proportion is $\ell^{1-k}\ell/(\ell^2-1)
=\ell^{-k}(1-\ell^{-2})^{-1}$.

\step{3}{Combine the factors and restrict the group}
The Chinese remainder theorem identifies $G_m$ with the product
of the prime-power groups, and trace zero is imposed separately
in each factor. Multiplication gives \eqref{eq:full}, also valid
at $m=1$ by the empty product convention. For any subset $C$
of $G_m$,
\[
 \frac{|C\cap\Gamma_m|}{|\Gamma_m|}
 \le [G_m:\Gamma_m]\frac{|C|}{|G_m|}.
\]
Apply this to the trace-zero subset. Expanding the geometric
series in the finite product in \eqref{eq:full} sums $n^{-2}$
over the integers supported on the primes dividing $m$.
This sum is at most $\zeta(2)$, which gives the claim.
\end{proof}

For $z\in\widehat\Z$ and $r\ge1$, the notation $r\mid z$
means $z\in r\widehat\Z$, or equivalently that $z$ reduces
to zero modulo $r$. Each event $r\mid\tr g$ is measurable
since it is a union of fibres of a finite reduction map. For each
$d\in\N$ we have the measurable event
\[
 \{D_\Gamma=d\}=\{d^2\mid\tr g\}\cap
       \bigcap_{\ell}\{(d\ell)^2\nmid\tr g\}.
\]
Indeed, once $d^2$ divides the trace, the remaining conditions
force $v_\ell(\tr g_\ell)$ to be $2v_\ell(d)$ or $2v_\ell(d)+1$
at every prime. The complement of the union of these events
over $d$ is $\{D_\Gamma=\infty\}$.

\begin{proposition}\label{prop:haar}
The random variable $D_\Gamma$ is finite almost surely and
for every $d\in\N$ one has
\begin{equation}\label{eq:rho}
 \rho_E(d)=\sum_{k\ge1}\mu(k)\nu((dk)^2),\qquad
 \rho_E(d)\le\nu(d^2)\ll_E d^{-2}.
\end{equation}
Its mass at $1$ is the positive constant \eqref{eq:constant}.
If all prime divisors of $d$ lie outside $S$, then
\begin{equation}\label{cor:outside}
 \rho_E(d)=\frac{\delta_E}{d^2}
         \prod_{\ell\mid d}\frac{\ell^2-1}{\ell^2-2}.
\end{equation}
In particular $\rho_E(\ell)=\delta_E(\ell^2-1)/
(\ell^2(\ell^2-2))$ for every prime $\ell\notin S$.
\end{proposition}
\begin{proof}
\step{1}{Prove almost sure finiteness}
The fibres of $\Gamma\to\Gamma_m$ are translates of its kernel
and hence have the same Haar probability. Therefore
$\Pr_\Gamma(r^2\mid\tr g)=\nu(r^2)$. Monotone convergence for
the nonnegative partial sums gives
\[
 \E_\Gamma\left(\sum_{r\ge1}\one_{r^2\mid\tr g}\right)
 =\sum_{r\ge1}\nu(r^2)
 \le I_E\zeta(2)\sum_{r\ge1}r^{-2}<\infty .
\]
Thus the sum inside the expectation is finite almost surely.
A zero component of $\tr g$ at a prime $\ell$ would contribute
every $r=\ell^j$ with $j\ge1$. Infinitely many components of
valuation at least two would contribute infinitely many primes
$r$. Both events have probability zero. Outside their union
$D_\Gamma(g)$ is finite, and comparison of valuations gives
$r^2\mid\tr g$ if and only if $r\mid D_\Gamma(g)$. In particular
the masses $\rho_E(d)$ sum to one.

\step{2}{Invert the divisibility events}
Fix $d\ge1$. On the full-measure set from Step~1,
\[
 \sum_{k\ge1}\mu(k)\one_{(dk)^2\mid\tr g}
 =
 \begin{cases}
  0,&d\nmid D_\Gamma(g),\\
  \displaystyle\sum_{k\mid D_\Gamma(g)/d}\mu(k),&d\mid D_\Gamma(g).
 \end{cases}
\]
For $u\ge1$ the sum $\sum_{k\mid u}\mu(k)$ is the expansion
of $\prod_{\ell\mid u}(1-1)$, hence equals $\one_{u=1}$.
The display therefore equals $\one_{D_\Gamma(g)=d}$.
Interchanging summation and expectation is legitimate since
\[
 \sum_{k\ge1}|\mu(k)|\,\nu((dk)^2)
 \le I_E\zeta(2)d^{-2}\sum_{k\ge1}k^{-2}<\infty .
\]
Taking expectations proves the equality in \eqref{eq:rho}.
The event $D_\Gamma=d$ implies $d^2\mid\tr g$, giving the bound.

\step{3}{Determine the local factors}
For any finite set $T$ of primes let $\mathcal A_T$ denote the
event that $\ell^2\nmid\tr g$ for all $\ell\in T$. For $T\supseteq S$,
\eqref{eq:indep} and \eqref{eq:full} give
\[
 \Pr_\Gamma(\mathcal A_T)
 =\Pr_\Gamma(\mathcal A_S)
   \prod_{\ell\in T\setminus S} b_\ell,
 \qquad
 b_\ell=1-\frac{\ell^{-2}}{1-\ell^{-2}}.
\]
Reduction at $B_S$ identifies $\Pr_\Gamma(\mathcal A_S)$ with
the finite ratio in \eqref{eq:constant}. Let $T$ increase to
all primes. The events decrease to $D_\Gamma=1$, so continuity
from above gives $\rho_E(1)$ as the product in \eqref{eq:constant}.
The identity matrix contributes to the finite ratio since
$\ell^2\nmid2$ for every prime. For the infinite product,
$0<1-b_\ell\le1/3$, so $0<-\log b_\ell\le 2(1-b_\ell)$.
The sum of these upper bounds converges by comparison with
$\sum_{n\ge2}n^{-2}$. This proves positivity.

\step{4}{Match the coefficient of Akhtari, David, Hahn and Thompson}
Expand the indicator of $\mathcal A_{S_0}$ as
$\prod_{\ell\mid M_E}(1-\one_{\ell^2\mid\tr g})$.
Each subset of $S_0$ contributes the sign $\mu(n)$ for the
squarefree product $n$ of its primes and imposes $n^2\mid\tr g$.
Since $\mu(n)=0$ for all other divisors,
\[
 \Pr_\Gamma(\mathcal A_{S_0})
   =\sum_{n\mid M_E}\mu(n)\nu(n^2).
\]
The product decomposition proved for $T=S_0$ gives
$\Pr_\Gamma(\mathcal A_S)=\Pr_\Gamma(\mathcal A_{S_0})
\prod_{\ell\in S\setminus S_0}b_\ell$. Substituting in Step~3
yields precisely \cite[(2.3)]{ADHT} at $f=X$. The same argument
works for every finite enlargement of $S_0$.

\step{5}{Recover the exact mass at one prime}
Let $\ell\notin S$. For $j\ge1$ the condition
$v_\ell(D_\Gamma)\ge j$ is equivalent almost surely to
$\ell^{2j}\mid\tr g$. Its probability by \eqref{eq:full} is
$\ell^{-2j}/(1-\ell^{-2})$. Subtracting the probability at
$j+1$ gives
\[
 \Pr_\Gamma(v_\ell(D_\Gamma)=j)
   =\frac{\ell^{-2j}-\ell^{-2j-2}}{1-\ell^{-2}}
   =\ell^{-2j}.
\]
The mass at $j=0$ is $1-1/(\ell^2-1)=b_\ell$.

\step{6}{Replace the factors at primes dividing $d$}
In passing from the event $D_\Gamma=1$ to $D_\Gamma=d$ we
change only the conditions at $\ell\mid d$. By \eqref{eq:indep}
these coordinates are independent of each other and of all
the remaining ones. Hence
\[
 \frac{\rho_E(d)}{\delta_E}
   =\prod_{\ell^j\parallel d,\ j\ge1}\frac{\ell^{-2j}}{b_\ell}
   =d^{-2}\prod_{\ell\mid d}\frac{\ell^2-1}{\ell^2-2}.
\]
The prime case follows by taking $d=\ell$.
\end{proof}

For curves with adelic image of index two, the finite factor in
\eqref{eq:constant} admits a closed form. Appendix~\ref{sec:serre}
computes it and illustrates the correction on a curve of conductor $37$.
The criteria below apply to every non-CM curve over $\Q$.

\subsection{What follows from fixed levels alone}
We next pass from the local law to prime traces. In this
subsection every application of the density theorem keeps the
modulus fixed while $x$ tends to infinity.

\begin{lemma}\label{lem:finite}
Fix $m\ge1$. For any union $C$ of conjugacy classes in
$\Gamma_m$, the proportion among all primes up to $x$ of good
$p\nmid m$ with $g_{m,p}\in C$ tends to $|C|/|\Gamma_m|$.
Moreover, $M_*(x)\sim\pi(x)$.
\end{lemma}
\begin{proof}
\step{1}{Count at a fixed modulus}
The field $L_m/\Q$ is finite Galois with group $\Gamma_m$.
Apply the natural-density form of Chebotarev's theorem to each
conjugacy class in $C$. For instance, in
\cite[Corollary~1.2]{TZ19} the degree and discriminant of a fixed
nontrivial extension are constant, and a possible exceptional
zero $\beta_1<1$ contributes $O_{E,m}(\Li(x^{\beta_1}))=o(\Li(x))$.
The trivial extension needs only the prime number theorem.
Summing over the finitely many classes gives
$(|C|/|\Gamma_m|)\Li(x)+o(\Li(x))$ unramified primes.
Omitting the bad primes and divisors of $m$ costs $O_{E,m}(1)$,
and $\pi(x)\sim\Li(x)$ gives the claimed proportion.

\step{2}{Remove trace zero}
For any $m$, every good prime with $a_p=0$ either divides $m$
or lies in the trace-zero event by \eqref{eq:frob}. Step~1 and
Lemma~\ref{lem:density} therefore give
\[
 0\le\limsup_{x\to\infty}
 \frac{\#\{p\in\primes:p\le x,\ a_p=0\}}{\pi(x)}
 \le \nu(m)\le I_E\zeta(2)/m.
\]
The left-hand side is independent of $m$. Letting $m$ grow
shows that zero traces have density zero. Removing also the
finitely many bad primes gives $M_*(x)/\pi(x)\to1$.
\end{proof}

\phantomsection\label{pf:D}
\begin{proof}[Proof of Theorem~\ref{thm:D}]
\step{1}{Fix the probability spaces}
Lemma~\ref{lem:finite} proves the first assertion and gives
$M_*(x)>0$ for large $x$. Use $D_y$, $\mathbb P_{x,y}$ and
$\rho_{E,y}$ as defined before Theorem~\ref{thm:D}.
The last of these is supported on $\N$ since $D_\Gamma$ is
finite almost surely by Proposition~\ref{prop:haar}.

\step{2}{Prove convergence at each atom}
Fix $y$ and $d\ge1$. If $d$ has a prime factor exceeding $y$,
both truncated masses at $d$ are zero. Otherwise $D_y=d$
requires, at each $\ell\le y$, that the trace be divisible by
$\ell^{2v_\ell(d)}$ but not by $\ell^{2v_\ell(d)+2}$.
The allowed valuations are exactly $2v_\ell(d)$ and
$2v_\ell(d)+1$. This condition is a union of conjugacy classes
modulo the fixed integer
\[
 m(y,d)=\prod_{\ell\le y}\ell^{2v_\ell(d)+2}.
\]
By \eqref{eq:frob} and Lemma~\ref{lem:finite}, the prime count
divided by $\pi(x)$ tends to its Haar probability $\rho_{E,y}(d)$.
Primes dividing $m(y,d)$ change the count by $O_{y,d}(1)$,
and removing zero traces costs $o(\pi(x))$. Since
$M_*(x)/\pi(x)\to1$, it follows that
$\mathbb P_{x,y}(d)\to\rho_{E,y}(d)$.

\step{3}{Pass to total variation at fixed $y$}
For $\epsilon>0$ choose a finite set $A\subseteq\N$ with
$\rho_{E,y}(A)>1-\epsilon$. The absolute discrepancies on $A$
sum to $o(1)$ by Step~2, so $\mathbb P_{x,y}(A)>1-\epsilon-o(1)$.
On the complement the sum of absolute discrepancies is bounded
by $\mathbb P_{x,y}(\N\setminus A)+\rho_{E,y}(\N\setminus A)
\le2\epsilon+o(1)$. Divide the combined bound by two and let
$\epsilon$ decrease to zero. This proves
$d_{\rm TV}(\mathbb P_{x,y},\rho_{E,y})\to0$.

\step{4}{Compare full and truncated laws}
If $u,v$ are the laws of random variables on the same space,
the indicators of membership in a set $A$ coincide whenever the
variables agree. Taking the supremum over $A$ bounds
$d_{\rm TV}(u,v)$ by the probability that the variables differ.

Let $\mathcal V(y)=\{d\in\N:\ell\mid d\text{ for some prime }\ell>y\}$.
On prime traces $D(a_p)\ne D_y(a_p)$ is equivalent to $D(a_p)\in\mathcal V(y)$,
and the same holds almost surely on adelic traces. By a union
bound and Lemma~\ref{lem:density},
\[
 \rho_E(\mathcal V(y))
 \le\sum_{\ell>y}\nu(\ell^2)
 \ll_E\sum_{n>y}n^{-2}\ll_E y^{-1}.
\]
The triangle inequality through the two truncated laws now gives
\[
 d_{\rm TV}(\mathbb P_x,\rho_E)
 \le \mathbb P_x(\mathcal V(y))
    +d_{\rm TV}(\mathbb P_{x,y},\rho_{E,y})
    +\rho_E(\mathcal V(y)).
\]
Testing the full laws on $\mathcal V(y)$ gives the reverse
bound $d_{\rm TV}(\mathbb P_x,\rho_E)\ge
\mathbb P_x(\mathcal V(y))-\rho_E(\mathcal V(y))$. The quotient
in \eqref{eq:escape} equals
$(M_*(x)/\pi(x))\mathbb P_x(\mathcal V(y))$. By Step~3 and
$M_*(x)/\pi(x)\to1$, the upper limits in $x$ of the distance
and the quotient differ by at most $\rho_E(\mathcal V(y))$ for
each fixed $y$. Letting $y$ grow proves both implications.

\step{5}{Isolate the squarefree event}
Dividing the restricted numerator by $M_*(x)$ instead of $\pi(x)$
changes the quotient by at most $1-M_*(x)/\pi(x)=o(1)$.
With this normalization it equals
$\mathbb P_{x,y}(1)-\mathbb P_x(1)$ since $D_y=1$ excludes
all small prime squares and $D=1$ excludes all prime squares.
This difference is nonnegative. For fixed $y$, Step~2 gives
\[
 \limsup_{x\to\infty}
   \bigl(\mathbb P_{x,y}(1)-\mathbb P_x(1)\bigr)
 =\rho_{E,y}(1)-\liminf_{x\to\infty}\mathbb P_x(1).
\]
Moreover $\limsup_x\mathbb P_x(1)\le\rho_{E,y}(1)$ by inclusion.
The events $D_y(\tr g)=1$ decrease to $D_\Gamma=1$, so
$\rho_{E,y}(1)\downarrow\delta_E$. Taking $y\to\infty$ shows
that the restricted condition is equivalent to
$\mathbb P_x(1)\to\delta_E$. Finally
$\sfcount(x)=M_*(x)\mathbb P_x(1)$, $M_*(x)\sim\pi(x)$ and
$\delta_E>0$, which proves the last assertion.
\end{proof}

\part{Cofactors, square divisors and the conditional asymptotic}

\section{From zero-free regions to prime sums}\label{sec:prime}
The local law gives an exact density for each fixed congruence on
the trace. To recover a squarefree count we must also estimate
the corresponding prime counts at levels that grow with $x$.
In this section we first bound the prime sums attached to an
abelian extension of a subfield of a division field. We then
apply the bound to the trace-zero condition modulo $m$.

\subsection{Prime sums over subfields of division fields}
For a number field $K$, write $\mathcal O_K$ for its ring of
integers, $n_K=[K:\Q]$ for its degree and
$\Nm\mathfrak a=|\mathcal O_K/\mathfrak a|$ for the absolute norm
of a nonzero integral ideal $\mathfrak a$ of $\mathcal O_K$.
Let $\Delta_K$ be the absolute value of the field discriminant
and $\rd(K)=\Delta_K^{1/n_K}$ its root discriminant.
For a finite abelian group $A$, write $\widehat A$ for the group
of homomorphisms $A\to\C^\times$. We use the arithmetic Frobenius
convention for the Euler factors attached to these characters.

For a nonzero prime ideal $\pfr$ of $\mathcal O_K$ over $p$, put
$f(\pfr/p)=[\mathcal O_K/\pfr:\F_p]$. Thus $\Nm\pfr=p^{f(\pfr/p)}$.
For a prime $\mathfrak P$ above $\pfr$ in an extension,
$f(\mathfrak P/\pfr)$ likewise denotes the degree of the
corresponding extension of residue fields.
For a finite abelian extension $J/K$ and $\pfr$ unramified in $J$,
let $\Frob_\pfr(J/K)$ act on the residue field above $\pfr$ by
raising to the power $\Nm\pfr$. The element is independent of
the prime chosen above $\pfr$ because $\Gal(J/K)$ is abelian.

For $\chi\in\widehat{\Gal(J/K)}$ let $\fcond_\chi$ be its finite
conductor ideal. More explicitly, let $K_\pfr$ be the completion
at $\pfr$, with valuation ring $\mathcal O_{K_\pfr}$. Fix a prime
of $J$ over $\pfr$. Its stabilizer is the decomposition group, and
the kernel of the action on its residue field is the inertia group.
Local reciprocity maps $K_\pfr^\times$ onto the decomposition
group, with uniformizers mapping to arithmetic Frobenius modulo
inertia. The exponent of $\pfr$ in $\fcond_\chi$ is the least
$j\ge0$ for which the resulting local character is trivial on
\[
 U_\pfr^0=\mathcal O_{K_\pfr}^{\times}\quad(j=0),
 \qquad U_\pfr^j=1+\pfr^j\mathcal O_{K_\pfr}\quad(j\ge1).
\]
In particular the exponent is zero precisely when $\chi$ is
trivial on inertia, the image of $U_\pfr^0$ under local reciprocity.
The primitive Hecke value $\chi(\pfr)$ is zero
if $\pfr\mid\fcond_\chi$. Otherwise it is the value of $\chi$
on a lift of residue Frobenius in the decomposition group. This
is well defined since the character is then trivial on inertia
and the different lifts differ by inertia. In particular the
value is $\chi(\Frob_\pfr(J/K))$ if $\pfr$ is unramified in $J$.
This distinction retains all the Euler factors of $\zeta_K$ for
the trivial character, even at primes that ramify in $J$.

With this convention the primitive Hecke function attached to
$\chi$ has Euler product
\[
 L(s,\chi)=\prod_{\pfr}\left(1-\chi(\pfr)(\Nm\pfr)^{-s}\right)^{-1}
 \qquad(\Re s>1).
\]
We write $L(s,\chi;J/K)$ when the extension needs to be specified.
For any nonzero meromorphic function $F$, $\operatorname{ord}_{s_0}F$
is its order at $s_0$, positive at a zero and negative at a pole.

\begin{lemma}\label{lem:desc}
Let $P/\Q$ be a finite Galois extension and $K\subseteq J\subseteq P$
with $J/K$ abelian. If $\mathcal Z(P,\sigma)$ holds for
$1/2\le\sigma<1$, then $\mathcal Z(J,\sigma)$ holds and every
finite order Hecke $L$-function attached to a character of
$\Gal(J/K)$ is zero-free in $\sigma<\Re s<1$.
\end{lemma}
\begin{proof}
\step{1}{Descend to $J$}
Every embedding of $P$ fixing $J$ fixes $\Q$ and sends $P$ to
itself. Thus $P/J$ is Galois, even when $J/\Q$ is not normal.
By the Aramata--Brauer theorem \cite{Brauer}, there is an entire
function $U$ such that $\zeta_P=U\zeta_J$. At a point of the
open critical strip both zeta functions are holomorphic. A zero
of $\zeta_J$ there is therefore a zero of $\zeta_P$, proving the
first implication.

\step{2}{Separate the abelian factors}
Abelian class field theory \cite{Neu} gives the identity
\[
 \zeta_J(s)=\prod_{\chi\in\widehat{\Gal(J/K)}} L(s,\chi)
\]
with the primitive Hecke functions of $K$. The trivial factor is
$\zeta_K$. Its only pole is at $1$, and all nontrivial factors
are entire. A zero of any factor in the open strip is therefore
a zero of the product. Apply Step~1. In particular, if we assume
$\mathcal Z(J,\sigma)$ directly, this second step alone gives
the conclusion for the characters, even when $J/\Q$ is not Galois.
\end{proof}

\begin{remark}\label{rem:uses}
For the sharp congruence count we take $P=J=P_m$ and $[J:K]\le2$.
For a permutation orbit alone $J=K\subseteq P_m$. For a mixed
moment $J\subseteq P_{m,Q}$ with $|Q|\le2$. We verify each inclusion
in the relevant proof. A bound for the zeta function of the full
division field would also descend to the indicated subfield.

The second line of \eqref{eq:H} need only be checked for pairs.
Given an admissible $q$, choose any prime $r$ outside $S$ not
dividing $mq$. Restriction from $L_{mqr}$ to $L_{mq}$ sends
$\mathscr C_{m,\{q,r\}}$ into $\mathscr C_{m,\{q\}}$ by the scalar
conditions in \eqref{eq:fields}. Hence every element fixed by the
latter subgroup is also fixed by the former. Restricting once more
gives
\[
 P_m\subseteq P_{m,\{q\}}\subseteq P_{m,\{q,r\}}.
\]
Step~1 of Lemma~\ref{lem:desc} transfers the bound with exponent
$\gamma$ to both smaller fields. This gives the first line as
well if $\beta=\gamma$. When $\beta<\gamma$ we use the better
bound on $P_m$ separately.
\end{remark}

\subsection{Prime ideal weights}
For the abelian extension $J/K$ and character $\chi$ above, set
$\delta_\chi=\one_{\chi=1}$ and $Q_\chi=\Delta_K\Nm\fcond_\chi$.
For $X\ge2$ and a bounded
weight $w:(0,\infty)\to\C$ vanishing for large arguments, define
\[
 \Psi_\chi(X;w)=\sum_{\pfr}\sum_{j\ge1}
    \chi(\pfr)^j\log\Nm\pfr\,w((\Nm\pfr)^j/X).
\]
The outer sum is over nonzero prime ideals of $\mathcal O_K$.
We use $C_c^\infty$ for smooth functions of compact support.
For a weight $w$ on $(0,\infty)$ its Mellin transform is
$\widehat w(s)=\int_0^\infty w(u)u^{s-1}\,\dd u$ wherever this
integral converges absolutely. In particular the main term in
\eqref{eq:smooth} below is $\delta_\chi X\widehat w(1)$.

\begin{lemma}[Abelian prime ideal sums]\label{lem:analytic}
Let $1/2\le\sigma<1$. Let $J/K$ and $\chi$ be as above,
including $J=K$, and assume $\mathcal Z(J,\sigma)$.
For $w\in C_c^\infty((0,\infty))$ fixed and $X\ge2$,
\begin{align}
 \Psi_\chi(X;w)
 &=\delta_\chi X\int_0^\infty w(u)\,\dd u
   +O_w\big(n_K X^\sigma\log(2\rd(J))\big),\label{eq:smooth}\\
 \Psi_\chi(X;\one_{(0,1]})
 &=\delta_\chi X+
   O\big(n_K X^\sigma\log(2X)\log(2X\rd(J))\big).\label{eq:sharp}
\end{align}
The constants are uniform in the fields, the character and
$\sigma$.
\end{lemma}
\noindent Appendix~\ref{app:explicit} proves both estimates directly
from the Hecke functional equation, the conductor--discriminant
formula and the stated zero bound. For a comparison at
$\sigma=1/2$, see the smoothed Artin character estimate of
Zywina \cite[Lemma~7.1]{Zyw}. Here the characters are
one-dimensional over $K$, so their continuation follows from
Hecke theory.

\begin{lemma}\label{lem:rd}
For $M\ge1$ and every subfield $J$ of $L_M$,
\[
 n_{L_M}\le M^4,\qquad \log(2\rd(J))\ll_E\log(2M).
\]
\end{lemma}
\begin{proof}
\step{1}{Locate ramification}
The Galois group of $L_M$ embeds in $G_M$, a subset of the
$M^4$ matrices modulo $M$. This proves the degree bound.
By the good reduction criterion used in \eqref{eq:frob}, only
primes dividing $M$ or of bad reduction can ramify in $L_M$.

\step{2}{Bound the local different}
Fix a ramified prime $q$ and a completion $F$ of $L_M$ above $q$.
Write $\Q_q$ for the $q$-adic completion of $\Q$. Let $F_0$ be the maximal unramified subextension of $F/\Q_q$.
Write $e=[F:F_0]$ for the ramification index and $f=[F_0:\Q_q]$
for the residue degree. Normalize the valuation $v_F$ by
$v_F(\varpi)=1$ for a uniformizer $\varpi$ of $F$. Then
$v_F(q)=e$ and $v_F(F_0^\times)=e\Z$. For $a_i\in F_0^\times$ the terms
$a_i\varpi^i$, $0\le i<e$, have valuations congruent to
$i\bmod e$. The smallest valuation in any nonempty sum of these
terms occurs only once. Thus $1,\varpi,\ldots,\varpi^{e-1}$ are
linearly independent over $F_0$ and form a basis by the degree.
A sum in this basis is integral precisely when all its coefficients
are integral, since $v_F(a_i)+i\ge0$ with $0\le i<e$ implies
$v_F(a_i)\ge0$. Hence $\mathcal O_F=\mathcal O_{F_0}[\varpi]$.
Write $F_\varpi(T)=\sum_{i=0}^e u_i T^i$ for the minimal
polynomial over $F_0$, with $u_e=1$. The unramified extension
has trivial different, so transitivity
and the monogenic different formula \cite{Neu} give different
exponent $v_F(F_\varpi'(\varpi))$ for $F/\Q_q$.

For $1\le i\le e$ with $u_i\ne0$ we have
\[
 v_F(iu_i\varpi^{i-1})=e v_q(i)+v_F(u_i)+i-1\equiv i-1\pmod e.
\]
These residues are distinct. The term of smallest valuation
therefore occurs once and cannot cancel. Bounding this minimum
by the valuation of the term $i=e$ gives
$v_F(F_\varpi'(\varpi))\le e v_q(e)+e-1$.

\step{3}{Return to the absolute discriminant}
All primes above $q$ have the same invariants since $L_M/\Q$ is
Galois. Their number is $n_{L_M}/(ef)$, and taking the norm of
the different multiplies each local exponent by $f$. Hence
\[
 \frac{v_q(\Delta_{L_M})}{n_{L_M}}
 \le\frac{f}{ef}\big(e v_q(e)+e-1\big)
 \le 1+v_q(n_{L_M}),
\]
where $e\mid n_{L_M}$. Let $\mathcal R_M$ denote the set of
ramified rational primes of $L_M$. Multiplication by $\log q$
and summation give
\[
 \log\rd(L_M)
 \le \sum_{q\in\mathcal R_M}\log q+
       \sum_{q\in\mathcal R_M} v_q(n_{L_M})\log q
 \le \log M+O_E(1)+\log n_{L_M}.
\]
The first sum uses Step~1 and the second is bounded by the full
prime factorization of the degree.

\step{4}{Pass to subfields}
Let $\mathfrak d_{L_M/J}$ be the relative discriminant ideal
in $\mathcal O_J$. The tower formula gives
$\Delta_{L_M}=\Delta_J^{[L_M:J]}\Nm\mathfrak d_{L_M/J}$.
The norm is at least one. Raising the inequality to the
power $1/n_{L_M}$ gives $\rd(J)\le\rd(L_M)$, and the degree bound
in Step~1 completes the proof. The assertion includes $M=1$,
when the only field is $\Q$.
\end{proof}

\subsection{Removing prime powers and inducing from a subgroup}
Fix $b\ge1$ and suppose $|w|\le1$ and $w(u)=0$ for $u>b$.
Let $\mathcal R$ be a finite set of rational primes. In the sum
$\Psi_\chi(X;w)$ we want to retain only $j=1$ and $f(\pfr/p)=1$,
with $p\notin\mathcal R$.
For a fixed $p$, the total absolute contribution from $\pfr\mid p$
is at most
\[
 \sum_{\pfr\mid p}
   \left\lfloor\frac{\log(bX)}{\log\Nm\pfr}\right\rfloor
       \log\Nm\pfr \le n_K\log(bX),
\]
since there are at most $n_K$ prime ideals above $p$.
Every discarded exponent with $j f(\pfr/p)\ge2$ satisfies
$p^2\le(\Nm\pfr)^j\le bX$. Thus the set of rational primes
supporting all discarded terms has size at most $\sqrt{bX}+|\mathcal R|$.
It follows that
\begin{equation}\label{eq:discard}
 \left|\Psi_\chi(X;w)-
 \sum_{p\notin\mathcal R}\,
 \sum_{\substack{\pfr\mid p\\ f(\pfr/p)=1}}
   \chi(\pfr)\log p\, w(p/X)\right|
 \ll_b n_K(\sqrt X+|\mathcal R|)\log(2X).
\end{equation}
For a general bounded weight supported in $(0,b]$ multiply the
right side by its supremum norm.

\begin{lemma}[Degree-one primes]\label{lem:ind}
Let $L/\Q$ be finite Galois with group $G$, let $H\le G$, and
let $N\triangleleft H$ with $H/N$ abelian. Set $K=L^H$ and $J=L^N$,
so that $\Gal(J/K)=H/N$ by restriction.
Fix a prime $p$ unramified in $L$ and a Frobenius element $g\in G$
at a chosen prime of $L$ above $p$. For every function $h:H/N\to\C$,
\begin{equation}\label{eq:ind}
 \sum_{\substack{\pfr\mid p\text{ in }K\\ f(\pfr/p)=1}}
        h(\Frob_\pfr(J/K))
 =\sum_{\substack{aH\in G/H\\ gaH=aH}}h(a^{-1}ga\bmod N).
\end{equation}
\end{lemma}
\begin{proof}
\step{1}{Identify the primes with orbits}
Let $\mathfrak P$ be the chosen prime of $L$. Its decomposition
group is $\langle g\rangle$ since $p$ is unramified.
Map the left coset $aH$ to $\pfr_a=a^{-1}\mathfrak P\cap K$.
Replacing $a$ by $au$ with $u\in H$ preserves the prime below
because $u$ fixes $K$. Left multiplication by a power of $g$
also preserves it because $g$ fixes $\mathfrak P$. The map
hits every prime of $K$ above $p$ since $G$ acts transitively
on the primes of $L$ above $p$.

Conversely, if $\pfr_a=\pfr_b$, the group $H=\Gal(L/K)$ acts
transitively on the primes above that common prime. Choose
$u\in H$ with $ua^{-1}\mathfrak P=b^{-1}\mathfrak P$.
Then $bua^{-1}\in\langle g\rangle$, so $bH=g^j aH$ for some
integer $j$. This proves the orbit correspondence.

\step{2}{Determine each degree}
The stabilizer of $aH$ in $\langle g\rangle$ is
$\langle g\rangle\cap aHa^{-1}$. Conjugating by $a^{-1}$ gives
the decomposition group of $a^{-1}\mathfrak P$ over $\pfr_a$.
Because inertia is trivial, the orders of the two decomposition
groups are the corresponding residue degrees. By the tower law
for residue fields, the orbit length is
\[
 \frac{|\langle g\rangle|}{|\langle g\rangle\cap aHa^{-1}|}
  =\frac{f(a^{-1}\mathfrak P/p)}{f(a^{-1}\mathfrak P/\pfr_a)}
  = f(\pfr_a/p).
\]
In particular the degree-one primes correspond bijectively to
the fixed cosets.

\step{3}{Read the Frobenius}
For a fixed coset, $a^{-1}ga\in H$ acts by the $p$th power
on the residue field at $a^{-1}\mathfrak P$. Since $\Nm\pfr_a=p$,
its image in $H/N$ is $\Frob_{\pfr_a}(J/K)$. A different
representative conjugates the element by a member of $H$, leaving
its image in the abelian quotient unchanged. The bijection in
Step~2 now identifies the two sums term by term.
\end{proof}

\subsection{The sharp count for small moduli}
For $m\in\N$ define
\[
 \Pi_m(x)=\#\{p\in\primes:p\le x,\ m\mid a_p\}.
\]
This count includes every zero trace, and also good primes
dividing $m$ when they meet the congruence. For explicit weighted
and unweighted Chebotarev estimates under the generalized Riemann
hypothesis (GRH) see
\cite[Theorem~1.1 and Corollary~1.2]{GM}.
We include the reduction to cyclic groups to record the size of
the trace-zero set and the order of the characters that occur.

\begin{proposition}\label{prop:sharp}
Under the projective hypothesis, uniformly for $1\le m\le x^2$ and $x\ge3$,
\begin{equation}\label{eq:small}
 \Pi_m(x)=\nu(m)\Li(x)+O_E(x^\beta m^2\log^2(2x)).
\end{equation}
\end{proposition}
\begin{proof}
\step{1}{Pass to the projective image}
Put $L=P_m$ and $G=\Gal(L/\Q)=\Gamma_m/(\Gamma_m\cap Z_m)$.
Let $\mathcal R$ consist of the bad primes and the divisors of
$m$. For $p\notin\mathcal R$ the Frobenius class of $L$ is the
image of $g_{m,p}$ in $G$. Multiplication by a scalar unit
multiplies the trace by a unit, so the condition of trace zero
is constant on each fibre of $\Gamma_m\to G$. Write $C^{(0)}$
for the set of elements of $G$ satisfying it. This is a union of
conjugacy classes and $|C^{(0)}|/|G|=\nu(m)$ because the
fibres have equal size. By \eqref{eq:frob}, membership of the
Frobenius class in $C^{(0)}$ is equivalent to $m\mid a_p$.

\step{2}{Count elements and bound their orders}
The kernel of $\Gamma_m\to G_m/Z_m$ is $\Gamma_m\cap Z_m$.
Hence $G$ embeds in the full quotient $G_m/Z_m$.
By the count and lifting argument of Lemma~\ref{lem:density}, the
number of invertible trace-zero matrices modulo $\ell^k$ is
\[
 (\ell^3-\ell^2)\ell^{3(k-1)}=\ell^{2k}\varphi(\ell^k).
\]
Multiplying over prime powers gives $m^2\varphi(m)$ matrices.
The scalar action on invertible matrices is free, since $zg=g$
implies $z=1$ after right multiplication by $g^{-1}$. Dividing
by $|Z_m|=\varphi(m)$ leaves $m^2$ elements in the full quotient.
In particular $|C^{(0)}|\le m^2$.

If $A\in\Gamma_m$ lifts an element of $C^{(0)}$, then
$A^2=-(\det A)I$ by Cayley--Hamilton. This scalar belongs to
$\Gamma_m\cap Z_m$ because $A^2\in\Gamma_m$. Thus every element
of $C^{(0)}$ has order dividing two, including at even moduli.
For $m=1$ the quotient consists of the identity alone.

\step{3}{Induce from the cyclic group of a representative}
For a conjugacy class $C\subseteq C^{(0)}$ fix $g_0\in C$,
write $C_G(g_0)=\{g\in G:gg_0=g_0g\}$, and put
$H=\langle g_0\rangle$. Then
\begin{equation}\label{eq:cyclic}
 \one_C(g)=\frac{|C|}{|G|}
 \sum_{\chi\in\widehat H}\overline{\chi(g_0)}
     \sum_{\substack{aH\in G/H\\gaH=aH}}\chi(a^{-1}ga).
\end{equation}
Indeed $gaH=aH$ means $a^{-1}ga\in H$. Summing over characters
first gives $|H|$ if $a^{-1}ga=g_0$ and zero otherwise, by
orthogonality. If $g\notin C$ no such $a$ exists. For $g\in C$
fix one solution $a_0$. All solutions are $a_0 C_G(g_0)$, a union
of $|C_G(g_0)|/|H|$ cosets since $H\le C_G(g_0)$. The sum before
multiplication by $|C|/|G|$ is therefore $|C_G(g_0)|=|G|/|C|$,
proving the formula.

\step{4}{Estimate each character sum}
Write $\bar g_{m,p}$ for a representative of the Frobenius class in $G$
for $p\notin\mathcal R$. Apply Lemma~\ref{lem:ind} with $N=\{1\}$,
$J=L$ and $K=L^H$. By Step~2, $L/K$ is trivial or quadratic, so
only trivial or quadratic characters occur. In the quadratic
case the nontrivial factor is exactly $\zeta_L/\zeta_K$ by
abelian factorization. Taking the negative logarithmic derivative
therefore expresses its weighted sum as the prime ideal sum for
$\zeta_L$ minus that for $\zeta_K$, with the same weight in both.
This identity includes the factors at ramified primes by the
Euler product convention above.

For $J=L$ the hypothesis of Lemma~\ref{lem:analytic} is precisely
$\mathcal Z(P_m,\beta)$, supplied by the projective hypothesis.
Every $p\notin\mathcal R$ is unramified in $L_m$, hence also in
$L$. The degree-one terms retained in \eqref{eq:discard} therefore
have the character values in \eqref{eq:ind}. Using the sharp
weight $\one_{(0,1]}$ in \eqref{eq:sharp} gives, for $2\le t\le x$,
\[
 \sum_{\substack{p\le t\\p\notin\mathcal R}}\log p
 \sum_{\substack{aH\in G/H\\\bar g_{m,p}aH=aH}}\chi(a^{-1}\bar g_{m,p}a)
 =\delta_\chi t+O_E\big([G:H]t^\beta\log^2(2x)\big).
\]
Indeed $n_K=[G:H]$, and Lemma~\ref{lem:rd} with $L\subseteq L_m$
gives $\log(2t\rd(L))\ll_E\log(2x)$ since $m\le x^2$.
Moreover $|\mathcal R|\ll_E1+\omega(m)\ll_E\log(2x)$, so
$(\sqrt t+|\mathcal R|)\log(2t)\ll_E t^\beta\log^2(2x)$.

\step{5}{Sum over the trace-zero classes}
Multiply \eqref{eq:cyclic} at $\bar g_{m,p}$ by $\log p$ and sum
over $p\le t$ outside $\mathcal R$. Only the trivial character
contributes a main term, giving $t|C|/|G|$. For the error,
$|\chi(g_0)|=1$ and the factor multiplying
$t^\beta\log^2(2x)$ is bounded up to a constant by
\[
 \frac{|C|}{|G|}|\widehat H|[G:H]=|C|.
\]
This cancellation of the subgroup index uses only
$|\widehat H|=|H|$. The order bound in Step~2 identifies the
particular factors needed here. Adding over the classes
$C\subseteq C^{(0)}$ and using Steps~1 and~2 gives
\[
 \theta_m(t):=\sum_{\substack{p\le t,\ p\notin\mathcal R\\m\mid a_p}}\log p
  =\nu(m)t+O_E\big(m^2t^\beta\log^2(2x)\big).
\]

\step{6}{Remove the logarithmic weight}
Partial summation against $1/\log t$ gives
\[
 \sum_{\substack{p\le x,\ p\notin\mathcal R\\m\mid a_p}}1
  =\frac{\theta_m(x)}{\log x}+\int_2^x
           \frac{\theta_m(t)}{t\log^2 t}\,\dd t .
\]
The derivative of $t/\log t$ is $1/\log t-1/\log^2 t$.
Hence the main term is $\nu(m)(\Li(x)+2/\log 2)$.
The accumulated integral error is at most a constant times
$m^2\log^2(2x)\int_2^x t^{\beta-1}\dd t$, and the integral is
at most $x^\beta/\beta\le2x^\beta$. The endpoint error obeys
the same bound. Absorb the bounded term $2\nu(m)/\log 2$ and
restore the at most $\omega(m)$ good primes dividing $m$.
This proves \eqref{eq:small}.
\end{proof}

\section{A divisibility bound from pairs of lines}\label{sec:perm}
For $m=d^2$, the error in \eqref{eq:small} contains the factor
$d^4$. In the intermediate range of $d$ we only need an upper
bound. We construct a nonnegative majorant by counting pairs of
lines. The sum of the degrees of the permutation characters,
weighted by the absolute values of their coefficients, will be
$\ll d^2 A(d^2)$. This is the factor that multiplies the error
for a single orbit in \sref{sec:mixed}.

Let $G$ be a finite group acting on a finite set $\mathscr V$.
Write
\[
 \fix_{\mathscr V}(g)=|\{v\in\mathscr V:gv=v\}|,\qquad
 \av{W}_G=\frac{1}{|G|}\sum_{g\in G}W(g)
\]
for the fixed point count and the group mean of a function
$W:G\to\C$, respectively. The fixed point count is the character
of the permutation representation since the diagonal entries of
each permutation matrix record its fixed points. The stabilizer
$\operatorname{Stab}_G(v)=\{g\in G:gv=v\}$ has index equal to
the size of the orbit $Gv$. Counting pairs $(g,v)$ with $gv=v$
gives
\[
 \av{\fix_{\mathscr V}}_G
 =\frac1{|G|}\sum_{v\in\mathscr V}|\operatorname{Stab}_G(v)|
 =\sum_{v\in\mathscr V}\frac{1}{|Gv|}
 =\#\{\text{orbits of }G\text{ on }\mathscr V\}.
\]
For a specified expression $W=\sum_i\vartheta_i\fix_{\mathscr V_i}$
we call $\sum_i|\vartheta_i|\,|\mathscr V_i|$ its total degree.
This is a property of the chosen expression. It can exceed
$W(1)$ when some coefficients are negative.
Splitting each set into orbits preserves both the expression and
this quantity. Each orbit retains the coefficient of the original
set and the orbit sizes add up to its cardinality.

\begin{lemma}\label{lem:W}
For every $m\ge1$ there are finite $\Gamma_m$-sets $\mathscr V_i$
and real coefficients $\vartheta_i$ such that
$W_m=\sum_i\vartheta_i\fix_{\mathscr V_i}$ satisfies
\begin{equation}\label{eq:W}
 W_m(g)\ge\one_{\tr g=0},\qquad
 \av{W_m}_{\Gamma_m}\ll_E A(m)/m,\qquad
 \sum_i|\vartheta_i|\,|\mathscr V_i|\ll mA(m).
\end{equation}
The first inequality holds for every $g\in\Gamma_m$, with trace
taken in $\Z/m\Z$. The subgroup $\Gamma_m\cap Z_m$ acts trivially
on each $\mathscr V_i$.
\end{lemma}
\begin{proof}
\step{1}{Count lines over a residue ring}
Begin with the full group $G_m$. For $m=1$ take $W_1=1$, the
fixed point count on a singleton, and put $s_1=1$.
For $m>1$ let $\mathbf R_m=\Z/m\Z$ and
$\lineset_m=\PP^1(\mathbf R_m)$ be the set of free rank-one direct
summands of $\mathbf R_m^2$. A column $(a,b)^{\mathsf t}$ generates such
a line precisely when $a,b$ generate the unit ideal. Indeed,
a projection onto the line sending the generator to $1$ in its
chosen coordinates gives $ua+vb=1$ for some $u,v\in \mathbf R_m$.
Conversely, this equality lets us append the column
$(-v,u)^{\mathsf t}$ to obtain a basis of determinant one.
Two generators of a line differ by a unit. Write $[a:b]$ for
the line generated by $(a,b)^{\mathsf t}$.

For $m=\ell^k$ at least one coordinate of any generator is a
unit. If the first is a unit, normalization gives $[1:z]$ for
a unique $z\in \mathbf R_m$. Otherwise we get $[z:1]$ with $\ell\mid z$.
These disjoint lists have lengths $\ell^k$ and $\ell^{k-1}$.
Both the unit ideal condition and equivalence up to a unit hold
component by component under the Chinese remainder theorem.
Thus $\lineset_m$ is the product of the line sets at the exact
prime powers dividing $m$, and
\[
 s_m:=|\lineset_m|=\prod_{\ell^k\parallel m}(\ell^k+\ell^{k-1})
 =m\prod_{\ell\mid m}(1+1/\ell).
\]

\step{2}{Count transverse pairs}
Two lines are transverse if their generators form a basis.
The determinant of two generators is a unit precisely when it is
nonzero modulo every $\ell\mid m$. Thus transversality is equivalent
to having different reductions at every such prime. Since a line
generator extends to a basis, $G_m$ acts transitively on the lines.
We can therefore count the partners of $[1:0]$. A generator of a
transverse partner must have second coordinate a unit, so the
partners are exactly the $m$ lines $[z:1]$ with $z\in \mathbf R_m$.
It follows that the numbers of ordered and unordered transverse
pairs are $s_m m$ and $s_m m/2$, respectively. Each of these two
sets is transitive, since a change of basis sends any ordered
pair of generators of transverse lines to any other such pair.

\step{3}{Construct the odd part of the majorant}
For odd $m>1$ let $\mathscr O_m$ and $\mathscr U_m$ denote
the sets of ordered and unordered transverse pairs, respectively.
Define
\begin{equation}\label{eq:odd}
 W_m(g)=\frac{2\fix_{\mathscr U_m}(g)-\fix_{\mathscr O_m}(g)}
                   {\varphi(m)}.
\end{equation}
For an unordered pair whose members are individually fixed, the
contribution to the numerator is $2-2=0$. If $g$ interchanges
the members, the contribution is $2-0=2$. In every other case
neither the unordered pair nor either ordering is fixed. Hence
the numerator counts the lines $L$ for which $g^2L=L$ and
$L,gL$ are transverse. In particular $W_m$ is nonnegative.

Suppose $\tr g=0$. The Cayley--Hamilton identity
$g^2-(\tr g)g+(\det g)I=0$ implies that $g^2$ is an invertible
scalar. Thus it fixes every line. For each $\ell\mid m$ the
reduction of $g$ is nonscalar, since a scalar of trace zero
over a field of odd characteristic would be the zero matrix.
A nonscalar matrix over a field fixes at most two lines. Indeed
two distinct invariant lines give an eigenbasis, and invariance
of a third line, with both coordinates nonzero in that basis,
forces the two eigenvalues to agree. At least
$(\ell+1)-2=\ell-1$ lines therefore move modulo $\ell$.
Each has exactly $\ell^{k-1}$ lifts modulo $\ell^k$, by the
two lists in Step~1. Indeed the free coordinate in its normalized
representative can vary over a fixed residue class modulo $\ell$.
By Step~2, $L$ and $gL$ are transverse if and only if the
reduction of $L$ moves at every prime divisor of $m$.
The number of such $L$ is at least
\[
 \prod_{\ell^k\parallel m}\ell^{k-1}(\ell-1)=\varphi(m).
\]
This proves $W_m(g)\ge1$. Conversely, an interchanged transverse
pair gives a basis in which the matrix has zero diagonal. In
particular $W_m$ vanishes off the trace-zero set for odd $m$.

\step{4}{Determine the mean and degree at odd moduli}
Each of the two transitive sets has mean fixed point count one.
The mean of \eqref{eq:odd} is therefore $(2-1)/\varphi(m)$.
Its total degree is
\[
 \frac{2|\mathscr U_m|+|\mathscr O_m|}{\varphi(m)}
 =\frac{2m s_m}{\varphi(m)}
 =2m\prod_{\ell\mid m}\frac{\ell+1}{\ell-1}=2m A(m).
\]
Here the factor $1+v_2(m)$ in $A(m)$ is one.

\step{5}{Change the test at powers of two}
A scalar modulo $2$ can have trace zero and fix every line.
For $m=2^k$, $k\ge1$, let $\mathscr O_m^{\rm all}$ and
$\mathscr U_m^{\rm all}$ be the ordered and unordered pairs of
distinct lines, allowing nontransverse pairs. Put
\[
 W_m(g)=\frac{\fix_{\lineset_m}(g^2)}{s_m}
 =\frac{2\fix_{\mathscr U_m^{\rm all}}(g)
            -\fix_{\mathscr O_m^{\rm all}}(g)
            +\fix_{\lineset_m}(g)}{s_m}.
\]
A line fixed by $g^2$ either belongs to a two-cycle of $g$ or is
fixed by $g$. The first two terms in the second numerator count
the lines in two-cycles by the pair calculation of Step~3. This
proves the identity. The first expression is nonnegative and
equals one on trace zero by Cayley--Hamilton. The total degree of
the second expression is
\[
 \frac{2\binom{s_m}{2}+s_m(s_m-1)+s_m}{s_m}=2s_m-1.
\]

\step{6}{Compute the mean at powers of two}
Fix the first line of an ordered pair to be $[1:0]$ using
transitivity. Its stabilizer consists of the invertible upper
triangular matrices. The transverse partners $[z:1]$ form a
single orbit because the unipotent matrices with upper right
entry $t$ send $[z:1]$ to $[z+t:1]$.
Every other distinct partner is $[1:z]$ with $z$ nonzero and
even. Its valuation $j$ is the unique integer with
$1\le j<k$ such that $z$ is divisible by $2^j$ but not $2^{j+1}$
in $\mathbf R_m$. If $z=2^j u$ and $z'=2^j u'$ with $u,u'$ units,
then $\operatorname{diag}(1,u'/u)$ sends $[1:z]$ to $[1:z']$.

The valuation of the determinant of the pair of generators
is unchanged by an invertible change of basis, multiplication
of either generator by a unit, or exchange of the generators.
In the displayed representatives it is zero for the transverse
pairs and $j$ for the others. Hence the $1+(k-1)=k$ ordered
orbits remain distinct after forgetting the order and account
for all unordered orbits. This includes $k=1$, when every pair
of distinct lines is transverse. The mean of $W_m$ is therefore
$(2k-k+1)/s_m=(k+1)/s_m$.

\step{7}{Combine the factors and restrict the action}
Write $m=2^k u$ with $u$ odd and $k\ge0$. Use the product of
$W_{2^k}$ and $W_u$ on the reductions of $g$, with the singleton
convention when either modulus is one. Their product majorizes
the trace-zero indicator since both factors are nonnegative and
trace zero holds exactly when it holds on both components.
The Chinese remainder theorem gives the product of the two
full groups, so the means multiply. The fixed count on a
Cartesian product is the product of the fixed counts. Explicitly,
if the two expressions use coefficients $a_i,b_j$ and sets
$\mathscr X_i,\mathscr Y_j$, respectively, the product uses
coefficients $a_i b_j$ on $\mathscr X_i\times\mathscr Y_j$.
Its total degree is
\[
 \sum_{i,j}|a_i b_j|\,|\mathscr X_i\times\mathscr Y_j|
 =\left(\sum_i|a_i|\,|\mathscr X_i|\right)
  \left(\sum_j|b_j|\,|\mathscr Y_j|\right).
\]

In particular the full-group mean is
\[
 \av{W_m}_{G_m}=\frac{k+1}{s_{2^k}\varphi(u)},
\]
also for $k=0$ or $u=1$ by the singleton convention.
For the odd factor,
$1/\varphi(u)=u^{-1}\prod_{\ell\mid u}\ell/(\ell-1)\le A(u)/u$.
For $k\ge1$ we have $s_{2^k}=3\cdot2^{k-1}$ and $A(2^k)=3(k+1)$.
Thus $(k+1)/s_{2^k}\le A(2^k)/2^k$ and
$2s_{2^k}-1\le 2^k A(2^k)$. The bounds also hold at modulus one.
Using $A(m)=A(2^k)A(u)$ proves the mean bound $A(m)/m$
and the degree bound $2mA(m)$ on $G_m$.

Every scalar fixes every line and consequently every pair and
every element of the product sets. On restricting to $\Gamma_m$
the total degree is unchanged. Since $W_m$ is nonnegative and
$[G_m:\Gamma_m]\le I_E$ by \sref{sec:local}, we have
\[
 \av{W_m}_{\Gamma_m}
 \le\frac{1}{|\Gamma_m|}\sum_{g\in G_m}W_m(g)
 =[G_m:\Gamma_m]\av{W_m}_{G_m}
 \le I_E\frac{A(m)}{m}.
\]
This completes the proof of \eqref{eq:W}.
\end{proof}

\begin{lemma}\label{lem:averages}
For $B,Z\ge1$ and $j=1,2$,
\begin{align}
 \sum_{m\le B} A(m^j)D^\sharp(m)&\ll B,&
 \sum_{m\le B}\frac{A(m)D^\sharp(m)}{\sqrt m}&\ll\sqrt B,\label{eq:av}\\
 \sum_{m>Z}\frac{A(m^2)}{m^2}&\ll Z^{-1},&
 \sum_{m\le B}m^2 A(m^2)&\ll B^3.\label{eq:av2}
\end{align}
\end{lemma}
\begin{proof}
\step{1}{Estimate the first moment over odd integers}
Both sums in \eqref{eq:av} also bound their versions without
$D^\sharp$ since $D^\sharp\ge1$. For odd $u$,
\[
 A(u^j)D^\sharp(u)=\prod_{\ell\mid u}
 \left(1+\frac{3\ell+1}{\ell(\ell-1)}\right).
\]
In the expansion a choice of nonconstant factors corresponds to
a squarefree divisor $r$ of $u$. Each $r$ has at most $B/r$
multiples up to $B$. Therefore
\[
 \sum_{\substack{u\le B\\u\ {\rm odd}}}A(u^j)D^\sharp(u)
 \le B\prod_{\ell>2}\left(1+\frac{3\ell+1}{\ell^2(\ell-1)}\right)
 \ll B.
\]
The product converges since the added terms are $O(\ell^{-2})$.

\step{2}{Include powers of two}
For $m=2^k u$ with $u$ odd, the additional local factor
$A(2^{jk})D^\sharp(2^k)$ is one at $k=0$ and $9(1+jk)/2$
for $k\ge1$. Apply Step~1 with $u\le B/2^k$ and sum over $k$.
The resulting bound is $O(B)$ since
$\sum_{k\ge0}(1+2k)2^{-k}$ converges.

\step{3}{Insert the weights}
For each $i\ge0$, the contribution of $B/2^{i+1}<m\le B/2^i$
to the second sum in \eqref{eq:av} is at most
\[
 \left(\frac{2^{i+1}}B\right)^{1/2}\sum_{m\le B/2^i}A(m)D^\sharp(m)
 \ll \sqrt B\,2^{-i/2}.
\]
The contribution is zero when $B/2^i<1$. For the first sum
in \eqref{eq:av2}, the interval $2^i Z<m\le 2^{i+1} Z$ contributes
at most
\[
 (2^i Z)^{-2}\sum_{m\le2^{i+1}Z}A(m^2)\ll 2^{-i}/Z .
\]
Sum the two geometric series over $i\ge0$. Finally,
$\sum_{m\le B}m^2 A(m^2)\le B^2\sum_{m\le B}A(m^2)\ll B^3$.
\end{proof}

We record also the elementary divisor bound used below.
The estimate $\tau(n)\ll_\eta n^\eta$ holds for each
$\eta>0$. Indeed $j+1\le 2^j\le\ell^{j\eta}$ for
$\ell^\eta\ge2$, and $\sup_{j\ge0}(j+1)\ell^{-j\eta}$ is finite
at each of the finitely many remaining primes. Multiplication
proves the bound.

\section{A centered test for the cofactor}\label{sec:mixed}
Fix a nonzero integer $c$. Throughout this section, an auxiliary
prime $q$ satisfies $q\notin S$, $q\ge5$ and $q\nmid c$.
If $g\in G_q$ satisfies $\tr g=cu^2$ with $u\in\F_q$,
the character $\lambda_q(\tr g)$
can only be zero or $\lambda_q(c)$. We detect the opposite sign
on the part of $G_q$ having distinct eigenvalues in $\F_q$.
Subtracting the count of this excluded pattern from its mean
will give a positive value on every trace of the form $cu^2$
and mean zero on $G_q$.

The diagonal torus $\mathcal T_q=\F_q^\times\times\F_q^\times$
is the group of ordered pairs with componentwise multiplication.
For $(s,t)\in\mathcal T_q$ put
\begin{equation}\label{eq:test}
 h_{q,c}(s,t)=\one_{s\ne t}\one_{\lambda_q(c)\lambda_q(s+t)=-1},
 \qquad b_q^*=\frac{q-3}{2(q-1)}.
\end{equation}
Here $b_q^*$ is the torus mean computed below, distinct from
the local squarefree factor $b_q$ in the introduction.
If $g\in G_q$ preserves $L\in\lineset_q$, let $s_L,t_L$ be
the scalars by which $g$ acts on the one-dimensional spaces $L$
and $\F_q^2/L$, respectively. In a basis beginning with a
generator of $L$ the matrix is upper triangular with diagonal
$(s_L,t_L)$. In particular $s_L+t_L=\tr g$. Define
\[
 B_{q,c}(g)=\sum_{\substack{L\in\lineset_q\\gL=L}}
                 h_{q,c}(s_L,t_L),\qquad
 V_{q,c}(g)=b_q^*-B_{q,c}(g).
\]
These are class functions. Conjugation by a change of basis
carries the stable lines bijectively to the new stable lines
and preserves the corresponding scalars on both spaces.

The characters of $\mathcal T_q$ are the functions
$(s,t)\mapsto\alpha(s)\eta(t)$ for multiplicative characters
$\alpha,\eta$ of $\F_q^\times$. For a complex function $h$
on this torus use the normalization
\[
 \widehat h(\alpha,\eta)=\frac1{(q-1)^2}
  \sum_{s,t\in\F_q^\times}h(s,t)\overline{\alpha(s)\eta(t)},
 \qquad
 \|\widehat h\|_1=\sum_{\alpha,\eta}|\widehat h(\alpha,\eta)|.
\]
For any finite abelian group the same convention averages
$h\overline\chi$ over the group for each character $\chi$.
The Fourier support consists of the characters with nonzero
coefficients. In particular $\widehat h(1)$ denotes the mean of
$h$ on the group, with $1$ the trivial character.

\begin{lemma}[An excluded pattern]\label{lem:fourier}
The mean of $h_{q,c}$ on $\mathcal T_q$ is $b_q^*$ and
$\|\widehat h_{q,c}\|_1\le \sqrt{q-3}$. Every character in its
Fourier support is trivial on $(z^2,z^2)$ for $z\in\F_q^\times$.
Moreover
\begin{equation}\label{eq:two}
 \av{V_{q,c}}_{G_q}=0,\qquad |V_{q,c}|\le2,\qquad
 V_{q,c}(g)=b_q^*\ge\tfrac14\quad
       \text{if }\tr g=cu^2,\ u\in\F_q .
\end{equation}
The last assertion includes $u=0$.
\end{lemma}
\begin{proof}
\step{1}{Compute the torus mean}
For each of the $q-1$ choices of $s$, the two distinct values
$t=s$ and $t=-s$ cannot contribute. This leaves $(q-1)(q-3)$
pairs. Multiplying both coordinates by a fixed nonsquare
permutes these pairs and interchanges the signs of
$\lambda_q(c)\lambda_q(s+t)$. Exactly half contribute, and division
by $(q-1)^2$ gives $b_q^*$.

\step{2}{Determine the allowed Fourier support}
Fix $z\in\F_q^\times$. Simultaneously multiplying $s,t$ by
$z^2$ changes neither their equality nor the character of their
sum. Making this substitution in the definition of the Fourier
coefficient yields
\[
 \widehat h_{q,c}(\alpha,\eta)
 =\overline{\alpha(z^2)\eta(z^2)}\,\widehat h_{q,c}(\alpha,\eta).
\]
A nonzero coefficient requires $\alpha\eta$ to be trivial on
squares. As the subgroup of squares has index two, $\alpha\eta$
is either trivial or $\lambda_q$. Each of the $q-1$ choices for
$\alpha$ leaves at most two choices for $\eta$.

\step{3}{Bound the sum of absolute coefficients}
For $s,s'\in\F_q^\times$, character orthogonality gives
$\sum_\alpha\alpha(s)\overline{\alpha(s')}
=(q-1)\one_{s=s'}$. Apply this in both variables to the
definition of $\widehat h$ to obtain
\[
 h(s,t)=\sum_{\alpha,\eta}\widehat h(\alpha,\eta)\alpha(s)\eta(t).
\]
Multiplying the two sides by $\overline{h(s,t)}$ and averaging
over the torus yields Parseval's identity. For $h=h_{q,c}$ it reads
\[
 \sum_{\alpha,\eta}|\widehat h_{q,c}(\alpha,\eta)|^2
 =\frac1{(q-1)^2}\sum_{s,t\in\F_q^\times}|h_{q,c}(s,t)|^2=b_q^*,
\]
since $h_{q,c}$ is an indicator. By Cauchy--Schwarz and Step~2,
$\|\widehat h_{q,c}\|_1\le\sqrt{2(q-1)b_q^*}=\sqrt{q-3}$.

\step{4}{Compute the mean over matrices}
The stabilizer of any given line has index $q+1$ in $G_q$
by transitivity. In an adapted basis, each ordered pair of
nonzero diagonal entries occurs equally often in the stabilizer,
since the upper right entry is arbitrary. Thus the contribution
of a given line to the average of $B_{q,c}$ over $G_q$ is
$b_q^*/(q+1)$. Summing over the $q+1$ lines gives $b_q^*$ and
hence $\av{V_{q,c}}_{G_q}=0$.

\step{5}{Check the pointwise bounds}
A matrix with two distinct eigenvalues in $\F_q$ preserves
precisely the two eigenspaces. They give the two orderings of the
diagonal entries, and $h_{q,c}$ is symmetric. Its sum over the
two eigenspaces is either zero or two. Any other matrix has no
stable line or has $s_L=t_L$ on every stable line, so its sum is
zero. As $0<b_q^*<1/2$, this gives $|V_{q,c}|\le2$.
For a candidate $\tr g=cu^2$ the character product on each
stable line is
$\lambda_q(c)\lambda_q(cu^2)=\lambda_q(c)^2\lambda_q(u^2)$.
This is one for $u\ne0$ and zero for $u=0$. Thus $B_{q,c}(g)=0$
even if there are no stable lines. Finally
$b_q^*=1/2-1/(q-1)\ge1/4$ for $q\ge5$.
\end{proof}

\subsection{A joint estimate for divisibility and two tests}
Fix once and for all a nonnegative smooth function $w$ of compact
support in $(1/3,2)$ with $w\ge1$ on $[1/2,1]$. Constants below
may depend on this choice. For $X\ge2$ put
\[
 w_X(p)=w(p/X)\log p,\qquad I_w=\int_0^\infty w(u)\,\dd u.
\]
For $p\in\primes$ define the prime evaluation of the test by
\[
 V^{\rm pr}_{q,c}(p)=
 \begin{cases}
 V_{q,c}(g_{q,p}),&p\ne q,\\
 0,&p=q .
 \end{cases}
\]
The second line avoids evaluating a Frobenius class at its
own modulus. For each $m$ use the expression $W_m$ constructed
in Lemma~\ref{lem:W}.

\begin{proposition}\label{prop:mixed}
Let $X\ge2$ and $1\le m\le X^2$. Under the projective hypothesis,
\begin{equation}\label{eq:diag}
 \sum_{\substack{p\in\primes\\p\nmid m}}w_X(p)W_m(g_{m,p})
 \ll_E A(m)\left(\frac Xm+X^\beta m\log(2X)\right).
\end{equation}
In the same range of $X,m$, assume \eqref{eq:H}. For two distinct
auxiliary primes $q,r\le X^2$ with $(qr,mc)=1$, uniformly in $c$,
\begin{equation}\label{eq:off}
 \left|\sum_{\substack{p\in\primes\\p\nmid m}}
 w_X(p)W_m(g_{m,p})V^{\rm pr}_{q,c}(p)V^{\rm pr}_{r,c}(p)\right|
 \ll_E X^\gamma m A(m)(qr)^{3/2}\log(2X).
\end{equation}
\end{proposition}
\begin{proof}
\step{1}{Pass from each orbit to a field}
Split the $\Gamma_m$-sets in Lemma~\ref{lem:W} into orbits.
For a given orbit let $H$ be the stabilizer of one point. The
map sending a coset to the translate of that point identifies
the orbit with $\Gamma_m/H$. Put $e=[\Gamma_m:H]$ and $K=L_m^H$.
Thus $n_K=e$. Every scalar in $\Gamma_m$ acts trivially by
Lemma~\ref{lem:W}, so $H$ contains $\Gamma_m\cap Z_m$ and
$K\subseteq P_m$. Under the projective hypothesis,
Lemma~\ref{lem:desc} gives $\mathcal Z(K,\beta)$ with $J=K$.

\step{2}{Evaluate a single orbit}
Apply \eqref{eq:smooth} of Lemma~\ref{lem:analytic} with $J=K$
and the trivial character.
Its main term is $X I_w$ and its error is
$O_E(e X^\beta\log(2X))$, since Lemma~\ref{lem:rd} gives
$\log(2\rd(K))\ll_E\log(2m)\ll\log(2X)$. Remove terms with
$jf(\pfr/p)\ge2$ from $\Psi_1(X;w)$. As the exceptional set
$\mathcal R$ in \eqref{eq:discard}, use the bad primes and the
divisors of $m$. There are $O_E(1+\omega(m))=O_E(\log(2X))$ of these,
since $2^{\omega(m)}\le m\le X^2$. The cost by
\eqref{eq:discard} is
\[
 \ll_E e(\sqrt X+\log(2X))\log(2X)\ll_E e X^\beta\log(2X).
\]
At each remaining rational prime the degree-one terms have
weight $w_X(p)$. Their number is $\fix_{\Gamma_m/H}(g_{m,p})$
by \eqref{eq:ind} of Lemma~\ref{lem:ind} with $L=L_m$, $N=H$
and constant function one.
We have proved
\begin{equation}\label{eq:orbit}
 \sum_{\substack{p\in\primes\\p\nmid m}} w_X(p)
       \fix_{\Gamma_m/H}(g_{m,p})
 = X I_w+O_E(e X^\beta\log(2X)).
\end{equation}

\step{3}{Sum over the orbits}
Each orbit has mean fixed point count one. Thus the sum of the
coefficients of the orbits is $\av{W_m}_{\Gamma_m}$. In the
error we sum their absolute values times the orbit sizes, which
gives the total degree. Consequently the left side of
\eqref{eq:diag} equals
\[
 X I_w\av{W_m}_{\Gamma_m}
 +O_E\left(X^\beta\log(2X)\sum_i|\vartheta_i|\,|\mathscr V_i|\right).
\]
The two bounds of \eqref{eq:W} give \eqref{eq:diag}.

\step{4}{Construct an abelian extension for the selected tests}
Return to a single orbit $\Gamma_m/H$. For any
$Q\subseteq\{q,r\}$ put $M=m\prod_{v\in Q}v$.
The primes in $Q$ are outside $S$, distinct and prime to $m$.
Thus \eqref{eq:indep} gives
$\Gamma_M=\Gamma_m\times\prod_{v\in Q}G_v$.
For $v\in Q$ let $\mathbf B_v$ be the upper triangular subgroup
of $G_v$, $\mathbf U_v$ its subgroup with diagonal $(1,1)$, and
$\mathbf N_v=\mathbf U_v Z_v^{(2)}$. Under the surjective
diagonal map $\mathbf B_v\to\mathcal T_v$ the kernel is
$\mathbf U_v$ and the preimage of
$\mathcal D_v=\{(z^2,z^2):z\in\F_v^\times\}$ is $\mathbf N_v$.
Indeed the latter matrices become unipotent after division by
a square scalar. Hence $\mathbf N_v$ is normal in $\mathbf B_v$
and the quotient is $\mathcal T_v/\mathcal D_v$.

Set
\begin{align*}
 H_Q&=H\times\prod_{v\in Q}\mathbf B_v, &K_Q&=L_M^{H_Q},\\
 N_Q&=H\times\prod_{v\in Q}\mathbf N_v, &J_Q&=L_M^{N_Q}.
\end{align*}
Each $\mathbf B_v$ is the stabilizer of $[1:0]$, of index $v+1$.
Normality of $N_Q$ in $H_Q$ and the product decompositions give
\[
 n_{K_Q}=e\prod_{v\in Q}(v+1),\qquad
 \Gal(J_Q/K_Q)\simeq H_Q/N_Q
       \simeq\prod_{v\in Q}(\mathcal T_v/\mathcal D_v).
\]
The direct product description of $\Gamma_M$ gives
\[
 \mathscr C_{m,Q}
   =(\Gamma_m\cap Z_m)\times\prod_{v\in Q}Z_v^{(2)}
   \subseteq N_Q,\qquad K_Q\subseteq J_Q\subseteq P_{m,Q}.
\]
Here we used Step~1 for the first factor. The field $P_{m,Q}$
is Galois over $\Q$ by centrality of $\mathscr C_{m,Q}$.
For $1\le |Q|\le2$, the second line of \eqref{eq:H} and
Lemma~\ref{lem:desc} now give $\mathcal Z(J_Q,\gamma)$.
For $Q=\varnothing$ we have $K_Q=J_Q=K$ and Step~1 supplies
the same conclusion since $\beta\le\gamma$.

\step{5}{Identify the degree-one sum}
The invariance in Lemma~\ref{lem:fourier} lets $h_{v,c}$ descend
to $\mathcal T_v/\mathcal D_v$. Denote by $h_{Q,c}$ the product
of these functions on $\Gal(J_Q/K_Q)$, with the empty product
equal to one. For $p\in\primes$ with $p\nmid mqr$ the Frobenius
class modulo $M$ projects to those modulo $m$ and the primes $v$
in $Q$. The cosets are parametrized by
\[
 \Gamma_M/H_Q\simeq(\Gamma_m/H)\times\prod_{v\in Q}\lineset_v,
 \qquad (a,(a_v)_v)H_Q\longmapsto (aH,(a_v[1:0])_v).
\]
A tuple is fixed precisely when each entry is fixed. In that
case, for $L=a_v[1:0]$ the conjugate $a_v^{-1}g_{v,p}a_v$ is
upper triangular with diagonal $(s_L,t_L)$, where we take
compatible representatives of the Frobenius classes. Replacing
$a_v$ by another representative conjugates by an upper triangular
matrix and leaves the diagonal unchanged.
Equation~\eqref{eq:ind} applied to $H_Q,N_Q$ now gives
\[
 \sum_{\substack{\pfr\mid p\ {\rm in}\ K_Q\\f(\pfr/p)=1}}
       h_{Q,c}(\Frob_\pfr(J_Q/K_Q))
 =\fix_{\Gamma_m/H}(g_{m,p})\prod_{v\in Q}B_{v,c}(g_{v,p}).
\]
Here the product of sums arises because the choices of stable
lines are independent in the Cartesian product of the coset sets.

\step{6}{Evaluate the weighted product}
The coefficient of a quotient character is the coefficient of
its pullback to $\mathcal T_v$, since the fibres of the quotient
map have equal size. All coefficients outside these pullbacks
vanish by Lemma~\ref{lem:fourier}. The characters of the product
are products of the component characters, and the normalized
coefficient of such a character factors by finite summation.
Thus the trivial coefficient of $h_{Q,c}$ is $\prod_{v\in Q}b_v^*$,
and the sum of absolute coefficients is at most
$\prod_{v\in Q}\sqrt{v-3}$.

Put
\[
 \Sigma_Q=\sum_{\substack{p\in\primes\\p\nmid mqr}}w_X(p)
   \fix_{\Gamma_m/H}(g_{m,p})\prod_{v\in Q}B_{v,c}(g_{v,p}).
\]
The same exclusions apply even when $Q$ omits $q$ or $r$.
Expand $h_{Q,c}$ into characters in the degree-one sum of Step~5.
On the common range these characters take their primitive Hecke
values at $\pfr$, since $p$ is unramified in $L_M$.
By \eqref{eq:discard}, applied separately to each character,
\[
 \Sigma_Q=\sum_{\chi\in\widehat{\Gal(J_Q/K_Q)}}
    \widehat h_{Q,c}(\chi)\Psi_\chi(X;w)
 +O_E\left(n_{K_Q}\|\widehat h_{Q,c}\|_1
          (\sqrt X+1+\omega(mqr))\log(2X)\right).
\]
As $mqr\le X^6$, we have $1+\omega(mqr)\ll\log(2X)\ll\sqrt X$.
Also $M\le X^6$ gives $\log(2\rd(J_Q))\ll_E\log(2X)$ by
Lemma~\ref{lem:rd}. Applying \eqref{eq:smooth} at $\gamma$ now
gives a main term only at the trivial character. The two errors
together are $O_E(n_{K_Q}\|\widehat h_{Q,c}\|_1 X^\gamma\log(2X))$
since $\gamma\ge1/2$. Substituting the degree from Step~4 gives
\begin{equation}\label{eq:product}
 \Sigma_Q=X I_w\prod_{v\in Q}b_v^*
 +O_E\left(e X^\gamma\log(2X)
                 \prod_{v\in Q}\big((v+1)\sqrt{v-3}\big)\right).
\end{equation}

\step{7}{Cancel the main terms and reassemble the orbits}
At $p=q$ or $p=r$ the summand of \eqref{eq:off} vanishes by
definition. On the common range $p\nmid mqr$, expanding the two
centered tests gives the orbit sum
\[
 b_q^*b_r^*\Sigma_{\varnothing}
 -b_r^*\Sigma_{\{q\}}-b_q^*\Sigma_{\{r\}}+\Sigma_{\{q,r\}} .
\]
The main terms from \eqref{eq:product} sum to
$X I_w b_q^*b_r^*(1-1-1+1)=0$. Since $0<b_v^*<1$ and
$(v+1)\sqrt{v-3}\le 2v^{3/2}$ for $v\ge5$, all four errors
together are $O_E(eX^\gamma(qr)^{3/2}\log(2X))$.
As in Step~3, summing with absolute coefficients replaces $e$
by the total degree $\ll mA(m)$. This proves \eqref{eq:off}.
\end{proof}

\begin{corollary}\label{lem:zero}
Under the projective hypothesis, uniformly for $1\le m\le\sqrt x$,
\begin{equation}\label{eq:modupper}
 \Pi_m(x)\ll_E\sqrt x+A(m)
 \left(\frac{x}{m\log x}+x^\beta m\right).
\end{equation}
The number $P_0(x)$ of good primes $p\le x$ with $a_p=0$ is
$O_E(x^{(1+\beta)/2})$.
\end{corollary}
\begin{proof}
\step{1}{Use the smoothed bound on prime intervals}
Assume first that $x\ge4$. Count the primes $p\le\sqrt x$
trivially by $\sqrt x$. For larger $p$ we have $p>m$ and hence
$p\nmid m$. Cover $(\sqrt x,x]$ by the disjoint intervals
$(X/2,X]$ with $X=x/2^j>\sqrt x$ and integers $j\ge0$, intersected
with $(\sqrt x,x]$. On each intersection $w_X(p)\ge(\log x)/2$.
If $m\mid a_p$, then $W_m(g_{m,p})\ge1$ by \eqref{eq:frob} and
\eqref{eq:W}. All other terms in \eqref{eq:diag} are nonnegative.
As $m\le X^2$, the number counted in this intersection is at most
\[
 \frac{2}{\log x}\sum_{\substack{p\in\primes\\p\nmid m}}
    w_X(p)W_m(g_{m,p})
 \ll_E A(m)\left(\frac{X}{m\log x}+X^\beta m\right),
\]
using $\log(2X)\le\log(2x)\ll\log x$.

\step{2}{Sum the intervals}
For any $t\ge1/2$ the corresponding scales satisfy
\[
 \sum_{j\ge0:\,x/2^j>\sqrt x}(x/2^j)^t
 \le x^t\sum_{j\ge0}2^{-jt}
 \le\frac{x^t}{1-2^{-1/2}} .
\]
Apply this with $t=1$ and $t=\beta$ and restore the small
primes to get \eqref{eq:modupper}.

\step{3}{Choose a single modulus for the zero traces}
For $x\ge16$ put $z=x^{(1-\beta)/2}$, so $1<z\le x^{1/4}$.
If $z\ge2$, Bertrand's postulate applied to $\lfloor z\rfloor$
supplies an odd prime $m$ with $z<m\le2z$. For $z<2$ take $m=3$.
In both cases $z<m\le3z$, $m\le\max(3,2x^{1/4})\le\sqrt x$
and $A(m)=(m+1)/(m-1)\le2$. Every zero trace is counted in
$\Pi_m(x)$, and
\[
 \frac{x}{m\log x}\le\frac{x^{(1+\beta)/2}}{\log x},
 \qquad x^\beta m\le3x^{(1+\beta)/2}.
\]
These estimates and $\sqrt x\le x^{(1+\beta)/2}$ prove the second
assertion. Enlarging the constants covers bounded $x$ in both
statements.
\end{proof}

\section{The cofactor estimate}\label{sec:sieve}
For $a_p=cd^2$ the trace vanishes modulo $m=|c|$ and lies in
$c$ times the set of squares modulo each auxiliary prime.
The first condition lets us insert $W_m$. The second makes all
the centered tests positive at the same prime $p$.

\phantomsection\label{pf:B1}
\begin{proof}[Proof of Theorem~\ref{thm:B}, estimate \eqref{eq:cofactor}]
\step{1}{Select the auxiliary primes}
Assume \eqref{eq:H}, $0<\epsilon<(1-\gamma)/2$ and
$1\le m=|c|\le x^{(1-\gamma)/2-\epsilon}$. Set
\begin{equation}\label{eq:Y}
 \begin{gathered}
 Y=x^{(1-\gamma)/4}/\sqrt m, \qquad
 \mathcal Q_Y=\{q\text{ prime}:Y<q\le2Y,\ q\ge5,\
                         q\notin S,\ q\nmid m\},\\
 j_Y=|\mathcal Q_Y|.
 \end{gathered}
\end{equation}
The two bounds on $m$ and $\gamma\ge1/2$ imply
\[
 x^{\epsilon/2}
 =x^{(1-\gamma)/4-((1-\gamma)/2-\epsilon)/2}
 \le Y\le x^{(1-\gamma)/4}\le x^{1/8}.
\]
Thus $Y$ tends to infinity uniformly in $m$. If $m$ has $k$
distinct prime divisors greater than $Y$, their product is at
least $Y^k$, and therefore $k\le\log m/\log Y=O_\epsilon(1)$.
Together with $S$ and the primes below five, these remove
only $O_{E,\epsilon}(1)$ primes from $(Y,2Y]$. By the prime
number theorem $\pi(2Y)-\pi(Y)\sim Y/\log Y$. Hence
$j_Y\asymp_{E,\epsilon}Y/\log Y$. As
$(\epsilon/2)\log x\le\log Y\le(\log x)/8$, this gives
$j_Y\log x\asymp_{E,\epsilon}Y$ uniformly for large $x$.

\step{2}{Detect every candidate}
For good $p$ let
$S_c(p)=\sum_{q\in\mathcal Q_Y} V^{\rm pr}_{q,c}(p)$.
Suppose $\sqrt x<p\le x$ and $a_p=cd^2$ for some $d\in\N$.
For large $x$ we have $m\le x^{1/4}<p$ and
$2Y\le2x^{1/8}<p$. In particular all Frobenius classes in this
test exist. By \eqref{eq:frob} the trace modulo $m$ is zero
and its reduction modulo $q$ is $c(d\bmod q)^2$.
Equations \eqref{eq:W} and \eqref{eq:two} give
\[
 W_m(g_{m,p})\ge1,\qquad
 S_c(p)=\sum_{q\in\mathcal Q_Y} b_q^*\ge j_Y/4 .
\]
The equality still holds at every $q\mid d$, where the trace
is zero modulo $q$.

\step{3}{Majorize the count by a second moment}
For $X=x/2^i>\sqrt x$ with $i\ge0$ an integer, restrict to
$(X/2,X]\cap(\sqrt x,x]$. Each candidate $p$ in this interval
satisfies $w(p/X)\ge1$ and $\log p>(\log x)/2$. Step~2 gives
\[
 w_X(p)W_m(g_{m,p})S_c(p)^2
 \ge \tfrac12(\log x)\,(j_Y/4)^2=j_Y^2(\log x)/32.
\]
For every good $p\nmid m$ the summand is nonnegative, since
$W_m\ge0$ and $S_c(p)$ is real. Thus the candidate count in
the interval is at most
\begin{equation}\label{eq:moment}
 \frac{32}{j_Y^2\log x}
 \sum_{\substack{p\in\primes\\p\nmid m}}
       w_X(p)W_m(g_{m,p})S_c(p)^2 .
\end{equation}

\step{4}{Separate equal and distinct primes}
Expand the square as a sum over ordered pairs $q,r\in\mathcal Q_Y$.
The $j_Y$ terms with $q=r$ each contribute at most four times
the left side of \eqref{eq:diag}, by $|V^{\rm pr}_{q,c}|\le2$.
Bound each of the remaining $j_Y(j_Y-1)$ sums in absolute value
by \eqref{eq:off}. Indeed $m,q,r\le x<X^2$, $(qr,mc)=1$ and
$(qr)^{3/2}\le8Y^3$.
The zero value of $V^{\rm pr}_{q,c}(q)$ handles $p=q$ in this
expansion, and likewise for $p=r$.
Thus, before multiplication by $32/(j_Y^2\log x)$, the sum
in \eqref{eq:moment} is bounded by a constant depending on $E$
times
\[
 A(m)\left[
    j_Y\left(\frac{X}{m}+X^\beta m\log(2X)\right)
       +j_Y^2 X^\gamma mY^3\log(2X)\right].
\]
Since $\log(2X)\ll\log x$, the bound for the count becomes
\[
 \ll_E A(m)\left(
   \frac{X}{m j_Y\log x}+\frac{X^\beta m}{j_Y}+X^\gamma mY^3
                       \right).
\]

\step{5}{Sum over scales and balance the terms}
The parameters $Y,j_Y$ are the same for all the scales $X$.
The intersections from Step~3 partition $(\sqrt x,x]$.
For $t=1,\beta,\gamma$ their scales satisfy
$\sum_X X^t\le x^t/(1-2^{-t})\ll x^t$, since $t\ge1/2$.
Summing Step~4 and adding at most $\sqrt x$ smaller primes gives
\begin{align*}
 N_c(x)&\ll_E \sqrt x+
 A(m)\left(\frac{x}{m j_Y\log x}
           +\frac{x^\beta m}{j_Y}+x^\gamma mY^3\right)\\
 &\ll_{E,\epsilon}\sqrt x+
 A(m)\left(\frac{x}{mY}+x^\gamma mY^3\right).
\end{align*}
For the last inequality use Step~1 for the first term and
$x^\beta/j_Y\le x^\gamma Y^3$ for the second, since $\beta\le\gamma$
and $j_Y,Y\ge1$. The two remaining terms in parentheses are equal
precisely when $Y^4=x^{1-\gamma}/m^2$, as in \eqref{eq:Y}.
Substitution gives
\[
 \frac{x}{mY}=x^\gamma mY^3
 =\frac{x^{(3+\gamma)/4}}{\sqrt m}
 \ge x^{(3+\gamma)/4-(1-\gamma)/4}
 = x^{(1+\gamma)/2}.
\]
Since $A(m)\ge1$, this absorbs $\sqrt x$. All inequalities
are uniform in either sign of $c$. Bounded $x$ leaves only
finitely many possibilities for $c$ and is covered by increasing
the implicit constant. This proves \eqref{eq:cofactor}.
\end{proof}

\section{From cofactors to large square divisors}\label{sec:tail}
The first assertion of Theorem~\ref{thm:B} counts primes for one
cofactor. Its second assertion counts every pair $(p,d)$ with
$d>Z$ and $d^2\mid a_p\ne0$. We first sum the divisibility bound
\eqref{eq:modupper} over intermediate $d$. Above that range,
$a_p=cd^2$ forces $|c|$ to be small enough to use \eqref{eq:cofactor}.

\begin{lemma}\label{lem:medium}
Under the projective hypothesis, for $Z\ge1$ and $1\le R\le x^{1/4}$,
\begin{equation}\label{eq:medium}
 \sum_{Z<d\le R}\Pi_{d^2}(x)
       \ll_E \frac{x}{Z\log x}+x^\beta R^3 .
\end{equation}
\end{lemma}
\begin{proof}
\step{1}{Bound each congruence}
If $R\le Z$ the sum is empty. Otherwise for every $d$ in
the sum, the modulus $m=d^2$ satisfies $m\le R^2\le\sqrt x$.
Thus \eqref{eq:modupper} applies. There are at most
$\lfloor R\rfloor$ terms. Positivity lets us extend the two
sums involving $A(d^2)$ in opposite directions, giving the bound
\[
 \sum_{Z<d\le R}\Pi_{d^2}(x)\ll_E
 \sqrt x\,R+\frac{x}{\log x}\sum_{d>Z}\frac{A(d^2)}{d^2}
           +x^\beta\sum_{d\le R}d^2 A(d^2).
\]
\step{2}{Average the arithmetic weights}
The first estimate of \eqref{eq:av2} bounds the middle term by
$O(x/(Z\log x))$. The second estimate of \eqref{eq:av2} bounds
the last term by $O(x^\beta R^3)$. Finally
$\sqrt x R/(x^\beta R^3)=x^{1/2-\beta}/R^2\le1$.
Each zero trace is included once for each integer $d\in(Z,R]$.
\end{proof}

\subsection{A logarithmic saving with full multiplicity}
We now work only with the counting assumptions stated below.
The sum over all possible roots in \eqref{eq:medium} loses the
sparsity of prime roots near the balancing point. We recover it
by separating roots with a large prime factor. The remaining
roots have a divisor in a shorter range, where a power saving
absorbs repetitions. We state the result in terms of counting
estimates to distinguish the argument from their analytic source.

\begin{lemma}[Transfer of the cofactor bound]\label{lem:gain}
Let $1/2\le\beta\le\gamma<1$ and $4\beta+3\gamma<4$, with
$\kappa=(12+4\beta+3\gamma)/16$. Fix $0\le h\le1/4$ and put
$\vartheta_h^{\star}=(1+3h)/4$. Assume \eqref{eq:modupper} in its stated
range and, for each $0<\epsilon<(1-\gamma)/2$, the bound
\[
 N_c(x)\ll_{E,\epsilon}
   \frac{x^{(3+\gamma)/4}}{(\log x)^h}
   \frac{A(m)D^\sharp(m)}{\sqrt m}
 \qquad\big(1\le m=|c|\le x^{(1-\gamma)/2-\epsilon}\big).
\]
Then uniformly for $Z\ge1$,
\begin{equation}\label{eq:loggain}
 T_E(x,Z)\ll_E \frac{x}{Z\log x}
                     +\frac{x^\kappa}{(\log x)^{\vartheta_h^{\star}}} .
\end{equation}
In particular this bounds the sum over prime roots alone, with
the zero traces removed.
\end{lemma}
\begin{proof}
\step{1}{Choose the cutoffs}
Write
\[
 r_0=\frac{4+\gamma-4\beta}{16},\qquad
 R=x^{r_0}(\log x)^{(1-h)/4},\qquad
 V=x^{1/10},\qquad K_0=x^{1/40}.
\]
Since $\beta\le\gamma$ and $4\beta+3\gamma<4$, one has
$\beta<4/7$. Hence $4+\gamma-4\beta\ge4-3\beta>16/7$.
Also $4+\gamma-4\beta<3$, so $1/7<r_0<3/16$.
For all sufficiently large $x$ we have
$V<R\le x^{1/4}$ and $\log(R/K_0)\gg\log x$.
The choice of $R$ balances the two ranges adjoining it.
Indeed $\beta+3r_0=1+\gamma/4-r_0=\kappa$ and
$1-3(1-h)/4=h+(1-h)/4=\vartheta_h^{\star}$, whence
\[
 \frac{x^\beta R^3}{\log x}
   =\frac{x^{1+\gamma/4}}{R(\log x)^h}
   =\frac{x^\kappa}{(\log x)^{\vartheta_h^{\star}}}.
\]

The proof of \eqref{eq:medium} only uses \eqref{eq:modupper}
and Lemma~\ref{lem:averages}, so that estimate is available
under the present assumptions. The roots $Z<d\le V$ contribute
at most
\[
 \sum_{Z<d\le V}\Pi_{d^2}(x)
 \ll_E x/(Z\log x)+x^{\beta+3/10}.
\]
Here $\beta+3/10<4/7+3/10<31/32\le\kappa$.
For each remaining range we can drop the condition $d>Z$ in
an upper bound.

\step{2}{Use prime sparsity when one factor is large}
For $V<d\le R$, let $q$ be the largest prime factor of $d$
and write $d=kq$. First suppose $k\le K_0$. The map
$(p,d)\mapsto(p,k,q)$ is injective since $d=kq$. We can therefore
keep all multiplicities while dropping the condition that $q$
is the largest prime factor and replacing $d^2\mid a_p$ by
$q^2\mid a_p$. Since $q>V/k\ge x^{3/40}$ and
$q^2\le R^2\le\sqrt x$, we may use \eqref{eq:modupper} with
$A(q^2)=(q+1)/(q-1)\le2$ for large $x$. This part is bounded by
\[
 \begin{aligned}
 &\sum_{k\le K_0}\ \sum_{\substack{V/k<q\le R/k\\q\ {\rm prime}}}
       \Pi_{q^2}(x)\\
 &\quad\ll_E
 \sqrt x\,R\sum_{k\le K_0}\frac1k
 +\frac{x}{\log x}\sum_{k\le K_0}\frac{k}{V}
 +x^\beta\sum_{k\le K_0}\frac{(R/k)^3}{\log(R/k)}.
 \end{aligned}
\]
Indeed the number of primes up to $R/k$ is at most $R/k$,
$\sum_{n>V/k} n^{-2}\ll k/V$, and
$\sum_{q\le t,\ q\ {\rm prime}}q^2\le t^2\pi(t)\ll t^3/\log t$
for $t\ge3$. In the last sum use $\log(R/k)\gg\log x$ and
$\sum_{k\ge1}k^{-3}<\infty$. The resulting bound is
\[
 \ll_E \sqrt x\,R\log x+\frac{x^{19/20}}{\log x}
                     +\frac{x^\beta R^3}{\log x}.
\]
The first two powers are strictly below $\kappa$, since
$R\le x^{1/4}$ and $\kappa\ge31/32$. The last term is exactly
$x^\kappa/(\log x)^{\vartheta_h^{\star}}$.

\step{3}{Extract an intermediate divisor in the other case}
Suppose $V<d\le R$ and $k>K_0$. Put $W=x^{1/25}$.
We claim that $d$ has a divisor $v$ with $W\le v\le R/K_0$.
If $q\ge W$, take $v=q$ since $q=d/k<R/K_0$.
Otherwise every prime factor of $d$ is smaller than $W$. Multiply
them successively with repetitions, stopping at the first product
$v\ge W$. Such a product exists since $d>V>W$ and it is less
than $W^2=x^{2/25}$. Now $2/25<1/7-1/40<r_0-1/40$,
so $W^2\le R/K_0$.

A nonzero trace has at most $\tau(D(a_p))$ roots $d$.
Apply the divisor bound at the end of \sref{sec:perm} with $\eta=1/50$. Since
$D(a_p)\le\sqrt{2}\,x^{1/4}$ by Hasse, the multiplicity is
$O(x^{1/200})$. Each prime counted here has $v^2\mid a_p$ for
at least one extracted $v$. Thus \eqref{eq:medium} bounds this
part by
\[
 \ll_E x^{1/200}\sum_{W/2<v\le R/K_0}\Pi_{v^2}(x)
 \ll_E \frac{x^{193/200}}{\log x}
          +x^\beta R^3 x^{-7/100}.
\]
Using $193/200<31/32$ and $x^{-7/100}\log x\ll1$ shows that
both terms are $O_E(x^\kappa/(\log x)^{\vartheta_h^{\star}})$.

\step{4}{Sum the cofactors beyond the enlarged cutoff}
If $d>R$ and $d^2\mid a_p\ne0$, then $c=a_p/d^2$ satisfies
\[
 1\le |c|<B_0=\frac{2\sqrt x}{R^2}
       =\frac{2x^{(4\beta-\gamma)/8}}{(\log x)^{(1-h)/2}}.
\]
Set $\epsilon=(4-4\beta-3\gamma)/16>0$. Since $4\beta\ge2>\gamma$,
\[
 0<\frac{4\beta-\gamma}{8}=\frac{1-\gamma}{2}-2\epsilon.
\]
In particular $\epsilon<(1-\gamma)/2$ and
$1\le B_0\le x^{(1-\gamma)/2-\epsilon}$ for large $x$.
Each pair $(p,c)$ determines at most one $d>0$.
Apply the assumed cofactor bound and then \eqref{eq:av}.
Both signs together contribute at most
\[
 \sum_{1\le |c|\le B_0}N_c(x)
 \ll_E \frac{x^{(3+\gamma)/4}\sqrt{B_0}}{(\log x)^h}
 \ll_E \frac{x^{1+\gamma/4}}{R(\log x)^h}
 =\frac{x^\kappa}{(\log x)^{\vartheta_h^{\star}}} .
\]
This proves \eqref{eq:loggain} after adding Steps~1--3.
For bounded $x$ the count is uniformly bounded in $Z$, since
$T_E(x,Z)\le T_E(x,1)$ and $d\le\sqrt{2}\,x^{1/4}$ by Hasse.
\end{proof}

\phantomsection\label{pf:B2}
\begin{proof}[Completion of Theorem~\ref{thm:B}]
Assume \eqref{eq:H} and $4\beta+3\gamma<4$. Corollary~\ref{lem:zero}
gives \eqref{eq:modupper}. Since $D^\sharp(m)\ge1$, the cofactor
estimate \eqref{eq:cofactor} proved in \sref{sec:sieve} implies
the hypothesis of Lemma~\ref{lem:gain} with $h=0$.
Now $\vartheta_0^{\star}=1/4$, so \eqref{eq:loggain} gives
\eqref{eq:tail}. The strict inequality $4\beta+3\gamma<4$
ensures both the positive margin in the range of cofactors
and the power saving $\kappa<1$.
\end{proof}

\begin{remark}[Boundary of the cofactor range]\label{rem:threshold}
Before the logarithmic adjustment, the balance in Step~1 of
Lemma~\ref{lem:gain} gives $R=x^{5/32}$ and
$2\sqrt x/R^2=2x^{3/16}$ at $\beta=\gamma=1/2$.
At $4\beta+3\gamma=4$ the two exponents
$(4\beta-\gamma)/8$ and $(1-\gamma)/2$ coincide.
Even with the logarithmic adjustment in $R$, a fixed
power margin $\epsilon>0$ for the cofactor bound is then
unavailable, and the balanced power is $\kappa=1$.
\end{remark}

\section{Uniformity for the entire square part}\label{sec:law}
For the squarefree indicator, the coefficients in M\"obius
inversion have absolute value at most one. For a general bounded
test they may grow like the divisor function. We isolate a short
range of divisors where this loss can be absorbed, so that
\eqref{eq:tail} can be used without any extra factor.

\begin{lemma}\label{lem:short}
For $F:\N\to\C$ with $|F|\le1$ and real $U\ge1$, put
\[
 b_F(r)=\sum_{d\mid r}F(d)\mu(r/d),\qquad
 F^{\le U}(n)=\sum_{\substack{r\mid n\\r\le U}} b_F(r).
\]
If $n$ has no divisor in $(U,U^2]$, then $|F^{\le U}(n)|\le1$.
For every $n\in\N$ we have $|F^{\le U}(n)|\le\tau(n)^2$, and for $n\le U$
we have $F^{\le U}(n)=F(n)$.
\end{lemma}
\begin{proof}
\step{1}{Invert and bound the full sum}
Reindex the finite sum by writing $r=dk$ to get
\[
 \sum_{r\mid n} b_F(r)
 =\sum_{d\mid n} F(d)\sum_{k\mid n/d}\mu(k)=F(n).
\]
Indeed the inner sum is $\prod_{\ell\mid n/d}(1-1)$, which is
one when $n/d=1$ and zero otherwise. For $n\le U$ this full
sum is exactly the truncated sum.
For $r\mid n$ we have $|b_F(r)|\le\tau(r)\le\tau(n)$ since
every divisor of $r$ divides $n$. Summing over at most $\tau(n)$
terms proves the general bound.

\step{2}{Use the gap in the divisors}
Let $n_0=\prod_{\ell\le U}\ell^{v_\ell(n)}$. If $n_0>U$,
multiply those prime factors one at a time, with repetitions.
The first partial product larger than $U$ is at most $U^2$ and
divides $n$. In the absence of such a divisor we have $n_0\le U$,
and the divisors of $n$ up to $U$ are exactly all the divisors of
$n_0$. Thus $F^{\le U}(n)=F(n_0)$, proving the assertion.
\end{proof}

\begin{corollary}[From a cofactor estimate to the full law]\label{cor:loggain}
Assume the counting conditions of Lemma~\ref{lem:gain}, with the
same parameters $\beta,\gamma,h,\kappa,\vartheta_h^\star$.
Choose $M(x)=\Li(x)$ or $M(x)=\pi(x)$. Suppose that the number
$P_0(x)$ of good primes $p\le x$ with $a_p=0$ is
$O_E(x^{(1+\beta)/2})$ and that
\[
 \Pi_m(x)=\nu(m)M(x)+O_E(x^\beta m^2\log^2(2x))
       \qquad(1\le m\le x^{1/12}).
\]
Then, uniformly for all tests $F:\N\to\C$ with $|F|\le1$,
\begin{equation}\label{eq:gainlaw}
 \sum_{\substack{p\in\primes,\ p\le x\\a_p\ne0}}F(D(a_p))
 =M(x)\sum_{d\ge1}F(d)\rho_E(d)
       +O_E\!\left(\frac{x^\kappa}{(\log x)^{\vartheta_h^\star}}\right).
\end{equation}
In particular the count with $D(a_p)=1$ has main term
$\delta_E M(x)$ and the same error. For the entire law,
\[
 d_{\rm TV}(\mathbb P_x,\rho_E)
 \ll_E x^{\kappa-1}(\log x)^{1-\vartheta_h^\star}.
\]
\end{corollary}
\begin{proof}
\step{1}{Traces without an intermediate divisor}
Take $U=x^{1/24}$. We first replace $F$ by $F^{\le U}$ on the prime
side of \eqref{eq:gainlaw}. For $D(a_p)\le U$ there is no error.
When $D(a_p)>U$ has no divisor in $(U,U^2]$, the error per prime is
at most two by Lemma~\ref{lem:short}. Each such prime gives at
least one term $d=D(a_p)$ of $T_E(x,U)$. Thus the total
error in this case is at most $2T_E(x,U)$. We keep this term
separate to allow sharper tail estimates later.

\step{2}{Traces with an intermediate divisor}
For the remaining primes some $r\in(U,U^2]$ satisfies $r^2\mid a_p$.
Since $U^2=x^{1/12}\le x^{1/4}$, we can take $Z=U$ and $R=U^2$
in \eqref{eq:medium}. Its proof uses only \eqref{eq:modupper}
and the elementary weight averages, both available here.
The number of these primes is therefore
\[
 \le\sum_{U<r\le U^2}\Pi_{r^2}(x)
 \ll_E x/(U\log x)+x^\beta U^6
 \ll_E x^{23/24}/\log x+x^{\beta+1/4}.
\]
Since $D(a_p)\le\sqrt2\,x^{1/4}$, taking $\eta=1/100$
in the divisor bound at the end of \sref{sec:perm}
gives $1+\tau(D(a_p))^2\ll x^{1/200}$. By Lemma~\ref{lem:short}
this bounds the error per prime. As $\beta+1/4<4/7+1/4<23/24$,
the total error here is $O_E(x^{23/24+1/200})$.

\step{3}{Sum over small moduli}
The exact contribution of the truncated test is
\[
 \sum_{r\le U} b_F(r)(\Pi_{r^2}(x)-P_0(x)).
\]
This follows by interchanging two finite sums and using
$r\mid D(a_p)$ if and only if $r^2\mid a_p$ on the nonzero
traces. For each $r$, every zero trace is counted once by
$\Pi_{r^2}(x)$, which accounts for the same subtraction $P_0(x)$
in every term. The assumed congruence estimate applies up to
$m=r^2\le U^2=x^{1/12}$, where $m^2=r^4\le U^4$.
Using it and the assumed bound on $P_0(x)$ gives
\begin{align*}
 \sum_{\substack{p\in\primes,\ p\le x\\a_p\ne0}} F^{\le U}(D(a_p))
 &=M(x)\sum_{r\le U} b_F(r)\nu(r^2)\\
 &\quad+O_E\left(
 (x^\beta U^4\log^2(2x)+x^{(1+\beta)/2})\sum_{r\le U}\tau(r)\right).
\end{align*}
Here $\sum_{r\le U}\tau(r)=\sum_{j\le U}\lfloor U/j\rfloor
\le U(1+\log U)$. The two powers are $\beta+5/24$ and
$(1+\beta)/2+1/24$, both strictly below $23/24$ since
$\beta<4/7$. This absorbs the logarithmic factors.

\step{4}{Compare with the Haar expectation}
On the Haar side we may interchange expectation and summation,
since $\sum_r\tau(r)\nu(r^2)\ll_E\sum_r\tau(r)/r^2
=\sum_{a,b\ge1}(ab)^{-2}=\zeta(2)^2<\infty$.
For each finite $D_\Gamma$, the identity in Lemma~\ref{lem:short}
gives $F(D_\Gamma)=\sum_{r\mid D_\Gamma}b_F(r)$.
The probability of a given term occurring is $\nu(r^2)$.
Thus
\[
 \sum_{d\ge1}F(d)\rho_E(d)=\sum_{r\ge1} b_F(r)\nu(r^2).
\]
Apply the divisor sum from Step~3 on each $(2^jU,2^{j+1}U]$ to obtain
\[
 \sum_{r>U}|b_F(r)|\nu(r^2)
 \ll_E\sum_{j\ge0}\frac{2^{j+1}U(1+\log(2^{j+1}U))}{(2^jU)^2}
 \ll \frac{1+\log U}{U}.
\]
Multiplication by $M(x)\ll x/\log x$ costs $O_E(x^{23/24})$.
Combining the four steps gives the uniform estimate
\begin{equation}\label{eq:shorttransfer}
 \left|\sum_{d\ge1}F(d)\big(M_d(x)-M(x)\rho_E(d)\big)\right|
 \le 2T_E(x,x^{1/24})+O_E(x^{23/24+1/200}).
\end{equation}
For $Z=x^{1/24}$ the first term of \eqref{eq:loggain} is
$x^{23/24}/\log x$. Since $23/24+1/200<31/32\le\kappa$, both
this term and the last error in \eqref{eq:shorttransfer} are
$O_E(x^\kappa(\log x)^{-\vartheta_h^\star})$. The remaining
term of \eqref{eq:loggain} gives \eqref{eq:gainlaw}.

\step{5}{Specialize and normalize}
The squarefree count follows by testing with $F=\one_{\{1\}}$,
since $\rho_E(1)=\delta_E$ by Proposition~\ref{prop:haar}.
For the full law put $e_d=M_d(x)-M(x)\rho_E(d)$.
Taking $F(d)=\operatorname{sgn}(e_d)$ with value zero when $e_d=0$
shows that $\sum_d|e_d|\ll_E x^\kappa(\log x)^{-\vartheta_h^\star}$.
Here $e_d$ is real and $\sum_d|e_d|\le M_*(x)+M(x)$ is finite.
Moreover $|M_*(x)-M(x)|=|\sum_d e_d|\le\sum_d|e_d|$.
Thus $\sum_d|M_d(x)-M_*(x)\rho_E(d)|\le2\sum_d|e_d|$.
The preceding bound gives $M_*(x)\sim M(x)$ because
$\kappa<1$ and $M(x)\sim x/\log x$. Dividing by $2M_*(x)$
proves the total variation estimate.
\end{proof}

\phantomsection\label{pf:C}
\begin{proof}[Proof of Theorem~\ref{thm:C}]
Assume \eqref{eq:H} and $4\beta+3\gamma<4$, as required in
Lemma~\ref{lem:gain}. Proposition~\ref{prop:sharp} gives the
required congruence estimate with $M(x)=\Li(x)$.
Corollary~\ref{lem:zero} bounds $P_0(x)$ and gives
\eqref{eq:modupper}. By \eqref{eq:cofactor} and $D^\sharp(m)\ge1$,
the cofactor hypothesis of Lemma~\ref{lem:gain} holds with $h=0$.
Corollary~\ref{cor:loggain} now gives \eqref{eq:C} with
$\vartheta_0^\star=1/4$. Proposition~\ref{prop:haar} gives the
value of $\rho_E(1)$. The normalization in Step~5 of
Corollary~\ref{cor:loggain}, with the same parameters, yields the following
bounds.
\begin{equation}\label{cor:tv}
 \begin{aligned}
  \sum_{d\ge1}|M_d(x)-\rho_E(d)\Li(x)|
      &\ll_E x^\kappa(\log x)^{-1/4},\\
  d_{\rm TV}(\mathbb P_x,\rho_E)
      &\ll_E x^{\kappa-1}(\log x)^{3/4}.
 \end{aligned}
\end{equation}
\end{proof}

\phantomsection\label{pf:A}
\begin{proof}[Proof of Theorem~\ref{thm:A}]
For $F=\one_{\{1\}}$ the left side of \eqref{eq:C} counts the
nonzero traces divisible by no prime square. Indeed
$D(a_p)=1$ if and only if every $v_\ell(a_p)$ is zero or one.
The right side has coefficient $\rho_E(1)=\delta_E$. This proves
\eqref{eq:A}. Proposition~\ref{prop:haar} identifies the coefficient
and proves its positivity without a zero hypothesis. Finally
$\kappa<1$ and $\pi(x)\sim\Li(x)\sim x/\log x$, so the error is
$o(\pi(x))$ and the asserted asymptotic follows. At
$\beta=\gamma=1/2$ the exponent is $(12+2+3/2)/16=31/32$.
\end{proof}

\section{A squarefree amplifier under the full zero hypothesis}\label{sec:amp}

The estimate \eqref{eq:cofactor} uses at most two auxiliary primes
in a single field. Under \eqref{eq:ERH} we can use squarefree
products of the centered tests from \sref{sec:mixed}, as in the
large sieve of \cite[\S1.5]{LS}. This saves a factor
$(\log x)^{1/4}$ in the cofactor bound up to a local weight.
The proof uses only abelian character sums over the fields below.

Recall that for a positive integer $m$ we set
\[
 D^\sharp(m)=\prod_{q\mid m}(1+1/q).
\]
This factor accounts for the auxiliary primes dividing $m$.

\begin{proposition}\label{prop:amp}
Assume \eqref{eq:ERH}. For $0<\epsilon<1/4$ and
$c\in\Z\setminus\{0\}$, put $m=|c|$. Uniformly for
$1\le m\le x^{1/4-\epsilon}$ one has
\begin{equation}\label{eq:amp}
 N_c(x)\ll_{E,\epsilon}
 \frac{A(m)D^\sharp(m)}{\sqrt m}\,
 \frac{x^{7/8}}{(\log x)^{1/4}} .
\end{equation}
The weights satisfy, unconditionally for $B\ge1$,
\begin{equation}\label{eq:ampmean}
 \sum_{m\le B}A(m)D^\sharp(m)\ll B,\qquad
 \sum_{m\le B}\frac{A(m)D^\sharp(m)}{\sqrt m}\ll\sqrt B .
\end{equation}
\end{proposition}
\begin{proof}
\step{1}{Choose the local weights}
Call $q$ admissible if $q\ge5$, $q\notin S$ and $q\nmid m$.
For each such prime use $b_q^*$ from \eqref{eq:test} and put
\[
 u_q^*=\frac{b_q^*}{2-b_q^*}=\frac{q-3}{3q-1},\qquad
 f_q(g)=\frac{b_q^*-B_{q,c}(g)}{2-b_q^*}
 \quad(g\in G_q).
\]
Thus $0<u_q^*<1/3$. By Lemma~\ref{lem:fourier}, $B_{q,c}$
takes only the values $0,2$ and has group mean $b_q^*$.
Hence $f_q$ has mean zero and takes only the values $u_q^*,-1$.
Since $(f_q-u_q^*)(f_q+1)=0$, we obtain
\[
 f_q^2=u_q^*+(u_q^*-1)f_q,\qquad
 \av{f_q^2}_{G_q}=u_q^*.
\]
If $a_p=cd^2$ and $p\ne q$, \eqref{eq:frob} and
\eqref{eq:two} give $f_q(g_{q,p})=u_q^*$, even when $q\mid d$.

\step{2}{Retain the leading constant in the Fourier bound}
For brevity write $\lambda=\lambda_q$. On $\mathcal T_q$,
\[
 h_{q,c}(s,t)
  =\tfrac12(1-\one_{s=t}-\one_{s=-t})
   -\tfrac12\lambda(c)\lambda(s+t)\one_{s\ne t}.
\]
Indeed $s,t$ are nonzero, the two excluded diagonals are
disjoint and $\lambda(0)=0$. Each of the two diagonal indicators
has Fourier norm one. For $z=1,-1$, expand
$\one_{s=zt}=(q-1)^{-1}\sum_\alpha\alpha(s/(zt))$,
where $\alpha$ runs over the characters of $\F_q^\times$.
The first term thus costs at most $3/2$ in Fourier norm.
The second term scales by $\lambda(v)$ under $(s,t)\mapsto(vs,vt)$.
In the Fourier coefficient at $(\alpha,\eta)$ this substitution
forces $\alpha\eta=\lambda$ for a nonzero coefficient. There are
$q-1$ such pairs and the pointwise absolute value is at most $1/2$.
By Parseval as proved in Lemma~\ref{lem:fourier} and by
Cauchy--Schwarz, its Fourier norm is at most $\sqrt{q-1}/2$.
Consequently
\[
 \|\widehat h_{q,c}\|_1\le h_q^+:=(3+\sqrt{q-1})/2.
\]
To encode the cost of a constant and a line test, define
\[
 L_q^+=u_q^*+\frac{q+1}{2-b_q^*}h_q^+,\qquad
 t_q^+=L_q^+/q^{3/2}.
\]
Here $L_q^+\ge1$ since $q+1\ge6$, $2-b_q^*<2$ and $h_q^+\ge1$.
Using $b_q^*=1/2-1/(q-1)$ gives
\[
 t_q^+=1/3+O(q^{-1/2}),\qquad u_q^*=1/3+O(1/q).
\]
The constant $1/3$ in both estimates will give the same
logarithmic exponent in two different sums.

\step{3}{Bound a sum of multiplicative costs}
For every squarefree integer $n$ supported on admissible primes
put $u_n^*=\prod_{q\mid n}u_q^*$ and $t_n^+=\prod_{q\mid n}t_q^+$,
so $u_1^*=t_1^+=1$. For $Y\ge3$ let $\mathscr I_m(Y)$ consist of
the integers of this form up to $Y$. Define
\[
 \mathfrak L_m(Y)=\sum_{n\in\mathscr I_m(Y)}u_n^*,\qquad
 \mathfrak B_m(Y)=\sum_{n\in\mathscr I_m(Y)}n^{3/2}t_n^+ .
\]
First,
\[
 \sum_{n\in\mathscr I_m(Y)}\frac{t_n^+}{n}
 \le \prod_{\substack{q\le Y\\q\ {\rm admissible}}}
               \left(1+\frac{t_q^+}{q}\right)
 \ll(\log Y)^{1/3}.
\]
Indeed $\log(1+z)\le z$ for $z\ge0$, and Step~2 introduces
an error bounded by a constant times $\sum_q q^{-3/2}$.
Here and below we use
$\sum_{q\le z}1/q=\log\log z+O(1)$ and
$\sum_{q\le z}(\log q)/q=\log z+O(1)$ for $z\ge3$.
Both follow by partial summation from the classical prime number
theorem $\pi(z)=\Li(z)+O(z/\log^4 z)$. In fact the main integrals
for the two weights are $\int_3^z\dd t/(t\log t)$ and
$\int_3^z\dd t/t$. The error contributes $O(1)$ at the endpoints
and $O(\int_3^\infty\dd t/(t\log^3 t))=O(1)$ to the integrals.

Write $\log n=\sum_{q\mid n}\log q$ for squarefree $n$.
Factoring out $q$ and dropping the coprimality restriction
on the remaining integer $d$ gives
\[
 \sum_{n\in\mathscr I_m(Y)}t_n^+\log n
 \le\sum_{d\in\mathscr I_m(Y)}t_d^+
        \sum_{\substack{q\le Y/d\\q\ {\rm admissible}}}t_q^+\log q
 \ll Y\sum_{d\in\mathscr I_m(Y)}\frac{t_d^+}d
 \ll Y(\log Y)^{1/3}.
\]
We used boundedness of $t_q^+$ and $\sum_{q\le z}\log q\ll z$.
For $n>\sqrt Y$ divide by $(\log Y)/2$. For $n\le\sqrt Y$
bound $\sum t_n^+$ by $\sqrt Y\sum t_n^+/n$. The two
parts give $\sum_{n\in\mathscr I_m(Y)}t_n^+\ll
Y(\log Y)^{-2/3}$, whence
\[
 \mathfrak B_m(Y)\ll Y^{5/2}(\log Y)^{-2/3}.
\]

\step{4}{Lower-bound the sum over admissible products}
For the remainder of the proof take
\[
 Y=\frac{x^{1/8}}{\sqrt m\,(\log x)^{1/12}}.
\]
For sufficiently large $x$ depending on $\epsilon$ we have
$x^{\epsilon/3}\le Y\le x^{1/8}$, so
$\log Y\asymp_\epsilon\log x$. Put $z=Y^{1/4}$ and let
$\mathscr J$ be the finite set of all squarefree products of
admissible primes at most $z$, without a bound on the product.
Their total weight satisfies
\[
 \sum_{d\in\mathscr J}\frac{u_d^*}{d}
 =\prod_{\substack{q\le z\\q\ {\rm admissible}}}
                 \left(1+\frac{u_q^*}{q}\right)
 \gg_E \frac{(\log Y)^{1/3}}{\sqrt{D^\sharp(m)}} .
\]
To see this, first include every prime $q\ge5$ up to $z$,
using $(q-3)/(3q-1)$ also at excluded primes in this calculation.
Taking logarithms gives $(1/3)\log\log z+O(1)$ by Step~2 and
$\sum_q q^{-2}<\infty$. Removing $S$ costs a bounded factor.
For the other removals use
\[
 \prod_{\substack{q\mid m\\5\le q\le z}}
     \left(1+\frac{u_q^*}{q}\right)^2
 \le\prod_{q\mid m}\left(1+\frac1{3q}\right)^2
 \le\prod_{q\mid m}(1+1/q)=D^\sharp(m).
\]

In this finite weighted set the mean of $\log d$ is
\[
 \frac{\sum_{d\in\mathscr J}(u_d^*/d)\log d}
      {\sum_{d\in\mathscr J}u_d^*/d}
 =\sum_{\substack{q\le z\\q\ {\rm admissible}}}
       \frac{u_q^*\log q}{q+u_q^*}
 \le \tfrac13\log z+O(1).
\]
The equality follows by summing the weight of the products
containing each $q$. On $d>Y^{1/3}$ we have
$\log d>(\log Y)/3$. Dividing the mean bound by this threshold
shows that the fraction of weight there is at most
$(\log z+O(1))/\log Y=1/4+O(1/\log Y)<1/2$ for large $Y$.
For each remaining $d$, append a prime $q\in(Y/(2d),Y/d]$.
The prime number theorem gives $\gg Y/(d\log Y)$ choices,
uniformly since $Y/d\ge Y^{2/3}$. At most $O_E(1+\log x)$ primes
are excluded by $S$ and $m$. The lower bound persists because
$Y^{2/3}/\log Y$ grows faster than $\log x$. For large $Y$ each
such $q$ exceeds $Y^{2/3}/2>\sqrt Y\ge d$. Thus $dq$ is squarefree,
lies in $\mathscr I_m(Y)$ and has $q$ as its unique prime factor
above $\sqrt Y$. This recovers $(d,q)$ from $dq$, so no product
is counted twice.
Since $u_q^*\ge1/7$ for $q\ge5$, we conclude
\[
 \mathfrak L_m(Y)\gg_E
 \frac{Y}{\log Y}\sum_{\substack{d\in\mathscr J\\d\le Y^{1/3}}}
           \frac{u_d^*}{d}
 \gg_E\frac{Y}{(\log Y)^{2/3}\sqrt{D^\sharp(m)}} .
\]

\step{5}{Evaluate an arbitrary product of line tests}
Let $X=x/2^j>\sqrt x$ with $j$ a nonnegative integer.
All primes of nonzero weight $w_X(p)$ satisfy
$p>X/3>\max(m,Y)$ for large $x$, since $m\le x^{1/4}$ and
$Y\le x^{1/8}$. Thus at good primes all the required Frobenius
classes are defined. For $n,n'\in\mathscr I_m(Y)$ take any
subset $Q$ of the prime
factors of $nn'$. Consider an orbit $\Gamma_m/H$ in
Lemma~\ref{lem:W} and write $e=[\Gamma_m:H]$. We claim
\begin{align*}
 &\sum_{\substack{p\in\primes,\ p>Y\\p\nmid m}}
 w_X(p)\fix_{\Gamma_m/H}(g_{m,p})
          \prod_{q\in Q} B_{q,c}(g_{q,p})\\
 &\qquad=X I_w\prod_{q\in Q} b_q^*
  +O_E\left(e\sqrt X\log(2X)
              \prod_{q\in Q}\big((q+1)h_q^+\big)\right).
\end{align*}
The implied constant is independent of $|Q|$. To verify this,
set $M=m\prod_{q\in Q}q$. Since the product divides $nn'$,
\[
 M\le mnn'\le mY^2=x^{1/4}(\log x)^{-1/6}\le X.
\]
By \eqref{eq:indep} the group at level $M$ is
$\Gamma_m\times\prod_{q\in Q}G_q$. Use the subgroups
$\mathbf B_q,\mathbf N_q$ defined in Step~4 of
Proposition~\ref{prop:mixed} and set
\[
 H_Q=H\times\prod_{q\in Q}\mathbf B_q,\qquad
 N_Q=H\times\prod_{q\in Q}\mathbf N_q,\qquad
 K_Q=L_M^{H_Q},\qquad J_Q=L_M^{N_Q}.
\]
This gives $n_{K_Q}=e\prod_{q\in Q}(q+1)$ and the abelian
group $H_Q/N_Q=\prod_{q\in Q}(\mathbf B_q/\mathbf N_q)$
up to the natural isomorphism. At $Q=\varnothing$ the fields both equal $L_m^H$.
In general each $H$ contains $\Gamma_m\cap Z_m$, and
$\mathbf N_q$ contains $Z_q^{(2)}$. Hence
$\mathscr C_{m,Q}\subseteq N_Q$ and $J_Q\subseteq P_{m,Q}$.
Apply Lemma~\ref{lem:desc} to the Galois field $P_{m,Q}$ and
its subfields $K_Q\subseteq J_Q$. This gives
$\mathcal Z(J_Q,1/2)$ from \eqref{eq:ERH}. In this step we need
only $\mathcal Z(P_{m,Q},1/2)$, but $Q$ may be any finite set
of admissible primes, including $\varnothing$.

A fixed coset at level $M$ consists of a fixed coset in
$\Gamma_m/H$ and one stable line at every $q\in Q$. Applying
Lemma~\ref{lem:ind} to the product of the descended $h_{q,c}$
therefore gives the left side as a degree-one prime ideal sum.
Indeed, invariance under square scalars lets each $h_{q,c}$
descend to $\mathbf B_q/\mathbf N_q$. Each character on this
quotient has the same coefficient as its pullback since every
fibre has equal size. Characters nontrivial on the kernel have
coefficient zero by summation over a fibre. Finite
summation over a Cartesian product multiplies both the constant
coefficients and the sums of absolute coefficients. These give
$\prod_{q\in Q}b_q^*$ and an upper bound $\prod_{q\in Q}h_q^+$,
respectively. For each character use \eqref{eq:smooth} at
$\sigma=1/2$. By Lemma~\ref{lem:rd},
$\log(2\rd(J_Q))\ll_E\log(2M)\ll\log(2X)$.
Removing prime powers and excluding the bad primes and the
divisors of $M$ costs $O_E(n_{K_Q}\sqrt X\log(2X))$ by
\eqref{eq:discard}, since $\omega(M)\ll\log(2X)$.
Primes below or equal to $Y$ have zero weight. The uniform
error for one character is thus multiplied only by the stated
Fourier norm bound, giving the claim.

\step{6}{Expand the centered products including shared primes}
For $p\in\primes$ with $p>Y$ set
\[
 \mathcal F_m(p;Y)=\sum_{n\in\mathscr I_m(Y)}
                        \prod_{q\mid n} f_q(g_{q,p}).
\]
The dependence on the fixed $c$ is suppressed. For an individual
orbit as in Step~5 expand $\mathcal F_m(p;Y)^2$, keeping the
ordered pair $(n,n')$. The local factor at $q\mid nn'$ is
$f_q$ or $f_q^2$ according to whether it occurs once or twice.
Write the local factor as $\xi_q+\eta_q B_{q,c}$. Step~1 gives
the two choices
\[
 (\xi_q,\eta_q)=
 \begin{cases}
  \big(u_q^*,-1/(2-b_q^*)\big),& q\mid nn',\ q^2\nmid nn',\\[2pt]
  \big((u_q^*)^2,(1-u_q^*)/(2-b_q^*)\big),& q\mid n,\ q\mid n'.
 \end{cases}
\]
For $\mathcal U=\{q:q\mid nn'\}$ expansion and Step~5 give the
main factor $\prod_{q\in\mathcal U}(\xi_q+\eta_q b_q^*)$.
After removing the common bound $O_E(e\sqrt X\log(2X))$, the
sum of the absolute error bounds factors as
\[
 \sum_{Q\subseteq\mathcal U}
 \prod_{q\in\mathcal U\setminus Q}|\xi_q|
 \prod_{q\in Q}|\eta_q|(q+1)h_q^+
 =
 \prod_{q\in\mathcal U}\big(|\xi_q|+|\eta_q|(q+1)h_q^+\big).
\]

For $f_q$ the main factor is zero and the error factor is $L_q^+$.
For $f_q^2$ the main factor is $u_q^*$ and the error factor
is at most $u_q^*+(1-u_q^*)L_q^+\le (L_q^+)^2$ by Step~1 and
$L_q^+\ge1$. Thus only $n=n'$ contributes to the main term,
with factor $u_n^*$. For every ordered pair the error factor is
at most
\[
 \prod_{q\mid n}L_q^+\prod_{q\mid n'}L_q^+
 =n^{3/2}t_n^+(n')^{3/2}t_{n'}^+ .
\]
The diagonal main factors sum to $\mathfrak L_m(Y)$, and the
error factors sum to at most $\mathfrak B_m(Y)^2$. In particular
the expansion over $Q$ incurs no further constant per prime.

\step{7}{Sum the orbits and majorize the primes}
Each orbit has mean fixed point count one. Consequently
summing the main terms with the coefficients from Lemma~\ref{lem:W}
introduces $\av{W_m}_{\Gamma_m}$, whereas summing the error
bounds introduces the total degree $\ll m A(m)$. We have proved
\begin{align}
 &\sum_{\substack{p\in\primes,\ p>Y\\p\nmid m}}
   w_X(p)W_m(g_{m,p})\mathcal F_m(p;Y)^2 \notag\\
 &\quad=X I_w\av{W_m}_{\Gamma_m}\mathfrak L_m(Y)
 +O_E\left(m A(m)\sqrt X\log(2X)\mathfrak B_m(Y)^2\right).
 \label{eq:ampmoment}
\end{align}
Every term on the left is nonnegative by \eqref{eq:W}. For
$p\in(X/2,X]$ with $p>\sqrt x$ and $a_p=cd^2$ we have $p>m$,
$m\mid a_p$, $W_m(g_{m,p})\ge1$ and $w_X(p)\ge(\log x)/2$.
By Step~1 $\mathcal F_m(p;Y)=\mathfrak L_m(Y)$.
Divide the right side by $\mathfrak L_m(Y)^2(\log x)/2$
to bound the count of those primes. Sum over the dyadic
intervals using $\sum X\le2x$ and $\sum\sqrt X\ll\sqrt x$.
Adding at most $\sqrt x$ smaller primes and applying
\eqref{eq:W} yields
\[
 N_c(x)\ll_E \sqrt x+A(m)\left(
 \frac{x}{m\log x\,\mathfrak L_m(Y)}
 +m\sqrt x\frac{\mathfrak B_m(Y)^2}{\mathfrak L_m(Y)^2}
 \right).
\]

\step{8}{Balance the two terms}
By Steps~3 and~4 the terms in parentheses are bounded by a
constant depending only on $E,\epsilon$ times
\[
 \frac{x\sqrt{D^\sharp(m)}}{mY(\log x)^{1/3}}
       +m\sqrt x\,Y^3 D^\sharp(m).
\]
Substitution of $Y$ gives
\[
 \frac{x}{mY(\log x)^{1/3}}=m\sqrt x\,Y^3
   =\frac{x^{7/8}}{\sqrt m\,(\log x)^{1/4}}.
\]
Use $\sqrt{D^\sharp(m)}\le D^\sharp(m)$. As $m\le x^{1/4}$,
the last expression is at least $x^{3/4}(\log x)^{-1/4}$,
which absorbs $\sqrt x$. This proves \eqref{eq:amp}. The
bounded range of $x$ allows only bounded $m$ and is absorbed
by enlarging the constant.

\step{9}{Average the local weight}
Both estimates in \eqref{eq:ampmean} are the case $j=1$ of
\eqref{eq:av}, proved in Lemma~\ref{lem:averages} independently
of the zero hypothesis.
\end{proof}

\subsection{The two bounds for squarefree traces}
Theorem~\ref{thm:F} combines estimates with different hypotheses.
Its upper bound follows directly from the unconditional estimate for
the truncated law in Lemma~\ref{lem:growing}. The asymptotic with a power saving
also requires control of large squares, supplied here by
Proposition~\ref{prop:amp} under \eqref{eq:ERH}.

\phantomsection\label{pf:F1}
\begin{proof}[Proof of Theorem~\ref{thm:F}]
\step{1}{Obtain the unconditional upper bound}
Put $y=Y_-(x)$ and $\xi_x=\mathcal L_x^{-1/4}\mathcal H_x^{-3/4}$.
Every squarefree nonzero trace passes the sieve at $y$, and
$M_*(x)\le\pi(x)$. Thus Lemma~\ref{lem:growing} gives
\[
 \frac{\sfcount(x)}{\pi(x)}
 \le\frac{M_*(x)}{\pi(x)}\mathbb P_{x,y}(1)
 \le\rho_{E,y}(1)+O_E(\xi_x).
\]
On the Haar space, $D_y=1$ and $D_\Gamma>1$ require at least
one prime $\ell>y$ with $\ell^2\mid\tr g$. The union bound and
Lemma~\ref{lem:density} give
\[
 0\le \rho_{E,y}(1)-\delta_E
 \le\sum_{\ell>y}\nu(\ell^2)
 \ll_E \sum_{n>y} n^{-2}\ll_E y^{-1}=o(\xi_x),
\]
since $y^{-1}/\xi_x=c_E^{-1}\mathcal L_x^{-1/4}\mathcal H_x^{5/4}\to0$.
This proves \eqref{eq:upper4}. Theorem~\ref{thm:E} gives the same
bound by dropping the nonnegative term in \eqref{eq:windowsf}. Indeed,
for $a=1/10$ the ratio of the second error term in \eqref{eq:cuts}
to $\xi_x$ is $\mathcal H_x^{11/4}\mathcal L_x^{-1/20}\to0$.
Retaining the probability term in that identity shows that a matching lower bound with this error
is equivalent to
$\P\xi_x^*(\mathscr W_x\cap\mathscr A_x)
\ll_E \mathcal L_x^{-1/4}\mathcal H_x^{-3/4}$.

\phantomsection\label{pf:F2}
\step{2}{Supply the full input}
Now assume \eqref{eq:ERH}. Apply it at $P_m$ and $P_{m,Q}$
to obtain \eqref{eq:H} with $\beta=\gamma=1/2$.
Then $\kappa=31/32$, Proposition~\ref{prop:sharp} supplies
\eqref{eq:small} and Corollary~\ref{lem:zero} gives
\eqref{eq:modupper} and $P_0(x)\ll_E x^{3/4}$.
Proposition~\ref{prop:amp} supplies $h=1/4$ through \eqref{eq:amp}
in Lemma~\ref{lem:gain}, with the range $1\le m\le x^{1/4-\epsilon}$
required at $\gamma=1/2$. Thus $r_0=5/32$,
$R=x^{5/32}(\log x)^{3/16}$ and $\vartheta_{1/4}^{\star}=7/16$.
Equation~\eqref{eq:loggain} proves \eqref{eq:alltail}.

\step{3}{Transfer the improvement to the full law}
Apply \eqref{eq:shorttransfer} with \eqref{eq:alltail} at $Z=x^{1/24}$.
For every admissible test the counting error is bounded by
\[
 \ll_E \frac{x^{23/24}}{\log x}
         +\frac{x^{31/32}}{(\log x)^{7/16}}+x^{23/24+1/200}.
\]
Since $23/24+1/200<31/32$, the middle term dominates, proving
\eqref{eq:alllaw}. Test first with $F=\one_{\{1\}}$ for the
squarefree count and then with the sign test of
Corollary~\ref{cor:loggain}, Step~5. The latter bounds the sum of the absolute
counting errors by the same order. Dividing by $M_*(x)\sim x/\log x$
as in that corollary gives logarithmic exponent $1-7/16=9/16$.
\end{proof}

\subsection{The interval left by the unconditional sieve}
The error in Theorem~\ref{thm:E} can be larger than the
expected mass of the moving interval. To find this mass we
compare moving sets directly by total variation, using the
rate for the full law. This also explains the utility of
uniformity for all bounded tests.

\begin{corollary}[Size of the remaining event]\label{cor:mass}
Assume either \eqref{eq:ERH} or the relative splitting condition
\eqref{eq:allsplit} of Corollary~\ref{cor:alt}. For every fixed
$0<a<1/4$, with $y=Y_-(x)$,
\begin{equation}\label{eq:mass}
 \Pr_x^*(\mathscr W_x)\sim\frac1{y\log y},\qquad
 \Pr_x^*(\mathscr A_x\cap\mathscr W_x)\sim
                           \frac{\delta_E}{y\log y}.
\end{equation}
\end{corollary}
\begin{proof}
\step{1}{Evaluate the event for the Haar law}
Write $z=Y_+(x)$ and take $x$ large enough that $y>\max S$.
On $\N$ let $B$ be the event that the integer has a prime
factor in $(y,z]$, and let $A$ be the event that it has no
prime factor at most $y$. Under $\rho_E$ these are independent
by \eqref{eq:indep} and the local description of $D_\Gamma$.
For each $\ell>y$, divisibility of $D_\Gamma$ by $\ell$ has
probability $1/(\ell^2-1)$. Put
$S_1=\sum_{y<\ell\le z}(\ell^2-1)^{-1}$. The union bound and
the first pair correction give
\[
 S_1-S_1^2/2\le\rho_E(B)\le S_1 .
\]
Indeed, when exactly $k$ conditions hold, the lower indicator
bound is $k-\binom{k}{2}\le\one_{k\ge1}$, and each pair
probability is the product of the individual probabilities.

\step{2}{Estimate the prime sum}
The difference between $1/(\ell^2-1)$ and $\ell^{-2}$ is
$O(\ell^{-4})$, giving a total error $O(y^{-3})$.
Partial summation gives
\[
 \sum_{\ell>y}\ell^{-2}=-\pi(y)y^{-2}
       +2\int_y^\infty\frac{\pi(t)}{t^3}\,\dd t
       \sim (y\log y)^{-1}.
\]
Indeed the prime number theorem is uniform for $t\ge y$ as
$y\to\infty$, and integration by parts gives
$\int_y^\infty(t^2\log t)^{-1}\dd t
=(y\log y)^{-1}+O(1/(y\log^2 y))$.
The sum beyond $z$ is $O(1/z)=o(1/(y\log y))$.
Hence $\rho_E(B)\sim1/(y\log y)$.
Also $\rho_E(A)\to\rho_E(1)=\delta_E$ by decreasing
intersection. This proves both equivalents under $\rho_E$.

\step{3}{Transfer moving sets}
Under $\mathbb P_x$, the probabilities of $B$ and $A\cap B$
are exactly those on the left of \eqref{eq:mass}. By
Theorem~\ref{thm:F}, or Corollaries~\ref{cor:alt}
and~\ref{cor:loggain} under the relative condition, the error
on each set is
$O_E(x^{-1/32}(\log x)^{9/16})=o(1/(y\log y))$,
since \eqref{eq:cuts} gives $y\log y\ll_E
(\mathcal L_x\mathcal H_x)^{1/2}$.
Since $\delta_E>0$, both asymptotics follow.
\end{proof}

\subsection{Squarefree multiples of the trace}
\begin{corollary}\label{cor:poly}
Let $c\ne0$ be a fixed squarefree integer. Put
\[
 \delta_{E,c}=\Pr_\Gamma\big(D_\Gamma=1,\
               \ell\nmid\tr g\ \text{for every prime }\ell\mid c\big).
\]
If $\sfcount(x)\sim\delta_E\pi(x)$, then for $f=cX$ and $f=cXY$,
\[
 \#\{p\in\primes:p\le x,\ f(a_p,p)\text{ squarefree}\}
      =\delta_{E,c}\pi(x)+o_{E,c}(\pi(x)).
\]
In particular this holds under the hypotheses of
Theorem~\ref{thm:A}, hence also under \eqref{eq:ERH}.
Unconditionally, $\delta_{E,c}=0$ if and only if $c$ is even
and $E$ has a rational point of order two. In that case at
most the prime $2$ can contribute.
\end{corollary}
\begin{proof}
\step{1}{Reduce both polynomials to the same local conditions}
Zero traces contribute to neither count. For $p>\max(4,|c|)$ and
$a_p\ne0$, Hasse gives $0<|a_p|<p$, so $p\nmid ca_p$.
Since $c$ is squarefree, both tests are then equivalent to
$D(a_p)=1$ and $(a_p,c)=1$.

\step{2}{Compare the losses from truncation}
Fix $z>\max(|c|,\max S)$ and set $m_z=\prod_{\ell\le z}\ell^2$.
Let $C_z(c)$ consist of the matrices in $\Gamma_{m_z}$ whose
trace is nonzero modulo $\ell^2$ for every prime $\ell\le z$
and nonzero modulo $\ell$ for every prime $\ell\mid c$.
Write $S_z(c;x)$ for the number of good primes $p\le x$
satisfying these conditions on $a_p$. By \eqref{eq:frob} and
Lemma~\ref{lem:finite}, the proportion $S_z(c;x)/\pi(x)$ tends
to $\alpha_z(c)=|C_z(c)|/|\Gamma_{m_z}|$. The finitely many
primes dividing $m_z$ have no effect on this limit.

Let $S_\infty(c;x)$ denote the count imposing $D(a_p)=1$ on nonzero
traces together with $(a_p,c)=1$. Every missed square in
the truncated test is also missed when the coprimality
condition is removed. Consequently
\[
 0\le S_z(c;x)-S_\infty(c;x)\le S_z(1;x)-\sfcount(x).
\]
Divide by $\pi(x)$ and take the upper limit as $x\to\infty$.
The last difference after division tends to
$\alpha_z(1)-\delta_E$ by hypothesis. The Haar events
defining $\alpha_z(c)$ decrease to the event for $\delta_{E,c}$.
Thus $\alpha_z(c)\to\delta_{E,c}$ and $\alpha_z(1)\to\delta_E$.
Letting $z\to\infty$ proves the count by Step~1. These are
the local conditions of \cite[(2.3)]{ADHT} for both polynomials,
since the determinant is a unit at every prime.

\step{3}{Classify the obstruction}
By \eqref{eq:indep} and \eqref{eq:full},
$\delta_{E,c}=\alpha_z(c)\prod_{\ell>z}b_\ell$ for our fixed $z$.
The product is positive by Proposition~\ref{prop:haar}.
For odd $c$ the identity matrix belongs
to $C_z(c)$, as its trace is $2$. For even $c$ we require odd trace.
A rational point of order two is a nonzero vector fixed by
$\Gamma_2$ on $E[2]$. In a basis beginning with this vector every
element is upper triangular with diagonal $(1,1)$ over $\F_2$.
Thus every trace is even. At each odd good prime, \eqref{eq:frob}
then gives $4\mid ca_p$.

Conversely, suppose $c$ is even and there is no such rational
point. The action of $\Gamma_2$ on the three nonzero vectors of
$E[2]$ has no singleton orbit, so it is transitive. By the
orbit--stabilizer formula and Cauchy's theorem, $\Gamma_2$
contains an element of order three. Lift it to $g\in\Gamma_{m_z}$
and write the order of $g$ as $3^j b$ with $3\nmid b$.
Then $g^b$ has odd order and still has order three modulo $2$.
Its reduction modulo $2$ has no fixed nonzero vector, so the
characteristic polynomial is $T^2+T+1$ and the trace is odd.
For any odd prime $\ell\le z$, trace zero modulo $\ell$ would
make the square of the reduction scalar by Cayley--Hamilton.
As the reduction has odd order, it is a power of its square,
hence itself scalar. An invertible scalar matrix in odd
characteristic has nonzero trace. This contradiction shows
$g^b\in C_z(c)$ and proves positivity.
\end{proof}

\part{The remaining interval and the role of trace multiplicities}

\section{An unconditional estimate for the cofactors}\label{sec:logtail}

At a good prime with $a_p=cd^2\ne0$, $d\in\N$, Hasse's bound gives
$|c|\le 2\sqrt{x}/d^2$ for $p\le x$. Thus a uniform estimate for
the frequency of a single $c$ controls all square divisors above a
chosen threshold. To obtain the upper end of the interval in
Theorem~\ref{thm:E}, it suffices to work at logarithmic auxiliary
levels.
We apply the test of \sref{sec:mixed} with $m=1$ to a family
of auxiliary primes whose size grows logarithmically with $x$.
The sign of a possible exceptional term is crucial. Such a term
for the trivial character decreases the uncentered two-prime sum.
In the one-prime sums we need lower bounds, so we exclude that
zero by comparing the actions on lines and on ordered pairs of lines.

Proposition~\ref{prop:log} gives the uniform estimate used in
Theorem~\ref{thm:E}. As a comparison, Zywina's large sieve applied to
the division groups modulo square scalars gives
$N_c(x)\ll_{E,\epsilon}\pi(x)(\log x)^{-1/18+\epsilon}$ uniformly
in the signed cofactor $c\ne0$. The local proportions and the resulting
tail estimate are derived in \sref{sec:large}.

\Needspace{5\baselineskip}
\subsection{Cofactors at logarithmic auxiliary levels}
\begin{proposition}\label{prop:log}
As $x\to\infty$, unconditionally,
\begin{equation}\label{eq:log}
 \sup_{c\in\Z\setminus\{0\}}N_c(x)
 \ll_E \pi(x)\frac{(\log\log x)^2}{\sqrt{\log x}} .
\end{equation}
For all $Z\ge1$ we have
\[
 T_E(x,Z)\ll_E
 \pi(x)\frac{\sqrt x}{Z^2}\frac{(\log\log x)^2}{\sqrt{\log x}} .
\]
In particular, for $0<a<1/4$ put $Z^{\rm tail}_a(x)=x^{1/4}/(\log x)^a$.
Then
\begin{equation}\label{eq:logtail}
 T_E(x,Z^{\rm tail}_a(x))\ll_E
 \pi(x)\frac{(\log\log x)^2}{(\log x)^{1/2-2a}}=o(\pi(x)).
\end{equation}
\end{proposition}

\subsection{A short zero-free region for the fields of lines}
Fix a constant $0<c_{\rm aux}\le1$ to be chosen below, depending
only on $E$. For sufficiently large $x$, set
\[
 Y=c_{\rm aux}\frac{\sqrt{\log x}}{\log\log x},\qquad
 T_0=(\log x)^4,\qquad
 \delta_x=30\,\frac{\log\log x}{\log x}.
\]
For this choice of $Y$ put
\[
 \mathcal Q_Y=\{q\text{ prime}:Y<q\le 2Y,\ q\ge5,\ q\notin S\},
 \qquad j_Y=|\mathcal Q_Y|.
\]
For any finite set $Q$ of primes $v\ge5$ outside $S$ put
$M=\prod_{v\in Q}v$.
Use the construction of Proposition~\ref{prop:mixed} with the
singleton orbit at $m=1$, taking the product over all $v\in Q$.
In the notation of that proof,
\[
 K_Q=L_M^{\prod_{v\in Q}\mathbf B_v},\qquad
 J_Q=L_M^{\prod_{v\in Q}\mathbf N_v},\qquad
 n_{K_Q}=\prod_{v\in Q}(v+1).
\]
By \eqref{eq:indep}, the quotient
$\Gal(J_Q/K_Q)\simeq\prod_{v\in Q}(\mathcal T_v/\mathcal D_v)$
is abelian. For $Q=\varnothing$ both fields are $\Q$.
We also use the field
$K^{\rm pair}_q\subseteq L_q$ fixed by the stabilizer of an
\emph{ordered} pair of distinct lines over $\F_q$, for
$q\in\mathcal Q_Y$. Its degree is $q(q+1)$ since there are that many
ordered pairs and any two distinct lines admit generators
forming a basis. Thus the full group $G_q$ acts transitively,
and it is the Galois image by \eqref{eq:indep}.

\begin{lemma}\label{lem:logregion}
One can choose $c_{\rm aux}>0$ depending only on $E$ so that,
for all sufficiently large $x$ and each extension $J/K$ in the list
\[
 J_Q/K_Q\quad(Q\subseteq\mathcal Q_Y,\ |Q|\le2),\qquad
 K^{\rm pair}_q/K^{\rm pair}_q\quad(q\in\mathcal Q_Y),
\]
the zeta function $\zeta_J$ has at most one zero in
\[
 1-\delta_x<\Re s<1,\qquad |\Im s|\le T_0 .
\]
Any such zero is real, simple and belongs to a real character
of $\Gal(J/K)$. Denote it by $\alpha_{J/K}$ and its character
by $\chi_{J/K}$ when they exist. Use the fixed weight $w$ of
\sref{sec:mixed}, with Mellin transform
$\widehat w(s)=\int_0^\infty w(t)t^{s-1}\dd t$.
For $\sqrt x\le X\le x$ and every character $\chi$ of the
extension we have
\[
 \Psi_\chi(X;w)=\delta_\chi XI_w
      -\one_{\chi=\chi_{J/K}} X^{\alpha_{J/K}}\widehat w(\alpha_{J/K})
      +O_E\big(X(\log x)^{-6}\big),
\]
with the entire second term omitted if the rectangle is zero-free.
\end{lemma}

\begin{proof}
\step{1}{Control all conductors at once}
For each character $\chi$ let $\fcond_\chi$ be its finite conductor
and $Q_\chi=\Delta_K\Nm\fcond_\chi$. Put
$\mathfrak C(J/K)=n_K^{n_K}\max_\chi Q_\chi$.
In all cases $n_K\le9Y^2$ for $Y\ge1$, and $J$ lies in a
division field of level at most $4Y^2$. The conductor inequality
\eqref{eq:cond} and Lemma~\ref{lem:rd} give
\[
 \log Q_\chi\le 2n_K\log\rd(J)\ll_E Y^2\log(2Y).
\]
Adding $n_K\log n_K$ and $n_K\log(T_0+3)$, we find a constant
$C_0$ depending only on $E$ such that
\[
 \log\big(\mathfrak C(J/K)(T_0+3)^{n_K}\big)
 \le C_0Y^2\log\log x
 = C_0 c_{\rm aux}^2\frac{\log x}{\log\log x}.
\]
Here $Y\le\sqrt{\log x}$, so $C_0$ is independent of the
eventual choice of $c_{\rm aux}$.

\step{2}{Choose the constant in the auxiliary range}
By Thorner and Zaman \cite[(1-11), (3-1) and Theorem~3.1]{TZ19},
for an abelian extension $J/K$ there is at most one zero of
$\zeta_J$ in the region
\[
 \Re s>1-\frac{c_*}
 {\log\big(\mathfrak C(J/K)(|\Im s|+3)^{n_K}\big)}
\]
with an absolute $c_*>0$. Such a zero is real and simple and
comes from a real character. This applies also to the trivial
extension. Fix $c_{\rm aux}$ small enough that
$30 C_0 c_{\rm aux}^2\le c_*$. Step 1 places the stated
rectangle in the region. In the abelian factorization
$\zeta_J(s)=\prod_\chi L(s,\chi)$ over primitive Hecke
functions of $K$, the trivial factor is $\zeta_K$ and every
factor is holomorphic on $0<\Re s<1$. A zero of a factor there
is therefore a zero of the product, with multiplicities adding.
In particular the possible simple zero occurs in just one factor.

\step{3}{Estimate the other zeros}
Use the explicit formula \eqref{eq:shift} and the local zero
count \eqref{eq:zeros}. Both are proved in
Appendix~\ref{app:explicit} before any estimate requiring
\eqref{eq:H}. For a zero $\rho$ outside this rectangle with
$|\Im\rho|\le T_0$ we have
\[
 |X^\rho|\le X\exp(-\delta_x\log X)
          \le X(\log x)^{-15}.
\]
For $\rho=\sigma+it$ the substitution $v=\log u$ gives
$\widehat w(\rho)=\int_{\mathbb R}w(e^v)e^{\sigma v}e^{itv}\,\dd v$.
The first five derivatives of $w(e^v)e^{\sigma v}$ are bounded
uniformly for $0\le\sigma\le1$ and have common compact support.
Using the integral directly for $|t|\le1$ and integrating by parts
five times otherwise gives $|\widehat w(\rho)|\ll_w(1+|t|)^{-5}$.
Thus \eqref{eq:zeros} at height zero bounds the sum of the
absolute values of the transforms by $O_w(\log Q_\chi+n_K)$.
For $|\Im\rho|>T_0$ we use $|X^\rho|\le X$ and
\[
 |\widehat w(\rho)|\ll_w
       T_0^{-3}\big(1+|\Im\rho|^2\big)^{-1}.
\]
The total error from these two ranges is therefore
\[
 \ll_w X\big((\log x)^{-15}+T_0^{-3}\big)(\log Q_\chi+n_K)
 \ll_E X(\log x)^{-11}.
\]
The last inequality uses Step 1.

\step{4}{Retain the exceptional term}
The residue at zero and the remaining vertical integral in
\eqref{eq:shift} are together
$O_w(n_K+X^{-1/2}(\log Q_\chi+n_K))$. This is
$O_E(X(\log x)^{-6})$ since $X\ge\sqrt x$. The pole at one gives
$\delta_\chi XI_w$. The exceptional zero, if it belongs to
$\chi$, contributes with a minus sign and multiplicity one.
These are exactly the two terms asserted.
\end{proof}

\subsection{Excluding a zero of the field of one line}
\begin{lemma}\label{lem:logsingle}
For each $q\in\mathcal Q_Y$, the function $\zeta_{K_{\{q\}}}$
has no real zero in $(1-\delta_x,1)$.
\end{lemma}
\begin{proof}
\step{1}{Compare three permutation actions}
We give a fixed-point proof of the character identity of
de Smit and Edixhoven \cite[(3), proof of Theorem~2]{dSE}.
Let $\mathscr R_q=\PP^1(\F_{q^2})\setminus\PP^1(\F_q)$ and
write $\mathscr O_q$ for the ordered pairs of distinct points
of $\lineset_q=\PP^1(\F_q)$. Both are $G_q$-sets.
The action on $\mathscr R_q$ is transitive. Indeed its points
have affine coordinates in $\F_{q^2}\setminus\F_q$. Given two
such coordinates $u,v$, the pair $1,u$ is a basis over $\F_q$,
so $v=b+au$ with $a\in\F_q^\times$ and $b\in\F_q$. The affine
map $z\mapsto b+az$ is induced by a matrix in $G_q$. Let
$K^{\rm nr}_q\subset L_q$ be the field fixed by the stabilizer
of one such point.

For each $g\in G_q$ we have
\[
 \fix_{\mathscr O_q}(g)+2
   =\fix_{\mathscr R_q}(g)+2\fix_{\lineset_q}(g).
\]
To check it, let $j$ be the number of fixed rational lines.
There are $j(j-1)$ fixed ordered pairs. A scalar fixes all
$q+1$ rational lines and all $q^2-q$ nonrational lines.
A nonscalar matrix with a repeated eigenvalue has exactly one
eigenline, defined over $\F_q$. With distinct split eigenvalues
it has two rational eigenlines and no others. With irreducible
characteristic polynomial it has two conjugate nonrational
eigenlines and no rational eigenline. The respective pairs of
counts $(j,\fix_{\mathscr R_q}(g))$ are thus
$(q+1,q^2-q),(1,0),(2,0),(0,2)$, proving the identity.

\step{2}{Pass to Euler factors}
The identity applies to every power of $g$. For a permutation
with $a_j$ cycles of length $j$, the number fixed by its $k$th
power is $\sum_{j\mid k}j a_j$. This determines all the $a_j$
recursively. Hence the disjoint union on the left, with two
fixed points added to $\mathscr O_q$, has the same cycle counts
as the union on the right, with two copies of $\lineset_q$.
At an unramified prime the cycle lengths of Frobenius are the
residue degrees in the corresponding fixed field, by the orbit
argument in Lemma~\ref{lem:ind}. Each cycle of length $j$
contributes the Euler factor $(1-p^{-js})^{-1}$.

Let $\mathcal R$ consist of the primes ramified in $L_q$ and
let a superscript $(\mathcal R)$ mean that Euler factors over
these primes have been removed. The cycle counts give
\begin{equation}\label{eq:permid}
 \zeta_{K^{\rm pair}_q}^{(\mathcal R)}(s)
      \big(\zeta_{\Q}^{(\mathcal R)}(s)\big)^2
 =
 \zeta_{K^{\rm nr}_q}^{(\mathcal R)}(s)
      \big(\zeta_{K_{\{q\}}}^{(\mathcal R)}(s)\big)^2 .
\end{equation}
First valid for $\Re s>1$, this identity holds by meromorphic
continuation. Removing finitely many factors does not change
any zero order in $\Re s>0$ since $|p^{-js}|<1$ there.

\step{3}{Apply simplicity to the ordered-pair field}
For large $x$ the interval in question lies in $(0,1)$.
The Riemann zeta function has no real zero there, since
$(1-2^{1-s})\zeta_{\Q}(s)$ is the positive alternating
Dirichlet series $\sum_{n\ge1}(-1)^{n-1}n^{-s}$ on this interval.
Also $\zeta_{K^{\rm nr}_q}$ has no pole there. A zero of the
line-field zeta function in the interval would therefore give
a zero of order at least two for $\zeta_{K^{\rm pair}_q}$ by
\eqref{eq:permid}. Lemma~\ref{lem:logregion}, applied to the
trivial extension of $K^{\rm pair}_q$, rules this out.
\end{proof}

\subsection{The sign in the mixed moment}
\begin{lemma}\label{lem:logmoment}
Let $q,r\in\mathcal Q_Y$ be distinct and let $u$ be an integer
coprime to $qr$. Uniformly for $\sqrt x\le X\le x$,
\begin{equation}\label{eq:logcross}
 \sum_{p\in\primes} w_X(p)
      V^{\rm pr}_{q,u}(p)V^{\rm pr}_{r,u}(p)
       \le C_{\rm mix} X/Y
\end{equation}
for a constant $C_{\rm mix}$ depending only on $E$. This is a one-sided bound.
\end{lemma}
\begin{proof}
\step{1}{Compute the coefficients at real characters}
For $v=q$ or $r$ put $d_v=v-1$ temporarily and write
$\lambda=\lambda_v$. A real character of $\F_v^\times$
is either $1$ or $\lambda$. Thus on the diagonal torus
$\mathcal T_v$ the only nontrivial real characters are the
pairs $(\lambda,\lambda),(1,\lambda),(\lambda,1)$. They are
all trivial on the diagonal squares, so the same list applies
to the quotient torus. We claim
\[
 \begin{aligned}
 \widehat h_{v,u}(\lambda,\lambda)
     &=-\frac{1+\lambda(-1)}{2d_v},\\
 \widehat h_{v,u}(1,\lambda)
    =\widehat h_{v,u}(\lambda,1)
     &=\frac{\lambda(u)(1+\lambda(2))}{2d_v}.
 \end{aligned}
\]
Indeed write $s=zt$ with $z,t\in\F_v^\times$ in the Fourier
sum. Only $z\ne\pm1$ can contribute. For each such $z$ the test
is one precisely when
$\lambda(t)=-\lambda(u)\lambda(1+z)$, on $d_v/2$ choices of
$t$. For the first coefficient the character value is
$\lambda(z)$, and summing over $z\ne0,1,-1$ gives
$-1-\lambda(-1)$. For the second the character value is
$\lambda(t)$, and the sum of $\lambda(1+z)$ on the same range
is $-1-\lambda(2)$. Multiplying by $d_v/2$ and dividing by
$d_v^2$ gives the formulas. The third coefficient equals the
second by symmetry in $s,t$. In particular each nontrivial
real coefficient has modulus at most $1/(v-1)$.

\step{2}{Express the uncentered prime sums}
For each $Q\subseteq\{q,r\}$ define
\[
 \mathcal S_Q(X)=
 \sum_{\substack{p\in\primes\\p\nmid qr}} w_X(p)
         \prod_{v\in Q} B_{v,u}(g_{v,p}),\qquad
 b_Q=\prod_{v\in Q}b_v^* .
\]
All four sums omit the same primes. For a character $\chi$ of
$\Gal(J_Q/K_Q)$, let $a_Q(\chi)$ be the product of the
coefficients of $h_{v,u}$ at its components, viewed as characters
of the respective tori. For the empty product $a_Q(1)=b_Q=1$.
Fourier inversion, the fixed-line count in Lemma~\ref{lem:ind}
and the removal of prime powers in \eqref{eq:discard} give
\[
 \mathcal S_Q(X)=
  \sum_{\chi} a_Q(\chi)\Psi_\chi(X;w)
 +O_E\left(n_{K_Q}(\sqrt X+1)\log(2X)
                         \sum_\chi |a_Q(\chi)|\right).
\]
Indeed the stabilizer of the tuple of standard lines $[1:0]$
is $\prod_{v\in Q}\mathbf B_v$. Every other tuple has a conjugate
stabilizer. In bases adapted to a Frobenius-stable tuple, the
character of Frobenius evaluates on the two diagonal scalars
at each line, modulo diagonal squares. Summing first over the
characters gives the product of the tests on that choice.
Summing next over the choices gives the product of the $B_{v,u}$.
The omitted rational primes are the bad primes and $q,r$,
a set of bounded size containing all primes ramified in $L_M$.
Each omitted prime contributes at most $O_w(n_{K_Q}\log(2X))$
per character, since the sum of residue degrees above that prime
is at most $n_{K_Q}$.
This reasoning uses only the finite-group part of the proof
of Proposition~\ref{prop:mixed}.

\step{3}{Separate the exceptional contribution}
By Lemma~\ref{lem:fourier},
\[
 a_Q(1)=b_Q,\qquad
 \sum_\chi|a_Q(\chi)|\le\prod_{v\in Q}\sqrt{v-3}\ll Y .
\]
Apply Lemma~\ref{lem:logregion} in Step 2. Let $\mathcal E_Q(X)$ be zero
if there is no exceptional zero. Otherwise put
\[
 \mathcal E_Q(X)=a_Q(\chi_{J_Q/K_Q})X^{\alpha_{J_Q/K_Q}}
                  \widehat w(\alpha_{J_Q/K_Q}).
\]
The summed errors are bounded by a constant depending only on
$E$ times
\[
 XY(\log x)^{-6}+Y^3(\sqrt X+1)\log(2X)
 \ll X(\log x)^{-4},
\]
using $Y\le\sqrt{\log x}$ and $X\ge\sqrt x$. Hence
$\mathcal S_Q(X)=b_Q XI_w-\mathcal E_Q(X)+O_E(X(\log x)^{-4})$.

For $Q=\varnothing$ the zeta function is that of $\Q$, so
$\mathcal E_\varnothing(X)=0$. If $Q$ is a singleton, a zero of the
trivial character would be a zero of the field of one line,
excluded by Lemma~\ref{lem:logsingle}. For any nontrivial
real character of the product, each component is real by
restriction to the corresponding factor. One component is
nontrivial and costs at most $1/(v-1)$ by Step 1. The other
coefficient, if present, is at most one in modulus. Since
$0\le\widehat w(s)\ll_w1$ for real $0\le s\le1$, this gives
$|\mathcal E_Q(X)|\ll X/Y$ whenever the exceptional character is
nontrivial. The remaining possibility is a trivial exceptional
character for $Q=\{q,r\}$. In that case
$\mathcal E_Q(X)\ge0$ since $a_Q(1)=b_q^*b_r^*>0$.

\step{4}{Center the tests}
The preceding estimates give
\[
 \begin{aligned}
 \mathcal S_\varnothing(X)&=XI_w+O_E(X/Y),\\
 \mathcal S_{\{v\}}(X)&=b_v^* XI_w+O_E(X/Y)
                                  \qquad(v=q,r),\\
 \mathcal S_{\{q,r\}}(X)&\le b_q^*b_r^* XI_w+O_E(X/Y).
 \end{aligned}
\]
The left side of \eqref{eq:logcross} is
\[
 b_q^*b_r^*\mathcal S_\varnothing(X)
 -b_r^*\mathcal S_{\{q\}}(X)
 -b_q^*\mathcal S_{\{r\}}(X)
 +\mathcal S_{\{q,r\}}(X).
\]
At $p=q$ or $r$ one factor $V^{\rm pr}$ vanishes, explaining
the common exclusion in the four sums. The four main terms cancel, and the coefficient
of the only expression estimated from above is positive. This
proves \eqref{eq:logcross}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:log}]
\step{1}{Treat all cofactors at once}
For any $c\in\Z\setminus\{0\}$ choose a positive integer $u$
by the Chinese remainder theorem so that for every
$q\in\mathcal Q_Y$
\[
 u\equiv
 \begin{cases}
 c\pmod q &\text{if }q\nmid c,\\
 1\pmod q &\text{if }q\mid c .
 \end{cases}
\]
Thus $u$ is a unit at every auxiliary prime. If $a_p=cd^2$ and
$p>\sqrt x$, then $p>2Y$ for sufficiently large $x$.
Modulo each $q$ the trace is $ud^2$ if $q\nmid c$ and
$u\cdot0^2$ otherwise. In either case \eqref{eq:two} gives
$V^{\rm pr}_{q,u}(p)\ge1/4$. In particular no prime divisor
of $c$ has to be removed from $\mathcal Q_Y$.

\step{2}{Use the one-sided bound}
Put $S_u(p)=\sum_{q\in\mathcal Q_Y}V^{\rm pr}_{q,u}(p)$.
For each dyadic interval $(X/2,X]$ with $X=x/2^j>\sqrt x$,
$j\ge0$, the number of target primes in the interval above
$\sqrt x$ is at most
\[
 \frac{32}{j_Y^2\log x}\sum_{p\in\primes}w_X(p)S_u(p)^2 .
\]
Indeed on each target prime the square is at least $j_Y^2/16$
and $w_X(p)\ge(\log x)/2$. All terms in the majorant are
nonnegative. Expanding the square gives $j_Y$ diagonal terms,
each at most $4\sum_{p\in\primes}w_X(p)\ll X$ by
\eqref{eq:two} and the prime number theorem. Each of the
$j_Y(j_Y-1)$ ordered off-diagonal terms is bounded from above
by \eqref{eq:logcross}. Consequently the number in this interval
is
\[
 \ll_E\frac{X}{\log x}\left(\frac1{j_Y}+\frac1Y\right).
\]

\step{3}{Sum the intervals}
The sum of the $X$ is at most $2x$ and there are at most
$\sqrt x$ smaller primes. By the prime number theorem
$j_Y\asymp Y/\log Y$ for large $x$, since $S$ is fixed. We get
\[
 N_c(x)\ll_E \sqrt x+\frac{x}{\log x}\frac{\log Y}{Y}
 \ll_E \pi(x)\frac{(\log\log x)^2}{\sqrt{\log x}}.
\]
Here $\log Y\ll\log\log x$ and $c_{\rm aux}$ is fixed.
The constants are independent of the choice of $u$ and of $c$.

\step{4}{Count every large square divisor}
For $d>Z$ with $d^2\mid a_p\ne0$, Hasse's bound gives
$1\le|c|=|a_p|/d^2<2\sqrt x/Z^2$. Each pair $(p,c)$ determines
at most one positive $d$. Thus summing \eqref{eq:log} over the
at most $4\sqrt x/Z^2$ possible signed integers $c$ bounds
$T_E(x,Z)$ with its full multiplicity. Substituting $Z=Z^{\rm tail}_a(x)$
gives \eqref{eq:logtail}, since $1/2-2a>0$.
\end{proof}

The saving in \eqref{eq:logtail} controls the large square divisors.
At the opposite end of the interval, the individual condition
$\ell^2\mid a_p$ can be counted by the splitting type at $\ell$.

\section{An unconditional estimate for prime squares}\label{sec:cart}
The lower end of the interval in Theorem~\ref{thm:E} requires a bound
for primes $p$ with $\ell^2\mid a_p$ that is uniform in $\ell$.
Away from $S$ there are two cases, according as the Frobenius
polynomial splits or is irreducible modulo $\ell$.
The inverse images of the corresponding tori modulo $\ell$ admit
abelian quotients that detect trace zero modulo $\ell^2$. Their base
fields have degrees $\ell(\ell+1)$ and $\ell(\ell-1)$. We keep the
two contributions separate since their exact multiplicities also
determine the law of the splitting signs in \sref{sec:joint}.

\begin{proposition}\label{prop:cart}
Fix $c_E>0$ sufficiently small in terms of $E$. For all sufficiently
large $x$ one has, uniformly for primes $\ell$ in the indicated range,
\begin{equation}\label{eq:cart}
 \Pi_{\ell^2}(x)\ll_E\frac{\Li(x)}{\ell^2-1},
 \qquad
 \ell\le c_E\left(\frac{\log x}{\log\log x}\right)^{1/2}.
\end{equation}
This estimate includes trace zero and requires no assumption on zeros
of zeta functions. For $\ell\notin S$ and $\eta\in\{1,-1\}$ the
corresponding Haar probability at a prescribed sign is
\begin{equation}\label{eq:cartmass}
 \Pr_\Gamma\big(\ell^2\mid\tr g_\ell,\
                    \lambda_\ell(-\det(g\bmod\ell))=\eta\big)
 =\frac1{2\ell(\ell-\eta)}.
\end{equation}
\end{proposition}
\begin{proof}
\step{1}{Choose two quadratic algebras}
First suppose $\ell\notin S$, so $\ell$ is odd. Put
$R=\Z/\ell^2\Z$, $P=P_{\ell^2}$ and
$G=\Gal(P/\Q)=G_{\ell^2}/Z_{\ell^2}$, using \eqref{eq:indep}.
Write $[D]$ for the projective class of an invertible matrix $D$
over $R$ or $\F_\ell$. Let $\bar G=G_\ell/Z_\ell$. Reduction
$G\to\bar G$, denoted by a bar, is surjective because any lift
of an invertible matrix modulo $\ell$ has unit determinant.
Let $\mathscr C_\ell^0\subset G$ consist of the classes with
trace zero in $R$. This is well defined since a unit scalar
multiplies the trace by a unit.

A bar will also denote reduction modulo $\ell$ of scalars,
matrices, multiplication operators and the involutions below.
For each $\eta\in\{1,-1\}$ choose $u_\eta\in R^\times$ with
$\lambda_\ell(\bar u_\eta)=\eta$, taking $u_1=1$. Define
\[
 \mathfrak A_\eta=R[T]/(T^2-u_\eta),\quad
 t_\eta=T\bmod (T^2-u_\eta),\quad
 \overline{\mathfrak A}_\eta=\mathfrak A_\eta/\ell\mathfrak A_\eta .
\]
The reduced algebra is $\F_\ell\times\F_\ell$ for $\eta=1$,
since the polynomial has two distinct roots, and is the field
$\F_{\ell^2}$ for $\eta=-1$, since the polynomial is irreducible.
Use the basis $(1,t_\eta)$ to identify $\mathfrak A_\eta$ with
$R^2$. Write $U_\eta(a)$ for multiplication by $a$, and let
$\iota_\eta$ be the $R$-algebra involution taking $t_\eta$ to
$-t_\eta$. Put
\[
 T_\eta=\mathfrak A_\eta^\times/R^\times,\qquad
 \bar T_\eta=\overline{\mathfrak A}_\eta^\times/\F_\ell^\times .
\]
These groups embed by multiplication in $G$ and $\bar G$,
respectively, because a multiplication operator is scalar exactly
when its value at $1$ is scalar. Let $H_\eta$ be the full inverse
image of $\bar T_\eta$ in $G$.

\step{2}{Construct an abelian quotient of the inverse image}
For this step and the next fix $\eta$ and omit it from $\mathfrak A,t,U,\iota,u$.
Every $R$-linear endomorphism of $\mathfrak A$ has a unique expression
$U(a)+U(b)\iota$. Indeed, given its values $v$ at $1$ and $w$ at
$t$, the equations are $a+b=v$ and $(a-b)t=w$, so
\[
 a=(v+wt^{-1})/2,\qquad b=(v-wt^{-1})/2 .
\]
Both $2$ and $t$ are units. The same calculation holds modulo $\ell$.
Consequently an invertible matrix represents an element of $H_\eta$
precisely when $b\in\ell\mathfrak A$ and $a\in\mathfrak A^\times$.
Here being a unit can be checked after reduction, since an inverse
modulo $\ell$ lifts by the identity $(1+z)(1-z)=1$ for
$z\in\ell\mathfrak A$.

For $b,b'\in\ell\mathfrak A$ the product of the two endomorphisms
with coefficients $(a,b)$ and $(a',b')$ has multiplication component
$aa'+b\iota(b')=aa'$ and remaining coefficient
$a b'+b\iota(a')\in\ell\mathfrak A$. Rescaling the first
endomorphism by a unit of $R$ rescales $a$ by the same unit. Hence
\[
 \theta_\eta:H_\eta\longrightarrow T_\eta,\qquad
 [U(a)+U(b)\iota]\longmapsto aR^\times
\]
is a well-defined homomorphism. It is onto by taking $b=0$.
Let $N_\eta=\ker\theta_\eta$ and $h_\eta=tR^\times\in T_\eta$.

\step{3}{Read both digits of the trace}
Write $a=a_0+a_1t$ and $b=b_0+b_1t$ with coefficients in $R$.
In the chosen basis the two summands are
\[
 U(a)=\begin{pmatrix}a_0&u a_1\\a_1&a_0\end{pmatrix},
 \qquad
 U(b)\iota=\begin{pmatrix}b_0&-u b_1\\b_1&-b_0\end{pmatrix}.
\]
Their sum has trace $2a_0$. If $a$ is a unit and $a_0=0$,
then $a_1$ is a unit since $t$ is. The trace vanishes exactly
when $aR^\times=h_\eta$. Thus
$\mathscr C_\ell^0\cap H_\eta=\theta_\eta^{-1}(h_\eta)$.
In particular every element of this fibre reduces to
$[\overline{U_\eta(t_\eta)}]$.

\step{4}{Compute the multiplicity of induction}
For $g\in G$ we claim the exact identity
\begin{equation}\label{eq:cartid}
 2\one_{\mathscr C_\ell^0}(g)
 =\sum_{\eta\in\{1,-1\}}
    \sum_{\substack{aH_\eta\in G/H_\eta\\gaH_\eta=aH_\eta}}
      \one_{\{h_\eta\}}\big(\theta_\eta(a^{-1}ga)\big).
\end{equation}
The summand is independent of the coset representative because
$T_\eta$ is abelian. If $g\notin\mathscr C_\ell^0$, Step~3
makes every summand zero. Suppose now that $g=[D]$ with $\tr D=0$.
The matrix $\bar D$ is nonscalar, since a scalar of trace zero
in odd characteristic is zero. There exists a vector $v$ such that
$v,\bar D v$ are independent. Otherwise every line is stable, and
applying this to two basis lines and their sum forces a scalar.
Since $\bar D^2=-(\det\bar D)I$, the matrix in this basis has
columns $(0,1)$ and $(-\det\bar D,0)$. After scaling $\bar D$
by a nonzero scalar and using the corresponding basis, we may
replace $-\det\bar D$ by $\bar u_\eta$ for the unique sign
$\eta=\lambda_\ell(-\det\bar D)$. Indeed the quotient of these
two units is a square. Thus $\bar g$ is conjugate to
$[\overline{U_\eta(t_\eta)}]$ for exactly this sign.

Reduction identifies $G/H_\eta$ with $\bar G/\bar T_\eta$ by the
definition of $H_\eta$. For this fixed $g$ of trace zero,
the cosets counted are precisely those conjugating $\bar g$ to
$[\overline{U_\eta(t_\eta)}]$. One direction follows from Step~3.
Conversely, the reduced conjugacy condition puts $a^{-1}ga$
in $H_\eta$, and its trace is still zero, so Step~3 applies again.

Put $D_0=\overline{U_\eta(t_\eta)}$. A representative $Y$ of
an element centralizing $[D_0]$ satisfies
$YD_0Y^{-1}=zD_0$ with $z\in\F_\ell^\times$. Squaring gives
$z^2=1$ because $D_0^2=\bar u_\eta I$. For $z=1$, $Y$ commutes
with every multiplication operator, since $t_\eta$ generates
the algebra. It is multiplication by $Y(1)$. For $z=-1$,
$Y\bar\iota_\eta$ commutes with $D_0$, giving a second disjoint
coset of $\bar T_\eta$. Hence the centralizer in $\bar G$ has
order $2|\bar T_\eta|$. The conjugating elements form a translate
of that centralizer, giving exactly two cosets modulo $\bar T_\eta$.
This proves \eqref{eq:cartid}.

\step{5}{Compute the two field degrees}
For each sign set $K_\eta=P^{H_\eta}$ and $J_\eta=P^{N_\eta}$.
Since $N_\eta$ is normal in $H_\eta$, the extension $J_\eta/K_\eta$
is Galois with abelian group $T_\eta$ via $\theta_\eta$.
The two reduced unit groups have orders $(\ell-1)^2$ and
$\ell^2-1$. Dividing by $\ell-1$ gives $|\bar T_\eta|=\ell-\eta$.
Reduction on the units of $\mathfrak A_\eta$ has kernel
$1+\ell\mathfrak A_\eta$ of size $\ell^2$ and reduction on
scalar units has kernel of size $\ell$. As $|\bar G|=\ell(\ell^2-1)$,
\begin{equation}\label{eq:cartdeg}
 [K_\eta:\Q]=[\bar G:\bar T_\eta]=\ell(\ell+\eta),
 \qquad
 [J_\eta:K_\eta]=|T_\eta|=\ell(\ell-\eta).
\end{equation}
The summand of \eqref{eq:cartid} for sign $\eta$ is twice
the indicator of the corresponding signed condition by Step~4.
For a fixed coset $aH_\eta$ its contribution to the mean over $G$
is $|N_\eta|/|G|$, since $a^{-1}ga$ must belong to the fibre over
$h_\eta$. Summing over the $[G:H_\eta]$ cosets gives $1/|T_\eta|$.
Haar measure projects to the uniform measure on $G$, proving
\eqref{eq:cartmass}.

\step{6}{Pass to degree-one prime ideals}
Let $\mathscr N_\eta(x)$ count the prime ideals of $K_\eta$ of norm
at most $x$, unramified in $J_\eta/K_\eta$, whose Frobenius is
$h_\eta$. For $p\in\primes$ with $p\ne\ell$, the extension $P/\Q$
is unramified at $p$. For its Frobenius $g$, \eqref{eq:frob}
identifies $\ell^2\mid a_p$ with $g\in\mathscr C_\ell^0$.
By Lemma~\ref{lem:ind} applied with $L=P$, $H=H_\eta$,
$N=N_\eta$, the inner sum in \eqref{eq:cartid} counts the
degree-one prime ideals above $p$ with the indicated Frobenius.
Their norms are $p$. Dropping the degree and good reduction
restrictions increases the count. Restoring the possible prime
$p=\ell$ gives
\[
 \Pi_{\ell^2}(x)\le 1+\tfrac12\big(\mathscr N_1(x)+\mathscr N_{-1}(x)\big).
\]

\step{7}{Check the uniform Chebotarev range}
Fix a sign and write $J=J_\eta$, $K=K_\eta$. For each character
$\chi$ of $\Gal(J/K)$ let $\fcond_\chi$ be its finite conductor
and put $\mathfrak q_{\max,\eta}=\max_\chi\Nm\fcond_\chi$.
The conductor inequality \eqref{eq:cond} is unconditional.
Indeed, putting $h=[J:K]$, summing
$\log\Nm\fcond_\chi\le\log\Nm\fcond_{\chi\psi}
+\log\Nm\fcond_{\psi^{-1}}$ over the characters $\psi$ gives
\[
 h\log\Nm\fcond_\chi\le
  2(\log\Delta_J-h\log\Delta_K)
\]
by the conductor--discriminant formula. Consequently
$\log(\Delta_K\mathfrak q_{\max,\eta})\le 2n_K\log\rd(J)$.
Since $J\subseteq L_{\ell^2}$, Lemma~\ref{lem:rd} and
\eqref{eq:cartdeg} give a constant $C_E'>0$ independent of $\eta$
and $\ell$ such that
\[
 \log(\Delta_K\mathfrak q_{\max,\eta} n_K^{n_K})
 \le n_K\big(2\log\rd(J)+\log n_K\big)
 \le C_E'\ell^2\log\ell .
\]

Apply Thorner and Zaman \cite[Theorem~1.4]{TZ19} to $J/K$ with
the whole abelian group as their subgroup, so its fixed field
is $K$ and the conjugacy class is the singleton $\{h_\eta\}$.
Their size condition is
$x\ge(\Delta_K\mathfrak q_{\max,\eta} n_K^{n_K})^{c_2}$ for an absolute
constant $c_2>0$. Choose $0<c_E\le1$ with
$c_2 C_E'c_E^2\le1$. This choice may be decreased further as
in \eqref{eq:cuts}. In the range of \eqref{eq:cart}, for
large $x$ one has $\log\ell\le\log\log x$ and therefore
$c_2 C_E'\ell^2\log\ell\le\log x$, as required.

\step{8}{Allow the exceptional zero and add the two bounds}
The relative error in the cited theorem is bounded by a constant
times a sum of two exponentials with nonpositive exponents.
Its main expression is $\Li(x)/[J:K]$ if there is no exceptional
zero. If there is one, say $\beta_1$, the numerator becomes
$\Li(x)-\chi_1(h_\eta)\Li(x^{\beta_1})$, where $\chi_1$ is a
real character. The convention preceding \cite[Theorem~1.4]{TZ19}
gives $1-\beta_1<1/(8\log(\Delta_K\mathfrak q_{\max,\eta}n_K^{n_K}))$
and $n_K\ge2$. Since $1/2<\beta_1<1$ and $|\chi_1(h_\eta)|=1$,
this is at most $2\Li(x)$ for $x\ge4$. Thus
$\mathscr N_\eta(x)\ll\Li(x)/(\ell(\ell-\eta))$. Inserting this
in Step~6 and using
\[
 \frac12\left(\frac1{\ell(\ell-1)}+\frac1{\ell(\ell+1)}\right)
     =\frac1{\ell^2-1}
\]
gives the claim. The additive $1$ is absorbed since
$\ell^2\ll\log x$ and $\Li(x)\gg x/\log x$. Finally the
finitely many $\ell\in S$ satisfy \eqref{eq:cart} by
$\Pi_{\ell^2}(x)\le\pi(x)\ll\Li(x)$ after enlarging the constant
by a factor depending on $E$.
\end{proof}

This controls each prime square through the lower cutoff. To recover a
law for the product of the square divisors one must count simultaneous
divisibilities. We now pass to composite levels.

\section{The remaining interval without zero hypotheses}\label{sec:window}
The bound on individual prime squares in \sref{sec:cart}
controls the change in the square part as we raise the prime cutoff.
To reconstruct its law from divisibility by squares we also need
joint tests at composite levels. We give two bounds for these tests,
then use real-character descent to obtain the main term for the
smaller levels. These estimates and the cofactor bound of
\sref{sec:logtail} prove Theorem~\ref{thm:E}.
Throughout we use the cutoffs of \eqref{eq:cuts} and write
$y=Y_-(x)$.

\subsection{Composite square levels}

\begin{lemma}[Lifting at a composite level]\label{lem:lift}
For some $c'_E>0$ and all sufficiently large $x$, uniformly for
integers $1\le s\le c'_E(\mathcal L_x/\mathcal H_x)^{1/3}$,
\begin{equation}\label{eq:lift}
 \Pi_{s^2}(x)\ll_E \nu(s^2)\Li(x)+1+\log(2s)
             \ll_E \pi(x)/s^2 .
\end{equation}
This includes even $s$ and arbitrary powers of the primes in $S$.
\end{lemma}
\begin{proof}
\step{1}{Work in the actual projective image}
For $s=1$ use the prime number theorem. For $s\ge2$ put
$G=\Gal(P_{s^2}/\Q)$ and $\bar G=\Gal(P_s/\Q)$. These are the
projective images of $\Gamma$ at levels $s^2$ and $s$, so
reduction $\varpi_s:G\to\bar G$ is onto. We identify these images
with subgroups of the full projective groups. A representative
matrix of a projective class may therefore be rescaled by any
unit, even when the resulting matrix lies outside the Galois image.
Let $B$ be the kernel of $\varpi_s$.
For $k\in B$, multiply a matrix representative by a scalar unit
to put it in the form $I+sX$ modulo $s^2$. Indeed the inverse of
its scalar reduction modulo $s$ lifts to a unit modulo $s^2$.
The matrix $X$ over $\Z/s\Z$ is unique up to adding a scalar
matrix, because a change between normalized representatives
is multiplication by $1+sz$ for some $z\in\Z/s\Z$. Multiplication
adds their $X$ coordinates modulo scalars, so $B$ is abelian.
The map from $B$ into this additive quotient need not be onto.

\step{2}{Detect trace zero above a single element}
Let $\mathfrak X\subseteq G$ consist of the classes of matrices
of trace zero modulo $s^2$. It is invariant under conjugation.
Take one representative $b$ of each conjugacy class in
$\varpi_s(\mathfrak X)$. For this $b$ choose $g\in\mathfrak X$
above it and a matrix representative $D$ of $g$. By
Cayley--Hamilton $D^2=-(\det D)I$, hence $g^2=1$ and $b^2=1$.
Writing $\bar D$ for $D\bmod s$, define
\[
 H_b=\varpi_s^{-1}(\langle b\rangle),\qquad
 \psi_b:B\to(\Z/s\Z,+),\quad
 [I+sX]\mapsto\tr(\bar D X),\qquad N_b=\ker\psi_b .
\]
Here brackets denote the projective class. Adding a scalar
matrix to $X$ has no effect since $\tr\bar D=0$, and addition
of coordinates proves that $\psi_b$ is a homomorphism.
Rescaling $D$ rescales $\psi_b$ by a unit, preserving $N_b$.
Conjugating by $g$ replaces $X$ by $\bar D X\bar D^{-1}$,
which leaves $\tr(\bar D X)$ unchanged by cyclicity. Since
$B$ and $g$ generate $H_b$, the subgroup $N_b$ is normal in
$H_b$. The group $B/N_b$ is abelian and all its elements
commute with $gN_b$, so $H_b/N_b$ is abelian.

The lifts of $b$ are the elements $gk$, $k\in B$.
The trace of $D(I+sX)$ modulo $s^2$ is $s\tr(\bar D X)$.
Consequently the lifts of trace zero form precisely $gN_b$.
This includes $b=1$, when $H_b=B$. No division by two is needed.

\step{3}{Normalize by the exact multiplicity}
Write $C_{\bar G}(b)$ for the centralizer of $b$ and
$\mathfrak X_b$ for the part of $\mathfrak X$ reducing into its
conjugacy class. Put $m_b=|C_{\bar G}(b)|/|\langle b\rangle|$.
For $z\in G$ we have
\begin{equation}\label{eq:cartcompositeid}
 \sum_{\substack{aH_b\in G/H_b\\zaH_b=aH_b}}
       \one_{gN_b}(a^{-1}za)=m_b\one_{\mathfrak X_b}(z).
\end{equation}
Indeed the left side is well defined by commutativity of
$H_b/N_b$. For any contributing coset, $z$ has trace zero and
its reduction is conjugate to $b$. Conversely, on $\mathfrak X_b$
a coset contributes exactly when its reduction conjugates
$\varpi_s(z)$ to $b$, by Step~2. Such a conjugation already
puts $a^{-1}za$ in $H_b$, giving the fixed coset condition.
The possible conjugating elements in $\bar G$ form a translate
of $C_{\bar G}(b)$. Quotienting by right multiplication by
$\langle b\rangle$ gives exactly $m_b$ cosets.

Average over $z\in G$. Each of the $[G:H_b]$ cosets contributes
$|N_b|/|G|$, since conjugation permutes $G$ and $gN_b\subset H_b$.
It follows that
\begin{equation}\label{eq:liftmass}
 \frac{|\mathfrak X_b|}{|G|}
 =\frac{1}{m_b[H_b:N_b]},\qquad
 \sum_b\frac{1}{m_b[H_b:N_b]}=\nu(s^2).
\end{equation}
For the second equality the $\mathfrak X_b$ partition $\mathfrak X$
and the projection from $\Gamma_{s^2}$ has equal fibres.
The identity also covers the empty partition.

\step{4}{Use a base of degree at most $s^3$}
Put $K_b=P_{s^2}^{H_b}$ and $J_b=P_{s^2}^{N_b}$. The extension
$J_b/K_b$ is abelian and $n_{K_b}=[\bar G:\langle b\rangle]\le s^3$.
Indeed $|G_s/Z_s|=s^3\prod_{\ell\mid s}(1-\ell^{-2})$,
by counting the two independent columns at each residue field,
lifting all four entries freely and dividing by $\varphi(s)$.
By \eqref{eq:cond} and Lemma~\ref{lem:rd}, with
$\mathfrak q_b=\max_\chi \Nm\fcond_\chi$ over the characters
of $H_b/N_b$,
\[
 \log(\Delta_{K_b}\mathfrak q_b n_{K_b}^{n_{K_b}})
 \le n_{K_b}\big(2\log\rd(J_b)+\log n_{K_b}\big)
 \ll_E s^3\log(2s).
\]
Choosing $c'_E\le1$ sufficiently small makes this at most
$(\log x)/c_2$ with the absolute $c_2$ in the proof of
Proposition~\ref{prop:cart}, since $\log(2s)\le\mathcal H_x$
for large $x$. The same upper bound from
\cite[Theorem~1.4]{TZ19}, including the possible exceptional
zero, now bounds the number of unramified prime ideals of $K_b$
of norm at most $x$ and Frobenius $gN_b$ by
$O(\Li(x)/[H_b:N_b])$. If $J_b=\Q$ use the prime number theorem.

\step{5}{Sum without a loss for the number of classes}
At good $p\nmid s$ the left side in Step~3 at Frobenius counts
degree-one prime ideals over $p$ with precisely this Frobenius
in $J_b/K_b$, by Lemma~\ref{lem:ind}. Dropping the degree
restriction and dividing by $m_b$ bounds the count for
$\mathfrak X_b$ by a constant times
$\Li(x)/(m_b[H_b:N_b])$. The constant in Step~4 is uniform in
$b$. Sum using \eqref{eq:liftmass}, then restore the at most
$\omega(s)$ good primes dividing $s$ just once. This proves the
first bound in \eqref{eq:lift}. The second follows from
Lemma~\ref{lem:density} and the prime number theorem, since
$s^2(1+\log(2s))=o(\pi(x))$ uniformly in this range.
\end{proof}

\begin{proposition}[An upper bound at larger composite levels]\label{prop:cartlift}
Uniformly for integers $1\le s\le\mathcal L_x^{1/2}/\mathcal H_x$,
as $x\to\infty$, one has unconditionally
\begin{equation}\label{eq:cartlift}
 \Pi_{s^2}(x)\ll_E \nu(s^2)\Li(x)+1+\log(2s)\ll_E\pi(x)/s^2.
\end{equation}
There exists $b_E>0$ such that \eqref{eq:cartlift} also holds
uniformly for $\omega(s)\le2$ and
$s\le b_E(\mathcal L_x/\mathcal H_x)^{1/2}$.
\end{proposition}
\begin{proof}
\step{1}{Locate the cost in the preceding argument}
Take $s\ge2$ and retain the notation $G,\bar G,B,b,g,D,N_b$
of Lemma~\ref{lem:lift}. There the subgroup at level $s$
was $\langle b\rangle$. We enlarge it inside the centralizer of
$b$ while keeping the coset $gN_b$. Write
$\mathcal G^{\rm pr}(k)=G_k/Z_k$ for the full projective group
at level $k$, and $B^+$ for the kernel of its reduction from
$s^2$ to $s$. Let $N^+$ be the kernel on $B^+$ of the functional
$[I+sX]\mapsto\tr(\bar D X)$ of Lemma~\ref{lem:lift}.
Then $B=B^+\cap G$ and $N_b=N^+\cap G$.

\step{2}{Choose commuting lifts at every prime power}
Fix $\ell^e\parallel s$. Work over $R=\Z/\ell^{2e}\Z$ and write
$D_\ell$ for the component of $D$ in this ring. If $D_\ell$
is nonscalar modulo $\ell$, put $A_\ell=D_\ell$. An invertible
scalar has nonzero trace over every odd residue field. Thus the
only remaining case has $\ell=2$ and $D_\ell\equiv I\bmod 2$.
Use an integral lift of $D_\ell$ and let $A_\ell$ be the reduction
modulo $2^{2e}$ of the difference between this lift and $I$,
divided by two. Its trace is odd, since the lift has trace
divisible by $2^{2e}$. It follows that $A_\ell$ is nonscalar
modulo two. Moreover $D_\ell=I+2A_\ell$ in $R$.

In both cases the commutative algebra $R[A_\ell]$ contains
$D_\ell$. It is free of rank two with basis $I,A_\ell$.
Cayley--Hamilton proves spanning. For independence, two of
the four coordinate rows of the pair $(I,A_\ell)$ give a
minor nonzero modulo $\ell$, hence invertible in $R$.
The same argument works at level $\ell^e$. A unit of the
reduced algebra lifts to a unit since the kernel of reduction
is nilpotent. Indeed, lift an inverse as well and invert the
resulting product $1+z$ by the finite geometric series in $-z$.
Conversely an invertible matrix in this algebra has its inverse
in the algebra by Cayley--Hamilton.

\step{3}{Count the reduced units modulo scalars}
Over $\F_\ell$ the algebra is the quotient by a quadratic
polynomial. It is a product of two copies of the field, a
quadratic field, or the ring of dual numbers. In the last case
$a+b\varepsilon$ with $\varepsilon^2=0$ is invertible precisely
when $a\ne0$. The three unit counts are $(\ell-1)^2$,
$\ell^2-1$ and $\ell(\ell-1)$, respectively. Each unit has
$\ell^{2(e-1)}$ lifts at level $\ell^e$. Dividing the lower
bound by $\varphi(\ell^e)$ leaves at least $\varphi(\ell^e)$
classes. Let $T^+$ be the projective image of the product of
the lifted unit groups at levels $\ell^{2e}$, and $\bar T^+$
its reduction at $s$. The Chinese remainder theorem yields
\[
 g\in T^+,\quad b\in\bar T^+,\quad |\bar T^+|\ge\varphi(s).
\]
Here $g\in T^+$ because every $D_\ell$ is an invertible matrix
in the corresponding algebra.

\step{4}{Preserve the abelian quotient on restriction}
The full inverse image of $\bar T^+$ at level $s^2$ is
$T^+B^+$ by surjectivity onto $\bar T^+$. Every element of
$T^+$ has a representative commuting with $D$. Conjugation by
that representative leaves $\tr(\bar D X)$ unchanged. Hence
$N^+$ is normal in $T^+B^+$, and $T^+$ acts trivially on
$B^+/N^+$. Both $T^+$ and $B^+$ are abelian, so the quotient
by $N^+$ is abelian. Put
\[
 T_b=\bar T^+\cap\bar G,\qquad H_b'=G\cap T^+ B^+ .
\]
The group $H_b'$ is the full inverse image of $T_b$ under
$\varpi_s$. Its quotient by $N_b$ embeds in the abelian quotient
just constructed. In particular $gN_b$ is a singleton conjugacy
class there. The trace-zero lifts above $b$ are still exactly
$gN_b$, by the calculation in Lemma~\ref{lem:lift}, Step~2.

\step{5}{Recompute the induction multiplicity and the base degree}
For a trace-zero element reducing to the class of $b$, the
conjugators of its reduction to $b$ form a translate of
$C_{\bar G}(b)$. Dividing by $T_b\subseteq C_{\bar G}(b)$
therefore gives $m_b'=|C_{\bar G}(b)|/|T_b|$ contributing
cosets. For all other elements there is no contribution.
Averaging as in \eqref{eq:liftmass} gives
\[
 \sum_b\frac1{m_b'[H_b':N_b]}=\nu(s^2).
\]
Let $K_b'=P_{s^2}^{H_b'}$. The natural map on cosets from
$\bar G/T_b$ to $\mathcal G^{\rm pr}(s)/\bar T^+$ is injective
by the definition of $T_b$. Thus
\[
 n_{K_b'}\le
 \frac{s^3\prod_{\ell\mid s}(1-\ell^{-2})}{\varphi(s)}
 =s^2\prod_{\ell\mid s}(1+\ell^{-1}).
\]
For large $s$ majorize the product over $\ell\le\log s$ by
the product over $2$ and all odd integers from $3$ to $\log s$.
Taking logarithms and using
$\sum_{3\le k\le t,\ k\ {\rm odd}}1/k\le\tfrac12\log t+O(1)$
gives $O(\sqrt{\log s})$ for the product. Larger prime factors
contribute at most $\exp(\omega(s)/\log s)\le\exp(1/\log 2)$.

\step{6}{Check the conductor in both ranges}
For the abelian extension $J_b/K_b'$ with $J_b=P_{s^2}^{N_b}$,
write $\mathfrak q_b'$ for the largest absolute norm of the
finite conductors of its characters. By \eqref{eq:cond} and
Lemma~\ref{lem:rd},
\[
 \begin{aligned}
 \log(\Delta_{K_b'}\mathfrak q_b' n_{K_b'}^{n_{K_b'}})
 &\le n_{K_b'}\big(2\log\rd(J_b)+\log n_{K_b'}\big)\\
 &\ll_E s^2(\log(2s))^{3/2}
 \ll_E \mathcal L_x/\sqrt{\mathcal H_x}=o(\log x).
 \end{aligned}
\]
For the second range the product in Step~5 is at most
$(3/2)^2$ because there are at most two different primes.
Hence $n_{K_b'}\le9s^2/4$. Repeating the conductor estimate gives
\[
 \log(\Delta_{K_b'}\mathfrak q_b' n_{K_b'}^{n_{K_b'}})
 \le C_E s^2\log(2s)\le C_E b_E^2\mathcal L_x
\]
for some fixed $C_E>0$, $b_E\le1$ and sufficiently large $x$.
Choose $b_E$ so that $c_2 C_E b_E^2<1$, where $c_2$ is the
absolute exponent in \cite[Theorem~1.4]{TZ19}. In both ranges
we have, uniformly in $b$,
\[
 x\ge (\Delta_{K_b'}\mathfrak q_b' n_{K_b'}^{n_{K_b'}})^{c_2}.
\]

\step{7}{Allow the exceptional zero and sum over classes}
Let $\mathcal I'_b(x)$ count prime ideals of $K_b'$ of norm at most
$x$, unramified in $J_b/K_b'$, with Frobenius $gN_b$. For
$J_b\ne\Q$ apply \cite[Theorem~1.4]{TZ19} with the whole abelian
group $H_b'/N_b$ as subgroup, so the fixed field is $K_b'$.
The relative error there is bounded by an absolute constant,
since both exponential terms have nonpositive exponents.
The main term has denominator $[H_b':N_b]$ and numerator
$\Li(x)$, possibly modified by $-\chi_1(gN_b)\Li(x^{\beta_1})$
for a real character $\chi_1$ and a real zero $1/2<\beta_1<1$.
Thus the numerator is at most $2\Li(x)$ for $x\ge4$, regardless
of the sign. We obtain
$\mathcal I'_b(x)\ll\Li(x)/[H_b':N_b]$, also valid for
$J_b=\Q$ by the prime number theorem.

At a good prime $p\nmid s$, the field $P_{s^2}$ is unramified.
By Lemma~\ref{lem:ind}, the left side of \eqref{eq:cartcompositeid}
with $H_b'$ in place of $H_b$, evaluated at Frobenius, counts
the degree-one ideals above $p$ with this specified Frobenius
in $J_b/K_b'$. By Step~5 the count is $m_b'$ on $\mathfrak X_b$
and zero elsewhere. Allowing all degrees increases the count.
Restoring good primes dividing $s$ only once and using Step~5,
\[
 \Pi_{s^2}(x)\le \omega(s)+\sum_b\frac{\mathcal I'_b(x)}{m_b'}
 \ll \log(2s)+\nu(s^2)\Li(x).
\]
This proves the first bound in \eqref{eq:cartlift}.
The second follows from Lemma~\ref{lem:density} since
$s^2(1+\log(2s))=o(\pi(x))$. The case $s=1$ follows immediately.
\end{proof}

\subsection{Relative counts below the truncation point}
\begin{lemma}[Descent of the real characters]\label{lem:descent4}
There is $d_E>0$ such that, unconditionally and uniformly for
integers $1\le s\le d_E(\mathcal L_x/\mathcal H_x^2)^{1/3}$,
\begin{equation}\label{eq:main4}
 \Pi_{s^2}(x)=\nu(s^2)\pi(x)+O_E(\pi(x)\mathcal L_x^{-5}).
\end{equation}
With $P_0(x)$ denoting the number of good primes $p\le x$ with $a_p=0$, we have
\[
 P_0(x)\ll_E\pi(x)\frac{\mathcal H_x}{\mathcal L_x},
 \qquad
 M_*(x)=\pi(x)\left(1+O_E\left(\frac{\mathcal H_x}{\mathcal L_x}\right)\right).
\]
\end{lemma}
\begin{proof}
\step{1}{Identify the fields that need a zero estimate}
For $s=1$ the first claim follows by omitting the bad primes.
Take $s\ge2$ and use the groups $G,\bar G,B,H_b,N_b$, the
fields $K_b,J_b$ and the multiplicity $m_b$ from
Lemma~\ref{lem:lift}. Recall that $B$ is the kernel of projective
reduction from $s^2$ to $s$ and $B\subseteq H_b$. The extension
$J_b/K_b$ is abelian. We shall count one Frobenius element $gN_b$
in this extension. The only possible exceptional term in
\cite[Theorem~1.4]{TZ19} comes from a real character of
$H_b/N_b$, including possibly the trivial character.

Fix such a character $\chi$. Its values lie in $\{1,-1\}$ because
it has finite order. Write $F_{b,\chi}=J_b^{\ker\chi}$, so
$[F_{b,\chi}:K_b]\le2$. Define $r_s=2M_Es$ and $P=P_{r_s}$.
We claim
\[
 F_{b,\chi}\subseteq P .
\]
The levels $r_s$ and $s^2$ need not divide one another.

\step{2}{Use a square in the actual reduction kernel}
Take any absolute Galois element fixing $P$, and let $A$ be its
adelic image in $\Gamma$. By the definition of $P$, the reduction
of $A$ modulo $r_s$ is scalar. Lift the scalar unit to
$u\in\widehat\Z^\times$ by choosing unit lifts at all primes
dividing $r_s$ and using $1$ elsewhere. Write
\[
 A=u(I+2M_EsY)
\]
for a matrix $Y$ over $\widehat\Z$. Form a matrix $V$ whose
$\ell$-component is $I+M_EsY_\ell$ at every $\ell\mid s$
and $I$ elsewhere. At a prime dividing $s$ this matrix is the
identity modulo $\ell$, hence invertible. Moreover
$V\equiv I\bmod M_E$, so $V\in\Gamma$ by the definition of $M_E$.
Its projective class $k$ modulo $s^2$ belongs to $B$ since
$V\equiv I\bmod s$. At every prime dividing $s$, squaring gives
\[
 V_\ell^2=I+2M_EsY_\ell+M_E^2s^2Y_\ell^2
           \equiv u_\ell^{-1}A_\ell\pmod{s^2\Z_\ell}.
\]
Thus the projective class of $A$ modulo $s^2$ is $k^2$.
It lies in $H_b$ and $\chi(k^2N_b)=\chi(kN_b)^2=1$.
The chosen Galois element therefore fixes $F_{b,\chi}$. Applying
the fixed-field correspondence proves the inclusion. This proof
does not require the scalar $uI$ to be chosen as a Galois image
and applies at the prime $2$.

\step{3}{Control the degree and the conductors}
The field $P/\Q$ is Galois and has degree at most $r_s^3$ by the
projective group count in Lemma~\ref{lem:lift}. As $P\subseteq L_{r_s}$,
Lemma~\ref{lem:rd} gives $\log\rd(P)\ll_E\log(2s)$.
Put $\mathfrak q_b=\max_\psi\Nm\fcond_\psi$, with $\psi$
running over the characters of $H_b/N_b$. Define
\[
 \Lambda_b=\log(\Delta_{K_b}\mathfrak q_b n_{K_b}^{n_{K_b}}),
 \qquad
 \Lambda_P=\log(\Delta_P n_P^{n_P}3^{n_P}).
\]
Since $n_{K_b}\le s^3$ and $J_b\subseteq L_{s^2}$, the
unconditional conductor estimate \eqref{eq:cond} gives
$\Lambda_b\le n_{K_b}(2\log\rd(J_b)+\log n_{K_b})$.
Consequently, for a constant $C_E^*>0$ independent of $s$ and $b$,
\[
 \max(\Lambda_b,\Lambda_P)\le C_E^* s^3\log(2s)
   \le C_E^* d_E^3\frac{\mathcal L_x}{\mathcal H_x},
 \qquad n_{K_b}\le d_E^3\frac{\mathcal L_x}{\mathcal H_x^2}.
\]
Here we take $d_E\le1$ and $x$ sufficiently large, so that
$\log(2s)\le\mathcal H_x$.

\step{4}{Transfer any sufficiently close real zero}
Let $c_2,c_3>0$ be the constants in \cite[Theorem~1.4]{TZ19}
and let $c_4>0$ be the zero-free region constant in
\cite[Theorem~3.1]{TZ19}. Choose $d_E>0$ sufficiently small that
\[
  10 C_E^* d_E^3\le\min(c_3,c_4),\qquad 100d_E^3\le c_3 .
\]
Suppose the Hecke function for $\chi$ has a real zero $\alpha$
in $(1-10\mathcal H_x/\mathcal L_x,1)$. We may assume $\alpha>1/2$.
If $\chi=1$, its function is $\zeta_{K_b}$. Otherwise its function
multiplied by $\zeta_{K_b}$ equals $\zeta_{F_{b,\chi}}$ by abelian
factorization. In both cases $\zeta_{F_{b,\chi}}(\alpha)=0$.
The extension $P/F_{b,\chi}$ is Galois because $P/\Q$ is normal
and $F_{b,\chi}$ is an intermediate field by Step~2. The
Aramata--Brauer theorem
\cite{Brauer} makes $\zeta_P/\zeta_{F_{b,\chi}}$ entire,
so $\zeta_P(\alpha)=0$.
Apply \cite[Theorem~3.1]{TZ19} to the trivial extension $P/P$,
whose finite conductor parameter is one. At height zero the
region contains the interval in question since
$c_4/\Lambda_P\ge10\mathcal H_x/\mathcal L_x$.
Thus this real zero of $\zeta_P$ must be simple.

\step{5}{Exclude the resulting quadratic zero}
By Heilbronn's theorem \cite[Theorem~1]{Heil} for the normal
extension $P/\Q$, a simple real zero of $\zeta_P$ occurs in the
zeta function of the compositum of its quadratic subfields.
The Galois group of this compositum embeds in a product of groups
of order two. Its abelian factorization consists of $\zeta_\Q$
and primitive quadratic Dirichlet functions. The alternating
series argument in Lemma~\ref{lem:logsingle} excludes a real zero
of $\zeta_\Q$ in $(0,1)$. Hence $L(\alpha,\xi)=0$ for a nontrivial
primitive quadratic Dirichlet character $\xi$ of conductor $f$
whose quadratic field lies in $P$. Only primes dividing $2M_Es$
and bad primes of $E$ can ramify there. Since the odd part of
a fundamental discriminant is squarefree and its $2$-part is at
most eight, $f\ll_E s$. Indeed, the product of the odd
ramified primes divides $M_Es\prod_{p\ {\rm bad}}p$.

The quadratic class number formula \cite{Neu} gives $L(1,\xi)\gg
f^{-1/2}$. In the imaginary case the numerator is $2\pi$ times the
class number divided by the number of roots of unity, at most six.
In the real case it is twice the class number times the logarithm
of a fundamental unit greater than one. Its integral trace and norm
$\pm1$ bound that unit below by $(1+\sqrt5)/2$.
The sum of $\xi$ on a full period vanishes, so its partial sums
are at most $f$ in absolute value. For $1/2\le v\le1$ partial
summation and differentiation under the integral give
\[
 L(v,\xi)=v\int_1^\infty
  \left(\sum_{n\le t}\xi(n)\right)t^{-v-1}\dd t,\qquad
 |L'(v,\xi)|\le f\int_1^\infty(1+\log t)t^{-3/2}\dd t\ll f.
\]
The integrable majorant justifies differentiation. By the mean
value theorem,
\[
 1-\alpha\gg f^{-3/2}\gg_E s^{-3/2}
 \gg_E\mathcal H_x/\sqrt{\mathcal L_x}.
\]
For large $x$ this contradicts $1-\alpha<10\mathcal H_x/\mathcal L_x$.
Thus no real character in Step~1 has a zero in that interval.

\step{6}{Count prime ideals with a relative error}
Let $\mathcal I_b(x)$ count prime ideals of $K_b$ of norm at most
$x$, unramified in $J_b/K_b$, with Frobenius $gN_b$. We apply
\cite[Theorem~1.4]{TZ19} to $J_b/K_b$ with the entire abelian
Galois group as the subgroup in that theorem. Its fixed field
is $K_b$. If $J_b=\Q$, use the rational prime number theorem
with its classical error instead. Otherwise the integer
$\exp(\Lambda_b)$ is at least two. Indeed, equality to one
would force $K_b=\Q$ and every conductor trivial, hence
$\Delta_{J_b}=1$ by the conductor--discriminant formula.
Minkowski's discriminant bound then gives $J_b=\Q$.
Step~3 gives $\mathcal L_x\ge c_2\Lambda_b$ for large $x$.
The relative error in the cited theorem is bounded by a constant
times
\[
  \exp(-c_3\mathcal L_x/\Lambda_b)
       +\exp(-\sqrt{c_3\mathcal L_x/n_{K_b}})
  \le 2\exp(-10\mathcal H_x)=2\mathcal L_x^{-10}.
\]
Its main numerator is $\Li(x)$ with a possible term
$-\chi(gN_b)\Li(x^{\beta_1})$ for a real character and an
exceptional real zero $\beta_1$. By Step~5 that zero satisfies
$\beta_1\le1-10\mathcal H_x/\mathcal L_x$.
The convention preceding \cite[Theorem~1.4]{TZ19} gives
$1-\beta_1<1/(8\Lambda_b)\le1/(8\log 2)$, hence $\beta_1>1/2$.
The bound $\Li(t)\ll t/\log t$ therefore gives
$\Li(x^{\beta_1})/\Li(x)\ll x^{\beta_1-1}\le\mathcal L_x^{-10}$.
We obtain
\[
 \mathcal I_b(x)=\frac{\Li(x)}{[H_b:N_b]}
                       \big(1+O_E(\mathcal L_x^{-8})\big).
\]

\step{7}{Recover the rational primes with the exact weights}
An ideal of residue degree at least two counted by $\mathcal I_b(x)$
lies above a prime at most $\sqrt x$. There are at most $n_{K_b}$
ideals above each rational prime. Removing these ideals as well
as those above bad primes or divisors of $s$ costs at most
$O_E(n_{K_b}(\sqrt x+\log(2s)))$. By Lemma~\ref{lem:ind} and
the multiplicity computation of Lemma~\ref{lem:lift}, each
remaining rational prime in the part $\mathfrak X_b$ contributes
exactly $m_b$ ideals. Divide by $m_b$ and sum over $b$.
By \eqref{eq:liftmass} the main terms sum to $\nu(s^2)\Li(x)$,
and the relative errors cost at most $O_E(\Li(x)\mathcal L_x^{-8})$.
There are at most $|\bar G|\le s^3$ choices of $b$, and $m_b\ge1$.
The total cost of the removals and of restoring good primes
dividing $s$ is therefore at most
\[
 O_E\big(s^6(\sqrt x+\log(2s))+\log(2s)\big)
     =o_E(\pi(x)\mathcal L_x^{-6}).
\]
This follows since $s^6\le\mathcal L_x^2$. Using the prime number
theorem in the form
$\Li(x)=\pi(x)+O(\pi(x)\mathcal L_x^{-6})$ proves \eqref{eq:main4}.

\step{8}{Bound the zero traces}
Choose a prime $\ell$ in $(Y_-(x)/2,Y_-(x)]$, which exists
for sufficiently large $x$ by the prime number theorem.
Every zero trace contributes to $\Pi_{\ell^2}(x)$. By
Proposition~\ref{prop:cart},
\[
 P_0(x)\le\Pi_{\ell^2}(x)\ll_E \pi(x)Y_-(x)^{-2}
               \ll_E\pi(x)\mathcal H_x/\mathcal L_x .
\]
Omitting also the finitely many bad primes gives the asserted
estimate for $M_*(x)$.
\end{proof}

The bounds above estimate the frequency with which a given square
divides a trace. We now pass from these probabilities to the
distribution of the truncated square part. The auxiliary divisor
cutoff in the inversion is smaller than the product of two primes
at the largest admissible prime cutoff.

\subsection{Truncation and the discrepancy of the squarefree count}
\begin{lemma}[A growing truncation]\label{lem:growing}
With the truncated laws $\mathbb P_{x,y}$ and $\rho_{E,y}$ from \sref{sec:intro} and $y=Y_-(x)$, one has
\begin{equation}\label{eq:growing}
 |\mathbb P_{x,y}(1)-\rho_{E,y}(1)|
 \le d_{\rm TV}(\mathbb P_{x,y},\rho_{E,y})
 \ll_E \mathcal L_x^{-1/4}\mathcal H_x^{-3/4}.
\end{equation}
\end{lemma}
\begin{proof}
\step{1}{Separate the prime cutoff from the divisor cutoff}
Take a fixed $u_E>0$ with $u_E^2<\min(c_E,b_E,1)$ and put
\[
 U=u_E(\mathcal L_x/\mathcal H_x)^{1/4},\qquad
 V=\mathcal L_x^{3/10}.
\]
For large $x$ we have $2<U<V<U^2<y$. Moreover
$V/(\mathcal L_x/\mathcal H_x^2)^{1/3}
=\mathcal L_x^{-1/30}\mathcal H_x^{2/3}\to0$.
Let $F:\N\to\C$ satisfy $|F|\le1$. We compare the sum
$F^{\le V}$ of Lemma~\ref{lem:short} at $D_U(a_p)$ and
$D_U(\tr g)$. Among the integers $r\le V$, only those supported on primes
at most $U$ can divide either truncated integer. For each such $r$,
the event $r\mid D_U$ means that $r^2$ divides the trace,
outside a Haar null set. By Lemma~\ref{lem:descent4},
\[
 \Pr_x^*(r\mid D_U(a_p))=\frac{\Pi_{r^2}(x)-P_0(x)}{M_*(x)}
     =\nu(r^2)+O_E(\mathcal H_x/\mathcal L_x).
\]
Here we subtracted the zero traces and used the estimate for
$M_*(x)$, with $\nu(r^2)\le1$. Uniformly in this range,
the absolute error after division by $M_*(x)$ is
$O_E(\mathcal L_x^{-5}+P_0(x)/\pi(x)+|1-M_*(x)/\pi(x)|)$.
On the Haar side the probability
is $\nu(r^2)$. For other $r\le V$ both probabilities are zero.
Since $|b_F(r)|\le\tau(r)$, the difference of the expectations
of $F^{\le V}$ is
\[
 \ll_E \frac{\mathcal H_x}{\mathcal L_x}\sum_{r\le V}\tau(r)
 \ll_E \frac{\mathcal H_x}{\mathcal L_x}V(1+\log V).
\]
We used $\sum_{r\le V}\tau(r)=\sum_{k\le V}\lfloor V/k\rfloor$
and the integral bound for the harmonic sum.

\step{2}{Cross the divisor cutoff in decreasing prime order}
The argument in this step is valid for all real $U,V\ge1$,
including $V<U$ as needed in \sref{sec:marked}.
Let $n$ be a positive integer supported on primes at most $U$.
For each divisor $r>V$ of $n$, multiply its prime factors in
nonincreasing order with repetitions. Let $s$ be the first partial
product exceeding $V$. Denote by $\mathscr B_{U,V}^{\downarrow}(n)$ the set of
distinct products obtained in this way. For arbitrary $|F|\le1$
put $j=1$. For $F=\one_{\{1\}}$ one may put $j=0$. We claim
\begin{equation}\label{eq:crossing}
 |F(n)-F^{\le V}(n)|\le
 \sum_{s\in\mathscr B_{U,V}^{\downarrow}(n)} 2^{j\omega(s)} .
\end{equation}
By inversion the difference is the sum of $b_F(r)$ over $r\mid n$,
$r>V$. For a fixed crossing $s$, let $p$ be its smallest prime
factor, $h=v_p(s)$, $k=v_p(n)$ and $m=s/p^h$.
Write $n_{<p}$ for the part of $n$ supported on primes smaller
than $p$. The divisors with first crossing $s$ are precisely
\[
 r=mp^i d,\qquad h\le i\le k,\qquad d\mid n_{<p}.
\]
Indeed $mp^{h-1}\le V<mp^h$ and every remaining factor is at
most $p$. If the first prime alone exceeds $V$, then $m=h=1$
and the preceding product is empty. Conversely all the indicated
choices have exactly this prefix, so the groups are disjoint.

For $t\in\N$ let $(\mathsf S_t F)(z)=F(tz)$ on $\N$.
These operators commute and satisfy $\mathsf S_u\mathsf S_v
=\mathsf S_{uv}$. By the definition of the M\"obius function,
\[
 b_F(r)=\left[
 \prod_{\ell^i\parallel r}(\mathsf S_{\ell^i}
              -\mathsf S_{\ell^{i-1}}) F\right](1).
\]
Expanding the product chooses exactly the squarefree divisors
of $r$ in the convolution. An empty product is the identity.
Summing over $d$ telescopes each prime power in $n_{<p}$,
since $\mathsf S_1+\sum_{i=1}^v(\mathsf S_{\ell^i}
-\mathsf S_{\ell^{i-1}})=\mathsf S_{\ell^v}$. Summing over
$i=h,\ldots,k$ telescopes the $p$-factor as well. Hence the sum
for this group is
\[
 \left[\mathsf S_{n_{<p}}
 (\mathsf S_{p^k}-\mathsf S_{p^{h-1}})
 \prod_{\ell^i\parallel m}(\mathsf S_{\ell^i}
 -\mathsf S_{\ell^{i-1}}) F\right](1).
\]
It is a signed sum of $2^{1+\omega(m)}=2^{\omega(s)}$ values of
$F$. For $F=\one_{\{1\}}$, at most one term is nonzero, since
an argument equal to one forces the lower power in every
difference. Summing the absolute bounds proves \eqref{eq:crossing}.

For instance take $U=5$, $V=6$ and $n=360=2^3 3^2 5$. For
$s=15$ we have $m=5$, $p=3$, $h=1$, $k=2$ and $n_{<p}=8$.
The eight terms reduce to
\[
 \sum_{i=1}^2\sum_{d\mid8} b_F(5\cdot3^i d)
   =F(360)-F(72)-F(40)+F(8).
\]
The two differences are $\mathsf S_5-\mathsf S_1$ and
$\mathsf S_9-\mathsf S_1$, followed by translation by $8$.

\step{3}{Check the two possible sizes of a crossing}
Any crossing has at least two prime factors with multiplicity
since a single prime is at most $U<V$. With exactly two,
$\omega(s)\le2$ and $s\le U^2<b_E(\mathcal L_x/\mathcal H_x)^{1/2}$.
With at least three, the product before the last prime $p$
contains at least two factors, each at least $p$. It follows
that $p^2\le s/p\le V$, so
\[
 s\le V^{3/2}=\mathcal L_x^{9/20}
       \le \mathcal L_x^{1/2}/\mathcal H_x
\]
for large $x$. These are precisely the two situations covered by
Proposition~\ref{prop:cartlift}. The event that $s$ is a crossing
for $D_U$ implies divisibility of the trace by $s^2$.
Its probability is $O_E(s^{-2})$ on primes by \eqref{eq:cartlift}
and $M_*(x)\sim\pi(x)$, and on the Haar space by
Lemma~\ref{lem:density}. All other $s$ have crossing probability
zero.

Since $2^{\omega(s)}\le\tau(s)$, Step~1 gives
$\sum_{s\le t}2^{j\omega(s)}\le t(1+\log t)^j$ for $t\ge1$.
The expected loss in \eqref{eq:crossing} on either space is
therefore at most a constant depending on $E$ times
\[
 \sum_{s>V}\frac{2^{j\omega(s)}}{s^2}
 \ll\sum_{i\ge0}\frac{2^{-i}(1+\log V+i)^j}{V}
 \ll\frac{(1+\log V)^j}{V}.
\]
We split at $2^iV$ and used $\sum_{i\ge0}(1+i)2^{-i}<\infty$.
Together with Step~1, taking all indicator functions gives
$d_{\rm TV}(\mathbb P_{x,U},\rho_{E,U})\ll_E
\mathcal H_x\mathcal L_x^{-3/10}$ because
$\mathcal H_x^2\mathcal L_x^{-7/10}=
o(\mathcal H_x\mathcal L_x^{-3/10})$.

\step{4}{Raise the prime cutoff to $y$}
The probability on primes that the two truncations differ is at most
\[
 \sum_{U<\ell\le y}\frac{\Pi_{\ell^2}(x)}{M_*(x)}
 \ll_E\sum_{\ell>U}\frac1{\ell^2-1}
 \ll \sum_{i\ge0}\frac{\pi(2^{i+1}U)}{(2^iU)^2}
 \ll\frac{1}{U\log U}
\]
by Proposition~\ref{prop:cart} and the prime number theorem.
The Haar probability satisfies the same bound by
Lemma~\ref{lem:density}. The coupling inequality in the proof of
Theorem~\ref{thm:D} bounds each change of law by the corresponding
probability. Since $\log U\sim\mathcal H_x/4$, this costs
$O_E(\mathcal L_x^{-1/4}\mathcal H_x^{-3/4})$.
The error from Step~3 is smaller because
$\mathcal H_x^{7/4}\mathcal L_x^{-1/20}\to0$.
The triangle inequality gives \eqref{eq:growing}, including
the bound at the singleton $\{1\}$.
\end{proof}

We keep the upper cutoff variable so that the estimates of
\sref{sec:witness} and Appendix~\ref{sec:cofactores6} can be used directly.
For any real $Z\ge y$ put
\[
 \mathscr W_x(Z)=\{p:\ell^2\mid a_p\text{ for some prime }y<\ell\le Z\},
 \qquad \mathscr T_x=\bigcup_{Z\ge y}\mathscr W_x(Z)
\]
on the prime space. Then $\mathscr W_x(Y_+(x))=\mathscr W_x$.
For $z\ge 2$ we also write $\mathscr A(z)$ for $\{D_z=1\}$ on
either space, so $\mathscr A(y)=\mathscr A_x$ on the prime space.
Write $\epsilon_x^-=\mathcal L_x^{-1/4}\mathcal H_x^{-3/4}$.

\phantomsection\label{pf:E}
\begin{proof}[Proof of Theorem~\ref{thm:E}]
\step{1}{Bound the two discarded tails}
Each prime in $\mathscr T_x\setminus\mathscr W_x(Z)$ contributes
at least one term to $T_E(x,Z)$. Thus, even after intersection
with any event $\mathscr B$ on the same space,
\begin{equation}\label{eq:cutreplace}
 0\le\Pr_x^*(\mathscr B\cap\mathscr T_x)
    -\Pr_x^*(\mathscr B\cap\mathscr W_x(Z))
 \le\frac{T_E(x,Z)}{M_*(x)} .
\end{equation}
For the Haar law, the probability of a square with prime root
larger than $y$ is at most $\sum_{\ell>y}\nu(\ell^2)\ll_E1/y$
by Lemma~\ref{lem:density}. This is $o_E(\epsilon_x^-)$ since
$\mathcal L_x^{1/4}\mathcal H_x^{3/4}/y=
c_E^{-1}\mathcal L_x^{-1/4}\mathcal H_x^{5/4}\to0$.

\step{2}{Compute the truncation distance}
The coupling inequality gives
$d_{\rm TV}(\mathbb P_x,\mathbb P_{x,y})\le\Pr_x^*(\mathscr T_x)$.
Equality holds by testing the set of positive integers with a
prime factor exceeding $y$. The truncated law assigns it mass
zero, and the full law assigns it mass $\Pr_x^*(\mathscr T_x)$.
The triangle inequality in both directions therefore gives
\[
 \big|d_{\rm TV}(\mathbb P_x,\rho_E)-\Pr_x^*(\mathscr T_x)\big|
 \le d_{\rm TV}(\mathbb P_{x,y},\rho_{E,y})
       +d_{\rm TV}(\rho_{E,y},\rho_E)\ll_E \epsilon_x^-.
\]
By Lemma~\ref{lem:growing} the first distance on the right
is $O_E(\epsilon_x^-)$. The second is at most the Haar probability
from Step~1 by the same coupling.

\step{3}{Identify the squarefree discrepancy}
The event $\mathscr A_x$ is $D_y(a_p)=1$. Its probability is
$\rho_{E,y}(1)+O_E(\epsilon_x^-)=\delta_E+O_E(\epsilon_x^-)$ by
Lemma~\ref{lem:growing} and Step~1. Exactly the primes in
$\mathscr A_x\cap\mathscr T_x$ pass these local tests and have
a nonsquarefree trace. Thus
\[
 \frac{\sfcount(x)}{M_*(x)}=
 \Pr_x^*(\mathscr A_x)-\Pr_x^*(\mathscr A_x\cap\mathscr T_x).
\]
The normalization $M_*(x)/\pi(x)=1+O_E(\mathcal H_x/\mathcal L_x)$
changes the left side by $o_E(\epsilon_x^-)$.
Consequently \eqref{eq:cutreplace}, first on the whole space
and then on $\mathscr A_x$, gives both comparisons
\eqref{eq:windowtv} and \eqref{eq:windowsf} with $\mathscr W_x(Z)$
and uniform error
\begin{equation}\label{eq:windowerror}
 O_E\left(\epsilon_x^-+\frac{T_E(x,Z)}{M_*(x)}\right)
 \qquad (Z\ge y).
\end{equation}
At $Z=Y_+(x)$, \eqref{eq:logtail} bounds the second term by
$O_E(\mathcal H_x^2\mathcal L_x^{-1/2+2a})$, as required.
Since $e_x\to0$ and $\delta_E>0$, the two equivalences follow.
\end{proof}

\medskip\noindent\textit{A disjoint form of the remaining count.}
For each prime $\ell$ let $R_\ell(x)$ count good $p\le x$ with
$a_p\ne0$, $\ell^2\mid a_p$, and $q^2\nmid a_p$ for every prime
$q<\ell$. Thus $\ell$ is the least prime whose square divides the
trace. The numerator of the remaining probability for
squarefreeness is exactly
\[
 M_*(x)\Pr_x^*(\mathscr A_x\cap\mathscr W_x)
      =\sum_{Y_-(x)<\ell\le Y_+(x)}R_\ell(x).
\]
Indeed each prime counted on the left has a unique least such
$\ell$, necessarily in the interval. Conversely, that least
prime witnesses both conditions. Hence it would suffice to prove
that this disjoint sum is $o(\pi(x))$. The endpoint estimates
do not give this. At a fixed root $\ell$, writing
$a_p=c\ell^2$ permits up to $4\sqrt x/\ell^2$ signed cofactors.
Summation of \eqref{eq:log} alone therefore gives only
\[
 R_\ell(x)\ll_E \pi(x)\frac{\sqrt x\,\mathcal H_x^2}
                                      {\ell^2\sqrt{\mathcal L_x}}.
\]
For $\ell$ of order $x^{1/8}$ the factor multiplying $\pi(x)$
grows without bound. At the same time this scale exceeds the
admissible range of \eqref{eq:cart}. A bound at fixed levels
cannot be substituted at this moving scale.

Proposition~\ref{prop:obstruction} makes this limitation precise for
integer sequences indexed by primes. A sequence can satisfy the two
endpoint estimates while almost every term has a prime square divisor in
the intervening interval. For Frobenius traces we can shorten the interval
further by using the splitting type at a prime dividing the cofactor.

\section{A smaller upper endpoint from split trace divisors}\label{sec:witness}
Write $L=\log x$ and $H=\log L$. The upper cutoff
$x^{1/4}L^{-a}$ of Theorem~\ref{thm:E} can be decreased to
\[
 Z_b^\ast(x)=x^{1/4}L^{-1/4}\exp(-b),\qquad 0\le b\le H/100.
\]
Proposition~\ref{prop:witness} bounds the tail there by
$O_E\big(\pi(x)\sqrt{(\log H+b)/H}\big)$, which is $o(\pi(x))$
for $b=o(H)$. The saving comes from the splitting sign at a
prime dividing the cofactor. We first control a prescribed
collection of such signs, then count the traces for which at
least one split prime occurs to the first power. This preserves
the multiplicity of every square divisor.

\subsection{Cofactors with prescribed splitting types}\label{sec:weighted}

The estimate in \eqref{eq:log} treats every cofactor alike.
If a prime $\ell$ divides $c$, then $\ell\mid a_p$ whenever
$a_p=cd^2$. At such a prime we can exploit the splitting type of
the characteristic polynomial. In the nonsplit case the index
of the inducing subgroup is of order $\ell^2$. Its square root
would cancel a saving of order $1/\ell$. We therefore keep the
factor $1/2$ in the local average. A possible exceptional zero
creates a sign problem. To resolve it, we enlarge a single point
of a product group to a subgroup of order two. We pay a factor
of two only once, independently of the number of coordinates.

For an odd prime $\ell$ define
\[
 r_+(\ell)=\frac{\sqrt{\ell+1}}{2(\ell-1)},\qquad
 r_-(\ell)=\frac{\sqrt{\ell(\ell-1)}}{2(\ell+1)},\qquad
 r(\ell)=r_+(\ell)+r_-(\ell).
\]
Let $t_+,t_-\in\N$ and let $t=t_+t_-$ be squarefree with every prime factor outside $S$
and at least five. For $t\mid c\ne0$, let $N_c(x;t_+,t_-)$
count the primes in $N_c(x)$ with $p\nmid t$ for which the
polynomial $T^2+p$ splits over $\F_\ell$ at every $\ell\mid t_+$
and is irreducible there at every $\ell\mid t_-$.
Indeed the polynomial in \eqref{eq:frob} reduces to this one at
$\ell\mid t$, and its two roots are distinct in the algebraic
closure since $p\ne\ell$ and $\ell$ is odd.

\begin{proposition}[The two splitting types]\label{prop:branch}
With $t=t_+t_-$ as above, suppose $t\mid c\ne0$ and
$t\le\mathcal L_x^{1/4}$. Uniformly in $t_+,t_-$ and $c$,
\begin{equation}\label{eq:branch}
 N_c(x;t_+,t_-)
 \ll_E \pi(x)\frac{\mathcal H_x^2}{\sqrt{\mathcal L_x}}
    \prod_{\ell\mid t_+} r_+(\ell)
    \prod_{\ell\mid t_-} r_-(\ell).
\end{equation}
In particular,
\begin{equation}\label{eq:btotal}
 N_c(x)\ll_E\pi(x)\frac{\mathcal H_x^2}{\sqrt{\mathcal L_x}}
                         \prod_{\ell\mid t} r(\ell).
\end{equation}
\end{proposition}
\begin{proof}
\step{1}{Choose the split test}
For each $\ell\mid t$ we specify a subgroup $H_\ell$ of
$G_\ell$, a surjection $\tau_\ell:H_\ell\to \mathfrak A_\ell$ onto an
abelian group and a nonnegative test $k_\ell$ on $\mathfrak A_\ell$.
Write $e_\ell=[G_\ell:H_\ell]$ and
$\eta_\ell=|\mathfrak A_\ell|^{-1}\sum_{a\in \mathfrak A_\ell}k_\ell(a)$.
Use the induced function
\[
 U_\ell(g)=
 \sum_{\substack{zH_\ell\in G_\ell/H_\ell\\gzH_\ell=zH_\ell}}
       k_\ell\big(\tau_\ell(z^{-1}gz)\big).
\]
The expression is well defined because $\mathfrak A_\ell$ is abelian.
For $\ell\mid t_+$ take the upper triangular group,
$\mathfrak A_\ell=\F_\ell^\times$ and the ratio of the two diagonal
entries as $\tau_\ell$. Put
$\iota_\ell=-1$ and $k_\ell(a)=\tfrac12\one_{a=\iota_\ell}$.
Then
\[
 e_\ell=\ell+1,\qquad \eta_\ell=1/(2(\ell-1)).
\]
A split trace-zero matrix fixes its two eigenlines, with ratio
$-1$ for each ordering. Hence $U_\ell(g)=1$ there.

\step{2}{Choose the nonsplit test}
For $\ell\mid t_-$ identify the two-dimensional vector space
with $\F_{\ell^2}$ and take the multiplication subgroup
$H_\ell=\F_{\ell^2}^\times$, embedded in $G_\ell$ by this action.
Use $\mathfrak A_\ell=\F_{\ell^2}^\times/\F_\ell^\times$ and its quotient
map $\tau_\ell$. This cyclic group of order $\ell+1$ has a unique
element $\iota_\ell$ of order two. Put
$k_\ell(a)=\tfrac12\one_{a=\iota_\ell}$. We get
\[
 e_\ell=\ell(\ell-1),\qquad \eta_\ell=1/(2(\ell+1)).
\]
In fact $|G_\ell|=(\ell^2-1)(\ell^2-\ell)$ by counting bases.
A nonsplit trace-zero matrix $g$ acts as multiplication by a
root $v$ of its characteristic polynomial after identifying the
space with the field generated by $g$. Both $v$ and $v^\ell=-v$
represent $\iota_\ell$ since $v^2\in\F_\ell^\times$ and
$v\notin\F_\ell$. These are precisely the two elements of
$H_\ell$ conjugate to $g$, since they have its irreducible
characteristic polynomial and any other conjugate in this
subgroup would give another root. The centralizer has size
$\ell^2-1$, as the invertible maps commuting with $g$ are
exactly the invertible linear maps over $\F_\ell[g]$ on its
one-dimensional space. Thus the number of fixed cosets is
$2(\ell^2-1)/|H_\ell|=2$ and $U_\ell(g)=1$ there.

In both cases $\iota_\ell$ is an involution. The normalized
coefficient at a local character $\alpha$ is
$\overline{\alpha(\iota_\ell)}/(2|\mathfrak A_\ell|)$, which may
be negative even for a real character. We correct the sign only
after combining the coordinates.

\step{3}{Assemble the base extension}
Write $H_\circ=\prod_{\ell\mid t}H_\ell$,
$N_\circ=\prod_{\ell\mid t}\ker\tau_\ell$ and
$\mathfrak A_\circ=\prod_{\ell\mid t}\mathfrak A_\ell$. Regard the first two as
subgroups of $\Gamma_t=\prod_{\ell\mid t}G_\ell$ using
\eqref{eq:indep}. Put
\[
 K_\circ=L_t^{H_\circ},\qquad J_\circ=L_t^{N_\circ},\qquad
 e=\prod_{\ell\mid t}e_\ell,\qquad \eta=\prod_{\ell\mid t}\eta_\ell.
\]
Thus $n_{K_\circ}=e$, $\Gal(J_\circ/K_\circ)=\mathfrak A_\circ$ up to
canonical isomorphism, and $J_\circ\subseteq P_t$ since every
scalar lies in $N_\circ$. Let $\iota=(\iota_\ell)_{\ell\mid t}$,
$D_\circ=\langle\iota\rangle\le\mathfrak A_\circ$, and
$\epsilon_t=|D_\circ|$. Thus $\epsilon_t=2$ for $t>1$ and
$\epsilon_1=1$. Use the joint test
\[
 k_\circ(a)=2^{-\omega(t)}\one_{a\in D_\circ}
 \qquad(a\in\mathfrak A_\circ)
\]
and let $U_\circ$ be its induction from $H_\circ$ to $\Gamma_t$
through the product of the $\tau_\ell$, as in Step~1.
Since $k_\circ$ majorizes the product of the $k_\ell$, the
Cartesian description of fixed cosets gives
$U_\circ\ge\prod_{\ell\mid t}U_\ell$. In particular $U_\circ$
is nonnegative and at least one on the prescribed splitting type
with trace zero. The empty products at $t=1$ give the trivial
group, the field $\Q$ and the constant function one.

For a character $\alpha$ on $\mathfrak A_\circ$, orthogonality
on $D_\circ$ gives
\[
 \widehat k_\circ(\alpha)=
 \frac{2^{-\omega(t)}}{|\mathfrak A_\circ|}
 \sum_{a\in D_\circ}\overline{\alpha(a)}
 =\epsilon_t\eta\,\one_{\alpha|_{D_\circ}=1}.
\]
Here $\eta=2^{-\omega(t)}/|\mathfrak A_\circ|$ by definition.
All coefficients are nonnegative, and the sum of their absolute
values is $k_\circ(1)=2^{-\omega(t)}\le1$ by Fourier inversion.
The mean is $\epsilon_t\eta\le2\eta$. Enlarging each local
support separately would have multiplied the mean by
$2^{\omega(t)}$. We shall use
\[
 e\le t^2,\qquad \eta\ge t^{-2},\qquad
 \eta\sqrt e=\prod_{\ell\mid t_+}r_+(\ell)
             \prod_{\ell\mid t_-}r_-(\ell).
\]
The lower bound follows from $2(\ell+1)\le\ell^2$ at all the
primes in question.

\step{4}{Check the uniform analytic range}
For this proof set
\[
 Y=c_{\rm wt}\frac{\sqrt{\mathcal L_x/e}}{\mathcal H_x},\qquad
 T_0=\mathcal L_x^4,\qquad
 \delta_x=30\mathcal H_x/\mathcal L_x ,
\]
where $0<c_{\rm wt}\le1$ is a sufficiently small constant
depending only on $E$. Take $\mathscr Q$ to be the primes
in $(Y,2Y]$ outside $S$, at least five and prime to $t$,
and put $j=|\mathscr Q|$. Since $e\le t^2\le\mathcal L_x^{1/2}$,
\[
 c_{\rm wt}\mathcal L_x^{1/4}/\mathcal H_x
 \le Y\le\sqrt{\mathcal L_x},\qquad j\asymp Y/\log Y .
\]
Indeed $Y$ tends uniformly to infinity, and at most
$O_E(1+\log t)=O_E(\mathcal H_x)$ primes are removed. This is
$o(Y/\log Y)$ even at the lower endpoint.

For $Q\subseteq\mathscr Q$, $|Q|\le2$, take $K_Q,J_Q$ as in
\sref{sec:logtail}, using $m=1$ for these auxiliary fields.
Let $K'_Q=K_\circ K_Q$, $J'_Q=J_\circ J_Q$ be composita.
By \eqref{eq:indep} the Galois group at the joint level
$t\prod_{q\in Q}q$ is a direct product. Taking fixed fields of
the two product subgroups therefore gives
\[
 n_{K'_Q}=e\prod_{q\in Q}(q+1),\qquad
 \Gal(J'_Q/K'_Q)\simeq \mathfrak A_\circ\times\Gal(J_Q/K_Q).
\]
Indeed an intersection of subgroups acting separately in the two
coordinates fixes the compositum. This also identifies the empty
case with $J_\circ/K_\circ$.

Apply the argument of Lemma~\ref{lem:logregion} to all these
abelian extensions and also to the trivial extension of every
field $F K^{\rm pair}_q$, where $q\in\mathscr Q$,
$K_\circ\subseteq F\subseteq J_\circ$ and $[F:K_\circ]\le2$.
Their base degrees are at most $18 eY^2$, since
$[F K^{\rm pair}_q:\Q]\le 2e q(q+1)$ and $q\le 2Y$.
All upper fields lie
in division fields of level at most $4tY^2$, whose logarithm
is $O(\mathcal H_x)$. Thus by \eqref{eq:cond} and
Lemma~\ref{lem:rd}, the bound for the logarithm of the
conductor parameter including height in Step~1 there is
\[
 C_E' eY^2\mathcal H_x=C_E' c_{\rm wt}^2
                   \mathcal L_x/\mathcal H_x
\]
for a fixed $C_E'>0$ independent of the branch. Take
$30 C_E' c_{\rm wt}^2$ at most the constant in
\cite[Theorem~3.1]{TZ19}. This proves the same uniqueness,
simplicity and reality statement in the rectangle of that
lemma. Since $\log Q_\chi+n_K\ll_E\mathcal L_x$ for each
extension $J/K$ here, the two zero tails of Step~3 there
contribute $O_E(X\mathcal L_x^{-11})$. The residue at zero and
the vertical integral are $O_E(X\mathcal L_x^{-6})$ throughout
$\sqrt x\le X\le x$. We may therefore use the displayed
prime sum of Lemma~\ref{lem:logregion} with that same error.

\step{5}{Exclude a zero from the base}
We first show that $\zeta_{P_t}$ has no real zero in
$(1-\delta_x,1)$. For $t=1$ use the alternating series for
$\zeta_\Q$ as in Lemma~\ref{lem:logsingle}. Otherwise the degree
of $P_t$ is at most $t^3$ and its logarithmic root discriminant
is $O_E(\log(2t))$. The logarithm of the parameter at height
zero for $P_t/P_t$ in \cite[Theorem~3.1]{TZ19} is therefore
\[
 O_E(t^3\log(2t))=O_E(\mathcal L_x^{3/4}\mathcal H_x)
                  =o(\mathcal L_x/\mathcal H_x).
\]
A real zero $\alpha_0$ in this interval would be simple. The
argument of Lemma~\ref{lem:descent4}, Step~5, now applies to
the normal field $P_t$. In detail, \cite[Theorem~1]{Heil}
places the zero in the compositum of its quadratic subfields.
Abelian factorization and the absence of rational real zeros
in the interval give a quadratic primitive Dirichlet character
of conductor $f\ll_E t$ vanishing at $\alpha_0$, since ramification
is confined to the primes of bad reduction and those dividing
$t$. The class number and derivative bounds in that step imply
$1-\alpha_0\gg_E t^{-3/2}\ge\mathcal L_x^{-3/8}$, contradicting
$1-\alpha_0<30\mathcal H_x/\mathcal L_x$ for large $x$.
By Aramata--Brauer \cite{Brauer}, every subfield of $P_t$ is also free of
such a zero, in particular $J_\circ$ and each $F$ in Step~4.

\step{6}{Exclude a base character on one auxiliary line}
Suppose an exceptional zero of $J'_{\{q\}}/K'_{\{q\}}$ belongs
to $\alpha\otimes1$ with $\alpha$ real on $\mathfrak A_\circ$. Put
$F=J_\circ^{\ker\alpha}$. Its degree over $K_\circ$ is at most
two. The field fixed by the kernel of $\alpha\otimes1$ is
$F K_{\{q\}}$ by the direct product in Step~4.
Abelian factorization would give a zero of $\zeta_{F K_{\{q\}}}$
there, also when $\alpha$ is trivial.

The extension $F L_q/F$ is Galois with group $G_q$ by
\eqref{eq:indep}, since $F\subseteq L_t$. Apply the three
permutation actions of Lemma~\ref{lem:logsingle} over this base.
For every unramified prime ideal of $F$ the cycle counts for its
Frobenius are the same as in that proof. Multiplying the
resulting Euler factors and continuing gives
\[
 \zeta_{F K^{\rm pair}_q}\zeta_F^2
       =\zeta_{F K^{\rm nr}_q}\zeta_{F K_{\{q\}}}^{\,2}
\]
with the finitely many Euler factors at ramified prime ideals
of $F$ suppressed on both sides. The removed factors are
nonzero and finite in the interval under consideration. By
Step~5 the factor $\zeta_F$ does not vanish there, so
$\zeta_{F K^{\rm pair}_q}$ would have a zero of order at
least two. This contradicts Step~4. In particular the factor in
the base degree for this argument is at most $2e$, independently
of the number of characters of $\mathfrak A_\circ$.

\step{7}{Keep the sign at two auxiliary primes}
Choose $u$ as in Step~1 of the proof of Proposition~\ref{prop:log}
for the new set $\mathscr Q$. For distinct $q,r\in\mathscr Q$
and $Q\subseteq\{q,r\}$ put
\[
 \mathcal S'_Q(X)=
 \sum_{\substack{p\in\primes\\p\nmid tqr}}
 w_X(p) U_\circ(g_{t,p})\prod_{v\in Q}B_{v,u}(g_{v,p}),
 \qquad b_Q=\prod_{v\in Q}b_v^* .
\]
The main term of this sum is $\epsilon_t\eta b_Q XI_w$.
Indeed the product of fixed-coset sums is the induced sum for
the product test $k_\circ\prod_{v\in Q}h_{v,u}$ in the extension
$J'_Q/K'_Q$, by Lemma~\ref{lem:ind}. Its Fourier coefficients
are the products of the separate coefficients, as in
Proposition~\ref{prop:mixed}, Step~6. The trivial coefficient
is $\epsilon_t\eta b_Q$ and the sum of absolute values is
$\le\prod_{v\in Q}\sqrt{v-3}\ll Y$ by Step~3 and
Lemma~\ref{lem:fourier}. By \eqref{eq:discard} and Step~4 the
total error apart from the exceptional term is
\[
 \ll_E XY\mathcal L_x^{-6}
       + eY^3(\sqrt X+1+\log t)\log(2X)
 \ll_E X\mathcal L_x^{-4}
 \ll_E \eta X/Y .
\]
For the last two inequalities use $eY^2\le\mathcal L_x$,
$Y\le\sqrt{\mathcal L_x}$, $X\ge\sqrt x$ and
$\eta\ge t^{-2}\ge\mathcal L_x^{-1/2}$.

The exceptional term is minus its Fourier coefficient times a
positive real number $X^{\alpha_0}\widehat w(\alpha_0)\ll_w X$,
where $\alpha_0$ denotes the zero. Each real character
nontrivial in some auxiliary component has coefficient of
modulus at most $2\eta/Y$ up to an absolute factor, by Step~1
of Lemma~\ref{lem:logmoment} and Step~3 above. When all auxiliary
components are trivial, Steps~5 and~6 exclude the zero for
$|Q|\le1$. For $|Q|=2$ the coefficient is then nonnegative by
Step~3, so the exceptional term may be discarded in an upper
bound. We have obtained
\[
 \mathcal S'_Q(X)=\epsilon_t\eta b_Q XI_w+O_E(\eta X/Y)
       \quad (|Q|\le1),\qquad
 \mathcal S'_{\{q,r\}}(X)\le\epsilon_t\eta b_q^*b_r^* XI_w+O_E(\eta X/Y).
\]
Expanding the centered product with coefficients
$b_q^*b_r^*,-b_r^*,-b_q^*,1$ for $Q=\varnothing,\{q\},\{r\},\{q,r\}$
cancels the main terms and gives
\[
 \sum_{\substack{p\in\primes\\p\nmid t}}w_X(p)
 U_\circ(g_{t,p})V^{\rm pr}_{q,u}(p)V^{\rm pr}_{r,u}(p)
 \le C_E''\eta X/Y .
\]
For large $x$ the weight is zero at $p=q,r$ since $2Y<X/3$,
so the common exclusions cause no change.

\step{8}{Sum the square and then the splitting types}
On the target primes above $\sqrt x$, Steps~1 and~2 give
$U_\circ(g_{t,p})\ge1$, and every $V^{\rm pr}_{q,u}(p)$ is
at least $1/4$ by the choice of $u$. Thus the majorant of
Proposition~\ref{prop:log}, Step~2, applies with the additional
nonnegative multiplier $U_\circ$. Each diagonal term is at most
$4\mathcal S'_\varnothing(X)\ll_E \eta X$ by \eqref{eq:two}.
There are at least two auxiliary primes for large $x$, so we
can use any distinct pair for this empty-set bound. Each
off-diagonal term is at most $C_E''\eta X/Y$. Summing over
$X=x/2^i>\sqrt x$ gives
\[
 N_c(x;t_+,t_-)
 \ll_E\sqrt x+\frac{x}{\log x}\eta\left(\frac1j+\frac1Y\right)
 \ll_E \pi(x)\eta\sqrt e\,
               \frac{\mathcal H_x^2}{\sqrt{\mathcal L_x}} .
\]
Here $\log Y\ll\mathcal H_x$ and the $\sqrt x$ term is
absorbed using $\eta\ge\mathcal L_x^{-1/2}$. This proves
\eqref{eq:branch}. In fact $p\mid t$ is impossible for a prime
counted by $N_c(x)$, since it would give $p\mid a_p$ and
$0<|a_p|<2\sqrt p<p$ for $p\ge5$. Each prime counted by $N_c(x)$
therefore occurs in exactly one of the $2^{\omega(t)}$ choices
of $(t_+,t_-)$. Summing \eqref{eq:branch} over them gives
\eqref{eq:btotal} by the distributive law.
\end{proof}

For the upper endpoint we apply \eqref{eq:branch} with one split
prime $m\mid c$. Its factor $r_+(m)\ll m^{-1/2}$ makes the sum
over possible witnesses converge with a saving. Averaging over both
splitting types gives a separate refinement for short ranges of $c$ in
Corollary~\ref{cor:wmean}.

\subsection{Split prime witnesses}

At $b=0$ the endpoint $Z_b^\ast(x)$ is already smaller than
the thresholds in \eqref{eq:logtail}. To reach this scale we
look for a prime divisor of the trace with a prescribed splitting
type. All estimates in this section are unconditional.

For a prime $m\ge5$ outside $S$, define on $G_m$ the indicator
\[
 I_m(g)=\one_{\tr g=0}\one_{\lambda_m(-\det g)=1}.
\]
Say that $m$ is a witness for a good prime $p\ne m$ if
$I_m(g_{m,p})=1$, or equivalently if $m\mid a_p$ and $-p$ is a
nonzero square modulo $m$. Throughout this section, a witness is
a prime. Its mean in the finite group is
\begin{equation}\label{eq:witmean}
 \beta_m^{\rm sp}:=\av{I_m}_{G_m}=\frac{1}{2(m-1)}.
\end{equation}
Indeed a trace-zero matrix has two distinct eigenvalues over
$\F_m$ precisely when $-\det g$ is a nonzero square. In that
case both stable lines have diagonal ratio $s_{\mathfrak l}/t_{\mathfrak l}=-1$,
using the scalars of \sref{sec:mixed} for a line $\mathfrak l$.
Conversely the ratio $-1$ at even one stable line forces trace
zero with distinct split eigenvalues. Thus $I_m$ is the sum over
stable lines of $\frac12\one_{s_{\mathfrak l}/t_{\mathfrak l}=-1}$. At each line,
the stabilizer has index $m+1$, and within it the diagonal ratio
is uniform on $\F_m^\times$ by surjectivity. Summing over the
$m+1$ lines proves \eqref{eq:witmean}.

The advantage of this restriction is that a single line suffices
for an extra test at $m$. A base degree of order $m$ in a
two-prime moment will allow a cofactor estimate saving a factor
$\sqrt m$. For the choice of $M$ in the last step of Proposition~\ref{prop:witness}, almost all good primes up to $x$ admit such a divisor when $b=o(H)$. We shall
control the exceptions even after counting all square divisors.

\subsection{Small levels and the absence of witnesses}

\begin{lemma}\label{lem:witcheb}
For all sufficiently large $x$ and integers $1\le n\le L^{11/50}$,
$\zeta_{L_n}$ has no real zero in $(1-30H/L,1)$. Uniformly
for any conjugacy-invariant set $\mathscr D\subseteq\Gamma_n$,
\begin{equation}\label{eq:witcheb}
 \#\{p\in\primes:\sqrt x<p\le x,\ g_{n,p}\in\mathscr D\}
 =\pi(x)\left(\frac{|\mathscr D|}{|\Gamma_n|}+O_E(L^{-10})\right).
\end{equation}
\end{lemma}
\begin{proof}
\step{1}{Exclude a real zero close to one}
Write $F=L_n$. Its degree is at most $n^4\le L^{22/25}$, and
Lemma~\ref{lem:rd} gives
\[
 \log(\Delta_F n_F^{n_F}3^{n_F})\ll_E L^{22/25}H.
\]
Since $L^{22/25}H^2=o(L)$,
\cite[Theorem~3.1]{TZ19} for $F/F$ would make a real zero
$\alpha$ in the stated interval simple. The extension $F/\Q$
is Galois. As in Step~5 of Lemma~\ref{lem:descent4}, Heilbronn's
theorem \cite[Theorem~1]{Heil} and abelian factorization would
give a nontrivial primitive quadratic character with that zero.
The rational zeta function has no real zero there. Only the
bad primes of $E$ and the divisors of $n$ can ramify in $F$.
Thus the quadratic conductor $f$ satisfies $f\ll_E n$, using
the squarefreeness of its odd part and the bound eight for its
dyadic part. The class number and derivative bounds in that
same step now imply
\[
 1-\alpha\gg f^{-3/2}\gg_E L^{-33/100},
\]
contradicting $1-\alpha<30H/L$ for sufficiently large $x$.

\step{2}{Count the classes}
For $F=\Q$ the result follows by counting rational primes.
Otherwise apply \cite[Theorem~1.1]{TZ19} directly to $F/\Q$
and each conjugacy class. This version uses the degree and
discriminant of $F$ and the possible exceptional real zero
of $\zeta_F$. The size condition follows
from Step~1. The two exponential errors there are bounded by
\[
 \exp(-c_1 L^{3/25}/H)+\exp(-c_2 L^{3/50})\ll_E L^{-12}
\]
for positive constants $c_1,c_2$ depending at most on $E$.
A possible exceptional term is bounded by
$\Li(x^{1-30H/L})\ll L^{-30}\Li(x)$ by Step~1 and monotonicity.
All these errors carry the density of each class. Summing over
the classes of $\mathscr D$ thus costs at most
$O_E(L^{-12}\Li(x))$. Remove primes up to $\sqrt x$ and
the bad primes at cost $O_E(\sqrt x+1)$. For large $x$ every
prime divisor of $n$ was already removed. Replacing $\Li(x)$
by $\pi(x)$ with the classical prime number theorem gives
\eqref{eq:witcheb}.
\end{proof}

For a real number $M$ with $H^6\le M\le L^{1/20}$ let
\[
 \mathscr M=\{m\text{ prime}: M<m\le L^{1/20},\ m\notin S\}.
\]
The dependence on $x,M$ is suppressed. Take $x$ large enough
that $M>\max(S\cup\{5\})$.

\begin{lemma}\label{lem:witnone}
Uniformly for $1\le v\le H$ integral and all such $M$,
\begin{align}
 &\#\{p\in\primes:\sqrt x<p\le x,\ v^2\mid a_p,\
                    I_m(g_{m,p})=0\ \text{for all }m\in\mathscr M\}
 \notag\\
 &\hspace{28mm}\ll_E
       \pi(x)\left(\frac1{v^2}\sqrt{\frac{\log M}{H}}+L^{-8}\right).
       \label{eq:witnone}
\end{align}
\end{lemma}
\begin{proof}
\step{1}{Form an orthogonal family of tests}
Put $R_0=L^{1/10}$ and let $\mathscr D_0$ be the set of squarefree
$d\le R_0$ with all prime factors in $\mathscr M$, including
$d=1$. For $m\in\mathscr M$ define on $G_m$
\[
 U_m^{\rm sp}(g)=\frac{\beta_m^{\rm sp}-I_m(g)}{1-\beta_m^{\rm sp}},
 \qquad t^{\rm sp}_m=\frac{\beta_m^{\rm sp}}{1-\beta_m^{\rm sp}}
           =\frac1{2m-3}.
\]
Then $U_m^{\rm sp}$ takes the value $t^{\rm sp}_m$ off the event and $-1$ on
it. Its mean is zero by \eqref{eq:witmean} and its second moment
is $(1-\beta_m^{\rm sp})(t^{\rm sp}_m)^2+\beta_m^{\rm sp}=t^{\rm sp}_m$.
For our primes $p$ put
\[
 U_d^{\rm pr}(p)=\prod_{m\mid d} U_m^{\rm sp}(g_{m,p}),\qquad
 t^{\rm sp}_d=\prod_{m\mid d}t^{\rm sp}_m,\qquad
 G_{\rm wt}=\sum_{d\in\mathscr D_0}t^{\rm sp}_d ,
\]
where $m$ in these products runs over primes.
If no witness occurs in $\mathscr M$, the sum
$\sum_{d\in\mathscr D_0}U_d^{\rm pr}(p)$ is $G_{\rm wt}$.

\step{2}{Estimate the second moment with the extra divisibility}
Fix $d,e\in\mathscr D_0$ and put $n=v^2\operatorname{lcm}(d,e)$.
As $H^2L^{1/5}\le L^{11/50}$ for large $x$, this level is
covered by Lemma~\ref{lem:witcheb}. Also $v\le H<M$, so
\eqref{eq:indep} gives a direct product of $\Gamma_{v^2}$ and
the groups $G_m$ for $m\mid de$. The test
$\one_{v^2\mid a_p}U_d^{\rm pr}(p)U_e^{\rm pr}(p)$ has absolute
value at most one and is a real class function at this level.
Formula \eqref{eq:witcheb} applies to it with at most twice the
absolute error there. Indeed for $-1\le t\le1$ integrate
$\one_{t>r}-\one_{t<-r}$ over $0\le r\le1$ to recover $t$.
The finite group average is zero when $d\ne e$, since a prime
in just one product contributes the mean zero. When $d=e$
the average is $\nu(v^2)t^{\rm sp}_d$ by \eqref{eq:frob} and Step~1.
On summing over the ordered pairs we obtain
\[
 \sum_{\substack{p\in\primes,\ \sqrt x<p\le x\\v^2\mid a_p}}
       \left(\sum_{d\in\mathscr D_0}U_d^{\rm pr}(p)\right)^2
 =\pi(x)\left(\nu(v^2)G_{\rm wt}+O_E(R_0^2 L^{-10})\right).
\]
Divide by $G_{\rm wt}^2$. Since $G_{\rm wt}\ge1$ and
$\nu(v^2)\ll_E v^{-2}$ by Lemma~\ref{lem:density}, it remains to
prove $G_{\rm wt}\gg\sqrt{H/\log M}$.

\step{3}{Keep a fixed fraction of the Euler product}
Extend $t^{\rm sp}_d$ by the same product to all squarefree products of
members of $\mathscr M$ without the size restriction. Their
total weight is $G_\infty=\prod_{m\in\mathscr M}(1+t^{\rm sp}_m)$.
Using $\log(1+t^{\rm sp}_m)=1/(2m)+O(m^{-2})$ gives
\[
 \log G_\infty=\tfrac12\log\left(\frac{H/20}{\log M}\right)+O(1).
\]
Here we use $\sum_{p\le z}1/p=\log\log z+O(1)$ and below
$\sum_{p\le z}(\log p)/p=\log z+O(1)$, both consequences of
partial summation from the classical prime number theorem with
error $O(z/\log^4 z)$. The mean of $\log d$ with weights
$t^{\rm sp}_d/G_\infty$ is
\[
 \sum_{m\in\mathscr M}\frac{t^{\rm sp}_m\log m}{1+t^{\rm sp}_m}
 =\sum_{m\in\mathscr M}\frac{\log m}{2(m-1)}
 \le H/40+O(1).
\]
Indeed the weight of the products containing $m$ is
$t^{\rm sp}_m/(1+t^{\rm sp}_m)$ after normalization. As $\log R_0=H/10$, at most
half this total weight can lie above $R_0$ for large $x$, by
Markov's inequality. Hence $G_{\rm wt}\ge G_\infty/2$, as required.
\end{proof}

\subsection{Conversion to a tail with all multiplicities}

\begin{proposition}[An endpoint beyond the single-cofactor bound]
\label{prop:witness}
Let $Z\ge1$ and put $B=2\sqrt x/Z^2$.
Uniformly for $1\le B\le L^{3/5}$ and $H^6\le M\le L^{1/20}$,
\begin{equation}\label{eq:wittransfer}
 \frac{T_E(x,Z)}{\pi(x)}
 \ll_E \sqrt{\frac{\log M}{H}}+\frac{B H^2}{\sqrt{L M}}.
\end{equation}
In particular, uniformly for $0\le b\le H/100$,
\begin{equation}\label{eq:witness}
 \frac{T_E(x,Z_b^\ast(x))}{\pi(x)}
 \ll_E \sqrt{\frac{\log H+b}{H}} .
\end{equation}
This tends to zero for every nonnegative $b=b(x)=o(H)$.
\end{proposition}
\begin{proof}
\step{1}{Keep track of the multiplicity at one prime}
Every pair counted by $T_E(x,Z)$ has $a_p=cd^2$ with
$d>Z$ and $1\le|c|< B$ by Hasse's bound. Write
$a_p=c_0D(a_p)^2$ with $c_0$ signed and squarefree. The integer
$c_0$ is determined by $p$. For each such $d$,
\[
 v=D(a_p)/d\in\N,\qquad c=c_0v^2,\qquad
 v\le\sqrt B,\qquad v^2\mid a_p.
\]
Conversely $p,v$ determine at most one $d$.
Consequently any set of exceptional primes can be charged with
its actual multiplicity by summing the extra conditions
$v^2\mid a_p$ for $v\le\sqrt B$. The total contribution from
$p\le\sqrt x$ is at most $\sqrt{xB}$, which is
$o(\pi(x)/H)$ since $B\le L^{3/5}$.

\step{2}{Discard large values of $v$ and witnesses occurring twice}
Since $\sqrt B\le L^{3/10}=o(\sqrt L/H)$, Proposition~\ref{prop:cartlift}
bounds the contribution from $v>H$ by
\[
 \sum_{H<v\le\sqrt B}\Pi_{v^2}(x)
       \ll_E\pi(x)\sum_{v>H}v^{-2}\ll_E\pi(x)/H .
\]
Next consider pairs with $v\le H$ for which some
$m\in\mathscr M$ has $m^2\mid a_p$. Such $m$ is larger than
$v$, hence coprime to $v$. Thus $(vm)^2\mid a_p$.
Since $vm\le HL^{1/20}=o(\sqrt L/H)$, the same proposition bounds
the cost by
\[
 \sum_{v\le H}\sum_{m\in\mathscr M}\Pi_{(vm)^2}(x)
 \ll_E\pi(x)\sum_{v\le H}v^{-2}\sum_{m>M}m^{-2}
 \ll_E\pi(x)/M.
\]
The last sum may run over all integers $m>M$.

\step{3}{Bound the cost of having no witness}
At each remaining $v\le H$ we apply Lemma~\ref{lem:witnone}.
Step~1 bounds the resulting contribution, divided by $\pi(x)$,
by a constant depending only on $E$ times
\[
 \sqrt{\frac{\log M}{H}}\sum_{v\le H}v^{-2}+HL^{-8}
 \ll\sqrt{\frac{\log M}{H}} .
\]
This also absorbs the bounds in Steps~1 and~2 since
$M\ge H^6$.

\step{4}{Force a split prime into the cofactor}
For every remaining pair choose a witness $m\in\mathscr M$.
We have $m\mid a_p$ but $m^2\nmid a_p$ by Step~2.
Therefore $m\nmid d$ and $m\mid c$. Also $p>\sqrt x>m$
and $T^2+p$ splits over $\F_m$ by the definition of a witness.
Since $m\le L^{1/20}<L^{1/4}$ we may take $t_+=m$, $t_-=1$ in
Proposition~\ref{prop:branch}. It gives
\[
 N_c(x;m,1)\ll_E\frac{\pi(x)H^2}{\sqrt L}\,
                      \frac{\sqrt{m+1}}{2(m-1)}
         \ll_E\frac{\pi(x)H^2}{\sqrt{Lm}}.
\]
At a given $m$ there are at most $2B/m$ possible signed
multiples $c$. For each pair $p,c$ the positive root $d$
is unique. Summing over all witnesses may overcount primes
but still bounds every occurrence of every divisor. The
remaining cost is therefore at most
\[
 \sum_{m\in\mathscr M}\ \sum_{\substack{1\le |c|\le B\\m\mid c}}
        N_c(x;m,1)
 \ll_E \frac{\pi(x) B H^2}{\sqrt L}
                         \sum_{m>M}m^{-3/2}
 \ll_E \frac{\pi(x) B H^2}{\sqrt{L M}} .
\]
Combining the four steps proves \eqref{eq:wittransfer}.

\step{5}{Choose the witness range}
For $Z=Z_b^\ast(x)$ the cofactor bound is $B=2\sqrt L\exp(2b)$.
Choose $M=H^6\exp(4b)$. The restrictions of \eqref{eq:wittransfer}
hold uniformly for $0\le b\le H/100$ and sufficiently large
$x$. Indeed $B\le2L^{13/25}\le L^{3/5}$ and
$M\le H^6L^{1/25}\le L^{1/20}$. The second term in
\eqref{eq:wittransfer} equals $2/H$, whereas
$\log M=6\log H+4b$. This proves \eqref{eq:witness}.
\end{proof}

For example $b=H^{2/3}$ eventually lies in the stated range and gives the endpoint
$x^{1/4}L^{-1/4}\exp(-H^{2/3})$ with normalized error
$O_E(H^{-1/6})$. This cutoff is smaller than
$x^{1/4}L^{-1/4}H^{-A}$ for every fixed $A>0$ and all large $x$.
A fixed positive multiple of $H$ in place of $b$ would give
a fixed positive power saving in $L$ at the endpoint, but
\eqref{eq:witness} does not give decay for that choice.

We can now shorten the interval in both comparisons of
Theorem~\ref{thm:E}. For $0\le b\le H/100$ and all large $x$,
the new endpoint satisfies $Z_b^\ast(x)\ge x^{1/4}L^{-13/50}>Y_-(x)$.
Thus \eqref{eq:windowerror} applies with $Z=Z_b^\ast(x)$.
By \eqref{eq:witness} and $M_*(x)\sim\pi(x)$ its error is at most
\[
 O_E\left(L^{-1/4}H^{-3/4}+\sqrt{\frac{\log H+b}{H}}\right)
 =O_E\left(\sqrt{\frac{\log H+b}{H}}\right).
\]
Replacing $\mathscr W_x$ by $\mathscr W_x(Z_b^\ast(x))$ therefore
preserves both criteria when $b=o(H)$. For every fixed $0<a<1/4$
the new interval is contained in the old one.

The endpoint comparison still allows a loss in the interior. On the integer sequence of
Proposition~\ref{prop:obstruction}, summing the uniform cofactor
bound there gives at most $O_\epsilon(L^{3/5}x^{3/4+\epsilon})$
pairs beyond the new cutoff, since $2\sqrt x/Z_b^\ast(x)^2\le L^{3/5}$.
Take $\epsilon=1/8$. This is $o(\pi(x))$, so the two limiting
probabilities for that sequence persist with the shorter interval.
The obstruction concerns the endpoint bounds alone.

\section{A remaining interval with power cutoffs}\label{sec:stripnew}

The unconditional estimates of \sref{sec:window} and
\sref{sec:witness} give a lower cutoff of logarithmic size.
A common zero-free half-plane for the relevant number fields
allows us to increase that cutoff to a power of $x$. At the
upper end, \eqref{eq:cofactor} controls the number of pairs
$(p,d)$ with $d^2\mid a_p\ne0$ and $d>Z$. The resulting interval
$(y,Z]$ contains precisely the remaining loss up to a power-saving
error. At the numerical boundaries used below, the individual
cofactor estimate of Theorem~\ref{thm:B} applies even though
the hypothesis $4\beta+3\gamma<4$ for its full tail estimate fails.

\subsection{Analytic input and the estimates}

The input at a boundary $\sigma$ is $\mathcal Z(K,\sigma)$ for
every number field $K$. This gives \eqref{eq:H} with
$\beta=\gamma=\sigma$. The numerical choices below correspond to
the following statements in the cited preprints. Each numerical conclusion
below is conditional on the indicated zero-free half-plane.
\begin{itemize}
\item The trivial representation in \cite[Theorem~1.1]{Hu}
gives $\sigma=7/8$. Corollary~\ref{cor:powergeneral} specifies
the resulting range.
\item By \cite[Theorem~17.1 and Corollary~19.2(1)]{Liu},
one may take $\sigma=0.8749$, since the stated boundary is
$B_\flat=0.874886647\ldots$. The strict gain over $7/8$ matters
at both endpoints below.
\item The choice $\sigma=0.8734$ follows by taking the principal
character in \cite[Theorem~1.1]{LiuSel}, where the boundary is
$(777-\sqrt{1081})/852=0.873381966\ldots$. It also follows
from \cite[Theorem~7.33]{LiuMix}, with boundary below $0.873333$.
Either result suffices for this choice.
\end{itemize}
Each input concerns every field separately with the same numerical
boundary. All uniformity in the field degrees and discriminants
in our prime counts comes from Lemmas~\ref{lem:analytic}
and~\ref{lem:rd}.

On the prime space with probability $\Pr_x^*$, for real $y,Z\ge1$ put
\[
 \mathscr A(y)=\{D_y(a_p)=1\},\qquad
 \mathscr W(y,Z)=\{p:q^2\mid a_p\text{ for some prime }y<q\le Z\}.
\]
Here $\mathscr A(y)$ extends the notation in \sref{sec:window} to
$1\le y<2$, and $\mathscr W(y,Z)$ is empty for $Z\le y$.

\begin{theorem}[Power cutoffs]\label{thm:stripnew}
Let $T=x^{1/6400}$ and $\eta_0=1/100000$. Assume
$\mathcal Z(K,\sigma)$ for every number field $K$. For
$\sigma=0.8749$ take $y=x^{1/24}$ and $Z=x^{7/32}$. For
$\sigma=0.8734$ one may take, uniformly,
\begin{equation}\label{eq:powercuts}
 x^{1/24}\le y\le x^{0.0421},\qquad
 x^{0.2184}\le Z\le x^{7/32}.
\end{equation}
For both choices we have
\begin{align}
 d_{\rm TV}(\mathbb P_{x,y},\rho_E)
  +\Pr_x^*(D_y(a_p)>T)
  +\Pr_x^*(\mathscr W(T,y))&\ll_E x^{-\eta_0},
                                          \label{eq:powerlocal}\\
 d_{\rm TV}(\mathbb P_x,\rho_E)
    &=\Pr_x^*(\mathscr W(y,Z))+O_E(x^{-\eta_0}),
                                          \label{eq:powerTV}\\
 \delta_E-\frac{\sfcount(x)}{\pi(x)}
    &=\Pr_x^*(\mathscr A(y)\cap\mathscr W(y,Z))
          +O_E(x^{-\eta_0}).               \label{eq:powerA}
\end{align}
For $m\le x^{1/100}$ and an arbitrary union $C$ of conjugacy classes
in $\Gamma_m$, assigning arbitrary outcomes at primes dividing $m$,
\begin{equation}\label{eq:powerclasses}
 \Pr_x^*(g_{m,p}\in C)=|C|/|\Gamma_m|+O_E(x^{-1/20}).
\end{equation}
Finally the input at $\sigma=0.8734$ gives
\begin{equation}\label{eq:powerupper}
 \sfcount(x)\le\delta_E\pi(x)+O_E(x^{491/500}).
\end{equation}
\end{theorem}

The squarefree asymptotic requires decay only for the event in
\eqref{eq:powerA}. A trace already divisible by a prime square
with root at most $y$ cannot contribute to this discrepancy.

\subsection{Inversion at a short power cutoff}

\begin{lemma}\label{lem:powerinversion}
Assume the projective hypothesis at $\beta=\sigma$.
For $U=x^b$, $0<b\le1/8$, and each $\epsilon>0$,
\begin{equation}\label{eq:powerinv}
 d_{\rm TV}(\mathbb P_{x,U},\rho_E)
 \ll_{E,\epsilon} x^\epsilon
  \left(x^{-b}+x^{\sigma-1+6b}+x^{(\sigma-1)/2+b}\right).
\end{equation}
\end{lemma}
\begin{proof}
\step{1}{Locate the first omitted divisor}
Let $|F|\le1$ on $\N$ and use $b_F$ and $F^{\le U}$ from
Lemma~\ref{lem:short}. On the prime space put $n=D_U(a_p)$.
For $n\le U$ the truncation is exact. For $n>U$, multiply
its prime factors, with multiplicity, one at a time. They are
all at most $U$, so the first product exceeding $U$ is a divisor
$r\in(U,U^2]$ with $r^2\mid a_p$. Since $U^2\le x^{1/4}$,
Lemma~\ref{lem:medium} gives
\[
 \#\{p\in\primes:p\le x,\ a_p\ne0,\ D_U(a_p)>U\}
 \le \sum_{U<r\le U^2}\Pi_{r^2}(x)
 \ll_E \frac{x}{U\log x}+x^\sigma U^6.
\]
The error per such prime is bounded by $1+\tau(n)^2$.
As $n\le D(a_p)\le\sqrt2\,x^{1/4}$, the elementary divisor bound
at the end of \sref{sec:perm} makes this $O_\epsilon(x^{\epsilon/2})$.
The total loss in the unnormalized sum is therefore
$\ll_{E,\epsilon} x^{\epsilon/2}(x/(U\log x)+x^\sigma U^6)$.
Only prime factors at most $U$ enter this estimate.

\step{2}{Evaluate the short inversion}
For $r\le U$, divisibility of $D_U(a_p)$ by $r$ is equivalent
to $r^2\mid a_p$ on nonzero traces. Thus with $P_0(x)$ the
number of zero traces we obtain
\begin{align*}
 \sum_{\substack{p\in\primes,\ p\le x\\a_p\ne0}}
        F^{\le U}(D_U(a_p))
 &=\sum_{r\le U} b_F(r)\big(\Pi_{r^2}(x)-P_0(x)\big)\\
 &=\Li(x)\sum_{r\le U} b_F(r)\nu(r^2)\\
 &\quad+O_E\left(\big(x^\sigma U^5\log^2(2x)
                  +x^{(1+\sigma)/2}U\big)(1+\log U)\right)
\end{align*}
by Proposition~\ref{prop:sharp}, Corollary~\ref{lem:zero} and
$\sum_{r\le U}\tau(r)\le U(1+\log U)$. In particular, the modulus
$r^2$ in \eqref{eq:small} contributes $(r^2)^2\le U^4$ to
the error for an individual $r$.
The Haar sum extended to all $r$ equals $\E_\Gamma F(D_\Gamma)$.
Indeed $\Pr_\Gamma(r\mid D_\Gamma)=\nu(r^2)$, and
$\sum_{r>U}\tau(r)\nu(r^2)\ll_E(1+\log U)/U$ by
Lemma~\ref{lem:density} and dyadic summation. This justifies
both the interchange and the tail estimate.

\step{3}{Normalize}
At $m=1$ Proposition~\ref{prop:sharp} and the same zero-trace
bound give
$M_*(x)=\Li(x)+O_E(x^\sigma\log^2(2x)+x^{(1+\sigma)/2})$.
Since $|\E_\Gamma F(D_\Gamma)|\le1$, replacing $\Li(x)$ by
$M_*(x)$ in the extended main term costs at most this same error.
Divide by $M_*(x)\asymp x/\log x$, use $U^5\le U^6$ and
absorb logarithms in $x^{\epsilon/2}$. Taking indicator functions
$F$ and then the supremum proves \eqref{eq:powerinv}.
\end{proof}

\subsection{Proof of the estimates at both ends}

\begin{proof}[Proof of Theorem~\ref{thm:stripnew}]
\step{1}{Count arbitrary classes for the local observations}
Work over $L=L_m$ with $G=\Gamma_m$ and $\mathcal Z(L,\sigma)$.
For a class $C_0\subseteq C$ with representative $g$, take
$H=\langle g\rangle$. The induction identity \eqref{eq:cyclic}
is valid without restricting the order of $g$. For each
$\chi\in\widehat H$ use Lemma~\ref{lem:ind} for $L/L^H$.
Equations \eqref{eq:sharp} and \eqref{eq:discard} give, for
$2\le t\le x$,
\[
 \sum_{\substack{p\in\primes,\ p\le t\\p\nmid m}}\log p
 \sum_{\substack{aH\in G/H\\g_{m,p}aH=aH}}
   \chi(a^{-1}g_{m,p}a)
 =\one_{\chi=1}t+O_E([G:H]t^\sigma\log^2(2x)).
\]
Indeed $[L^H:\Q]=[G:H]$, $\log(2t\rd(L))\ll_E\log(2x)$ by
Lemma~\ref{lem:rd}, and the excluded rational primes number
$O_E(1+\omega(m))$. Only the trivial character contributes to
the main term in \eqref{eq:cyclic}, giving $t|C_0|/|G|$.
The total absolute coefficient times the degree is
\[
       \frac{|C_0|}{|G|}\,|\widehat H|[G:H]=|C_0|.
\]
Adding over classes costs at most $|G|\le m^4$.
Partial summation gives main term $|C|\Li(x)/|G|$ with error
$O_E(m^4x^\sigma\log^2(2x))$, including $O(\omega(m))$ possible
changes at primes dividing $m$. For $\sigma\le7/8$ and
$m\le x^{1/100}$ we have $\sigma+4/100\le0.915$ and
$(1+\sigma)/2\le0.9375$. Thus the error, the exclusion of zero
traces by Corollary~\ref{lem:zero}, and the change of normalization
from $\Li(x)$ to $M_*(x)$ all give $O_E(x^{-1/20})$ in probability.
This proves \eqref{eq:powerclasses}.

\step{2}{Enlarge the lower cutoff}
Take $b=1/6400$ and $\epsilon=1/40000$ in
Lemma~\ref{lem:powerinversion}. For $\sigma\le7/8$ the largest
exponent on the right, including $\epsilon$, is
$-1/6400+1/40000=-0.00013125$. In particular
$d_{\rm TV}(\mathbb P_{x,T},\rho_E)\ll_E x^{-\eta_0}$.
Write $y=x^u$ and $Z=x^v$. By Lemma~\ref{lem:medium},
\begin{equation}\label{eq:powerbottom}
 \Pr_x^*(\mathscr W(T,y))
 \le M_*(x)^{-1}\sum_{T<d\le y}\Pi_{d^2}(x)
 \ll_E T^{-1}+x^{\sigma-1+3u}\log x .
\end{equation}
Here $\sigma-1+3u=-0.0001$ at $(0.8749,1/24)$ and it is at
most $-0.0003$ at $\sigma=0.8734$ in \eqref{eq:powercuts}.
The right side is $O_E(x^{-\eta_0})$.
On the same prime $D_T(a_p)$ and $D_y(a_p)$ differ precisely on
$\mathscr W(T,y)$. Coupling proves the total variation estimate
in \eqref{eq:powerlocal}. In turn this gives
$\Pr_x^*(D_y(a_p)>T)\ll_E T^{-1}+x^{-\eta_0}$ by
\eqref{eq:rho}, completing \eqref{eq:powerlocal}.

\step{3}{Sum over the cofactors at the upper end}
If $d>Z$ and $d^2\mid a_p\ne0$, the nonzero cofactor $c=a_p/d^2$
has absolute value at most $B_0=2x^{1/2-2v}$ by Hasse.
For each pair $(p,c)$ there is at most one positive $d$.
The exponent available in \eqref{eq:cofactor} before the
$\epsilon$ loss exceeds $1/2-2v$ by
\[
 \frac{1-\sigma}{2}-\left(\frac12-2v\right)
       =2(v-\sigma/4).
\]
At $(\sigma,v)=(0.8749,7/32)$ this difference is $0.00005$.
At $\sigma=0.8734$ and $v\ge0.2184$ it is at least $0.0001$.
Taking $\epsilon=1/40000$ in \eqref{eq:cofactor} leaves room
to absorb the factor two in $B_0$ for all sufficiently large $x$.
Thus \eqref{eq:av} gives
\begin{align}
 T_E(x,Z)
 &\le\sum_{1\le|c|\le B_0}N_c(x)
 \ll_E x^{(3+\sigma)/4}\sum_{m\le B_0}\frac{A(m)}{\sqrt m}
 \ll_E x^{1+\sigma/4-v}.                  \label{eq:powertop}
\end{align}
Since $v-\sigma/4\ge1/40000$, division by $M_*(x)$ bounds
the probability of even one such divisor by $O_E(x^{-\eta_0})$.
This application of Theorem~\ref{thm:B} uses only
\eqref{eq:cofactor}, which does not require $4\beta+3\gamma<4$.

\step{4}{Recover the two discrepancies}
Write $\mathscr T_y=\{D(a_p)\ne D_y(a_p)\}$. Coupling on the
same prime gives
$d_{\rm TV}(\mathbb P_x,\mathbb P_{x,y})\le\Pr_x^*(\mathscr T_y)$.
Testing for a prime factor above $y$ in the observed integer gives
the reverse inequality. Further,
$\mathscr W(y,Z)\subseteq\mathscr T_y$ and the difference has
probability at most $T_E(x,Z)/M_*(x)$. Apply the triangle inequality
in both directions with \eqref{eq:powerlocal} to get
\eqref{eq:powerTV}. For the singleton use the exact identity
\[
 \frac{\sfcount(x)}{M_*(x)}
   =\Pr_x^*(\mathscr A(y))
    -\Pr_x^*(\mathscr A(y)\cap\mathscr T_y).
\]
The first term is $\delta_E+O_E(x^{-\eta_0})$ by
\eqref{eq:powerlocal}. Replace $\mathscr T_y$ as above and use
$M_*(x)/\pi(x)=1+O_E(x^{(\sigma-1)/2}\log x)$ by
Corollary~\ref{lem:zero} and the fixed set of bad primes.
This proves \eqref{eq:powerA}.

\step{5}{Use a different cutoff for the upper bound}
Take $\sigma=0.8734$, $b=0.01805$ and $\epsilon=0.000025$ in
\eqref{eq:powerinv}. Before adding $\epsilon$, the three exponents
are
\[
 -0.01805,\qquad -0.01830,\qquad -0.04525 .
\]
Even after adding $\epsilon$ they are all smaller than
$-0.018=-9/500$. Every squarefree trace passes the test
$D_U(a_p)=1$. Hence
\[
 \sfcount(x)\le M_*(x)\Pr_x^*(D_U(a_p)=1)
   \le \pi(x)\big(\delta_E+O_E(x^{-9/500})\big),
\]
which gives \eqref{eq:powerupper}.
\end{proof}

The estimates for the law at $y=x^{1/24}$ and for residue classes in
\eqref{eq:powerclasses} enter Lemma~\ref{lem:joint-input}, where
valuations and splitting signs are observed at the same time.
Appendix~\ref{app:power-refinements} gives the corresponding open
ranges of exponents and a sharper one-sided estimate.

\section{Trace multiplicities and large square divisors}\label{sec:concnew}
The comparisons in \sref{sec:stripnew} localize the missing
mass to traces with a large prime square divisor. Among the
integers in the Hasse interval such values are sparse. Their
weight among the primes depends on how often each value occurs.
Counting such integers yields an unconditional inequality for their
prime weight. Under a fixed zero-free half-plane a power cutoff
then gives a more permissive sufficient bound on repeated traces.
Appendix~\ref{app:collision-models} constructs integer sequences that
satisfy specified local tests while giving positive weight to these values.

For $t\in\Z\setminus\{0\}$ let $r_x(t)$ count good primes $p\le x$
with $a_p=t$, and set $r_x(0)=0$. Write $L=\log x$.
The second moment $\sum_t r_x(t)^2$ counts ordered pairs of primes
having the same nonzero trace, including equal primes. If we first
discard a set of primes, use the remaining counts in the moment.
Throughout, probabilities for actual traces retain the original
denominator $M_*(x)$.

\subsection{From repeated traces to the missing mass}
For $v\ge2$ let $\mathcal B_v$ consist of the nonzero integers
$t$ with $|t|\le2\sqrt x$ divisible by some prime square $q^2$
with $q>v$. Counting multiples and summing by parts using
$\pi(z)\ll z/\log z$, we obtain
\[
 |\mathcal B_v|\le 2\sum_{q>v}\lfloor 2\sqrt x/q^2\rfloor
      \ll\frac{\sqrt x}{v\log v}.
\]
For any set $\mathcal A$ of allowed trace values,
\[
 \Big(\sum_{t\in\mathcal A\cap\mathcal B_v} r_x(t)\Big)^2
 \le |\mathcal B_v|\sum_{t\in\mathcal A}r_x(t)^2.
\]
The bound for $|\mathcal B_v|$
and $M_*(x)\asymp x/L$ therefore give
\begin{equation}\label{eq:costcol}
 \frac{1}{M_*(x)}
      \sum_{t\in\mathcal A\cap\mathcal B_v}r_x(t)
 \ll_E\left(\frac{L^2}{x^{3/2}v\log v}
           \sum_{t\in\mathcal A}r_x(t)^2\right)^{1/2}.
\end{equation}
Any discarded primes add at most their original proportion.
For example, at $v=Y_-(x)$ we have $v\log v\asymp_E\sqrt{L\log L}$.
Thus the right side tends to zero if the second moment is
$o(x^{3/2}\sqrt{\log L}/L^{3/2})$. By Theorem~\ref{thm:E} this
gives a criterion without any zero hypothesis. Take all nonzero
integers for the full law, or those with $D_v(t)=1$ for the
squarefree count.

The preceding argument used only Hasse's bound, a count of integers and
the unconditional truncation estimate. We next use a zero hypothesis to
admit a larger second moment.

\begin{theorem}[Collision exponent]\label{thm:colnew}
Suppose $\mathcal Z(K,\sigma)$ holds for every number field $K$,
where $0.87\le\sigma<1$, and set $a=(1-\sigma)/3$.
For $d_{\rm TV}(\mathbb P_x,\rho_E)\to0$ it suffices that
\begin{equation}\label{eq:colnew}
 \sum_{t\ne0} r_x(t)^2\le x^{3/2+a+o(1)} .
\end{equation}
For $\sfcount(x)\sim\delta_E\pi(x)$ it suffices to impose the
same bound on the sum over $t\ne0$ with $D_{x^{a-\epsilon_0}}(t)=1$, for
any one fixed $0<\epsilon_0<a$. Both criteria permit removing
$o(\pi(x))$ primes before forming the multiplicities. One may use
$a=0.0422$ at $\sigma=0.8734$ as in \cite[Theorem~1.1]{LiuSel}.
If for some $\delta>0$ the relevant sum is
$O(x^{3/2+a-\delta})$ and the number of removed primes is
$O(x^{1-\delta})$, the corresponding discrepancy
$d_{\rm TV}(\mathbb P_x,\rho_E)$ or
$|\sfcount(x)/\pi(x)-\delta_E|$ is $O(x^{-c})$ for some $c>0$.
\end{theorem}
\begin{proof}
\step{1}{Apply the collision inequality}
Use \eqref{eq:costcol} with all nonzero traces for the full law.
For the squarefree count take the traces passing the filter in the
statement. In both cases add the original proportion of any discarded
primes. It remains to choose the threshold $v$.

\step{2}{Remove a narrow interval of exponents}
Take $0<\epsilon<a/4$, requiring also $\epsilon<\epsilon_0$
in the squarefree case. Put $w=x^{a-\epsilon}$, $v=x^{a+\epsilon}$
and $T=x^c$ for $0<c<\min(a-\epsilon,(1-\sigma)/6)$.
Lemma~\ref{lem:powerinversion} gives a power saving at $T$.
By \eqref{eq:powerbottom} the additional probability of a
prime square with root in $(T,w]$ is
$O_E(x^{-c}+Lx^{-3\epsilon})$ since $3a=1-\sigma$.
Consequently $d_{\rm TV}(\mathbb P_{x,w},\rho_E)$ also has a
power saving for fixed $\epsilon$.

On $(w,v]$ we use $q^2\mid a_p\Rightarrow q\mid a_p$.
Since $v\le\sqrt x$ and $A(q)\ll1$, \eqref{eq:modupper}
and Mertens' estimate give
\begin{align*}
 \Pr_x^*(\exists q\in(w,v]:q^2\mid a_p)
 &\ll_E \sum_{w<q\le v}1/q+
      Lx^{-1/2}v+Lx^{\sigma-1}v^2\\
 &\ll_E \log\frac{a+\epsilon}{a-\epsilon}+o(1).
\end{align*}
In fact $\sigma-1+2(a+\epsilon)=-a+2\epsilon<-a/2$.
The implied constant multiplying the logarithm is independent of $\epsilon$.

\step{3}{Include the endpoint}
For the full law the probability that $D(a_p)$ and $D_w(a_p)$
differ bounds the variation distance of their laws by coupling.
For the squarefree count the only loss occurs when $D_w(a_p)=1$
but $D(a_p)>1$. This filter implies $D_{x^{a-\epsilon_0}}(a_p)=1$.
In either case all the relevant primes with a square above $v$
are covered by \eqref{eq:costcol} with the corresponding set
$\mathcal A$. The bound there is $x^{-\epsilon/2+o(1)}$ under
\eqref{eq:colnew}, before adding the discarded proportion.
By Corollary~\ref{lem:zero} and the finiteness of the bad primes,
$M_*(x)/\pi(x)=1+O_E(x^{(\sigma-1)/2}L)$. In particular the
absolute squarefree discrepancy is bounded by
\[
 d_{\rm TV}(\mathbb P_{x,w},\rho_E)
 +\Pr_x^*(D_w(a_p)=1,\ D(a_p)>1)+O_E(x^{(\sigma-1)/2}L).
\]
Thus the upper limit of each discrepancy is
$O_E(\log((a+\epsilon)/(a-\epsilon)))$. Now let $\epsilon$
tend to zero. Under the stronger bounds with saving $\delta$,
choose $\epsilon<\delta$ as well and apply \eqref{eq:costcol}
directly at $w$. This costs $O_E(x^{-(\delta-\epsilon)/2}\sqrt L)$
plus $O_E(x^{-\delta}L)$ for the removed primes, proving the
last assertion.
\end{proof}

Under the zero hypothesis of Theorem~\ref{thm:colnew}, in either case it suffices that, for every fixed $\lambda>0$,
allowed traces with $r_x(t)>x^{1/2+a+\lambda}$ carry $o(\pi(x))$ primes.
Indeed for each $j\ge1$ choose increasing $X_j\to\infty$
so that the exceptional proportion for $\lambda=1/j$ is at
most $1/j$ once $x\ge X_j$. On $[X_j,X_{j+1})$ discard those
primes. The remaining sum of squares is at most
$M_*(x)x^{1/2+a+1/j}$. Conversely, failure of the squarefree
asymptotic forces a positive proportion on these frequent
traces along a subsequence for some fixed $\lambda>0$.

Appendix~\ref{app:collision-models} gives a quantitative deficit under
a weaker moment bound and constructs sequences with specified local data.
Appendix~\ref{sec:ventanas6} proves a second criterion for actual
traces by comparing each multiplicity with the mean near that trace.

\part{Prime divisors, splitting types and the fixed-curve criterion}

\section{Small prime factors with their splitting signs}\label{sec:joint}
In \sref{sec:witness}, a prime divisor $\ell$ of $a_p$ at which
the Frobenius polynomial splits gave a sharper estimate for
large square divisors. Here we ask for the distribution of all
such divisors at once. For each odd $\ell\ne p$ dividing $a_p$,
the polynomial reduces to $T^2+p$ modulo $\ell$. The quadratic
character of $-p$ records which splitting type occurs. The vector
$\mathbf X_z$ of \sref{sec:observed} records both this sign and
the exact valuation at primes through $z$.

Put $L=\log x$, $H=\log L$, $y=Y_-(x)$ and $2\le z\le y$.
We compare the uniform law $\Pr_x^*$ on good primes $p\le x$
with $a_p\ne0$ to Haar probability $\Pr_\Gamma$. For the square
part we first use $D_y(a_p)$ on primes and the entire $D_\Gamma$
on the Haar space.
Gorodetsky \cite{Gor} treats the Kubilius model for sequences
with a positive level of distribution. Here the available level
is logarithmic, the two signs at each prime are mutually
exclusive, and the coordinates at the exceptional primes can be
dependent. We give a direct comparison for these data.

\begin{theorem}[Joint local distribution]\label{thm:joint}
Put $u=H/\log z$. Unconditionally, for some $c>0$ and uniformly
in $2\le z\le y$,
\begin{equation}\label{eq:joint}
 d_{\rm TV}\big(\operatorname{Law}(D_y(a_p),\mathbf X_z),
       \operatorname{Law}(D_\Gamma,\mathbf X_z^\Gamma)\big)
       \ll_E \exp\{-c\min(H,u\log(2u))\}.
\end{equation}
In particular the distance tends to zero if $\log z=o(H)$.
Outside $S$ the Haar coordinates are mutually independent and
independent of the exceptional coordinates. For $\ell\notin S$,
$\eta=\pm1$ and $k\ge1$,
\begin{equation}\label{eq:jointatom}
 \Pr_\Gamma(X_\ell^\Gamma=(j,\eta)\text{ for some }j\ge k)
       =\frac{\ell^{1-k}}{2(\ell-\eta)} .
\end{equation}
\end{theorem}
\begin{proof}
\step{1}{Identify the comparison law and the available level}
Independence follows from \eqref{eq:indep}. At $k=1$ the positive
sign has probability $1/(2(\ell-1))$ by \eqref{eq:witmean},
whose proof works also for $\ell=3$. Subtracting this from
$\ell/(\ell^2-1)$ in \eqref{eq:full} gives $1/(2(\ell+1))$.
Each new zero digit of trace costs $1/\ell$ by the lifting count
in Lemma~\ref{lem:density} and preserves the sign.

For $1\le m\le L^{1/5}$ and a union $A$ of conjugacy classes
in $\Gamma_m$ we have, uniformly,
\[
 \Pr_x^*(g_{m,p}\in A)=\frac{|A|}{|\Gamma_m|}+O_E(H/L),
\]
with arbitrary outcomes at $p\mid m$. Indeed $m\le L^{11/50}$
in Lemma~\ref{lem:witcheb}. Restoring $p\le\sqrt x$ costs at
most $\pi(\sqrt x)$ primes, including every $p\mid m$.
By Lemma~\ref{lem:descent4}, removing zero traces and dividing
by $M_*(x)$ instead of $\pi(x)$ costs $O_E(H/L)$ in probability.
In particular we may test lower bounds on valuations together
with prescribed signs, since the signs require only the first
digit of the determinant. At $p\mid m$ we always use the actual
valuation of $a_p$ and the convention of \sref{sec:observed}.

\step{2}{Choose blocks for the two kinds of information}
It suffices to treat $u$ above an absolute constant at least $128$, which
we may increase below, since a distance is bounded by one.
Let $T=L^{1/64}$. Then $z\le T<y$. For primes above $T$ a square
occurs with probability $O_E(1/T)$ up to $y$ on primes by
\eqref{eq:cart} and $M_*(x)\sim\pi(x)$, and on the entire
Haar space by $\sum_{\ell>T}\nu(\ell^2)\ll_E1/T$.
By coupling we may replace both square parts by
their versions truncated at $T$ at that cost.

Use the following disjoint blocks in the indicated order.
Write $v_\ell$ for the valuation of the trace on the space
in use. For each block the retained products are indices in the
expansion of Step~3. Their exponents range from zero to the
observed heights, subject to the indicated limits.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The primes $z<\ell\le T$ have height
$\lfloor v_\ell/2\rfloor$, with no sign. Retain products of their
powers up to $T$.
\item For $j=0,1,\ldots$, take the primes
$z^{2^{-j-1}}<\ell\le z^{2^{-j}}$ with $\ell>u$, stopping
when the upper endpoint is at most $u$. Use full heights
$v_\ell$ and their signs. Retain products with at most
$k_j=\lfloor u(3/2)^j/128\rfloor$ prime factors counted with
multiplicity.
\item At the remaining primes $\ell\le\min(u,z)$ retain
products up to $T$, again using full heights and signs.
\end{enumerate}
Zero height has a single state in every block.
The full array of heights and signs determines the requested pair
after truncation at $T$ since a full height $i$ contributes
$\ell^{\lfloor i/2\rfloor}$ to the square part.

\step{3}{Expand any test and group its errors}
Let $F$ be any function of the array with $|F|\le1$, extended
by zero to any formally possible states outside its domain.
Freeze the signs at their observed values, arbitrarily at
zero heights. For a prime $\ell$ write $E_{\ell,i}$ for
evaluation in its coordinate at height $i$ with the frozen
sign if appropriate. Define
$\Delta_{\ell,0}=E_{\ell,0}$ and
$\Delta_{\ell,i}=E_{\ell,i}-E_{\ell,i-1}$ for $i\ge1$.
Write $h_\ell$ for the observed height and set
$N=\prod_{\ell\le T}\ell^{h_\ell}$, finite almost surely.
Since $\sum_{i=0}^{h_\ell}\Delta_{\ell,i}=E_{\ell,h_\ell}$
and operators on distinct coordinates commute, we obtain
\[
 F(\text{observed array})=\sum_{r\mid N} \Delta_r F,\qquad
 \Delta_r F=\left(\prod_{\ell\le T}\Delta_{\ell,v_\ell(r)}\right) F .
\]
In particular, $\Delta_r F$ depends only on the signs at primes
$\ell\le z$ dividing $r$, and $|\Delta_r F|\le2^{\omega(r)}$.
We call $r$ present when $r\mid N$.

Keep the terms satisfying all block limits of Step~2. For the
other terms, take the first block violating its limit and fix
the product $a$ of the selected powers in earlier blocks.
All later blocks are unrestricted, so their sums telescope
to evaluation at the observed array there. In the offending
block read the factors in decreasing order with repetitions.
Let $s$ be the shortest prefix violating its limit. If $q$ is
its last prime and $j_*=v_q(s)$, the factors above $q$ are now
fixed, the exponent of $q$ ranges from $j_*$ to $h_q$, and
smaller factors are free. Conversely each such choice has
that first prefix. When $as\mid N$, the sum at $q$ is
$E_{q,h_q}-E_{q,j_*-1}$ and each smaller coordinate telescopes.
Thus the absolute value of the whole group is at most
$2^{\omega(a)+\omega(s)}\one_{as\mid N}$. This works both for
size limits and for limits on the number of factors.

\step{4}{Verify the level for every group}
For any retained index or any prefix $as$ just obtained, write
$r_0$ for its part in block (i) and $r_1$ for the rest.
For $r=r_0r_1$, presence is equivalent to divisibility of the
trace by $m=r_0^2r_1$.
We have $r_0\le T^2$ even at a crossing. All retained
products in (ii) together have logarithm at most
\[
 \sum_{j\ge0} k_j 2^{-j}\log z
 \le \frac{H}{128}\sum_{j\ge0}(3/4)^j=\frac H{32}.
\]
A crossing in (ii) adds at most $\log z\le H/128$.
A crossing in (iii) gives at most $Tu\le T^2$, since
$u\le H/\log 2$. In particular
\[
 m\le T^4 L^{1/32+1/128}T^2\le L^{1/5}.
\]
The probability of presence without signs is $O_E(1/m)$
on both spaces by Step~1 and Lemma~\ref{lem:density}, since
$mH/L\le H L^{-4/5}=o(1)$.
For a retained term there are at most $2^{\omega(r_1)}$
assignments of signs. With $r=r_0r_1\le L^{1/5}$, Step~1
therefore bounds the difference of both retained expectations by
\[
 \ll_E\frac H L\sum_{r\le L^{1/5}}4^{\omega(r)}
 \ll H L^{-2/5},
\]
using $4^{\omega(r)}\le r^2$. There is no factor for the number
of signs in the discarded terms, since Step~3 bounds each group
pointwise before averaging over signs.

\step{5}{Bound the expected loss in the first two types of blocks}
The first block costs at most a constant times
$\sum_{s>T}2^{\omega(s)}/s^2\ll(1+\log T)/T$
by the dyadic estimate of Lemma~\ref{lem:growing}.
Its total weight as an earlier block is bounded by the same
convergent series starting at $s=1$.

For a block $\mathscr J_j$ of type (ii) and $1\le b\le\sqrt u$
write $\Omega(s)=\sum_{\ell\mid s}v_\ell(s)$. Summing over all
positive integers supported on this block gives
\[
 \sum_s \frac{2^{\omega(s)}b^{\Omega(s)}}s
 =\prod_{\ell\in\mathscr J_j}
       \left(1+\frac{2b}{\ell-b}\right)\le\exp(C b)
\]
with an absolute constant $C$. Indeed $b/\ell\le1/\sqrt u$
and the sum of $1/\ell$ in an interval $(\sqrt w,w]$ is
bounded by the prime number theorem and partial summation,
uniformly for $w\ge2$. Each earlier such block costs at most
$e^C$ by taking $b=1$. A crossing at $j$ has $\Omega(s)>k_j$,
so taking $b=\sqrt u$ there gives total cost over all such
crossings bounded by a constant times
\[
 \sum_{j\ge0}\exp\left(Cj+C\sqrt u
           -\frac{u(3/2)^j\log u}{256}\right)
       \ll \exp(-c_1u\log u)
\]
for some $c_1>0$. For the last step use $(3/2)^j\ge1+j/2$,
absorb $C\sqrt u$ into half the constant negative term and sum
the resulting geometric series. The products of weights used
here are valid because $m=r_0^2r_1$ factors across the blocks.

\step{6}{Control the last block and conclude}
In block (iii) use $1/s\le T^{-1/2}/\sqrt s$ when $s>T$.
The unrestricted product for the remaining sum is at most
\[
 \prod_{\ell\le u}\left(1+\frac{2}{\sqrt\ell-1}\right)
 \le \exp(C'\sqrt u).
\]
This follows from $\log(1+t)\le t$ and
$\sum_{2\le n\le u}n^{-1/2}\le2\sqrt u$.
There were $O(1+\log H)$ preceding blocks since $\log z\le H$.
Thus the cost is $O_E(T^{-1/2}\exp(O(\sqrt H+\log H)))$,
which is $O_E(e^{-c_2H})$ for some $c_2>0$.
Combining the two discarded expectations, the retained difference
and the coupling cost proves \eqref{eq:joint} by taking indicator
tests. Replacing $\log u$ by $\log(2u)$ only changes the constant
for large $u$.
\end{proof}

\subsection{Restoring all square divisors}

The logarithmic comparison has now accounted for every observed
valuation and sign. The loss on replacing $D_y(a_p)$ by $D(a_p)$
is the probability of a square divisor with prime root above $y$.
The same loss is already visible in the first coordinate.

\phantomsection\label{pf:G}
\begin{proof}[Proof of Theorem~\ref{thm:G}]
\step{1}{Pass to the truncated variable}
Set $D_y(a_p)=\prod_{\ell\le y}\ell^{\lfloor v_\ell(a_p)/2\rfloor}$.
Apply Theorem~\ref{thm:joint} to $(D_y(a_p),\mathbf X_z)$.
It bounds the distance in \eqref{eq:jointfull} with $D_y$ on the
prime side by $O_E(\varepsilon_c)$. Let $m_h^y$ denote the masses
with this same substitution. Multiplying each joint atom by
$h(d)$ and summing over $d$ gives
$\sum_{\mathbf v}|m_h^y(\mathbf v)|\ll_E\varepsilon_c$ by the
triangle inequality and $|h|\le1$.

\step{2}{Restore all divisors}
Since $D_y(a_p)\mid D(a_p)$, we have $m_h\ge m_h^y$ pointwise.
Thus the negative mass of $m_h$ is at most
$\sum_{\mathbf v}|m_h^y(\mathbf v)|$. Twice the negative mass is the
difference between the absolute and signed sums, proving \eqref{eq:mono}.

\step{3}{Compare both distances}
Put $r=\Pr_x^*(D_y(a_p)\ne D(a_p))$. Coupling with the same
prime bounds the distance between the two prime laws by $r$,
even with the observed vector. Testing for a prime divisor above
$y$ in the first coordinate gives equality, also after forgetting
the vector. By Step~1 and projection, both distances in
\eqref{eq:jointfull} are within $O_E(\varepsilon_c)$ of $r$.
\end{proof}

For example, with $h=\one_{\{1\}}$, for every set $B$ of signed
vectors,
\[
 \Pr_x^*(D(a_p)=1,\ \mathbf X_z\in B)
 \le \Pr_\Gamma(D_\Gamma=1,\ \mathbf X_z^\Gamma\in B)
             +O_E(\varepsilon_c).
\]
Indeed the excess on the left is bounded by the negative mass
in Step~2. The error is absolute and uniform in $B$. Taking
$h(d)=\one_{d\le w}$ gives the corresponding estimate for
$D(a_p)\le w$, uniformly in $w\ge1$. For $\log z=o(H)$ the
identity \eqref{eq:mono} with $h=\one_{\{1\}}$ becomes
\[
 \sum_{\mathbf v}|m_h(\mathbf v)|
   =\delta_E-\frac{\sfcount(x)}{M_*(x)}+o(1).
\]
Thus convergence of the squarefree subprobability measures in
absolute sum is equivalent to $\sfcount(x)/\pi(x)\to\delta_E$,
since $M_*(x)\sim\pi(x)$.

\subsection{Two independent normal limits at the sieve cutoff}
For $p$ in the prime space put $c_p=a_p/D(a_p)^2$, the signed
squarefree part of the trace. For $\eta=\pm1$ and $w\ge2$, let
\[
 C_\eta(p,w)=\#\{\ell\le w:\ell\notin S,\ \ell\ne p,\
    \ell\mid c_p,\ \lambda_\ell(-p)=\eta\}.
\]
We use the choice of $c_E$ in \eqref{eq:cuts}.
Put $\mu_x=\tfrac12\log H$ for large $x$, and let
$\Phi(t)=(2\pi)^{-1/2}\int_{-\infty}^t e^{-s^2/2}\dd s$.

\begin{corollary}[Splitting signs in the squarefree part]\label{cor:normal}
For every $d\in\N$ and real $a,b$ one has unconditionally
\begin{align}
 &\Pr_x^*\left(D_y(a_p)=d,\
  \frac{C_1(p,y)-\mu_x}{\sqrt{\mu_x}}\le a,\
  \frac{C_{-1}(p,y)-\mu_x}{\sqrt{\mu_x}}\le b\right)
     \longrightarrow \rho_E(d)\Phi(a)\Phi(b).\label{eq:normal}
\end{align}
The same limit holds with $a_p$ in place of $c_p$ in the
divisor counts. The atom $d=1$ has positive limiting probability.
Consequently the two normalized counts also have independent
standard normal limits conditional on $\mathscr A_x$.
\end{corollary}

The center here has order $\log\log\log x$, corresponding to the
logarithmic cutoff $y$. For the count of distinct prime divisors
of the full trace, Cojocaru, Davis, Silverberg and Stange obtain
a scalar Gaussian limit under GRH \cite[Theorem~3]{CDSS}.
Under the hypotheses of Theorem~\ref{thm:normal-six} below,
we obtain a quantitative joint approximation for the two signs
with no upper cutoff on the prime factors.
\begin{proof}
\step{1}{Prove a bound for the first digit up to $y$}
For $\ell\le y$ outside $S$ we have
$\Pi_\ell(x)\ll_E\pi(x)/\ell$. Indeed work in
$\bar G=G_\ell/Z_\ell$ and use the two reduced tori
$\bar T_\eta$ of Proposition~\ref{prop:cart}. Both are cyclic
of even order, since $\bar T_1\simeq\F_\ell^\times$ and
$\bar T_{-1}\simeq\F_{\ell^2}^\times/\F_\ell^\times$. A trace-zero
projective element is conjugate to the unique involution in
exactly one of the two tori. The normal forms and the
centralizer count in Step~4 there give two contributing cosets
in $\bar G/\bar T_\eta$. Conversely a class meeting the
indicated involution is trace-zero. Thus twice the desired
indicator is the sum of the two induced point indicators.

The extension $P_\ell/P_\ell^{\bar T_\eta}$ is abelian of degree
$\ell-\eta$ and the base has degree $\ell(\ell+\eta)$.
By \eqref{eq:cond} and Lemma~\ref{lem:rd}, the logarithm in
the size condition of \cite[Theorem~1.4]{TZ19} is
$O_E(\ell^2\log(2\ell))=O_E(c_E^2 L)$.
The choice of $c_E$ ensures that this satisfies the cited size
condition. By Lemma~\ref{lem:ind} and Steps~6--8 of
Proposition~\ref{prop:cart}, each induced sum over good primes
$p\le x$, $p\ne\ell$, is bounded by the number of prime ideals
of the base of norm at most $x$ with the given Frobenius.
This number is $\ll\Li(x)/(\ell-\eta)$, since the exceptional
term in the numerator has absolute value at most $\Li(x)$.
Summing over the signs and restoring $p=\ell$ gives
$\Pi_\ell(x)\ll 1+\Li(x)\ell/(\ell^2-1)\ll\pi(x)/\ell$.

\step{2}{Compute the characteristic function on the Haar space}
Take $z=\exp(H/\log H)$ so that $u=\log H\to\infty$ and
$z<y$ eventually. First count all prime divisors of the trace,
once per prime. Fix $R>\max S$ and use only $R<\ell\le z$.
By \eqref{eq:indep} the coordinates are independent.
By \eqref{eq:jointatom} the probabilities of the two signs are
$p_{\ell,\eta}=1/(2(\ell-\eta))$, and the two signs at an
individual prime are mutually exclusive. At $\xi=(\xi_1,\xi_{-1})\in\mathbb R^2$
the characteristic function of the two counts centered at $\mu_x$
and scaled by $\sqrt{\mu_x}$ is
\[
 e^{-i\sqrt{\mu_x}(\xi_1+\xi_{-1})}
 \prod_{R<\ell\le z}\left(1+
 \sum_{\eta=\pm1}p_{\ell,\eta}
              (e^{i\xi_\eta/\sqrt{\mu_x}}-1)\right).
\]
Mertens' estimate gives
\[
 \sum_{R<\ell\le z}p_{\ell,\eta}
 =\tfrac12\log\log z+O_R(1)
 =\mu_x-\tfrac12\log\log H+O_R(1)
 =\mu_x+o_R(\sqrt{\mu_x}).
\]
For fixed $\xi$, in the logarithm of the product the sum of the quadratic
remainders from $\log(1+w)=w+O(|w|^2)$ is
$O_\xi(\mu_x^{-1}\sum_\ell\ell^{-2})=o(1)$.
For the inner exponentials the linear terms cancel the centering up
to $o_R(1)$ by the last display. The quadratic terms sum to
$-(\xi_1^2+\xi_{-1}^2)/2+o_R(1)$, and the sum of the cubic
remainders is $O_{\xi,R}(\mu_x^{-1/2})$. Thus the limiting
characteristic function is that of independent standard normals.
The continuity theorem for characteristic functions gives the
limit of the two inequalities since the rectangle boundary has
zero Gaussian measure.

\step{3}{Separate the square part}
By \eqref{eq:indep}, $D_R(\tr g)$ is independent of the counts
in Step~2. Adding the primes through $R$ changes each normalized
count by at most $\pi(R)/\sqrt{\mu_x}$ for fixed $R$, with only
primes outside $S$ counted.
Squeezing the rectangle between rectangles with each boundary
translated by that much preserves its limit by continuity.
Replacing $D_R(\tr g)$ by $D_\Gamma$ costs at most
$\sum_{\ell>R}\nu(\ell^2)\ll_E1/R$. The same bound applies
to the change of the probability at $d$. First let $x$ and
then $R$ tend to infinity. This gives the product limit on the
Haar space. Theorem~\ref{thm:joint} transfers it to primes at
the shorter cutoff $z$, with $D_y(a_p)$ as the first coordinate.
Excluding $\ell=p$ changes a normalized count by at most
$1/\sqrt{\mu_x}$.

\step{4}{Extend the interval and remove even valuations}
By Step~1 and $M_*(x)\sim\pi(x)$ the expected number of added
prime divisors is
\[
 \ll_E\sum_{z<\ell\le y}1/\ell
 =O_E(1+\log\log H)=o(\sqrt{\mu_x}),
\]
since $\log y\sim H/2$ and $\log z=H/\log H$.
The change when counting prime divisors of $c_p$ instead of
$a_p$ is at most the number of $\ell\le y$ with $\ell^2\mid a_p$.
By \eqref{eq:cart} its expectation is $O_E(\sum_\ell\ell^{-2})$.
Markov's inequality shows that both changes divided by
$\sqrt{\mu_x}$ tend to zero in probability. For any fixed
$\epsilon>0$ enlarge or shrink both boundaries by $\epsilon$
and add the probability that the combined change exceeds $\epsilon$
after normalization. Taking limits and then letting $\epsilon$
decrease to zero gives \eqref{eq:normal}. Finally divide the
case $d=1$ by $\Pr_x^*(\mathscr A_x)\to\delta_E>0$, using
Lemma~\ref{lem:growing} and the Haar tail estimate.
\end{proof}

\section{Signed valuations and unrestricted prime divisor counts}
\label{sec:joint-six}

We pass from the logarithmic range of \sref{sec:joint} to a
level of distribution which is a positive power of $x$. Two
different questions now arise. For the whole vector $\mathbf X_z$,
Hasse's bound imposes a sharp limit on $z$. For the two counts
of divisors with a prescribed splitting type, a bound on the
probability of a single count value allows all prime divisors
to enter the normal approximation.

\subsection{The threshold in total variation}

Use $\Pr_x^*$ on the good primes $p\le x$ with $a_p\ne0$, and
$\Pr_\Gamma$ on the adelic image. For $2\le z\le x$ set
\[
 y=x^{1/24},\qquad u=\frac{\log x}{\log z},\qquad
 B=\min\{\log x,u\log(2u)\}.
\]
These values of $y$ and $u$ replace those in \sref{sec:observed}.
Put $D_\infty(a_p)=D(a_p)$. For $b\in\{y,\infty\}$ write
\[
 \Delta_b(x,z)=d_{\rm TV}\big(
 \operatorname{Law}(D_b(a_p),\mathbf X_z),
 \operatorname{Law}(D_\Gamma,\mathbf X_z^\Gamma)\big).
\]
The Haar variable is untruncated in both comparisons.

\begin{theorem}[Threshold for the joint law]\label{thm:tv-six}
For $b=y$ assume $\mathcal Z(K,0.8749)$ for all number fields $K$,
the input cited in \sref{sec:stripnew} from
\cite[Theorem~17.1 and Corollary~19.2(1)]{Liu}.
For $b=\infty$ assume \eqref{eq:ERH}. The alternative inputs for the full square part appear in
Lemma~\ref{lem:joint-input}. There are constants $c,C>0$ such that uniformly for $2\le z\le x$,
\begin{equation}\label{eq:joint-range}
 e^{-CB}\ll_E\Delta_b(x,z)\ll_E e^{-cB}.
\end{equation}
Consequently $\Delta_b(x,z)\to0$ if and only if $\log z=o(\log x)$.
For either choice of $b$ the lower bound and the necessity of
the condition on $z$ hold without any zero estimate. More precisely,
as $u\to\infty$,
\begin{equation}\label{eq:joint-obstruction}
 \Delta_b(x,z)\ge
 \exp\left\{-(1+o(1))
       \min\big\{\tau_b\log x,\tfrac12u\log u\big\}\right\},
 \qquad
 \tau_y=\tfrac1{24},\quad \tau_\infty=\tfrac14 .
\end{equation}
\end{theorem}

The upper bound uses estimates for congruences and for the tail
of the square part. An event modulo
$m$ will mean a union of conjugacy classes in $\Gamma_m$ invariant
under multiplication by $\Gamma_m\cap Z_m$. Multiplication by a
scalar unit multiplies the trace by a unit and the determinant
by a square. This preserves divisibility of the trace and the
signs of the negative determinant at odd primes dividing $m$.
At $p\mid m$ we may prescribe arbitrary outcomes, at a cost of
at most $\omega(m)$ primes. For tests of valuations and signs
we use the values prescribed in \sref{sec:observed}.

\begin{lemma}\label{lem:joint-input}
Under the respective assumptions of Theorem~\ref{thm:tv-six},
for every such event $A$ and $1\le m\le x^{1/100}$ we have
\begin{align}
 \Pr_x^*(g_{m,p}\in A)&=|A|/|\Gamma_m|+O_E(x^{-1/20}),
                                            \label{eq:joint-level}\\
 \Pr_x^*(m\mid a_p)&\ll_E m^{-1}.            \label{eq:joint-div}
\end{align}
For some $\xi>0$ and all $t\ge1$,
\begin{equation}\label{eq:joint-escape}
 \Pr_x^*(D_b(a_p)>t)+\Pr_\Gamma(D_\Gamma>t)
       \ll_E t^{-1}+x^{-\xi}.
\end{equation}
For $b=\infty$ one may replace \eqref{eq:ERH} here and in
Theorems~\ref{thm:tv-six} and~\ref{thm:normal-six} below by
\eqref{eq:H} or $(\mathrm R_{\beta,\gamma})$ of \sref{sec:relative},
in either case with $4\beta+3\gamma<4$. In these alternatives
$\xi$, the constant $c$ in \eqref{eq:joint-range} and the implied
constants may depend on the fixed exponents.
\end{lemma}
\begin{proof}
\step{1}{Local estimates and the truncated square part}
For $b=y$ the assertion \eqref{eq:joint-level} is a special
case of \eqref{eq:powerclasses} in Theorem~\ref{thm:stripnew}.
Applying it to the trace-zero condition modulo $m$ gives
\[
 \Pr_x^*(m\mid a_p)=\nu(m)+O_E(x^{-1/20})\ll_E 1/m
\]
by Lemma~\ref{lem:density} and $m\le x^{1/100}$. By
\eqref{eq:powerlocal} the two probabilities in
\eqref{eq:joint-escape} differ by $O_E(x^{-1/100000})$.
The Haar probability is $\sum_{d>t}\rho_E(d)\ll_E1/t$ by
\eqref{eq:rho}. This proves the tail estimate without using
any square divisors with prime root above $y$ on the prime side.

\step{2}{The full square part and the two alternative inputs}
Under \eqref{eq:ERH} take $\beta=\gamma=1/2$ in \eqref{eq:H}.
For any of the stated full-law inputs let $G=\Gal(P_m/\Q)$.
By invariance the event descends to a union of classes in $G$,
with the same proportion. Fix one such class $C$ and a
representative $g_0$. The orthogonality argument for
\eqref{eq:cyclic} with $H=\langle g_0\rangle$ works for every
order of $g_0$. The extension $P_m/P_m^H$ is cyclic. For each
character $\chi$ of $H$, use \eqref{eq:sharp} under the
projective hypothesis or Lemma~\ref{lem:rel} with $P=P_m$
under the relative hypothesis. Lemma~\ref{lem:ind} and
\eqref{eq:discard} then give the induced sum with logarithmic
weights for $2\le t\le x$ in the form
\[
 \delta_\chi U(t)+O_E\big([G:H]t^\beta\log^2(2x)\big),
 \qquad
 U(t)=
 \begin{cases}
 t &\text{under \eqref{eq:H}},\\
 \sum_{p\le t}\log p &\text{under }(\mathrm R_{\beta,\gamma}).
 \end{cases}
\]
Indeed Lemma~\ref{lem:rd} gives $\log(2\rd(P_m))\ll_E\log(2m)$,
and the discarded rational prime powers in the relative main
term cost $O(\sqrt t\log(2t))$. Only the trivial character
contributes to the main term for $C$, with coefficient $|C|/|G|$.
The sum of absolute error factors is $|C||H|[G:H]/|G|=|C|$.
Summing over classes uses $\sum_C|C|\le |G|\le m^4$.
Partial summation, including the $O(\omega(m))$ possible
exceptions at $p\mid m$, gives the count of good primes in $A$ as
\[
 \frac{|A|}{|\Gamma_m|}M(x)+O_E(m^4 x^\beta\log^2(2x)),
\]
where $M(x)=\Li(x)$ or $\pi(x)$, respectively.

At $m=1$ the estimate also counts all good primes.
Corollary~\ref{lem:zero} or Proposition~\ref{prop:rel} bounds the
zero traces by $O_E(x^{(1+\beta)/2})$. Since $\beta\le\gamma$
and $4\beta+3\gamma<4$, we have $\beta<4/7$. Thus both
$\beta+4/100$ and $(1+\beta)/2$ are strictly below $19/20$.
Dividing by $M_*(x)\asymp x/\log x$ gives \eqref{eq:joint-level},
and \eqref{eq:joint-div} follows as in Step~1. If $D(a_p)>t$,
the divisor $D(a_p)$ itself contributes to $T_E(x,t)$. Hence
by \eqref{eq:tail} or Corollary~\ref{cor:alt} with $h=0$,
\[
 \Pr_x^*(D(a_p)>t)\le\frac{T_E(x,t)}{M_*(x)}
 \ll_E t^{-1}+x^{\kappa-1}(\log x)^{3/4}.
\]
With \eqref{eq:rho} this proves \eqref{eq:joint-escape} for
$\xi=(1-\kappa)/2>0$. All subsequent upper bounds use only
\eqref{eq:joint-level}--\eqref{eq:joint-escape} and the local law.
\end{proof}

\phantomsection\label{pf:threshold}
\begin{proof}[Proof of Theorem~\ref{thm:tv-six}]
\step{1}{Change the scale in the block decomposition}
We use the argument of Theorem~\ref{thm:joint} with a positive
power of $x$ as the level of distribution. See also the general
Kubilius model in \cite{Gor}. Set
\[
 h=\tfrac1{100}\log x,\qquad v=h/\log z,\qquad T=e^{h/64}.
\]
It suffices for the upper bound to consider $v$ larger than
a sufficiently large absolute constant, at least $128$. Otherwise
$B$ is bounded. Now $z<T$. Since $T<y$, replacing
each square part by its restriction to primes through $T$ costs
$O_E(T^{-1}+x^{-\xi})$ in total variation by \eqref{eq:joint-escape}.

For clarity we give the cutoffs and the error estimates.
First take the primes $z<\ell\le T$, with heights
$\lfloor v_\ell/2\rfloor$ and no signs, retaining products
up to $T$. At the primes $\ell\le z$ use the full valuations
and their signs. In the successive blocks
\[
 \mathcal J_j=\{\ell>v:z^{2^{-j-1}}<\ell\le z^{2^{-j}}\},
 \qquad j=0,1,\ldots,
\]
retain at most $k_j=\lfloor v(3/2)^j/128\rfloor$ factors
with multiplicity. Stop as soon as the upper endpoint is at most
$v$. In the final block $\ell\le\min(v,z)$ retain products up to $T$.

\step{2}{Control the moduli and the retained terms}
For a test $F$ with $|F|\le1$ freeze the signs as observed.
In one coordinate let $E_k$ denote evaluation at height $k$.
Expanding $E_k=E_0+\sum_{i=1}^k(E_i-E_{i-1})$ in each coordinate
gives a coefficient of modulus at most $2^{\omega(r)}$ at each
index $r$. For the omitted terms
group by the first block exceeding its limit, the earlier index
and the shortest prefix exceeding that limit in decreasing order
within the offending block. As in Step~3 of the proof of
Theorem~\ref{thm:joint}, summation over further copies of the
last prime gives one difference, and all later coordinates
telescope to their observed values. Thus the whole group is
bounded by $2^{\omega(r)}$ times the indicator of presence of
$r$, where $r$ now denotes the earlier index times this prefix.

For either a retained index or such a prefix let $r_0$ be the
first block part and $r_1=r/r_0$. Presence requires divisibility
by $m=r_0^2r_1$. The first block reaches at most $T^2$ at a
crossing. The middle blocks use
$\sum_j k_j2^{-j}\log z\le h/32$, plus at most $\log z\le h/128$
at a crossing. The last block reaches at most $Tv\le T^2$.
Consequently
\begin{equation}\label{eq:joint-budget}
 m\le T^4\exp(h/32+h/128)T^2\le e^{h/5}=x^{1/500}.
\end{equation}
A retained term can be split into at most $2^{\omega(r_1)}$
assignments of signs. Each condition is an event modulo $m$
in the sense of Lemma~\ref{lem:joint-input}. By \eqref{eq:joint-level}
the retained discrepancy is
\[
 \ll_E x^{-1/20}\sum_{r\le x^{1/500}}4^{\omega(r)}
 \ll_E x^{-1/20+3/500},
\]
using $4^{\omega(r)}\le r^2$.

\step{3}{Sum the crossings}
For a group of omitted terms we need no sum over signs.
Its presence probability on either space is $\ll_E1/m$ by
\eqref{eq:joint-div} and Lemma~\ref{lem:density}.
The first block costs $\ll_E\sum_{s>T}2^{\omega(s)}/s^2
\ll(1+\log T)/T$ and its full weight as an earlier block is
bounded. For $1\le b_0\le\sqrt v$,
\[
 \sum_{\ell\mid s\,\Rightarrow\,\ell\in\mathcal J_j}
 \frac{2^{\omega(s)}b_0^{\Omega(s)}}s
 =\prod_{\ell\in\mathcal J_j}\left(1+\frac{2b_0}{\ell-b_0}\right)
 \le e^{C_0b_0}
\]
by the bounded sum of reciprocals in each block.
Taking $b_0=1$ in earlier blocks and $b_0=\sqrt v$ at a crossing,
where $\Omega(s)>k_j$, gives
\[
 \ll\sum_{j\ge0}\exp\big(C_0j+C_0\sqrt v-
                     v(3/2)^j\log v/256\big)
 \ll e^{-c_0v\log v}.
\]
At a crossing in the last block use $s^{-1}\le T^{-1/2}s^{-1/2}$.
The product over $\ell\le v$ of $1+2/(\sqrt\ell-1)$ is
$\le\exp(O(\sqrt v))$, and there are $O(1+\log h)$ earlier
blocks. This contribution is $T^{-1/2}\exp(O(\sqrt v+\log h))$.
Since $v=u/100$, the preceding bounds prove the upper estimate.

\step{4}{Compare the supports of the square parts}
Hasse's bound \eqref{eq:frob} excludes $D(a_p)>R_0=\sqrt2\,x^{1/4}$.
For $(n,B_S)=1$ we have
\[
 \rho_E(n)=\frac{\delta_E}{n^2}
    \prod_{\ell\mid n}\left(1-\frac1{\ell^2-1}\right)^{-1}
 \ge\frac{\delta_E}{n^2}.
\]
Indeed, for $\ell\notin S$ the probability of
$\lfloor v_\ell/2\rfloor=j$ is $\ell^{-2j}$ for $j\ge1$ by
subtracting consecutive tails in \eqref{eq:full}. Divide by
the local probability of height zero and use \eqref{eq:indep}.
There are $\gg_E R_0$ integers $R_0<n\le2R_0$ coprime to $B_S$,
by counting complete residue blocks modulo $B_S$. Their total
Haar mass gives $\Delta_\infty(x,z)\gg_E x^{-1/4}$ by $\delta_E>0$.
For $b=y$ the first coordinate on primes has no prime divisor
in $(y,2y]$. The disjoint Haar atoms $D_\Gamma=\ell$ there
give $\Delta_y(x,z)\gg_E1/(y\log y)$ by the same formula and
the prime number theorem. Thus Step~4 gives a lower bound
$\exp(-(\tau_b+o(1))\log x)$ in both cases.

\step{5}{Use the support of the observed valuations}
The vector detects $\prod_{\ell\le z}\ell^{v_\ell}>2\sqrt x$,
another event excluded by \eqref{eq:frob}. Suppose $u\to\infty$.
If $\log z\le2\log u$, then $\tau_b\log x\le u\log u/2$ and Step~4
gives \eqref{eq:joint-obstruction}. Otherwise set
$\epsilon=(\log u)^{-1/2}$ and use primes in $(z^{1-\epsilon},z]$
outside $S$. Their divisibility indicators on the Haar space
are independent with probabilities $p_\ell=\ell/(\ell^2-1)$.
Mertens' estimate with error $O(1/\log z)$ on this interval gives
$P=\sum p_\ell=-\log(1-\epsilon)+O(1/\log z)\sim\epsilon$.
Let
\[
 k=\left\lfloor\frac{\log(2\sqrt x)}
                {(1-\epsilon)\log z}\right\rfloor+1
       =(\tfrac12+o(1))u .
\]
Then $k\max p_\ell\ll uz^{-(1-\epsilon)}\le u^{-1+2\epsilon}=o(P)$.
For exactly $k$ successes in this interval the probability is at least
\[
 \prod_\ell(1-p_\ell)\frac{(P-k\max p_\ell)^k}{k!}.
\]
To see this, expand over ordered distinct primes, use
$p_\ell/(1-p_\ell)\ge p_\ell$, and deduct at most $k\max p_\ell$
from the available weight at each choice. These successes force
the excluded event since $z^{(1-\epsilon)k}>2\sqrt x$.
As $\max p_\ell=o(1)$, we have $\sum_\ell\log(1-p_\ell)\ge-2P$
for large $x$. Using $k!\le k^k$, the logarithm of this lower
bound is at least
\[
 -2P+k\log(P/2)-k\log k
 =-(1/2+o(1))u\log u,
\]
since $|\log P|=O(\log\log u)$. Taking the larger of this
probability bound and that of Step~4 gives
\eqref{eq:joint-obstruction}.

For $1\le u\le U$ with $U$ fixed, use instead the primes of
$(\sqrt z,z]$ outside $S$. Now $P=\log2+o(1)$ and
$\max p_\ell=o(1)$ uniformly. For any fixed integer $k>U$ we have
$z^{k/2}\ge x^{k/(2U)}>2\sqrt x$ eventually. The same bound for
exactly $k$ successes gives a positive lower bound depending only
on $U$ for all sufficiently large $x$. Together with
\eqref{eq:joint-obstruction} this proves the lower bound of
\eqref{eq:joint-range}. Since $B\to\infty$ exactly when
$u\to\infty$, the claimed equivalence follows.
\end{proof}

\subsection{The observation range for squarefree traces}

For each set $\mathscr U$ in the countable space of observed
vectors define the subprobability measures
\[
 \mu_{x,z}(\mathscr U)=\Pr_x^*(D(a_p)=1,\ \mathbf X_z\in\mathscr U),\quad
 \nu_z(\mathscr U)=\Pr_\Gamma(D_\Gamma=1,\ \mathbf X_z^\Gamma\in\mathscr U).
\]
Their masses are $s_x=\Pr_x^*(D(a_p)=1)$ and $\delta_E$,
respectively. Write $\|\xi\|_1=\sum_{\mathbf v}|\xi(\{\mathbf v\})|$
for a signed measure on this space. Since $M_*(x)\sim\pi(x)$,
$s_x\to\delta_E$ is equivalent to the squarefree trace asymptotic.

\begin{corollary}[Squarefree traces with prescribed local observations]
\label{cor:squarefree-signs}
Assume the hypothesis for $b=y$ in Theorem~\ref{thm:tv-six}.
For every choice $2\le z=z(x)\le x$,
\[
 \|\mu_{x,z}-\nu_z\|_1\longrightarrow0
 \quad\Longleftrightarrow\quad
 s_x\longrightarrow\delta_E
 \quad\text{and}\quad \frac{\log z}{\log x}\longrightarrow0.
\]
Both necessary conditions hold unconditionally.
\end{corollary}
\begin{proof}
For every $\mathscr U$ we have
\[
 \mu_{x,z}(\mathscr U)\le\Pr_x^*(D_y(a_p)=1,\ \mathbf X_z\in\mathscr U)
              \le\nu_z(\mathscr U)+\Delta_y(x,z).
\]
The first inequality uses $D_y(a_p)\mid D(a_p)$ and the second
tests the two joint probability laws on $\{1\}\times\mathscr U$.
Taking the supremum over $\mathscr U$ bounds the positive mass of
$\mu_{x,z}-\nu_z$ by $\Delta_y(x,z)$. Its total mass is
$s_x-\delta_E$. Consequently
\[
 |s_x-\delta_E|\le\|\mu_{x,z}-\nu_z\|_1
       \le\delta_E-s_x+2\Delta_y(x,z).
\]
This proves necessity of the mass condition. The upper bound in
\eqref{eq:joint-range} now proves sufficiency.

If the range condition fails, take a sequence with
$z\ge x^\alpha$ for some $0<\alpha\le1$. Choose an integer
$k>1/\alpha$ and exponents
$\alpha/2=r_0<r_1<\cdots<r_k=\alpha$. Under Haar measure
conditional on $D_\Gamma=1$, the divisibility indicators at
$\ell\notin S$ are independent. Indeed the conditioning event
imposes one restriction on the components in $S$ and one at
each other prime. Its positive probability is $\delta_E$.
First imposing finitely many of these conditions and then using
continuity from above gives independence on every finite set
of primes outside $S$. By \eqref{eq:full}, at each such prime the
conditional probability of a positive valuation equals
\[
 \vartheta_\ell
 =\frac{\ell/(\ell^2-1)-1/(\ell^2-1)}
        {1-1/(\ell^2-1)}
 =\frac{\ell-1}{\ell^2-2}.
\]
For $j=1,\ldots,k$, the probability of no such divisor in
$(x^{r_{j-1}},x^{r_j}]$ tends to $r_{j-1}/r_j$. This follows
by taking logarithms of $\prod(1-\vartheta_\ell)$, using
$\vartheta_\ell=1/\ell+O(\ell^{-2})$ and Mertens' formula. Thus $\nu_z$
assigns to the event of at least one divisor in every interval
a mass tending to $\delta_E\prod_{j=1}^k(1-r_{j-1}/r_j)>0$.
The intervals are disjoint and contained in $[2,z]$ for large
$x$, so the vector detects this event. The product of the
recorded divisors exceeds $x^{k\alpha/2}>2\sqrt{x}$. By Hasse
the event has zero $\mu_{x,z}$-mass. This proves necessity of
the range condition.
\end{proof}

\subsection{Point probabilities with a prescribed divisor}

For the rest of this section write
\begin{equation}\label{eq:joint-scales}
 m_x=\tfrac12\log\log x,\quad a=10^{-4},\quad Y=x^a,\quad
 V=(\log m_x)^2,\quad Z=x^{1/V}.
\end{equation}
We take $x$ sufficiently large that $Z<Y<y$. Write $v_\ell$
for the valuation of $a_p$ or of $\tr g_\ell$ on the respective
spaces. At each $\ell\notin S$ we use either of two rules.
Count $\ell$ if $v_\ell>0$, or count it if $v_\ell$ is odd.
The first rule counts the distinct
prime divisors of the trace and the second those of its signed
squarefree part $c_p=a_p/D(a_p)^2$. In either case assign the
sign recorded by $X_\ell$. Denote by $C_\eta(<r)$ the
count of sign $\eta\in\{1,-1\}$ for $\ell<r$ and by $C_\eta(\le r)$
the corresponding count through $r$. On the Haar space use the
same definitions with $X_\ell^\Gamma$. We initially keep the
convention at $\ell=p$ from \sref{sec:observed}, so the counts
are functions of the vectors alone. We exclude $\ell=p$ in the
final counts as in Corollary~\ref{cor:normal}. Since $a_p\ne0$,
the condition $p\mid a_p$ forces $p\le3$ by \eqref{eq:frob}.
This change therefore costs at most $2/M_*(x)$ in probability.

The following estimate allows the rule to be chosen separately
at each prime, before observing any trace.

\begin{lemma}[Point probabilities with a divisor condition]
\label{lem:anti-six}
Assume \eqref{eq:joint-level} and \eqref{eq:joint-div}.
For $Z\le r\le Y$ and $s\in\N$ with $s\le x^{10a}$ and all
prime factors at least $r$, uniformly in the rules, the sign
$\eta$ and $k\in\Z$, we have
\begin{equation}\label{eq:joint-point}
 \Pr_x^*\big(\{s\mid a_p\}\cap\{C_\eta(<r)=k\}\big)
       \ll_E\frac{1}{s\sqrt{m_x}}.
\end{equation}
The same bound holds unconditionally on the Haar space with
$s\mid\tr g$ in place of $s\mid a_p$.
\end{lemma}
\begin{proof}
\step{1}{Estimate the Haar probabilities}
By \eqref{eq:indep} and \eqref{eq:jointatom}, the summands are
independent Bernoulli variables with probabilities
$1/(2\ell)+O(\ell^{-2})$ under either rule. Uniformly for
\begin{equation}\label{eq:joint-w}
 \exp(\sqrt{\log x}/2)\le w\le Y,
\end{equation}
the sum of their variances over $\ell<w$ outside $S$ is
$\tfrac12\log\log w+O_E(1)\gg_E m_x$ by Mertens' estimate,
since $\log\log w\ge m_x-\log2$. For independent Bernoulli variables
$B_\ell$, the absolute value of the characteristic function of
their sum at $t$ is at most
\[
 \exp\left(-2\sin^2(t/2)\sum_\ell\operatorname{Var}(B_\ell)\right),
\]
by taking the squared modulus of each factor.
On $[-\pi,\pi]$ one has $|\sin(t/2)|\ge |t|/\pi$.
Thus Fourier inversion bounds every point probability by
$O(\int_{\mathbb R}\exp(-c m_x t^2)\dd t)=O(m_x^{-1/2})$
for some $c>0$. Taking $w=r$ and using
independence from $s\mid\tr g$, of probability
$\nu(s)\ll_E1/s$, proves the Haar assertion.

\step{2}{Sieve an exact configuration of small primes}
For $w$ in \eqref{eq:joint-w} define
\[
 N(w)=\prod_{\substack{\ell<w\\ \ell\notin S}}\ell^{v_\ell}.
\]
Let $F$ specify all the coordinates at these primes, including
valuations and signs, with $N(w)=n\le Y$. If $1\le h_1\le x^{12a}$
is supported on primes at least $w$, we claim that
\begin{equation}\label{eq:selsix}
 \Pr_x^*\big(F\cap\{h_1\mid a_p\}\big)
 \ll_E \frac{\Pr_\Gamma(F)}{h_1}+x^{-1/25}.
\end{equation}
At primes dividing $n$, the prescribed positive valuations and
signs can be tested modulo $n\operatorname{rad}(n)$, where
$\operatorname{rad}(n)=\prod_{\ell\mid n}\ell$. Indeed an
exact valuation $i>0$ requires the residue modulo $\ell^{i+1}$,
and the sign uses only the determinant modulo $\ell$.
Call the joint Haar probability of these conditions $P_1$.
We must exclude divisibility at each prime in
$\mathcal P=\{\ell<w:\ell\notin S,\ \ell\nmid n\}$.
Write $\mathfrak g(\ell)=\ell/(\ell^2-1)$ and extend $\mathfrak g$
multiplicatively to squarefree arguments. We give the details of
the Selberg upper bound to keep the dependence on $n$ explicit.

Use real weights $\theta_d$ on squarefree $d<w$ supported on
$\mathcal P$, with $\theta_1=1$. The square
$(\sum_{d\mid a_p}\theta_d)^2$ majorizes the indicator of no
divisibility at primes of $\mathcal P$. Keeping the conditions
at $n$ and $h_1$, its main term by \eqref{eq:indep} is
\[
 \nu(h_1)P_1\sum_{d,e}\theta_d\theta_e \mathfrak g([d,e]),
\]
where $[d,e]$ denotes the least common multiple. Here
$h_1,n,[d,e]$ are pairwise coprime, and all primes dividing
$n[d,e]$ lie outside $S$. Set
$f(\ell)=\mathfrak g(\ell)/(1-\mathfrak g(\ell))$, again extended multiplicatively,
and $G_0=\sum_{d<w}f(d)$ on the same support as the weights.
Since $\mathfrak g([d,e])=\mathfrak g(d)\mathfrak g(e)/\mathfrak g((d,e))$, the quadratic form equals
\[
 \sum_j\frac1{f(j)}
        \bigg(\sum_{d:\,j\mid d}\theta_d \mathfrak g(d)\bigg)^2,
 \qquad
 \frac1{\mathfrak g((d,e))}=\sum_{j\mid(d,e)}\frac1{f(j)}.
\]
Choose the inner sum to be $\mu(j)f(j)/G_0$. The index set is
closed under division, so M\"obius inversion gives
\[
 \theta_d \mathfrak g(d)
 =\frac{\mu(d)f(d)}{G_0}
       \sum_{\substack{k'<w/d\\(k',d)=1}} f(k')
\]
with $k'$ on the same support. Hence $\theta_1=1$,
$|\theta_d|\le f(d)/\mathfrak g(d)\le d$ and the quadratic form is $1/G_0$.
Here $\ell\ge3$ on $\mathcal P$.

To estimate $G_0$, temporarily allow all primes below $w$.
The sum then dominates $\sum_{d<w}\mu^2(d)/d$ since
$f(\ell)\ge1/\ell$. This last sum is $\gg\log w$ because
writing each positive integer uniquely as $d j^2$ with $d$
squarefree gives
\[
 \sum_{k'<w}\frac1{k'}
 \le\zeta(2)\sum_{d<w}\frac{\mu^2(d)}d .
\]
Separating off primes dividing $n$
or belonging to $S$ bounds the unrestricted sum by $G_0$
times the product of $1+f(\ell)$ at those primes. Thus
\[
 G_0\gg_E (\log w)\prod_{\ell\mid n}(1-\mathfrak g(\ell)),
 \qquad
 G_0^{-1}\ll_E\prod_{\ell\in\mathcal P}(1-\mathfrak g(\ell)).
\]
The second estimate follows from Mertens' product formula since
$\mathfrak g(\ell)=1/\ell+O(\ell^{-3})$. After multiplication by $P_1$
the last product gives $\Pr_\Gamma(F)$.
Each condition in the expanded square is projectively invariant
at modulus $h_1 n\operatorname{rad}(n)[d,e]\le h_1n^2w^2
\le x^{16a}<x^{1/100}$. By \eqref{eq:joint-level}, the total
error is $\ll_E x^{-1/20}(\sum_{d<w}|\theta_d|)^2
\ll_E w^4 x^{-1/20}\ll_E x^{-1/25}$. Combining the main term
with $\nu(h_1)\ll_E1/h_1$ proves \eqref{eq:selsix}.

\step{3}{Tilt the small-prime distribution}
For $\lambda=1/\log w$, uniformly in \eqref{eq:joint-w},
\begin{equation}\label{eq:joint-tilt}
 \E_\Gamma N(w)^\lambda\ll_E1,\qquad
 \sum_{\substack{d\ge1\\ \ell\mid d\Rightarrow w\le\ell<w^2}}
                      d^{-1+\lambda}\ll1 .
\end{equation}
For the first assertion, \eqref{eq:full} gives the factor
$1+O((\ell^\lambda-1)/\ell+\ell^{-2})$ at $\ell<w$ outside $S$.
Indeed $\ell^\lambda\le e$ and the geometric series for exponents
at least two has ratio $\ell^{-1+\lambda}$ bounded away from one.
Use $\ell^\lambda-1\ll\log\ell/\log w$ and
$\sum_{\ell<w}(\log\ell)/\ell\ll\log w$. The second assertion
follows from the Euler product since $\ell^\lambda\le e^2$
and $\sum_{w\le\ell<w^2}1/\ell\ll1$.
Weighting Haar measure by $N(w)^\lambda$ and normalizing
preserves independence by \eqref{eq:indep}, since the weight
factors over the coordinates outside $S$. At all sufficiently
large primes below $w$, the counted sign has probability
$\asymp1/\ell$ under this weight. Valuation one alone gives the
lower bound by \eqref{eq:jointatom}, since its unweighted mass
for sign $\eta$ is $(1-1/\ell)/(2(\ell-\eta))$.
Summing the weighted geometric series over positive valuations
gives the upper bound, and the local normalizing factor is
between $1$ and a fixed constant.
The point probability estimate of Step~1 thus holds for the
tilted law as well.

\step{4}{Choose the largest usable cutoff}
Let $w_j=r^{2^{-j}}$, starting with $j=0$ and ending at the
first $J$ for which $\log w_J\le\sqrt{\log x}$. Since
$\log Z>\sqrt{\log x}$ for large $x$, all these cutoffs satisfy
\eqref{eq:joint-w}. Put $U_j=\log x/\log w_j$.
Classify the traces by the first $j$ with $N(w_j)\le Y$, leaving
those with no such $j$ for Step~5.
In the class $j=0$, sum \eqref{eq:selsix} with $h_1=s$ over
configurations having $C_\eta(<r)=k$. The Haar terms contribute
$\ll_E1/(s\sqrt{m_x})$ by Step~1. We account for all additive
sieve errors at the end.

For $j\ge1$ the condition $C_\eta(<r)=k$ implies
\[
 k-\frac{\log(2\sqrt x)}{\log w_j}\le C_\eta(<w_j)\le k
\]
by \eqref{eq:frob}, since each added prime is at least $w_j$.
This interval contains $O(1+U_j)$ integers. Put $\lambda=1/\log w_j$.
If $N(w_j)>\sqrt Y$, first apply \eqref{eq:selsix} with $h_1=s$.
In the sum of the Haar terms only, insert the majorant
$N(w_j)^\lambda Y^{-\lambda/2}$. The normalizing factor is
bounded by \eqref{eq:joint-tilt}, so summing the tilted point
estimate of Step~3 over this interval gives a contribution
\begin{equation}\label{eq:joint-jcost}
 \ll_E \frac{1+U_j}{s\sqrt{m_x}}\,e^{-aU_j/2}.
\end{equation}

If $N(w_j)\le\sqrt Y$, minimality of $j$ implies that the part
$N(w_{j-1})/N(w_j)$ supported in $[w_j,w_j^2)$ exceeds $\sqrt Y$.
Multiplying its prime factors one by one, with repetitions,
we find a divisor
$d$ in $(\sqrt Y,\sqrt Y\,w_j^2]$. We have $w_j^2=w_{j-1}\le r$,
so $d\le x^{2a}$ and $(d,s)=1$. Use \eqref{eq:selsix} with
$h_1=sd\le x^{12a}$. The sum of $1/d$ over the possible divisors
is $\ll Y^{-\lambda/2}$ by \eqref{eq:joint-tilt}. The untilted
point probability estimate gives \eqref{eq:joint-jcost} again.
The sum over $j\ge1$ converges uniformly after factoring out
$1/(s\sqrt{m_x})$, since $U_{j+1}=2U_j$.

\step{5}{Bound the exceptional cases and the additive errors}
If $N(w_J)>Y$, multiplying its factors up to the first crossing
of $Y$ gives a divisor $d\in(Y,Yw_J]$ supported below $w_J$.
Then $(d,s)=1$ and $sd\le x^{12a}$. Applying \eqref{eq:joint-div}
to $sd$ and using $\one_{d>Y}\le(d/Y)^{1/\log w_J}$, we bound
the contribution by
\[
 \ll_E\frac{Y^{-1/\log w_J}}s
        \prod_{\ell<w_J}(1-\ell^{-1+1/\log w_J})^{-1}
 \ll_E\frac{e^{-a\sqrt{\log x}}\log w_J}{s}.
\]
For the last product compare with Mertens' product, bounding
the ratio as in Step~3. This is $o(1/(s\sqrt{m_x}))$.
Finally there are $O(\log\log x)$
levels, at most $\sum_{n\le Y}2^{\omega(n)}\le Y(1+\log Y)$
configurations at each level and at most $x^{2a}$ auxiliary
divisors per configuration. Thus all additive errors from
\eqref{eq:selsix} total $O_E(x^{-1/30})$, which is admissible
uniformly for $s\le x^{10a}$.
\end{proof}

\subsection{A two-dimensional normal approximation with optimal order}

Write $C_\eta=C_\eta(p)$ for the count over all $\ell\notin S$,
$\ell\ne p$, on the prime space, using one of the two rules
above throughout. We use $C_+$ and $C_-$ for $C_1$ and $C_{-1}$,
respectively. Put
$W_\eta=(C_\eta-m_x)/\sqrt{m_x}$ and
$\rho_E(A)=\sum_{d\in A}\rho_E(d)$ for $A\subseteq\N$.
Recall that $\Phi$ is the standard normal distribution function.

\begin{theorem}[All prime divisors with their splitting signs]
\label{thm:normal-six}
For $b=y=x^{1/24}$ assume the zero bound at $0.8749$ of
Theorem~\ref{thm:tv-six}. For $b=\infty$ assume \eqref{eq:ERH}
or one of the alternatives in Lemma~\ref{lem:joint-input}.
Uniformly in $A\subseteq\N$ and $t_+,t_-\in\mathbb R$,
\begin{equation}\label{eq:normal-all}
 \Pr_x^*(D_b(a_p)\in A,\ W_1\le t_+,\ W_{-1}\le t_-)
 =\rho_E(A)\Phi(t_+)\Phi(t_-)+O_E(m_x^{-1/2}).
\end{equation}
The estimate holds for the distinct prime divisors of $a_p$
and for those of $c_p=a_p/D(a_p)^2$. It extends with the same
order of error to every rectangle with sides parallel to the
axes, using its probability under two independent standard
normals. In particular, $A=\N$ and $b=y$ give the joint normal
approximation for either choice of divisor count under the
zero bound at $0.8749$. For each fixed $d$ with $\rho_E(d)>0$,
the conditional law given $D_b(a_p)=d$ has the same normal
approximation with error $O_{E,d}(m_x^{-1/2})$. The order of
the uniform error in \eqref{eq:normal-all} is optimal.
\end{theorem}

For $d=1$ the conditioning at $b=y$ requires that no prime
square through $y$ divide the trace. At $b=\infty$ it requires
a squarefree trace. The center $m_x$ is larger than the center
$\tfrac12\log\log\log x$ for the shorter counts in
Corollary~\ref{cor:normal}. For the number of distinct prime
divisors of the trace without the splitting signs, compare
\cite[Theorem~3]{CDSS}.

\phantomsection\label{pf:normal}
\begin{proof}
\step{1}{Condition the Haar model on the square part}
We first prove the estimate for the two Haar counts through
$Y=x^a$ and the entire $D_\Gamma$. Given $D_\Gamma=d$ of positive
mass, the variables at $\ell\notin S$ remain independent. Each
is conditioned separately by $\lfloor v_\ell/2\rfloor=v_\ell(d)$.
This follows from \eqref{eq:indep} first with finitely many
conditions and then by continuity from above. At $\ell\nmid d$
outside $S$, the only possible positive valuation is one.
Thus by \eqref{eq:jointatom} and \eqref{eq:full} the probability
of counting sign $\eta$ under either rule is
\[
 \frac{1-1/\ell}{2(\ell-\eta)}
       \left(1-\frac1{\ell^2-1}\right)^{-1}
   =\frac1{2\ell}+O(\ell^{-2}).
\]
Changing the parameters at $\ell\mid d$ affects each sum of
means or variances by $O(\omega(d))$. By Mertens' estimate and
$\log\log Y=\log\log x+O(1)$ the mean and variance of each
count equal $m_x+O_E(1+\omega(d))$. When $\omega(d)\le m_x/4$
each variance is $\gg_E m_x$, since omitting the $\ell\mid d$
from the case $d=1$ loses at most $\omega(d)$.

\step{2}{Obtain the product of the two normal laws}
In the conditional model write $\alpha_\ell,\beta_\ell$ for
the probabilities of the positive and negative signs being
counted. All sums in this step over $\ell$ are restricted to
$\ell\le Y$ outside $S$. Both parameters are positive since
valuation $2v_\ell(d)+1$ with either sign has positive probability
by \eqref{eq:jointatom}. In particular $\alpha_\ell<1$.
Given the positive indicators $I_\ell$, the negative indicators
are independent Bernoulli variables with parameters
\[
 \widetilde\beta_\ell=\frac{\beta_\ell(1-I_\ell)}{1-\alpha_\ell}.
\]
This follows from mutual
exclusion at each prime and independence across primes. When
$I_\ell=1$ the absolute parameter change is $\beta_\ell$, and
when $I_\ell=0$ it is $\alpha_\ell\beta_\ell/(1-\alpha_\ell)$.
Consequently
\[
 \E_\Gamma\!\left(\sum_\ell|\widetilde\beta_\ell-\beta_\ell|
                  \,\middle|\,D_\Gamma=d\right)
 =2\sum_\ell\alpha_\ell\beta_\ell\ll_E1+\omega(d).
\]
Here $\alpha_\ell\beta_\ell\ll\ell^{-2}$ away from the prime
divisors of $d$. The absolute changes in the mean and variance of the negative
count are each at most that sum of absolute changes, since
$t(1-t)$ is $1$-Lipschitz on $[0,1]$. If $\omega(d)\le m_x/4$,
the variance before conditioning on the positive indicators is
at least $m_x/2$ for large $x$, by Step~1. By Markov's inequality
the sum of the absolute changes exceeds $m_x/4$ with conditional
probability $O_E((1+\omega(d))/m_x)$. Outside this exceptional
set the variance after conditioning is at least $m_x/4$.

For independent Bernoulli variables of total variance $\sigma^2>0$,
the distribution function of their standardized sum differs from
$\Phi$ by $O(1/\sigma)$. Indeed the sum of their third absolute
centered moments is at most $\sigma^2$, so this is the
one-dimensional Berry--Esseen inequality for independent,
possibly nonidentically distributed variables
\cite[Theorem~0.1]{Vershynin}.
Changing a normal law of mean $m$ and variance $\sigma^2\gg m_x$
to one of mean and variance $m_x$ costs, uniformly in the argument,
\[
 \ll |m-m_x|/\sqrt{m_x}+|\sigma^2-m_x|/m_x
\]
by differentiating $\Phi((t-m)/\sigma)$ in $m$ and $\sigma^2$.
Indeed the derivatives are bounded by constant multiples of
$1/\sigma$ and $1/\sigma^2$ since both $\Phi'(v)$ and
$v\Phi'(v)$ are bounded on $\mathbb R$.

Apply these estimates to the negative count given all positive
indicators. In expectation over those indicators the uniform
error is $O_E((1+\omega(d))/\sqrt{m_x})$, including the exceptional
set above. Multiplication by the indicator for the positive
threshold cannot enlarge this absolute error bound.
Applying the same one-dimensional estimate to the positive
count now gives the product $\Phi(t_+)\Phi(t_-)$ with that error.
For $\omega(d)>m_x/4$ this last bound holds trivially.
Since $\E_\Gamma\omega(D_\Gamma)=\sum_\ell\nu(\ell^2)<\infty$,
summing with weights $\rho_E(d)$ over $d\in A$ proves the
claimed Haar estimate.

\step{3}{Keep the small-prime law with additional divisibility and signs}
We compare the counts through $Y$ on the two spaces. On each,
replace the square part by $D_Z$ and retain the chosen counting
rule through $Z$. On $Z<\ell\le Y$ count every positive valuation
once, with its sign. A change of rule affects the count only at
a positive even valuation. Since $Y<y$, any change in the square
part or either count requires a prime above $Z$ in $D_b(a_p)$
or $D_\Gamma$, respectively. Its probability is
$O_E(1/Z+x^{-\xi})=o(m_x^{-1/2})$ by \eqref{eq:joint-escape}.
For $b=y$, restoring the square coordinate after this change
requires only control of square divisors through $y$.

For squarefree $s\le x^{10a}$ supported in $(Z,Y]$, let $J_s$
specify divisibility and one prescribed sign at each prime of $s$.
For some $c_1>0$ and uniformly for all such $s$, all assignments
of signs and all tests $|F|\le1$ on the coordinates through $Z$,
\begin{align}
 &\left|\E_x^*\!\left[F(\mathbf X_Z)\one_{J_s}\right]-
   \E_\Gamma\!\left[F(\mathbf X_Z^\Gamma)\one_{J_s}\right]\right|
 \ll_E \frac{e^{-c_1 V\log V}}s+x^{-1/25}.
 \label{eq:weightsix}
\end{align}
To check this, use Steps~1--3 of the proof of
Theorem~\ref{thm:tv-six} with $z=Z$ and $v=V/100\to\infty$.
Omit the first block of square heights since $D_Z$ is determined
by the coordinates through $Z$. The remaining blocks involve
only primes $\le Z$, so $(m,s)=1$ for every modulus $m$ they
produce. Imposing $J_s$ replaces $m$ by
$ms\le x^{1/500+10a}<x^{1/100}$ by \eqref{eq:joint-budget}.
The signs on $s$ are already fixed, so the retained error is
$\ll_E x^{-1/20+3/500}\ll x^{-1/25}$. Each crossing now requires
$ms\mid a_p$ or the Haar analogue.
The bound $O_E(1/(ms))$ gives the additional factor $1/s$
in the sum of crossings. The contribution of the last block
is absorbed because $V\log V=o(\log x)$.

\step{4}{Expand the remaining signs}
For $j\ge0$ use the blocks of primes
\[
 \mathcal I_j=\{\ell: Z<\ell\le Y,\ Y^{2^{-j-1}}<\ell\le Y^{2^{-j}}\},
 \qquad K_j=\lfloor(3/2)^j\rfloor .
\]
Set $t_1=t_+$, $t_{-1}=t_-$ and
$k_\eta=\lfloor m_x+t_\eta\sqrt{m_x}\rfloor$.
Take the indicator of $D_Z\in A$ and of both modified counts
through $Y$ being at most their respective $k_\eta$. At each
prime of $(Z,Y]$ write evaluation as evaluation at zero plus
the difference between evaluation at the observed sign and at
zero, with zero difference when the prime does not divide.
Retain at most $K_j$ differences in each block. Index the terms
by the squarefree product $s$ of the primes at which a difference
was selected. Each retained index, and each prefix through a first crossing,
satisfies
\[
 \log s\le\left(\sum_{j\ge0} K_j2^{-j}+1\right)\log Y
 \le5\log Y .
\]
A retained index gives at most $2^{\omega(s)}$ assignments of
signs. The corresponding coefficients are functions only of
$\mathbf X_Z$, of modulus at most $2^{\omega(s)}$. By
\eqref{eq:weightsix} the retained discrepancy is
\begin{align*}
 &\ll_E e^{-c_1 V\log V}\prod_{Z<\ell\le Y}(1+4/\ell)
        +x^{-1/25}\sum_{s\le x^{5a}}4^{\omega(s)}\\
 &\ll_E e^{-c_1 V\log V}V^4+x^{-1/25+15a}
 =o(m_x^{-1/2}),
\end{align*}
where we used $4^{\omega(s)}\le s^2$ and
$V\log V/\log m_x\to\infty$. Mertens' estimate bounds the
product by $O(V^4)$ since $\log Y/\log Z=aV$.

\step{5}{Localize each crossing to a boundary of the rectangle}
For omitted indices fix the first block exceeding its limit
and the product $s$ of all selected primes through this first
crossing, including the selections in all earlier blocks.
Read in decreasing prime order, and write $r$ for the last
prime of $s$. No constraint remains on the choices in $(Z,r)$,
so their sum telescopes to evaluation at the observed states.
For a fixed assignment of signs on $s$, expand every difference
above $r$ into its two evaluations. The difference at $r$ now
changes a single count by one and leaves $D_Z$ unchanged.
If the sign at $r$ is $\eta$ and the fixed contribution above
$r$ to that count is $j_0$, the difference in its threshold
indicator is
\[
 \one_{C_\eta(<r)+j_0+1\le k_\eta}
 -\one_{C_\eta(<r)+j_0\le k_\eta}
 =-\one_{C_\eta(<r)=k_\eta-j_0}.
\]
Here the count uses the chosen rule through $Z$ and positive
valuations on $(Z,r)$. This is precisely the reason for allowing
different rules in Lemma~\ref{lem:anti-six}.

There are at most $2^{\omega(s)}$ assignments of signs and
$2^{\omega(s)-1}$ evaluations from the earlier differences.
In each term keep the divisibility by $s$ and the point condition
just obtained, dropping the prescribed signs and all other
constraints for an upper bound. We have $Z<r\le Y$,
$s\le Y^5=x^{5a}$ and all prime factors of $s$ are at least
$r$. Thus \eqref{eq:joint-point} gives a bound of
$O_E(4^{\omega(s)}/(s\sqrt{m_x}))$ for the group on either space.
To sum over prefixes, use $\sum_{\ell\in\mathcal I_j}4/\ell\le C_2$
uniformly. The earlier blocks contribute at most $e^{C_2j}$,
and the crossing block must supply exactly $K_j+1$ primes.
Hence
\[
 \sum_{\text{crossing prefixes }s}\frac{4^{\omega(s)}}s
 \le\sum_{j\ge0} e^{C_2 j}\frac{C_2^{K_j+1}}{(K_j+1)!}<\infty .
\]
Indeed the ordered sum over $K_j+1$ distinct primes in the
crossing block is at most $C_2^{K_j+1}$, and each set occurs
$(K_j+1)!$ times. The factorial gives convergence since $K_j$
grows geometrically. The bound is independent of $x$.
This proves comparison through
$Y$ with error $O_E(1/\sqrt{m_x})$ after restoring the original
rules and square parts by Step~3.

\step{6}{Remove the last cutoff and check the order of the error}
On the prime space at most $\log(2\sqrt x)/\log Y=O(1)$
distinct prime divisors of a nonzero trace exceed $Y$. The
same bound holds for its squarefree part. Excluding $\ell=p$
costs at most $2/M_*(x)$ as noted above. For the remaining
primes, choose a constant $K$ bounding the number of added
divisors. The desired probability lies between the probabilities
for the counts through $Y$ with both thresholds lowered by
$K/\sqrt{m_x}$ and with both thresholds unchanged, up to this
exceptional error. The normal density is bounded, so Steps~1--5
prove \eqref{eq:normal-all}. For $b=y$ this argument uses no
estimate for square divisors with prime root above $y$.
Taking one-sided limits in the thresholds and applying
inclusion--exclusion with at most four terms gives the result
for arbitrary rectangles with sides parallel to the axes.
Taking $A=\{d\}$ and sending both thresholds to infinity gives
$\Pr_x^*(D_b(a_p)=d)=\rho_E(d)+O_E(m_x^{-1/2})$. For fixed
$d$ with $\rho_E(d)>0$, this is at least $\rho_E(d)/2$ for
large $x$. Division proves the conditional assertion.

Take $A=\N$ and send one threshold to infinity. The other marginal
has mass bounded below in $[-1,1]$ for large $x$ by the convergence
just proved. This mass is distributed among $O(\sqrt{m_x})$
points of the standardized lattice. A jump of size
$\gg1/\sqrt{m_x}$ forces uniform distance at least half its size
from every continuous distribution function.
\end{proof}

\section{The remaining estimate for a fixed curve}\label{sec:last}

For squarefreeness only the mass lost at $d=1$ matters. For the
full distribution one must also account for the loss at every
other value of the square part. We give a single comparison that
separates these losses and retains the splitting signs if desired.

Write $L=\log x$, $H=\log L$, $y=Y_-(x)$ and $Z=Z_b^\ast(x)$
as in \sref{sec:witness}, with $0\le b\le H/100$.
Let $\mathscr T_x$ be the event that $\ell^2\mid a_p$ for some
prime $\ell>y$ and $\mathscr W_x(Z)$ the same event with
$y<\ell\le Z$. For $d\in\N$ put
\[
 w_x(d;Z)=\Pr_x^*(D_y(a_p)=d,\ \mathscr W_x(Z)),\qquad
 r_+=\max\{r,0\}\quad(r\in\mathbb R).
\]
We use $\mathscr W_x(\infty)=\mathscr T_x$.

\begin{corollary}[The deficit at each value of the square part]\label{cor:profile}
Unconditionally,
\begin{equation}\label{eq:profile}
 \sum_{d\ge1}\left|(\rho_E(d)-\mathbb P_x(d))_+-w_x(d;Z)\right|
 \ll_E L^{-1/4}H^{-3/4}+\sqrt{(\log H+b)/H}.
\end{equation}
For $Z=\infty$ the square-root term can be omitted. There is
also a joint version. For $2\le z\le y$ replace the Haar and
prime masses by the joint masses at $(d,\mathbf v)$ for the
full square part and the observed vector. Intersect the event in
$w_x$ with $\{\mathbf X_z=\mathbf v\}$ and sum over $d,\mathbf v$.
Then the same estimates hold with $L^{-1/4}H^{-3/4}$ replaced
by $\varepsilon_c$ of Theorem~\ref{thm:G} for some $c>0$.
\end{corollary}

\begin{proof}
If $d$ has no prime factor exceeding $y$, then $D(a_p)=d$ is
equivalent to $D_y(a_p)=d$ and $\mathscr T_x$ failing. If $d$ has
a prime factor above $y$, the truncated mass and $w_x(d;\infty)$
are both zero. Consequently, in both cases,
\[
 (\mathbb P_{x,y}(d)-\mathbb P_x(d))_+=w_x(d;\infty).
\]
The same identity holds within each observed vector value, without
dividing by its probability. Since $|r_+-s_+|\le|r-s|$, replacing
the truncated law by the Haar law on the left costs at most twice
their total variation distance in the sum of absolute errors.
For any $Z\ge y$ the decrease in $w_x(d;Z)$ from the infinite
cutoff is nonnegative for each $d$. Since the events $D_y(a_p)=d$
partition the sample, the sum of these decreases is precisely
$\Pr_x^*(\mathscr T_x\setminus\mathscr W_x(Z))$. Each prime in
this difference contributes at least one pair to $T_E(x,Z)$.
We have thus proved, with $T_E(x,\infty)=0$,
\[
 \sum_{d\ge1}\left|(\rho_E(d)-\mathbb P_x(d))_+-w_x(d;Z)\right|
 \le 2d_{\rm TV}(\mathbb P_{x,y},\rho_E)+\frac{T_E(x,Z)}{M_*(x)}.
\]
Inserting the vector only refines the partition, so the same
inequality holds with the joint distance and the joint masses.

Without observations this distance is bounded by \eqref{eq:growing}
and the Haar tail $\sum_{\ell>y}\nu(\ell^2)\ll_E1/(y\log y)$,
using Lemma~\ref{lem:density} and partial summation. With observations
use \eqref{eq:joint}. For the finite upper endpoint apply
\eqref{eq:witness} and Theorem~\ref{thm:D}.
\end{proof}

\noindent
The comparison treats a loss at a given atom even if some other
atoms carry an excess. In particular, for $b=o(H)$ the total
variation distance differs from the loss at $d=1$ by
\[
 d_{\rm TV}(\mathbb P_x,\rho_E)-
     \left(\delta_E-\frac{\sfcount(x)}{\pi(x)}\right)
 =\Pr_x^*(D_y(a_p)>1,\ \mathscr W_x(Z))+o(1).
\]
Indeed sum \eqref{eq:profile} over $d>1$, use
$M_*(x)/\pi(x)\to1$ and apply \eqref{eq:upper4} to remove
the positive part at $d=1$. The right side counts traces already
rejected at a small prime.

\subsection{A disjoint count for the trace case of ADHT}
Take $b=0$ so that $Z=x^{1/4}(\log x)^{-1/4}$. Recall that
$R_\ell(x)$ counts the good primes $p\le x$ with $a_p\ne0$
for which $\ell$ is the least prime whose square divides $a_p$.
Then the precise outstanding estimate is
\begin{equation}\label{eq:last}
 \boxed{\displaystyle
 \sum_{c_E\sqrt{\log x/\log\log x}<\ell\le (x/\log x)^{1/4}}
       R_\ell(x)=o(\pi(x)).}
\end{equation}
The sum runs over primes. Here is a direct proof of the equivalence.
For $y=Y_-(x)$ let $S_y(x)$ be the number of good primes $p\le x$
with $a_p\ne0$ and $D_y(a_p)=1$. For any $Z\ge y$,
\begin{equation}\label{eq:first-failure-bound}
 0\le S_y(x)-\sfcount(x)-\sum_{y<\ell\le Z}R_\ell(x)\le T_E(x,Z).
\end{equation}
Indeed each nonsquarefree trace counted by $S_y(x)$ has a unique
least prime $\ell$ whose square divides it. If $\ell\le Z$, then $p$
contributes exactly once to the sum. If $\ell>Z$, the pair
$(p,\ell)$ contributes to $T_E(x,Z)$. In particular the displayed
prime sum is exactly $M_*(x)w_x(1;Z)$.

The Haar tail is at most $\sum_{\ell>y}\nu(\ell^2)\ll_E1/(y\log y)$
by Lemma~\ref{lem:density} and partial summation over the primes.
Consequently \eqref{eq:growing} gives
$S_y(x)/M_*(x)=\delta_E+O_E(L^{-1/4}H^{-3/4})$. To pass to the
proportion among all primes, Lemma~\ref{lem:descent4} supplies
$M_*(x)/\pi(x)=1+O_E(H/L)$. Inserting these estimates and the tail
bound \eqref{eq:witness} into \eqref{eq:first-failure-bound} gives,
uniformly for $0\le b\le H/100$ and $Z=Z_b^\ast(x)$,
\[
 \left|\frac{\sfcount(x)+\sum_{y<\ell\le Z}R_\ell(x)}{\pi(x)}
          -\delta_E\right|
 \ll_E L^{-1/4}H^{-3/4}+\sqrt{(\log H+b)/H}.
\]
At $b=0$ the right side tends to zero. This proves that
\eqref{eq:last} is necessary and sufficient for
$\sfcount(x)\sim\delta_E\pi(x)$. The same conclusion holds for any one
choice $b=o(H)$ in the stated range with the corresponding upper
endpoint. A lower bound $\sfcount(x)/\pi(x)\ge\delta_E-o(1)$ would
therefore suffice. Alternatively, specialize \eqref{eq:profile} to
$d=1$ and use \eqref{eq:upper4} to remove the positive part.

For two probability laws the sum of the positive differences is
their total variation distance. Thus the full law requires
$\sum_d w_x(d;Z)=o(1)$. Equivalently, it suffices and is necessary
that $w_x(d;Z)\to0$ for each fixed $d$. Indeed for fixed $R$
the tail is at most $\Pr_x^*(D_y(a_p)>R)$, which tends to
$\rho_E((R,\infty)\cap\N)$ by the truncated comparison used above.
Let $R$ tend to infinity after $x$. The condition at $d=1$ alone
does not control the other losses by this argument.

\subsection{A sufficient bound for repeated traces}
The elementary inequality \eqref{eq:costcol} gives one way to prove
\eqref{eq:last} without a zero hypothesis. With the multiplicities
$r_x(t)$ of \sref{sec:concnew}, it would suffice to show
\[
 \sum_{\substack{0<|t|\le2\sqrt x\\D_y(t)=1}}r_x(t)^2
     =o\left(\frac{x^{3/2}\sqrt H}{L^{3/2}}\right),
\]
where $y\log y\asymp_E\sqrt{LH}$. Indeed there are at most
$4\sqrt x\sum_{\ell>y}\ell^{-2}\ll\sqrt x/(y\log y)$ possible
nonzero signed traces in the sum \eqref{eq:last}. Applying
Cauchy--Schwarz to their multiplicities would bound that sum by
\[
 \left(\frac{O(\sqrt x)}{y\log y}
       \,o\left(\frac{x^{3/2}\sqrt H}{L^{3/2}}\right)\right)^{1/2}
       =o(x/L)=o(\pi(x)).
\]
The same moment hypothesis over all nonzero traces would give
the full law. This moment estimate asks for more information
than the exceptional count alone. Neither
it nor \eqref{eq:last} is established by our unconditional estimates.
The constructions in Appendix~\ref{app:collision-models} show how a
positive loss can persist in sequences of integers satisfying the
specified local tests. For actual Frobenius traces the remaining
squarefree question is exactly the disjoint count in \eqref{eq:last}.

\appendix
\phantomsection\addcontentsline{toc}{part}{Appendices}

\section{Proof of the prime ideal estimates}\label{app:explicit}
Lemma~\ref{lem:analytic} supplies the prime ideal estimates used in the
cofactor sieve. We give its proof here so that the unconditional
identities can also be used in the proofs of the relative estimates
in \sref{sec:relative} and \sref{sec:shortstrip}. The classical inputs are
abelian class field theory, the conductor--discriminant formula
and the continuation, growth and functional equation of the
completed $L$-functions of finite order Hecke characters. See
\cite[Chapters~VI and VII]{Neu} and \cite[\S2C]{TZ19}.
We work with the finite abelian extension $J/K$ and a character
$\chi$ of $\Gal(J/K)$, writing $n=n_K$, $h=[J:K]$ and
$\delta=\delta_\chi$. Thus $n_J=hn$. The argument below also
applies to $J=K$. All sums over zeros count multiplicities.
Everything through the exact formula \eqref{eq:shift}, including
\eqref{eq:cond} and \eqref{eq:zeros}, holds without any zero-free
hypothesis in the open strip. We impose the hypothesis of
Lemma~\ref{lem:analytic} only in Step~5 of \sref{app:shift} and
the subsequent removal of smoothing.

\subsection{Conductors and zero location}\label{app:cond}
\step{1}{Bound a single conductor by averaging over characters}
Recall $Q_\chi=\Delta_K\Nm\fcond_\chi$. We claim
\begin{equation}\label{eq:cond}
 \log Q_\chi\le 2n\log\rd(J).
\end{equation}
For any character $\psi$ of $\Gal(J/K)$, write
$\chi=(\chi\psi)\psi^{-1}$. At each finite place $\pfr$ the unit
subgroups $U_\pfr^j$ of \sref{sec:prime} decrease with $j$. At
the larger of the conductor exponents of $\chi\psi$ and $\psi^{-1}$
both factors are trivial on $U_\pfr^j$, so $\chi$ is trivial there
as well. Its exponent is therefore at most that maximum.
In particular
$\fcond_\chi\mid\fcond_{\chi\psi}\fcond_{\psi^{-1}}$.
Taking logarithms of norms and summing over the $h$ characters,
each of the maps $\psi\mapsto\chi\psi$ and $\psi\mapsto\psi^{-1}$
permutes the group. The conductor--discriminant identity
$\Delta_J=\Delta_K^h\prod_\psi\Nm\fcond_\psi$ gives
\[
 h\log\Nm\fcond_\chi\le2\sum_{\psi}\log\Nm\fcond_\psi
 =2(\log\Delta_J-h\log\Delta_K).
\]
Divide by $h$ and add $\log\Delta_K$ to get
$\log Q_\chi\le (2/h)\log\Delta_J-\log\Delta_K
\le 2n\log\rd(J)$, as $\Delta_K\ge1$.

\step{2}{Check the boundary at real part one}
For $v>1$ and real $t$, expand the logarithm of the Euler
product for $\zeta_J$. Since
$3+4\cos u+\cos(2u)=2(1+\cos u)^2\ge0$ for real $u$, each prime
power makes a nonnegative contribution to the logarithm of
\[
 \zeta_J(v)^3\,|\zeta_J(v+it)|^4\,|\zeta_J(v+2it)|.
\]
The product is at least one. If $t\ne0$ and $\zeta_J(1+it)=0$,
the first factor is $O_J((v-1)^{-3})$, the second is
$O_{J,t}((v-1)^4)$ and the last stays bounded as $v\downarrow1$.
This contradicts the lower bound. Abelian factorization now gives
nonvanishing of every factor on $\Re s=1$ away from $1$.
At $1$ the trivial factor $\zeta_K$ accounts for the simple
pole of $\zeta_J$. The quotient of the two zeta functions has a
finite nonzero limit there, so all the other factors are nonzero
at $1$ as well.

\step{3}{Complete the functions and locate their zeros}
Write $\Gamma_{\rm Eu}$ for the Euler gamma function and define
$\Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma_{\rm Eu}(s/2)$. The
archimedean shifts $\iota_j\in\{0,1\}$ are the parities at real
places, with $0$ for the trivial character and $1$ for the sign
character of $\mathbb R^\times$. At a complex place a continuous
character of finite order is trivial by connectedness of
$\C^\times$. We include one shift of each kind there, since
the duplication formula gives
\[
 \Gamma_{\mathbb R}(s)\Gamma_{\mathbb R}(s+1)
 =2(2\pi)^{-s}\Gamma_{\rm Eu}(s).
\]
The resulting list has length $n$ because each complex place
accounts for two embeddings. Define
\[
 \mathfrak g_\chi(s)=\prod_{j=1}^n\Gamma_{\mathbb R}(s+\iota_j),
 \qquad
 \Lambda(s,\chi)=Q_\chi^{s/2}\mathfrak g_\chi(s)L(s,\chi),
 \qquad
 \xi_\chi(s)=(s(s-1))^\delta\Lambda(s,\chi).
\]
Complex conjugation preserves the kernel of the character at
each finite place and its parity at each real place. In
particular $Q_{\bar\chi}=Q_\chi$ and
$\mathfrak g_{\bar\chi}=\mathfrak g_\chi$.
The completed function satisfies
$\Lambda(s,\chi)=\varepsilon_\chi\Lambda(1-s,\overline\chi)$ with
$|\varepsilon_\chi|=1$. The function $\xi_\chi$ is entire of order
one. The Euler product and Step~2 give no zeros for $\Re s\ge1$,
including at $1$ after cancellation of the possible simple pole.
The functional equation then excludes zeros for $\Re s\le0$.
In the open strip the completion factors are regular and nonzero.
Thus the zeros $\rho=u_\rho+i t_\rho$ of $\xi_\chi$ are precisely
the zeros of $L(s,\chi)$ in $0<\Re s<1$, where $u_\rho,t_\rho$
are real.

\subsection{A uniform local count of zeros}\label{app:zeros}
For every real $t$ put $H_\chi(t)=\log Q_\chi+n\log(2+|t|)$.
In this subsection only $0<u_\rho<1$ will be used. We claim
\begin{equation}\label{eq:zeros}
 \sum_\rho\frac{1}{1+(t-t_\rho)^2}\ll H_\chi(t).
\end{equation}
\step{1}{Justify the real-part sums}
By Hadamard factorization of the entire function of order one
with $\xi_\chi(0)\ne0$, we have $\sum_\rho|\rho|^{-2}<\infty$
and, for a constant $B_\chi$ and $s$ away from the zeros,
\[
 \frac{\xi_\chi'}{\xi_\chi}(s)
  =B_\chi+\sum_\rho\left(\frac1{s-\rho}+\frac1\rho\right).
\]
For $s=v+it$ fixed and $|\rho|>2|s|$, the real part of
$1/(s-\rho)$ has absolute value $|v-u_\rho|/|s-\rho|^2
\le4(|v|+1)/|\rho|^2$. Likewise $\Re(1/\rho)=u_\rho/|\rho|^2$.
The two real-part sums therefore converge separately and absolutely.

\step{2}{Remove the unknown constant}
Complex conjugation in the Euler product and continuation give
$\xi_{\bar\chi}(\bar s)=\overline{\xi_\chi(s)}$. Combining
this with the functional
equation gives $|\xi_\chi(v+it)|=|\xi_\chi(1-v+it)|$ and pairs
each zero $\rho$ with $1-\bar\rho$ of the same multiplicity.
Choose $t$ outside the countable set of zero ordinates. The
derivative in $v$ of $\log|\xi_\chi(v+it)|$ vanishes at $v=1/2$
by symmetry. This derivative is $\Re(\xi_\chi'/\xi_\chi)(v+it)$.
At $s=1/2+it$ the two members of each pair give opposite real
parts in $1/(s-\rho)$, while a zero on the line contributes
zero by itself. Step~1 justifies the pairing. We conclude that
$\Re B_\chi+\sum_\rho\Re(1/\rho)=0$. This identity is independent
of $t$. Substituting it at $s=2+it$ now gives, for all real $t$,
\[
 \Re\frac{\xi_\chi'}{\xi_\chi}(2+it)
    =\sum_\rho\frac{2-u_\rho}{(2-u_\rho)^2+(t-t_\rho)^2}.
\]

\step{3}{Estimate on the line of absolute convergence}
Since $1<2-u_\rho<2$, each summand is at least
$1/(4(1+(t-t_\rho)^2))$. In the logarithmic derivative of
$\xi_\chi$ the conductor contributes $(\log Q_\chi)/2$.
The two factors in $(s(s-1))^\delta$ give bounded terms.
Stirling's formula for large $|t|$ and boundedness on compact
sets avoiding poles give a total $O(n\log(2+|t|))$ for the
gamma derivatives. For $v=2$ or $v=3/2$ the Euler product yields
\[
 \left|\frac{L'}{L}(v+it,\chi)\right|
 \le\sum_p\sum_{\pfr\mid p}
       \frac{f(\pfr/p)\log p}{p^{v f(\pfr/p)}-1}
 \le n\sum_p\frac{\log p}{p^v-1}\ll n.
\]
Indeed if $e(\pfr/p)$ is the exponent of $\pfr$ in $p\mathcal O_K$,
taking norms in the factorization of this ideal gives
$\sum_{\pfr\mid p}e(\pfr/p)f(\pfr/p)=n$. Thus the residue degrees
sum to at most $n$. The last series converges even at $v=3/2$
by comparison with $\sum_{k\ge2}(\log k)/k^{3/2}$.
This proves \eqref{eq:zeros}.
Each zero with $|t_\rho-t|\le1$ contributes at least $1/2$ on
the left of \eqref{eq:zeros}, so there are $O(H_\chi(t))$ such
zeros.

\subsection{Mellin inversion and the shift}\label{app:shift}
\step{1}{Invert the weight}
For the general explicit formula see Iwaniec and Kowalski
\cite[Theorem~5.11]{IK}, used in the proof of \cite[Lemma~7.1]{Zyw}.
We derive the version needed here to keep the conductor, the
residue at zero and the dependence on the weight explicit.
For $w\in C_c^\infty((0,\infty))$ the change of variables
$u=e^y$ in the Mellin transform gives
$\widehat w(v+it)=\int_{\mathbb R} w(e^y)e^{vy}e^{ity}\dd y$.
The support in $y$ is fixed, so the transform is entire by
differentiation under the integral. Repeated integration by parts
gives decay faster than any power of $1+|t|$, uniformly for
$-1/2\le v\le2$, since each derivative of $w(e^y)e^{vy}$ is
bounded uniformly in this range. Fourier inversion for this
smooth compactly supported function, followed by division by
$e^{vy}$, gives
\[
 w(u)=\frac1{2\pi i}\int_{(v)}\widehat w(s)u^{-s}\,\dd s
 \qquad (u>0),
\]
where $\int_{(v)}$ denotes upward integration on $\Re s=v$.
The Euler product on $\Re s=2$ gives
\[
 -\frac{L'}{L}(s,\chi)=\sum_{\pfr}\sum_{j\ge1}
     \chi(\pfr)^j\log\Nm\pfr\,(\Nm\pfr)^{-js}.
\]
The absolute sum is bounded by the Euler product estimate of
\sref{app:zeros}. Mellin inversion applied at $(\Nm\pfr)^j/X$
and absolute convergence permit the exchange of sum and integral.
Thus
\begin{equation}\label{eq:mellin}
 \Psi_\chi(X;w)=\frac1{2\pi i}\int_{(2)}
        -\frac{L'}{L}(s,\chi)X^s\widehat w(s)\,\dd s .
\end{equation}

\step{2}{Bound the new vertical line}
On $\Re s=-1/2$, logarithmic differentiation of the functional
equation gives
\[
 -\frac{L'}{L}(s,\chi)=\log Q_\chi+
   \frac{\mathfrak g_\chi'}{\mathfrak g_\chi}(s)
  +\frac{\mathfrak g_{\bar\chi}'}{\mathfrak g_{\bar\chi}}(1-s)
  +\frac{L'}{L}(1-s,\bar\chi).
\]
The minus sign from differentiating $1-s$ puts both halves of
$\log Q_\chi$ on the right, since $Q_{\bar\chi}=Q_\chi$.
The last term is $O(n)$ by the estimate at real part $3/2$.
Both sets of gamma arguments stay away from poles. Their
logarithmic derivatives sum to $O(n\log(2+|\Im s|))$ as before,
giving $O(H_\chi(\Im s))$ for the whole expression.

\step{3}{Choose the horizontal segments}
For $T\ge3$, the number of zeros with ordinates in $[T-1,T+2]$
is $O(H_\chi(T))$ by \eqref{eq:zeros} at $T$ and $T+1$.
Delete intervals of radius
$c_1/H_\chi(T)$ about these ordinates from $[T,T+1]$. The deleted
length is less than one for a sufficiently small absolute
$c_1>0$. Choose a remaining height $t$. For $s=v+it$ with
$-1/2\le v\le2$ subtract the Hadamard logarithmic derivatives at
$s$ and $2+it$. The constant and all $1/\rho$ terms cancel.
Each remaining summand is
\[
 \frac1{s-\rho}-\frac1{2+it-\rho}
     =\frac{2-v}{(s-\rho)(2+it-\rho)}.
\]
When $|t_\rho-t|\le1$, the two denominator factors have modulus
at least $c_1/H_\chi(T)$ and $1$, respectively. There are
$O(H_\chi(T))$ such terms, with total $O(H_\chi(T)^2)$.
Otherwise each term is $O((t-t_\rho)^{-2})$, so the total for
these zeros is $O(H_\chi(T))$ by \eqref{eq:zeros}.
The bounds for the individual terms in Step~3 of \sref{app:zeros}
control the full logarithmic derivative at $2+it$ in absolute
value by $O(H_\chi(T))$. On the segment, $|t|\ge3$ keeps every
gamma argument away from poles. Removing the completion factors
therefore costs another $O(H_\chi(T))$ by Stirling's formula.
We obtain $|L'/L(s,\chi)|\ll H_\chi(T)^2$ throughout this segment.
Use the same construction independently in $[-T-1,-T]$.
The horizontal integrals tend to zero by Step~1 for fixed $X$,
field and weight. The estimates on the new vertical line are
uniform in the field.

\step{4}{Compute the residues}
If $L(s,\chi)=(s-s_0)^d F(s)$ near $s_0$, with $F$ holomorphic
and $F(s_0)\ne0$, then $-L'/L=-d/(s-s_0)-F'/F$. The residue is
$-d=-\operatorname{ord}_{s_0}L(s,\chi)$. At $1$ it equals $\delta$.
At zero, the gamma product has one simple pole per shift
$\iota_j=0$. Since $\xi_\chi(0)\ne0$, the completion gives
\[
 \operatorname{ord}_{s=0} L(s,\chi)=\#\{j:\iota_j=0\}-\delta.
\]
Its absolute value is at most $n$. There are no further gamma
poles in $-1/2\le\Re s\le2$. Away from $0,1$ in this region
the other poles of $-L'/L$ therefore occur precisely at the zeros
of $\xi_\chi$. Apply the residue theorem to the rectangle with
vertical sides at $-1/2$ and $2$ and horizontal sides as in
Step~3. Letting $T\to\infty$ in \eqref{eq:mellin} gives
\begin{equation}\label{eq:shift}
\begin{aligned}
 \Psi_\chi(X;w)
   &=\delta X\widehat w(1)-\sum_\rho X^\rho\widehat w(\rho)
   -\operatorname{ord}_{s=0} L(s,\chi)\,\widehat w(0)\\
   &\quad+\frac1{2\pi i}\int_{(-1/2)}
                  -\frac{L'}{L}(s,\chi)X^s\widehat w(s)\,\dd s .
\end{aligned}
\end{equation}
Absolute convergence of the zero sum follows already from
$|X^\rho|\le X$, the decay in Step~1 and \eqref{eq:zeros} at $t=0$.
The integral on the left vertical side converges absolutely by
Steps~1 and~2. Thus the choice of the two sequences of heights
does not affect the identity.

\step{5}{Use the one-sided zero bound}
Assume now $\mathcal Z(J,\sigma)$. The abelian product for
$\zeta_J$ has no poles among its factors in the open strip,
so a zero $\rho$ of any factor there satisfies $u_\rho\le\sigma$.
By $|X^\rho|=X^{u_\rho}\le X^\sigma$ and \eqref{eq:zeros},
\[
 \sum_\rho |X^\rho\widehat w(\rho)|
 \ll_w X^\sigma\sum_\rho(1+t_\rho^2)^{-1}
 \ll_w X^\sigma(\log Q_\chi+n).
\]
The integral is $O_w(X^{-1/2}(\log Q_\chi+n))$ by Step~2, since
$\log(2+|t|)/(1+t^2)$ is integrable. The term at zero is $O_w(n)$.
Using \eqref{eq:cond}, $\log Q_\chi+n\ll n\log(2\rd(J))$.
Finally $\widehat w(1)=\int_0^\infty w(u)\,\dd u$, proving
\eqref{eq:smooth}.

\subsection{Removing the smoothing}\label{app:sharp}
\step{1}{Approximate one dyadic interval}
For $X\ge64$ set $\eta=X^{-1/2}$. Fix once and for all a
nonnegative smooth function $\phi$ supported in $(-1,1)$ with
integral one. Let $\phi_\eta(y)=\eta^{-1}\phi(y/\eta)$ and
\[
 w_\eta(u)=\int_{1/2}^1 \phi_\eta(u-y)\,\dd y .
\]
This weight satisfies $0\le w_\eta\le1$ and is supported in
$[1/2-\eta,1+\eta]\subseteq[3/8,9/8]$. Its integral is $1/2$
by interchanging the integrations. It agrees with $\one_{(1/2,1]}$
outside intervals of radius $\eta$ about the two endpoints.
We apply the exact formula \eqref{eq:shift} separately at each
$X$, since the implied constant in \eqref{eq:smooth} depends on
the weight. The estimates below make this dependence explicit
for the family $w_\eta$.

\step{2}{Estimate the transform uniformly}
Write $\|g\|_1=\int_{\mathbb R}|g(y)|\,\dd y$ here. Since
$w_\eta'(u)=\phi_\eta(u-1/2)-\phi_\eta(u-1)$, we obtain
$\|w_\eta'\|_1\le2$ and
$\|w_\eta''\|_1\le 2\|\phi'\|_1/\eta$. For $s=v+it$ with
$|t|\ge1$, integration by parts gives
\[
 \widehat w_\eta(s)
 =-\frac1s\int_0^\infty w_\eta'(u)u^s\,\dd u
 =\frac1{s(s+1)}\int_0^\infty w_\eta''(u)u^{s+1}\,\dd u.
\]
There are no boundary contributions by compact support.
For $|t|\le1$ bound the original integral absolutely. Since the
support stays away from zero, these bounds give, uniformly for
$-1/2\le v\le2$,
\begin{equation}\label{eq:transform}
 |\widehat w_\eta(v+it)|
 \ll\min\{1,(1+|t|)^{-1},\eta^{-1}(1+|t|)^{-2}\}.
\end{equation}

\step{3}{Sum the estimates on unit intervals}
Set $V=1/\eta=\sqrt X$. For each integer $j\ge0$, the zeros
with $j\le |t_\rho|<j+1$ number $O(H_\chi(j))$ by \eqref{eq:zeros}
at the two heights $\pm j$. For $|t_\rho|\le V$ the bound from
\eqref{eq:transform}, summed over such zeros, is at most a
constant times
\[
 \sum_{0\le j\le V}\frac{H_\chi(j)}{1+j}
 \ll H_\chi(V)\log(2V).
\]
For the rest the corresponding sum is bounded by a constant times
\[
 V\sum_{j\ge\lfloor V\rfloor}\frac{H_\chi(j)}{(1+j)^2}
 \ll\sum_{k\ge0} 2^{-k}\big(H_\chi(V)+n(k+1)\big)\ll H_\chi(V).
\]
Indeed partition $j\ge\lfloor V\rfloor$ into intervals
$[2^k\lfloor V\rfloor,2^{k+1}\lfloor V\rfloor)$, each containing
$O(2^kV)$ indices. On each interval the denominator is
$\gg(2^kV)^2$ and the logarithm in $H_\chi$ increases by at most
$O(k+1)$ from its value at $V$.

Multiplying by $X^\sigma$ bounds the contribution of the zeros in
\eqref{eq:shift} by $O(X^\sigma H_\chi(V)\log(2V))$. In the vertical
integral use the bound $O(H_\chi(t))$ of \sref{app:shift} on the
line $-1/2$. Integration over $j\le|t|<j+1$ gives the same two
series with $X^{-1/2}$ in place of $X^\sigma$.
The residue at zero is $O(n)$ since $\widehat w_\eta(0)\ll1$.
By \eqref{eq:cond}, $H_\chi(V)\ll n\log(2X\rd(J))$. Hence
\[
 \Psi_\chi(X;w_\eta)=\frac{\delta X}{2}
  +O\big(nX^\sigma\log(2X)\log(2X\rd(J))\big).
\]

\step{4}{Remove the transition intervals}
After rescaling by $X$, the two intervals of possible discrepancy
have lengths $2X\eta=2\sqrt X$ each. They contain $O(\sqrt X)$
integers in total. At an integer $k$ the sum of absolute
coefficients in $\Psi_\chi$ vanishes unless $k=p^a$ for some
prime $p$ and integer $a\ge1$. In that case each $\pfr\mid p$
can contribute for at most one $j$, namely $j=a/f(\pfr/p)$ if
this is an integer. The total absolute coefficient is at most
$\sum_{\pfr\mid p} f(\pfr/p)\log p\le n\log p\le n\log k$.
Replacing the weight by the indicator thus costs
$O(n\sqrt X\log(2X))$, absorbed by the preceding error since
$\sigma\ge1/2$. We have proved the sharp estimate for $(X/2,X]$.

\step{5}{Sum the dyadic intervals}
Use Step~4 at each scale $X/2^j\ge64$, $j\ge0$. The remaining
interval has bounded length and contributes $O(n)$ by the same
integer coefficient estimate. This argument also treats $2\le X<64$.
Indeed, if $X/2^k$ is the first scale below $64$, the main terms
from the larger scales sum to $\delta(X-X/2^k)=\delta X+O(1)$.
Both logarithms
are bounded by their values at $X$, and
\[
 \sum_{j\ge0}(X/2^j)^\sigma
   =\frac{X^\sigma}{1-2^{-\sigma}}
   \le \frac{X^\sigma}{1-2^{-1/2}} .
\]
This proves \eqref{eq:sharp} and completes Lemma~\ref{lem:analytic}.
\hfill$\square$

\section{A relative approach to the prime sums}\label{sec:relative}

The square-divisor sieve in \sref{sec:sieve} compares counts of
prime Frobenius classes with their predicted densities. Comparing
each class count with the observed number of rational primes allows
the rational zeta factor to cancel in the explicit formula.
Proposition~\ref{prop:deficit} identifies the zero hypothesis on the
quotient with a one-sided inequality at completely split primes.
Proposition~\ref{prop:rel} carries this comparison through the
cofactor sieve. It leads to the error terms of
Corollary~\ref{cor:alt} with main term expressed using $\pi(x)$.
That corollary assumes a zero bound for a family of quotients, or
an equivalent one-sided estimate for completely split primes.
Proposition~\ref{prop:deficit} proves the equivalence for each field.

\subsection{A one-sided test at completely split primes}\label{sec:deficit}
The idea of converting a hypothetical zero into an imbalance
among primes is inspired by the prime-excess argument in
\cite{OAI}. Here we give a separate proof using the identity
Frobenius class, a relative zeta function and Landau's positivity
argument. For the weight below, the Mellin transform of the discrepancy has
a strictly negative residue at every real zero of the quotient in
$(1/2,1)$.

Let $P/\Q$ be a finite Galois extension. As in \sref{sec:prime},
$n_P=[P:\Q]$ and $\Delta_P$ is the absolute discriminant.
Write $\mathfrak F_P=\zeta_P/\zeta_{\Q}$.
This quotient is entire by Aramata--Brauer \cite{Brauer}.
For $1/2\le\sigma<1$, let $\mathcal Z_{\rm rel}(P,\sigma)$ mean
$\mathfrak F_P(s)\ne0$ for $\sigma<\Re s<1$. Let $\mathscr S_P$
be the set of rational primes unramified and split completely
in $P$. For $u>0$ put $w_0(u)=u\max(1-u,0)$. For $X\ge1$ define
\begin{equation}\label{eq:deficit}
 \mathfrak d_P(X)=
 n_P\sum_{p\in\mathscr S_P}(\log p)w_0(p/X)
      -\sum_p(\log p)w_0(p/X).
\end{equation}
The last sum includes the ramified primes.

\begin{proposition}[Relative splitting deficit]\label{prop:deficit}
For each such $P$ and $1/2\le\sigma<1$, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathcal Z_{\rm rel}(P,\sigma)$ holds.
\item There exists a finite constant $C_{P,\sigma}\ge0$ such that
$\mathfrak d_P(j^2)\ge-C_{P,\sigma}j^{2\sigma}$ for every $j\in\N$.
\end{enumerate}
In fact, \textup{(i)} implies the two-sided estimate
\[
 |\mathfrak d_P(X)|\ll(\log\Delta_P+n_P)X^\sigma
\]
with an absolute implied constant. If \textup{(i)} fails, then
$\liminf_{j\to\infty}j^{-2\sigma}\mathfrak d_P(j^2)=-\infty$.
\end{proposition}

\begin{proof}
\step{1}{Isolate the coefficients of degree one}
For $K=P$ or $\Q$ and a rational prime $p$, define
\[
 c_K(p^j)=
  (\log p)\sum_{\substack{\pfr\mid p\ {\rm in}\ K\\ f(\pfr/p)\mid j}}
                        f(\pfr/p)\qquad(j\ge1).
\]
These are the Dirichlet coefficients of $-\zeta_K'/\zeta_K$,
since the term of norm $p^j$ for $\pfr$ comes from its
$j/f(\pfr/p)$th power when that exponent is integral. The
sum of residue degrees is at most $n_K$. For $p$ unramified
in $P$, all residue degrees are equal because $P/\Q$ is Galois.
Thus $c_P(p)=n_P\one_{p\in\mathscr S_P}\log p$ there.
For $p$ ramified, let $e_p\ge2$ be the common ramification
index. The different exponent at each prime above $p$ is at
least $e_p-1$. Indeed after passage to the maximal unramified
local subextension the different is generated by the derivative
of an Eisenstein polynomial at a uniformizer, as in the proof of
Lemma~\ref{lem:rd}. The leading derivative term has valuation
at least $e_p-1$ and each other nonzero term has valuation
at least $e_p$, by divisibility of its coefficient by $p$.
Taking norms therefore gives
\[
 v_p(\Delta_P)\ge(e_p-1)\sum_{\pfr\mid p}f(\pfr/p)
 \ge c_P(p)/\log p.
\]
In particular $\sum_{p\mid\Delta_P}c_P(p)\le\log\Delta_P$.

\step{2}{Control the discarded coefficients in both transforms}
Put
\[
 \mathfrak h_P(s)=\sum_{p\mid\Delta_P}\frac{c_P(p)}{p^s}
 +\sum_p\sum_{j\ge2}\frac{c_P(p^j)-c_{\Q}(p^j)}{p^{js}}.
\]
This is holomorphic for $\Re s>1/2$. On $\Re s\ge v>1/2$
the double sum is dominated by
$(n_P+1)\sum_p(\log p)p^{-2v}/(1-2^{-v})$, which converges.
Define $\mathfrak b_K(X)=\sum_p\sum_{j\ge1}c_K(p^j)w_0(p^j/X)$.
Since $0\le w_0\le1$, the terms with $j\ge2$ have total at most
\[
 n_K\sum_{p\le\sqrt X}(\log p)\frac{\log X}{\log p}
 =n_K\pi(\sqrt X)\log X\ll n_K\sqrt X
\]
by the prime number theorem, with the sum empty for $1\le X<4$.
Together with Step~1 this proves
\[
 \mathfrak d_P(X)=\mathfrak b_P(X)-\mathfrak b_{\Q}(X)
   +O(\log\Delta_P+n_P\sqrt X).
\]

\step{3}{Justify the kernel in the exact formula}
The continuous weight $w_0$ has a corner at $1$ and its
support reaches down to zero. Direct integration gives
\[
 \widehat w_0(s)=\int_0^1(1-u)u^s\,\dd u
 =\frac1{(s+1)(s+2)}\qquad(\Re s>-1).
\]
In particular the transform is holomorphic and nonzero in
$-1/2\le\Re s\le2$ and is $O((1+|\Im s|^2)^{-1})$ uniformly
there. Mellin inversion on $\Re s=2$ follows by Fourier inversion
of $y\mapsto e^{2y}w_0(e^y)$, a continuous integrable function
with integrable Fourier transform. Absolute convergence of the
Euler product derivative justifies \eqref{eq:mellin} for this
kernel and the trivial character of $K/K$.

For clarity, on the horizontal segments chosen in Step~3 of
\sref{app:shift}, the integrals are
$O_{K,X}((1+\log T)^2/T^2)$ at height of modulus between
$T$ and $T+1$. They tend to zero. On $\Re s=-1/2$ the
logarithmic derivative bound of Step~2 there gives an absolutely
convergent integral of size
$O(X^{-1/2}(\log\Delta_K+n_K))$, since
$\log(2+|t|)/(1+t^2)$ is integrable. The zero sum converges
absolutely by \eqref{eq:zeros} at height zero. The transform
introduces no poles in the shift. The same residue computation
as in \eqref{eq:shift} therefore gives, for $X\ge2$,
\[
 \mathfrak b_K(X)=X\widehat w_0(1)
 -\sum_{\rho_K}X^{\rho_K}\widehat w_0(\rho_K)
 +O\big(n_K+X^{-1/2}(\log\Delta_K+n_K)\big),
\]
where $\rho_K$ runs over the open-strip zeros of $\zeta_K$
with multiplicity. The $O(n_K)$ term accounts for the residue
at zero. No restriction on the real parts inside the strip has
been imposed.

\step{4}{Subtract before taking absolute values}
The two terms $X\widehat w_0(1)$ cancel. At each point in the
open strip the zero order of $\zeta_P$ is that of $\zeta_\Q$
plus that of $\mathfrak F_P$. By absolute convergence the
difference of the zero sums can be taken with exactly these
multiplicities. If \textup{(i)} holds, each remaining zero $\rho$
has $\Re\rho\le\sigma$. Hence
\[
 \sum_{\substack{\mathfrak F_P(\rho)=0\\ 0<\Re\rho<1}}
    |X^\rho\widehat w_0(\rho)|
 \ll X^\sigma\sum_{\rho_P}\frac{1}{1+(\Im\rho_P)^2}
 \ll X^\sigma(\log\Delta_P+n_P)
\]
by \eqref{eq:zeros}. Step~2 and $\sqrt X\le X^\sigma$ give the
asserted bound. For $1\le X<2$ both prime sums are empty.
This proves \textup{(ii)}.

\step{5}{Compute the Mellin transform of the discrepancy}
For $\Re s>1$ absolute convergence permits integrating the prime
sums term by term. Substitution $u=p/X$ gives
$\int_1^\infty w_0(p/X)X^{-s-1}\dd X=p^{-s}\widehat w_0(s)$.
Subtracting precisely the coefficients in Step~2 yields
\begin{equation}\label{eq:defmellin}
 \int_1^\infty\mathfrak d_P(X)X^{-s-1}\dd X
 =\widehat w_0(s)
  \left(-\frac{\mathfrak F_P'}{\mathfrak F_P}(s)
                 -\mathfrak h_P(s)\right).
\end{equation}
The right side is meromorphic for $\Re s>1/2$. At $1$ the simple
poles of the two zeta functions give a finite nonzero quotient.
Elsewhere on $\Re s=1$ both are nonzero by Step~2 of
\sref{app:cond}. To the right of that line both Euler products
are nonzero. In $\Re s>1/2$ every pole on the right of
\eqref{eq:defmellin} thus comes from a zero of $\mathfrak F_P$.
A zero of order $m$ at $\rho$ gives a simple pole of residue
$-m\widehat w_0(\rho)$, which is nonzero and is strictly
negative when $\rho$ is real.

\step{6}{Pass from squares to every scale}
Assume \textup{(ii)}. For $Y\ge1$ put $j=\lfloor\sqrt Y\rfloor$
and $X=j^2$. Then $X\le Y<(j+1)^2\le4X$ and $Y-X\le3\sqrt Y$.
The function $w_0$ is $1$-Lipschitz on $(0,\infty)$ since it is
continuous at $1$ and its derivative has modulus at most one
on either side. For $p\le Y$ we thus have
\[
 |w_0(p/Y)-w_0(p/X)|\le\frac{p(Y-X)}{XY}\le\frac{Y-X}{X}.
\]
For $p>Y$ both values vanish. By the prime number theorem
$\sum_{p\le Y}\log p\ll Y$. Consequently
\[
 |\mathfrak d_P(Y)-\mathfrak d_P(X)|
 \le(n_P+1)\frac{Y-X}{X}\sum_{p\le Y}\log p
 \ll n_P\sqrt Y .
\]
Since $\sigma\ge1/2$ and $X^\sigma\le Y^\sigma$, there is a
constant $C'_{P,\sigma}\ge0$ such that
$\mathfrak d_P(Y)\ge-C'_{P,\sigma}Y^\sigma$ for every $Y\ge1$.

\step{7}{Prove the required positivity principle}
Set $B(X)=\mathfrak d_P(X)+C'_{P,\sigma}X^\sigma\ge0$.
Write $I(s)=\int_1^\infty B(X)X^{-s-1}\dd X$ and
$\alpha=\inf\{v\in\mathbb R:I(v)<\infty\}$, allowing
$\alpha=-\infty$. By Step~5 we have $\alpha\le1$. On
$\Re s>\alpha$ the integral defines a holomorphic function.
Indeed on a compact subset choose a real exponent strictly
between $\alpha$ and its left edge. Convergence at that
exponent dominates the integrand and all its fixed-order
derivatives, since any fixed power of $\log X$ is absorbed
by the remaining power of $X$.

Suppose $\alpha>\sigma$. We show that $I$ cannot continue
holomorphically to a disk $|s-\alpha|<r$ with $r>0$.
Otherwise set $b=\alpha+r/4$ and $h=r/2$. The Taylor series
at $b$ converges at $b-h$, because the disk of radius $3r/4$
about $b$ lies inside the given disk. Differentiating inside
the convergent integral at $b$ gives
\[
 I(b-h)=\sum_{j\ge0}\frac{h^j}{j!}
       \int_1^\infty B(X)X^{-b-1}(\log X)^j\dd X
       =\int_1^\infty B(X)X^{-(b-h)-1}\dd X .
\]
All summands are nonnegative, so the last equality follows by
monotone convergence. The finite value on the left contradicts
$b-h<\alpha$.

\step{8}{Use the sign of a real residue}
By Step~5, $I$ has meromorphic continuation to $\Re s>1/2$
given by the right side of \eqref{eq:defmellin} plus
$C'_{P,\sigma}/(s-\sigma)$. If $\alpha>\sigma$, Step~7 forces a
pole at $\alpha$. The added term is regular there and Step~5
gives a strictly negative residue. This is impossible because
$(v-\alpha)I(v)\ge0$ for every real $v>\alpha$ and its limit
as $v\downarrow\alpha$ would equal that residue.
Thus $\alpha\le\sigma$, including the possibility $\alpha=-\infty$.
The integral is holomorphic throughout
$\Re s>\sigma$, so uniqueness of continuation excludes all poles
of \eqref{eq:defmellin} there. Its kernel has no zeros there,
which proves \textup{(i)}. Finally, failure of \textup{(ii)} makes
the normalized discrepancies unbounded below. Deleting any finite
initial segment preserves that property, proving the limit inferior.
\end{proof}

Consequently, a proof of the one-sided lower bound in
\textup{(ii)} for a family of fields would give the relative
zero condition for every member of that family.

\subsection{Descent after cancellation of the rational factor}
We use the cyclic restriction argument for a Heilbronn
character \cite{Heil,Wong}. By working on prime series we can
define all the residues using only abelian functions. Here a
linear character of a finite group $H$ is a homomorphism
$\xi:H\to\C^\times$. In a Galois extension $P/\Q$ with
$H\le\Gal(P/\Q)$ we attach to it the primitive Hecke function
for the character of $H/\ker\xi=\Gal(P^{\ker\xi}/P^H)$
obtained by passage to the quotient.

\begin{lemma}[Local orders of vanishing]\label{lem:resorders}
For a finite Galois extension $P/\Q$ with group $G$ fix a complex
number $\rho$ with $1/2<\Re\rho<1$. There exists a class function
$\Theta$ on $G$ with
$|\Theta(g)|\le\Theta(1)=\operatorname{ord}_\rho\zeta_P$ for all $g$,
where $\operatorname{ord}_\rho$ is the multiplicity of a zero,
taken to be zero at a regular nonzero value.
For every $H\le G$ and linear character $\xi$ of $H$, the order
at $\rho$ of the Hecke function of $\xi$ over $P^H$ is
\[
 |G|^{-1}\sum_{g\in G}(\operatorname{Ind}_H^G\xi)(g)\Theta(g).
\]
Here $\operatorname{Ind}_H^G\xi$ denotes the character induced
from $H$, given by the coset sum below.
\end{lemma}
\begin{proof}
\step{1}{Continue the prime series for induced characters}
Write $G=\Gal(P/\Q)$. For a complex class function $\phi$ on $G$
let
\[
 B_\phi(s)=\sum_{p\nmid\Delta_P}
       \phi(\Frob_p)(\log p)p^{-s}\qquad(\Re s>1),
\]
where $\Frob_p$ represents rational Frobenius in $G$.
For any subgroup $H\le G$ and homomorphism
$\xi:H\to\C^\times$ put
\[
 \phi_{H,\xi}(g)=(\operatorname{Ind}_H^G\xi)(g)=
 \sum_{\substack{aH\in G/H\\gaH=aH}}\xi(a^{-1}ga).
\]
With base $P^H$ and upper field $P^{\ker\xi}$ the series
$B_{\phi_{H,\xi}}$ differs from the negative logarithmic
derivative of the corresponding Hecke function by a function
holomorphic on $\Re s>1/2$. At every unramified prime
the coefficients of $p^{-s}$ agree by Lemma~\ref{lem:ind}.
The terms of exponent at least two converge absolutely and
locally uniformly there, being bounded on $\Re s\ge v>1/2$
by a constant times
$[G:H]\sum_p(\log p)p^{-2v}/(1-2^{-v})$. The finitely many
omitted first coefficients are entire. If $\xi$ is realized
using a larger abelian extension inside $P$ the same argument
gives the same residue.

\step{2}{Represent the residues by a class function}
For each conjugacy class, \eqref{eq:cyclic} expresses its
indicator in terms of such functions for a cyclic subgroup.
The proof uses no order restriction on the representative.
Hence $B_\phi$ is meromorphic on $\Re s>1/2$ for every $\phi$.
By uniqueness of continuation the assignment
$\phi\mapsto-\operatorname{Res}_{s=\rho}B_\phi(s)$ is linear.
We use a bilinear pairing, without conjugating either factor.
There is a unique class function $\Theta$ satisfying
\[
 -\operatorname{Res}_{s=\rho}B_\phi(s)
    =\frac1{|G|}\sum_{g\in G}\phi(g)\Theta(g).
\]
Indeed for a class $C$ take $\phi=\one_C$ and multiply the
left side by $|G|/|C|$ to obtain the value on $C$.
Substitution of $\phi_{H,\xi}$ and the change of variable
$g=aha^{-1}$ for each fixed coset give
\[
 \frac1{|H|}\sum_{h\in H}\xi(h)\Theta(h)=m_{H,\xi}\ge0,
\]
where $m_{H,\xi}$ is the order of the corresponding Hecke
function at $\rho$. The sign follows from the negative
logarithmic derivative and holomorphy in the open strip.

\step{3}{Bound the character on cyclic subgroups}
For cyclic $H$ finite Fourier inversion now gives
$\Theta(h)=\sum_{\xi\in\widehat H}m_{H,\xi}\overline{\xi(h)}$.
All coefficients are nonnegative, so $|\Theta(h)|\le\Theta(1)$.
Each $g$ generates such an $H$, hence the bound holds on $G$.
For the trivial subgroup $H=\{1\}$ its unique character
has Hecke function $\zeta_P$. The last formula in Step~2 now
gives $\Theta(1)=\operatorname{ord}_\rho\zeta_P$.
\end{proof}

\begin{lemma}[Cancellation in induced sums]\label{lem:rel}
Let $P/\Q$ be finite Galois, $1/2\le\sigma<1$ and assume
$\mathcal Z_{\rm rel}(P,\sigma)$. Suppose
$\Q\subseteq K\subseteq J\subseteq P$ and $J/K$ is abelian.
For every character $\chi$ of $\Gal(J/K)$ and
$\sigma<\Re\rho<1$,
\begin{equation}\label{eq:orderrel}
 \operatorname{ord}_\rho L(s,\chi;J/K)
        =\delta_\chi\operatorname{ord}_\rho\zeta_{\Q}(s).
\end{equation}
Here $\delta_\chi=\one_{\chi=1}$. Let $\Psi_\Q$ denote the prime
power sum of the trivial character of $\Q/\Q$. For $X\ge2$ and a fixed
smooth weight $w$ of compact support in $(0,\infty)$ we have
\begin{align*}
 \Psi_\chi(X;w)-\delta_\chi\Psi_{\Q}(X;w)
    &\ll_w n_K X^\sigma\log(2\rd(J)),\\
 \Psi_\chi(X;\one_{(0,1]})-\delta_\chi\Psi_{\Q}(X;\one_{(0,1]})
    &\ll n_K X^\sigma\log(2X)\log(2X\rd(J)).
\end{align*}
\end{lemma}
\begin{proof}
\step{1}{Identify the class function}
Fix $\rho$ in the indicated strip and write $G=\Gal(P/\Q)$.
By Lemma~\ref{lem:resorders}, the order for each induced character
is its pairing with a class function $\Theta$ bounded in modulus
by $\Theta(1)=\operatorname{ord}_\rho\zeta_P$.

\step{2}{Average over the full Galois group}
For $H=G$ and the trivial character, the Hecke function is
$\zeta_\Q$. Hence $|G|^{-1}\sum_{g\in G}\Theta(g)
=\operatorname{ord}_\rho\zeta_\Q$. The quotient $\zeta_P/\zeta_\Q$
is nonzero at $\rho$, so this average equals $\Theta(1)$.

\step{3}{Recover all the orders}
Every $\Re\Theta(g)$ is at most $\Theta(1)$ and their average
attains this bound. Equality of the real parts and the modulus bound
force $\Theta(g)=\Theta(1)$ for every $g$. Take $H=\Gal(P/K)$ and
let $\xi$ be the pullback of $\chi$. Averaging the induced
coset sum on $G$ gives the mean of $\xi$ on $H$. By character
orthogonality that mean is $\delta_\chi$. Lemma~\ref{lem:resorders}
now yields \eqref{eq:orderrel}.

\step{4}{Retain the conductor of the smaller extension}
Subtract the two exact formulas \eqref{eq:shift}, the rational
one multiplied by $\delta_\chi$. The pole terms at one cancel.
By Step~3 all zeros with real part greater than $\sigma$
cancel with their full multiplicities. If $\rho_\chi$ and $\rho_\Q$
denote the open-strip zeros of the two functions, the remaining
zero contribution has modulus at most
\[
 \sum_{\Re\rho_\chi\le\sigma}|X^{\rho_\chi}\widehat w(\rho_\chi)|
 +\delta_\chi\sum_{\Re\rho_\Q\le\sigma}
                       |X^{\rho_\Q}\widehat w(\rho_\Q)|
 \ll_w X^\sigma(\log Q_\chi+n_K).
\]
Indeed \eqref{eq:zeros} applies separately at height zero and
$\widehat w(b+it)\ll_w(1+t^2)^{-1}$ for $0\le b\le1$.
The residues at zero and the vertical integrals together cost
$O_w(n_K+X^{-1/2}(\log Q_\chi+n_K))$ by \sref{app:shift}.
Here $n_K\ge1$ absorbs the rational terms. Applying \eqref{eq:cond}
to $J/K$ proves the first estimate.

For the second estimate use the transition weight $w_\eta$ of
\sref{app:sharp} with the same $\eta=X^{-1/2}$ in both formulas
at every dyadic scale $X\ge64$. Cancel the zeros before applying
\eqref{eq:transform}. Steps~2 and~3 there bound the remaining
zero sums and integrals by
$O(X^\sigma(\log Q_\chi+n_K\log(2X))\log(2X))$.
Each transition costs at most $O(n_K\sqrt X\log(2X))$ by the
coefficient estimate in Step~4 of \sref{app:sharp}, also covering
the rational transition. Summing the dyadic intervals as in
Step~5 of that subsection gives
the second estimate. The field $P$ was used only to prove
the cancellation. Both error bounds involve only $K$ and $J$.
\end{proof}

\subsection{The exact replacement in the sieve}\label{sec:relinputs}
For $1/2\le\beta\le\gamma<1$, write $(\mathrm R_{\beta,\gamma})$ for \eqref{eq:H} with
$\mathcal Z_{\rm rel}$ in place of $\mathcal Z$ in both lines.
By Proposition~\ref{prop:deficit} each condition may be supplied
by a one-sided bound at square arguments with its own constant.
No uniformity in these constants is required.

\begin{proposition}[Relative inputs]\label{prop:rel}
Under $(\mathrm R_{\beta,\gamma})$, the estimates
\eqref{eq:diag}, \eqref{eq:off}, \eqref{eq:modupper},
the zero-trace bound of Corollary~\ref{lem:zero} and
\eqref{eq:cofactor} hold unchanged. Moreover,
\begin{equation}\label{eq:relcount}
 \Pi_m(x)=\nu(m)\pi(x)+O_E(m^2 x^\beta\log^2(2x))
                     \qquad(1\le m\le x^2).
\end{equation}
The mixed assumption is needed here only for \eqref{eq:off}
and the cofactor bound.
\end{proposition}
\begin{proof}
\step{1}{Compare sharp counts with the rational prime count}
Use the groups in Proposition~\ref{prop:sharp} and set
$\vartheta(t)=\sum_{p\le t}\log p$ over all rational primes.
Lemma~\ref{lem:rel} with $P=P_m$ gives the estimate in Step~4
of that proof with $\delta_\chi\vartheta(t)$ in place of
$\delta_\chi t$. Indeed removing rational prime powers costs
$O(\sqrt t\log(2t))$, absorbed for $\beta\ge1/2$.
All error multipliers in Step~5 are unchanged. In particular
the main term for $\theta_m(t)$ is now $\nu(m)\vartheta(t)$.
Partial summation of $\vartheta$ against $1/\log t$ gives
exactly $\pi(x)$. The errors integrate as in Step~6 of that proof,
and restoring the good primes dividing $m$ costs at most $\omega(m)$.
This proves \eqref{eq:relcount}.

\step{2}{Compare smoothed counts with the same rational sum}
Put $W_\Q(X)=\sum_p w_X(p)$ over all rational primes. By the
prime number theorem $W_\Q(X)\ll_w X$. On each orbit in
Proposition~\ref{prop:mixed} use Lemma~\ref{lem:rel} with
$P=P_m$ for the empty product and $P=P_{m,Q}$ otherwise.
The field inclusions in Steps~1 and~4 there were purely algebraic.
For every character of $\Gal(J_Q/K_Q)$ that occurs, we obtain
\[
 \Psi_\chi(X;w)=\delta_\chi W_\Q(X)
     +O_{E,w}(n_{K_Q}X^{\sigma_Q}\log(2X)),\qquad
 \sigma_Q=
 \begin{cases}\beta& Q=\varnothing,\\ \gamma& Q\ne\varnothing.\end{cases}
\]
Indeed $\Psi_\Q(X;w)-W_\Q(X)\ll_w\sqrt X\log(2X)$
by \eqref{eq:discard}, and $J_Q\subseteq L_M$ with $M\le X^6$.
On the Hecke side the same exclusions as in
Proposition~\ref{prop:mixed}, including $q,r$ for all four
terms of the mixed moment, cost at most this error by
\eqref{eq:discard}.
Thus $XI_w$ is replaced throughout by $W_\Q(X)$ with no other
change. The diagonal estimate uses just its upper bound.
The mixed main term equals
$W_\Q(X)b_q^* b_r^*(1-1-1+1)=0$. This proves both moment
bounds.

\step{3}{Pass to the counts}
The dyadic majorization in Corollary~\ref{lem:zero} uses only
\eqref{eq:diag}, Hasse's bound, the local majorant and the
prime number theorem. It gives the same bound for $\Pi_m$ and
the same choice of modulus for zero traces. Finally the
second moment in \sref{sec:sieve} uses only the two moment
bounds and the finite tests. Its inequalities and optimization
therefore give \eqref{eq:cofactor}.
\end{proof}

This replacement leaves a substantial arithmetic problem. For
example, every quadratic field of fundamental discriminant $d$
is contained in $P_{|d|}$, since the Weil pairing identifies
the determinant with the cyclotomic character and a scalar has
square determinant. The associated quadratic Dirichlet
character of conductor $|d|$ is trivial on squares, and its
kernel fixes precisely this field in the cyclotomic extension
by the quadratic case of class field theory \cite{Neu}. Aramata--Brauer for
the extension of that quadratic field to $P_{|d|}$ shows that
its Dirichlet function divides $\mathfrak F_{P_{|d|}}$ with
entire quotient. Thus the first relative line at $\beta=1/2$
already implies the critical-line assertion for all primitive
nontrivial quadratic Dirichlet characters, by their functional
equations. This quadratic subfamily is among the zero conditions required
by the one-sided inequalities at the critical line.

\subsection{The squarefree count with main term in rational primes}
The preceding prime-sum estimates allow the cofactor method in
\sref{sec:amp} to be applied with $\pi(x)$ as the counting
function throughout.

\begin{corollary}[The relative alternative]\label{cor:alt}
Assume $(\mathrm R_{\beta,\gamma})$ and $4\beta+3\gamma<4$.
Then \eqref{eq:loggain} and \eqref{eq:gainlaw} hold with
$h=0$ and $M(x)=\pi(x)$. For the stronger assertion, let
$\mathscr K_E$ be the family of the fields $P_{m,Q}$ of
\eqref{eq:fields} with $m\ge1$ and $Q$ any finite admissible set,
including $\varnothing$. If one assumes
\begin{equation}\label{eq:allsplit}
 \forall P\in\mathscr K_E\ \exists C_P\ge0\ \forall j\in\N,\qquad
       \mathfrak d_P(j^2)\ge-C_P j ,
\end{equation}
then \eqref{eq:alltail} holds and \eqref{eq:alllaw} holds with
$\pi(x)$ in place of $\Li(x)$.
\end{corollary}
\begin{proof}
\step{1}{Use at most two auxiliary primes}
Apply Proposition~\ref{prop:rel} to the cofactor estimate, using
$D^\sharp(m)\ge1$, and to \eqref{eq:modupper}. Lemma~\ref{lem:gain}
now gives \eqref{eq:loggain} with $h=0$. The same proposition
bounds $P_0(x)$ and supplies \eqref{eq:relcount} with main term
in $\pi(x)$. Substitution in Corollary~\ref{cor:loggain}
gives \eqref{eq:gainlaw}.

\step{2}{Use all squarefree products}
By Proposition~\ref{prop:deficit}, \eqref{eq:allsplit} gives
$\mathcal Z_{\rm rel}(P,1/2)$ at every $P\in\mathscr K_E$.
Thus the first step applies with $\beta=\gamma=1/2$.
To improve the logarithmic exponent, repeat Step~5 of
Proposition~\ref{prop:amp} with the control field $P_{m,Q}$.
The inclusion $J_Q\subseteq P_{m,Q}$ proved there permits
the use of Lemma~\ref{lem:rel}. Replace $XI_w$ by the same
rational prime sum $W_\Q(X)$ defined in Proposition~\ref{prop:rel}.
For each character the extra cost of removing rational prime
powers is $O_w(\sqrt X\log(2X))$, absorbed before summing
the Fourier coefficients. Since $M\le X$ in that step, the
error constant is independent of $|Q|$. In Step~6
all terms with $n\ne n'$ still have zero main term. In Step~7
use $0\le W_\Q(X)\ll_w X$. The balance in Step~8 and the unconditional
averages in Step~9 give the same bounds, so
\eqref{eq:amp} is valid under \eqref{eq:allsplit}. Take $h=1/4$
and $M(x)=\pi(x)$ in Corollary~\ref{cor:loggain}.
\end{proof}

Condition \eqref{eq:allsplit} is an arithmetic reformulation
of a relative zero assertion. The argument supplies the equivalence
and uses the inequality as a hypothesis.
There is a further economy at a fixed level $M$.
Let $Q_M$ consist of all primes $q\notin S$ with $q\parallel M$
and put $m_M=M/\prod_{q\in Q_M}q$. Of the fields of
\eqref{eq:fields} with level $M$, it suffices to test
$P_{m_M,Q_M}$. Indeed every admissible $Q$ at this level
is contained in $Q_M$. Requiring a square scalar at every
additional coordinate makes the subgroup smaller, so
$P_{m,Q}\subseteq P_{m_M,Q_M}$. For Galois fields
$P\subseteq P'$ the identity
$\mathfrak F_{P'}=(\zeta_{P'}/\zeta_P)\mathfrak F_P$
and Aramata--Brauer transfer the nonvanishing to $P$.
Proposition~\ref{prop:deficit} transfers it back to the stated
inequality. This proves the sufficiency of one field per level.

The same test at $L_M$ for all $M$ would suffice as well.
This latter version would imply the critical-line assertion
for every nonprincipal primitive Dirichlet character, since
$L_M$ contains the cyclotomic field generated by the
$M$th roots of unity. This follows from the
Weil pairing, abelian factorization and the preceding descent.
Even the restricted test \eqref{eq:allsplit} entails the quadratic
case discussed at the end of \sref{sec:relinputs}.

\section{Two relative zeta quotients up to height one}\label{sec:shortstrip}

To detect a large prime square divisor it suffices to bound the
probability of at least one such divisor.
Theorem~\ref{thm:shortstrip} bounds this probability under
nonvanishing hypotheses for two families of relative zeta quotients
in a fixed rectangle of height one.
The first family controls square roots in the intermediate range.
For the larger roots, an estimate for discriminants with few split
auxiliary primes reduces the comparison to a single quadratic Hecke
character over a projective field. The resulting upper bound for
the omitted primes gives convergence in Theorem~\ref{thm:E}
at a logarithmic rate.

\subsection{The fields and the statement}
In this appendix only, enlarge $S$ to include the primes up to five.
This leaves \eqref{eq:indep} valid and does not change the Haar law.
For $\ell\notin S$ put
\[
 K_\ell=\Q\big(\sqrt{(-1)^{(\ell-1)/2}\ell}\big).
\]
By the Weil pairing and the quadratic subfield of the cyclotomic
field, $K_\ell\subseteq P_{\ell^2}$ corresponds to the quadratic
character of the determinant. To describe the second family, let $m$
be squarefree with all prime factors outside $S$, allowing $m=1$.
Let $q>r$ be primes outside $S$, prime to $m$, both $3\bmod4$.
Write $P=P_{m,\{q,r\}}$ as in \eqref{eq:fields}. By \eqref{eq:indep}
its group is
\[
 (G_m/Z_m)\times(G_q/Z_q^{(2)})\times(G_r/Z_r^{(2)}).
\]
In each of the last two factors $-I$ generates the group of
scalars modulo square scalars. Let $C_q,C_r$ be these two central
subgroups of order two and set $C=C_q\times C_r$.
Identify their nonidentity elements with $-1$ and put
\[
 \chi_C(u,v)=uv,\qquad B_{m,q,r}=P^{\ker\chi_C}.
\]
Dividing by $C$ replaces the two groups of square scalars by the
full scalar groups, so $P^C=P_{mqr}$. Since $C$ is central,
$B_{m,q,r}$ is Galois over $\Q$ and quadratic over $P_{mqr}$.
Thus $\zeta_{B_{m,q,r}}/\zeta_{P_{mqr}}$ is one quadratic Hecke
$L$-function over $P_{mqr}$.

For $Z\ge2$ define
\[
 U_E(x,Z)=\#\{p\in\primes:p\le x,\ a_p\ne0,\
       \ell^2\mid a_p\text{ for some prime }\ell>Z\}.
\]
This count records a prime once irrespective of the number of
its square divisors.

\begin{theorem}[Relative conditions in a fixed rectangle]\label{thm:shortstrip}
Put
\begin{equation}\label{eq:shortstrip}
 \mathscr R=\{s\in\C:11/20<\Re s<1,\ |\Im s|\le1\}.
\end{equation}
Suppose that both families satisfy the indicated nonvanishing
conditions throughout $\mathscr R$, using the continued quotients.
\begin{align}
 &\frac{\zeta_{P_{\ell^2}}}{\zeta_{K_\ell}}(s)\ne0
       &&\text{for all sufficiently large primes }\ell,
       \label{eq:shortprojective}\\
 &\frac{\zeta_{B_{m,q,r}}}{\zeta_{P_{mqr}}}(s)\ne0
       &&\text{for }r<q\le2r,\quad m\le 2r^{201},
       \label{eq:shortmixed}
\end{align}
where the second condition uses the restrictions above and holds
for all sufficiently large $r$, uniformly in $m,q$. Then
\begin{equation}\label{eq:shortexist}
 U_E(x,Z)\ll_E \frac{x}{Z\log Z\log x}+x^{1999/2000}
                 \qquad (Z\ge2).
\end{equation}
In particular,
\begin{equation}\label{eq:shortlaw}
 d_{\rm TV}(\mathbb P_x,\rho_E)+
 \left|\frac{\sfcount(x)}{\pi(x)}-\delta_E\right|
 \ll_E \mathcal L_x^{-1/4}\mathcal H_x^{-3/4}.
\end{equation}
The constants may depend on the two thresholds in the hypotheses.
\end{theorem}

These conditions concern infinitely many fields. They require
no separate zero bound for any Dirichlet $L$-function. Indeed,
the group of $P_{\ell^2}/K_\ell$ is the image of
$\mathrm{SL}_2(\Z/\ell^2\Z)$, since a unit whose reduction is a
square has a square root modulo $\ell^2$. This image lies in the
commutator subgroup. Over either $\Z/\ell^2\Z$ or $\F_q$ the
elementary upper and lower unipotents generate $\mathrm{SL}_2$
by elimination. To see the diagonal and interchange steps, write
$U(t)=\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)$
and $V(t)=U(t)^{\mathsf T}$, where $\mathsf T$ denotes transpose.
Then
\[
 U(t)V(-t^{-1})U(t)=
 \begin{pmatrix}0&t\\-t^{-1}&0\end{pmatrix}\quad(t\text{ a unit}).
\]
Multiplying this expression by its value at $-1$ gives
$\operatorname{diag}(t,t^{-1})$. The commutator of
$\operatorname{diag}(2,1)$ with $U(t)$ is $U(t)$, and the lower
case follows by interchange. In the second family the surviving
central involution in $C/\ker\chi_C$ is represented by $-I$ at $q$
and so also lies in the commutator subgroup.
Consequently the lower field contains the full abelian subextension
over $\Q$ in both cases.

Both quotients are entire by Aramata--Brauer \cite{Brauer},
since the upper fields are Galois over the lower ones. In particular,
at a zero of a denominator the hypothesis asks that the orders in
the numerator and denominator agree.

For comparison, let $A_0=P_{m,\{r\}}K_q$. Since $C_q$ fixes
$A_0$, abelian factorization for $P/P^C$ gives
\[
 \frac{\zeta_P}{\zeta_{A_0}}
 =\frac{\zeta_{P^{C_q}}}{\zeta_{A_0}}\,
  \frac{\zeta_{B_{m,q,r}}}{\zeta_{P^C}}\,
  \frac{\zeta_{P^{C_r}}}{\zeta_{P^C}} .
\]
Indeed $P^{C_q}$, $P^{C_r}$ and $B_{m,q,r}$ are the three
quadratic subfields over $P^C$. Their three nontrivial characters
exhaust the nontrivial characters of $C$. Factoring $\zeta_P$
over $P^C$ and combining $\zeta_{P^C}$ with the first character
gives the identity. Every factor is entire by Aramata--Brauer
\cite{Brauer}.
Thus \eqref{eq:shortmixed} retains just the factor on which both
scalar involutions act by the nontrivial sign. The full relative
hypotheses of \sref{sec:relative} with $\beta=\gamma=11/20$
imply both conditions, by the same factorization of successive
zeta quotients.

\subsection{A comparison on normal subgroups}\label{sec:shortnormal}

Let $P'/\Q$ be finite Galois with group $G$ and $N\triangleleft G$.
For a class function $F$ put
\[
 \mathcal E_N F(g)=|N|^{-1}\sum_{n\in N}F(gn).
\]
We only need the cases where $N$ is central or has index two.
For an arbitrary normal subgroup, Lemke Oliver and Smith
\cite[Definitions~2.1--2.2 and Theorem~2.3]{LOS} show that
the kernel of $\mathcal E_N$ on complex class functions is spanned by
characters induced from linear characters of nilpotent subgroups
$H$ that are nontrivial on $H\cap N$.
We deduce both cases from the class function of local orders in
Lemma~\ref{lem:resorders}.

\begin{lemma}[Cancellation at a single point]\label{lem:shortpoint}
Suppose $N$ is central in $G$ or $[G:N]=2$. Fix $\rho$ with
$1/2<\Re\rho<1$ where $\zeta_{P'}/\zeta_{(P')^N}$ is nonzero.
For $H\le G$ and a linear character $\xi$ of $H$, let
$F=\operatorname{Ind}_H^G\xi$. Then
the projected character $\mathcal E_N F$ is zero or induced from
a linear character of $HN$. The Hecke functions attached to
$F$ and $\mathcal E_N F$ have equal orders at $\rho$, with
the convention that the zero character has function $1$.
\end{lemma}
\begin{proof}
\step{1}{Project the induced representation}
The average of the representation matrices of $N$ is projection
onto the $N$-fixed subspace. Taking its product with the matrix
of $g$ and then the trace gives $\mathcal E_N F(g)$.
Realize the representation on functions $f:G\to\C$ satisfying
$f(hx)=\xi(h)f(x)$ for $h\in H$, with $G$ acting by right
translation. Since $N$ is normal, right $N$-invariance is
equivalent to left $N$-invariance. For $h\in H\cap N$ this forces
$f(x)=\xi(h)f(x)$, so there are no nonzero invariants if
$\xi|_{H\cap N}$ is nontrivial. Otherwise $\xi$ descends to
$H/(H\cap N)\simeq HN/N$. Its pullback $\xi_0$ to $HN$ satisfies
$\xi_0(hn)=\xi(h)$, and the invariant functions are precisely the
model for $\operatorname{Ind}_{HN}^G\xi_0$.

\step{2}{Determine the character of the residues on $N$}
Use Lemma~\ref{lem:resorders} with $P=P'$.
The average of $\Theta$ on $N$ is
$\operatorname{ord}_\rho\zeta_{(P')^N}$ by taking
$F=\operatorname{Ind}_N^G1$. This average equals $\Theta(1)$,
so $\Theta(n)=\Theta(1)$ for every $n\in N$.

\step{3}{Prove constancy on the cosets}
On any abelian subgroup the restriction of $\Theta$ is a character,
possibly zero, by Fourier inversion and nonnegativity of the Hecke
orders for linear characters of that subgroup.
The same holds on a finite $2$-subgroup $D$.
Indeed each irreducible character of $D$ is monomial, meaning
that it has the form $\operatorname{Ind}_{U}^{D}\psi$ for a
linear character $\psi$ of a subgroup $U\le D$. Its coefficient
in the orthonormal character expansion of $\Theta|_D$ is
\[
 \frac1{|D|}\sum_{g\in D}\Theta(g)
                \overline{(\operatorname{Ind}_U^D\psi)(g)}
 =\frac1{|U|}\sum_{u\in U}\Theta(u)\overline{\psi(u)}
 =m_{U,\bar\psi}\ge0 ,
\]
by the coset sum in Lemma~\ref{lem:resorders}. These coefficients
are integers, so the restriction is a character.

To see the monomial assertion, induct on $|D|$. Pass to the
faithful representation of the quotient $D_0$ by its kernel.
An induction formula on this quotient inflates to one on $D$
by taking the full inverse image of the inducing subgroup.
The abelian case is immediate. Otherwise write $Z$ for the centre
of $D_0$. The nontrivial $2$-group $D_0/Z$ has a nontrivial central
element $yZ$, by the class equation. Thus $\langle y,Z\rangle$
is a noncentral abelian normal subgroup of $D_0$.
Its simultaneous eigenspaces form one orbit, since the sum over
any orbit is invariant. There are at least two, since faithfulness
precludes a noncentral element acting as a scalar. The stabilizer
of one eigenspace is proper and acts irreducibly on that space.
Indeed the translates of a proper nonzero invariant subspace
would have a proper nonzero direct sum invariant under $D_0$.
The direct sum over the cosets realizes induction from this
stabilizer. The induction hypothesis and transitivity of induction
prove the assertion.

An element where a character takes its degree acts trivially,
as follows by summing roots of unity. For central $N$ apply this
observation on the abelian group $\langle g,N\rangle$ to obtain
$\Theta(gn)=\Theta(g)$. For index two, write $g=g_2 g_o$ in
$\langle g\rangle$ with orders a power of two and odd, respectively.
Then $g_o\in N$, so $\Theta(g)=\Theta(g_2)$ by the cyclic case.
Every $g_2$ outside $N$ can be conjugated into a fixed Sylow
$2$-subgroup $D$. There the character factors through $D/(D\cap N)$
by Step~2. This quotient has order two, so its value off the
identity is fixed. This proves constancy on both cosets.
Summing on each coset thus gives
$\sum_{g\in G}\Theta(g)F(g)=\sum_{g\in G}\Theta(g)\mathcal E_N F(g)$.
Lemma~\ref{lem:resorders} proves equality of the orders.
\end{proof}

We record a version for varying weights. Put $s=b+it$ and let
$W$ be a nonnegative smooth weight on $(0,\infty)$ such that
$e^{bv}W(e^v)$ is Schwartz in $v$ for $-1/2\le b\le2$,
with rapid Fourier decay uniform in this strip for each fixed
weight. Use the Mellin transform
$\widehat W(s)=\int_0^\infty W(u)u^s\,\dd u/u$.
Whenever $P'\subseteq L_M$, write $\Frob_p$ for the restriction
of $g_{M,p}$ to $P'$ and put
\[
 \Sigma_{X,M}(F,W)=
 \sum_{\substack{p\in\primes\\p\nmid M}}
     W(p/X)(\log p) F(\Frob_p).
\]

\begin{lemma}[A weighted comparison]\label{lem:shortcompare}
Retain the group conditions of Lemma~\ref{lem:shortpoint}.
Let $P'\subseteq L_M$ and assume $\zeta_{P'}/\zeta_{(P')^N}$
is nonzero throughout $\mathscr R$. Suppose $X\ge2$, $D>0$ and
\begin{gather}
 X^b|\widehat W(b+it)|\ll D(1+|t|)^{-4}
 \quad(-1/2\le b<1,\ b+it\notin\mathscr R),
 \label{eq:shortmellin}\\
 \sum_{j\ge2}\sum_p W(p^j/X)\log p+
 \sum_{p\notin\primes\ {\rm or}\ p\mid M}W(p/X)\log p
 \ll_E D\log(2M).
 \label{eq:shortremove}
\end{gather}
Then for $F=\operatorname{Ind}_H^G\xi$ as above,
\begin{equation}\label{eq:shortestimate}
 |\Sigma_{X,M}(F-\mathcal E_N F,W)|\ll_E [G:H]D\log(2M).
\end{equation}
The constant is uniform when those in
\eqref{eq:shortmellin}--\eqref{eq:shortremove} are uniform.
\end{lemma}
\begin{proof}
For $F$ take the Hecke function over $(P')^H$ attached to $\xi$,
and for a nonzero projection take the one over $(P')^{HN}$ attached
to $\xi_0$. We use \eqref{eq:shift} for each of these functions.
Even if $W$ has unbounded support, the prime power sum converges
absolutely because $W(u)\ll_W u^{-2}$ for $u\ge1$. Fourier
inversion at $b=3/2$ gives Mellin inversion on a line of
absolute convergence for the logarithmic derivative. The endpoint Schwartz
bounds give a holomorphic transform in the interior of the strip
and continuity on its boundary by domination. One may shift
first to $b=-1/2+\varepsilon$ and then let $\varepsilon\downarrow0$.
Indeed the functional equation estimate of \sref{app:shift},
Step~2, holds uniformly on $-1/2\le b\le-1/4$, where the reflected
Euler product converges absolutely. Uniform rapid decay justifies
the horizontal limits and this last passage for each fixed weight.
The terms at one cancel since the group mean of an induced linear
character is the indicator that its inducing character is trivial,
and $\mathcal E_N$ preserves the mean.
The zeros inside $\mathscr R$ cancel with multiplicity by
Lemma~\ref{lem:shortpoint}. If the projection vanishes, that
lemma gives order zero for the surviving term at each such
point. In the other case the two sums use the same weight
$X^\rho\widehat W(\rho)$ at a common zero $\rho$.
In the remaining zero sums use \eqref{eq:shortmellin} and
\eqref{eq:zeros} at height zero. The same weight bound controls
the residue at zero and the left vertical integral, using Step~2
of \sref{app:shift}. By \eqref{eq:cond} and Lemma~\ref{lem:rd},
the logarithmic conductors are $O_E([G:H]\log(2M))$ since both
base degrees are at most $[G:H]$ and the fields are inside $L_M$.
Thus the difference of the two weighted prime power sums is
$O_E([G:H]D\log(2M))$. At every rational prime power $p^j$
the absolute coefficient is at most $[G:H]\log p$ for either Hecke function, by summing
the residue degrees over the primes above $p$. Thus
\eqref{eq:shortremove} and Lemma~\ref{lem:ind} complete the proof.
\end{proof}

\subsection{Two positive weights}\label{sec:shortweights}

Put $\eta=10^{-4}$ and $S_\eta(v)=(\sin(\eta v)/(\eta v))^2$,
with value one at zero. We use
$S_\eta(v)\ll(1+v^2)^{-1}$ and the identity
\[
 S_\eta(v)=\frac14\int_{-1}^1\int_{-1}^1
          e^{i\eta(y+z)v}\,\dd y\,\dd z .
\]
In particular this factor averages frequency shifts of size
at most $2\eta$. We will also use
$\sum_{p^j\le z,\,j\ge2}\log p\ll\sqrt z$, by Chebyshev's bound
for $j=2$ and $O(z^{1/3}\log(2z))$ for the other exponents.

\begin{lemma}[A weight from the sphere]\label{lem:shortsphere}
For all sufficiently large $X$ there is a nonnegative smooth weight
$W$ supported on $[e^{-1}X^{-9/20},eX^{9/20}]$ and at least one
on $[1/2,1]$, with
\begin{equation}\label{eq:shortmass}
 \sum_p W(p/X)\log p\ll X .
\end{equation}
It satisfies \eqref{eq:shortmellin} and \eqref{eq:shortremove}
for every $M$ with $D=X^{1189/2000}$.
\end{lemma}

\begin{proof}
\step{1}{Construct the profile}
In this proof put
\[
 a=0.45,\qquad \tau=0.979,\qquad A=a\log X,\qquad
 I_0(z)=\frac1{2\pi}\int_0^{2\pi}e^{z\cos\phi}\,\dd\phi .
\]
All terminating decimals in this appendix represent exact rationals.
For $|v|\le A$ set
$f_A(v)=I_0(\tau\sqrt{A^2-v^2})/I_0(\tau A)$, and set $f_A(v)=0$
elsewhere. Fix a nonnegative smooth function $\psi$ of integral
one supported on $[-1,1]$. We write
$(f_A*\psi)(v)=\int_{\mathbb R} f_A(v-w)\psi(w)\,\dd w$.
With $v=\log u$ define
\[
 W(u)=4u^{-1}S_\eta(v)(f_A*\psi)(v).
\]
By symmetry one may integrate $\cosh(z\cos\phi)$ in the definition
of $I_0$, so $0\le f_A\le1$. For $|v|\le2$ we also have
$f_A(v)\ge\exp(-\tau(A-\sqrt{A^2-4}))\to1$ directly from the
integral. This proves the asserted majorization for large $X$.
Smoothness and support follow from convolution. On each block
$k\le\log(p/X)<k+1$, $k\in\Z$, we have $u^{-1}\le e^{-k}$
for $u=p/X$, while Chebyshev's bound gives
$\sum_{p\le Xe^{k+1}}\log p\ll Xe^{k+1}$. The factor $S_\eta$ supplies $O((1+k^2)^{-1})$,
giving \eqref{eq:shortmass}.

\step{2}{Compute the transform}
For complex $z$ one has
\[
 \int_{-A}^A e^{zv}f_A(v)\,\dd v=
 \frac{2A}{I_0(\tau A)}
 \frac{\sinh(A\sqrt{\tau^2+z^2})}{A\sqrt{\tau^2+z^2}} .
\]
For real $z$, average $\exp(A\tau u_1+Az u_3)$ on the unit sphere
in $\mathbb R^3$. Conditioning on the uniform coordinate $u_3=v/A$
gives the left side times $I_0(\tau A)/(2A)$. Rotating the vector
$(\tau,0,z)$ onto the vertical axis gives the hyperbolic quotient.
Analytic continuation gives the formula, since $\sinh w/w$ is entire
and even. The arc $0\le\phi\le A^{-1/2}$ gives
$I_0(\tau A)\gg A^{-1/2}e^{\tau A}$. The hyperbolic quotient is
the average of $e^{wt}$ on $-1\le t\le1$ with $w=A\sqrt{\tau^2+z^2}$,
so it is bounded in modulus by $e^{|\Re w|}$.

Convolution multiplies the transform by $\int\psi(v)e^{zv}\,\dd v$,
which is $O_j((1+|\Im z|)^{-j})$ for $-3/2\le\Re z\le1$, by
integration by parts. With $s=b+it$, substituting $u=e^v$ gives
$\widehat W(s)=4\int_{\mathbb R}e^{(s-1)v}S_\eta(v)(f_A*\psi)(v)\,\dd v$.
Use the identity for $S_\eta$ and interchange the integrals,
which have bounded support. Taking $z=b-1+it'$ with
$|t'-t|\le 2\eta$ gives, for $-1/2\le b<1$,
\begin{align}
 X^b|\widehat W(b+it)|
 &\ll_j (1+A)^{3/2}(1+|t|)^{-j}
    \max_{|t'-t|\le2\eta}X^{b+a(D_0(1-b,t')-\tau)},\label{eq:shortsphere}\\
 D_0(d,t')&=\big|\Re\sqrt{\tau^2+(-d+it')^2}\big| .\notag
\end{align}

\step{3}{Bound the exponent on the two parts of the complement}
Equating real and imaginary parts of the square of
$\sqrt{\tau^2+(-d+it')^2}$ shows that for $d\ge0$ the number
$D_0(d,t')^2$ is the larger root of
\[
 u^2+(t'^2-\tau^2-d^2)u-d^2t'^2=0.
\]
In particular $D_0(d,t')\le\sqrt{\tau^2+d^2}$ by substitution.
For $b\le0.55$ the increasing function
$b+a(\sqrt{\tau^2+(1-b)^2}-\tau)$ thus bounds the exponent by
$0.55+a(\sqrt{\tau^2+0.45^2}-\tau)<0.5944$.

For $|t|\ge1$ put $T=1-2\eta=0.9998$, so $|t'|\ge T$.
We claim that $aD_0(d,t')\le d+c$ for $c=0.035$ and $d\ge0$.
At $u=(d+c)^2/a^2$ the polynomial above increases with $t'^2$
since $u>d^2$. It suffices to test $t'^2=T^2$. After multiplying
by $a^4$ the value is
\[
 (d+c)^4+a^2(T^2-\tau^2-d^2)(d+c)^2-a^4d^2T^2
    =\sum_{j=0}^4 c_j d^j .
\]
A rational certificate for positivity is
\[
\begin{aligned}
 c_4&=0.7975, &c_3&=0.125825, &c_2&=-0.02555320604025,\\
 c_1&=0.000754929392, &c_0&=0.00001171063936 .
\end{aligned}
\]
Indeed $2\sqrt{c_4c_0}>0.00611$ and
$2\sqrt{c_3c_1}>0.01949$ by squaring. Pair the terms of degrees
four and zero and those of degrees three and one. Their sum
is at least $(0.00611+0.01949)d^2$ by the arithmetic--geometric
mean inequality. This proves the claim, including $d=0$.
With $d=1-b$, the exponent in \eqref{eq:shortsphere} is at most
$1+c-a\tau=0.59445$. Since $1189/2000=0.5945$, taking $j=4$
absorbs the factor $(1+A)^{3/2}$ in the strict margin and proves
\eqref{eq:shortmellin}.

\step{4}{Remove prime powers and excluded primes}
On $k\le v=\log(p^j/X)<k+1$, $j\ge2$, the sum of $\log p$
is $O(\sqrt X e^{k/2})$. From the integral for $I_0$ and
Cauchy--Schwarz applied to $(-v,\sqrt{A^2-v^2})$,
\[
 \sup_v e^{-v/2} f_A(v)
 \ll \sqrt A \exp\big(A(\sqrt{\tau^2+1/4}-\tau)\big).
\]
Convolving costs at most a factor $e^{1/2}$. Sum the blocks with
the factor $(1+k^2)^{-1}$. The resulting cost is
$O(X^{1189/2000})$ since $1/2+a(\sqrt{\tau^2+1/4}-\tau)<0.56$.
The support gives $\sup W\ll X^a$, so the excluded primes cost
$O_E(X^a\log(2M))$. This proves \eqref{eq:shortremove}.
\end{proof}

For intermediate prime squares the next weight places more mass
at large prime arguments. The factor $\ell^{-2}$ in the projected
mean allows this change once $\ell$ exceeds a small power of $x$.

\begin{lemma}[A weight depending on the prime square]\label{lem:shortgauss}
Suppose $\sqrt x<X\le x$ and $x^{1/20}<\ell\le x^{749/5000}$.
For $v=\log u$ put
\[
 W(u)=4u^{-11/20} S_\eta(v)\exp\big(-v^2/(16\log\ell)\big).
\]
This weight is at least one on $[1/2,1]$ for large $x$ and satisfies
\begin{equation}\label{eq:shortgmass}
 \sum_p W(p/X)\log p\ll X\ell^{81/100}.
\end{equation}
The bounds \eqref{eq:shortmellin} and \eqref{eq:shortremove} hold with
\[
 D=(\log\ell)^{1/2}
 \big(x^{11/20}+ X\ell^{-3.18}\big).
\]
\end{lemma}
\begin{proof}
Write $u_+=\max(u,0)$ for the positive part of a real number.
For fixed $\ell$ the profile satisfies the Schwartz conditions
of Lemma~\ref{lem:shortcompare} by the Gaussian factor.
The lower bound is immediate by uniform convergence of this
factor to one on the specified interval. Completing the square gives
\[
 \sup_{v\in\mathbb R}
  \exp\big(hv-v^2/(16\log\ell)\big)=\ell^{4h^2}.
\]
Using logarithmic blocks as in Lemma~\ref{lem:shortsphere}, choose
$h=1-11/20$ to get \eqref{eq:shortgmass}. For prime powers with
exponent at least two, choose $h=1/2-11/20$, giving cost
$O(\sqrt X\ell^{1/100})$. The excluded primes cost
$O_E(\ell^{121/100}\log(2M))$ by taking $h=-11/20$ and $S_\eta\le1$.
Since $\ell\le x^{749/5000}<x^{3/20}$, the two powers of $x$
are at most $x^{1/2+3/2000}$ and $x^{363/2000}$, respectively.
Both estimates suffice for \eqref{eq:shortremove}.

In the representation of $S_\eta$, integrate the Gaussian first.
Writing $h=b-11/20$ and $|t'-t|\le2\eta$, the integral
\[
 \int_{\mathbb R}\exp\big((h+it')v-v^2/(16\log\ell)\big)\,\dd v
   =4\sqrt{\pi\log\ell}\exp\big(4(h+it')^2\log\ell\big)
\]
follows by completing the square for real arguments and continuing
analytically. Hence
\[
 X^b|\widehat W(b+it)|\ll
 (\log\ell)^{1/2} X^b
 \ell^{4(b-11/20)^2-4(|t|-2\eta)_+^2}.
\]
The factor $X^b\ell^{4(b-11/20)^2}$ is log-convex in $b$.
On $[-1/2,11/20]$ its endpoint values are
$X^{-1/2}\ell^{4.41}\le x^{-1/4+4.41(749/5000)}$ and
$X^{11/20}$. Both are at most $x^{11/20}$, and
$\ell^{-4(|t|-2\eta)_+^2}\ll(1+|t|)^{-4}$ since $\ell\ge2$.
On $(11/20,1]$ the additional endpoint gives $X\ell^{0.81}$.
In this range it suffices to treat $|t|\ge1$.
The strict bound $4(1-2\eta)^2-0.81>3.18$ absorbs the last
factor at height one, and the remaining Gaussian decay supplies
$(1+|t|)^{-4}$ uniformly. This proves \eqref{eq:shortmellin}.
\end{proof}

\subsection{Prime squares up to the separation point}\label{sec:shortmedium}

For the proof of Theorem~\ref{thm:shortstrip} use
\begin{equation}\label{eq:shortcuts}
 R=x^{749/5000},\qquad B=2\sqrt x/R^2=2x^{501/2500},
 \qquad Y=x^{1/1000}.
\end{equation}
Call $m$ supported outside $S$ if no prime of $S$ divides $m$.
For such $m$, Lemma~\ref{lem:W} gives the additional bound
\begin{equation}\label{eq:shortW}
 \one_{\tr g=0}\le W_m(g)\le A(m)\one_{\tr g=0}.
\end{equation}
Indeed the numerator of \eqref{eq:odd} counts at most
$m\prod_{\ell\mid m}(1+1/\ell)$ lines and vanishes off trace zero.
At $m=1$ use $W_1=1$.

\begin{lemma}\label{lem:shortmedium}
Under \eqref{eq:shortprojective} alone, uniformly for $Z\ge2$,
\[
 \sum_{Z<\ell\le R}\Pi_{\ell^2}(x)
 \ll_E \frac{x}{Z\log Z\log x}+x^{1999/2000}.
\]
\end{lemma}
\begin{proof}
\step{1}{Compute a conditional mean exactly}
Take $\ell\notin S$ sufficiently large for \eqref{eq:shortprojective}.
For $P'=P_{\ell^2}$ and $N=\Gal(P'/K_\ell)$, each of the two
sets of transverse pairs in \eqref{eq:odd} is transitive under
$N$. Indeed, given an ordered pair, scale the first of its two
basis vectors to make the determinant one. For a transitive
$N$-set the average number of fixed points on $gN$ is one, since
for each point $v$ the fraction of $n$ satisfying $nv=g^{-1}v$
is the reciprocal of the size of the set. Hence
$\mathcal E_N W_{\ell^2}=(2-1)/\varphi(\ell^2)$.
Both actions factor through $\Gal(P'/\Q)$ since scalars fix
every line. Each permutation character is induced from the
trivial character of a point stabilizer. Apply \eqref{eq:shortestimate}
to each, using $[G:N]=2$ for $G=\Gal(P'/\Q)$ and total degree
$O(\ell^2)$ by \eqref{eq:W}. For either weight in its stated range,
\[
 \Sigma_{X,\ell^2}(W_{\ell^2},W)\ll_E
 \ell^{-2}\sum_p W(p/X)\log p+\ell^2D\log(2\ell).
\]
The finitely many primes excluded from this argument, including $S$,
contribute $O_E(\pi(x))$ in total. They occur only for bounded
$Z$, so this is absorbed into the first term of the lemma after
increasing the constant.

\step{2}{Sum over the levels}
Primes $p\le\sqrt x$ cost $O(R\sqrt x)$ in total. Cover the others
by $(X/2,X]$ with $X=x/2^j>\sqrt x$. The summands are nonnegative,
and each prime being counted has $p\ne\ell$ and contributes at least
$(\log x)/2$. For $\ell\le x^{1/20}$ use
Lemma~\ref{lem:shortsphere}. After division by $\log x$, the
projected means contribute
\[
 \ll \frac{x}{\log x}\sum_{\ell>Z}\ell^{-2}
 \ll \frac{x}{Z\log Z\log x}
\]
by partial summation. Since $\log(2\ell)\ll\log x$ and
$\sum_X X^{0.5945}\ll x^{0.5945}$, the errors cost
$O_E(x^{0.5945+3/20})$.

For $x^{1/20}<\ell\le R$ use Lemma~\ref{lem:shortgauss} and
drop the lower restriction $\ell>Z$. The projected means cost
$O(x\sum_{\ell>x^{1/20}}\ell^{-1.19})\ll x^{1-0.19/20}$.
The term with $X\ell^{-3.18}$ costs
$\ll_E x(\log x)^{3/2}\sum_{\ell>x^{1/20}}\ell^{-1.18}
\ll_E x^{1-0.18/20}(\log x)^{3/2}$.
In the term with $x^{11/20}$ the $O(\log x)$ dyadic scales
cancel the divisor $\log x$ from removing the prime weights.
The remaining error is
\[
 \ll_E x^{11/20}R^3(\log x)^{3/2}
       =x^{0.9994}O_E((\log x)^{3/2}).
\]
All three exponents are strictly below $1999/2000$.
\end{proof}

\subsection{An unconditional supply of split auxiliary primes}
\label{sec:shortsplit}
For the rest of the proof put
\[
 \mathcal Q=\{q\text{ prime}:Y<q\le2Y,\ q\equiv3\bmod4,\ q\notin S\},
 \qquad J=|\mathcal Q|\asymp_E Y/\log x ,
\]
using the prime number theorem in arithmetic progressions modulo four.

\begin{lemma}[Discriminants with few split primes]\label{lem:shortsplit}
For all but $O_E(x^{0.8502}(\log x)^{500})$ primes $p\in\primes$
up to $x$ with $a_p\ne0$ and $\ell^2\mid a_p$ for some prime $\ell>R$,
\begin{equation}\label{eq:shortsplit}
 \#\{q\in\mathcal Q:\lambda_q(a_p^2-4p)=1\}\ge J/4.
\end{equation}
This assertion holds for any assignment of nonzero integral
traces subject to the Hasse bound.
\end{lemma}
\begin{proof}
By \eqref{eq:frob}, $a_p^2-4p$ is an integer in $[-4x,0)$.
For any integer $h$ in that interval put
$T(h)=\sum_{q\in\mathcal Q}\lambda_q(h)$.
At most $\omega(|h|)=O(\log x)$ terms vanish. Thus fewer than $J/4$ positive
terms imply $|T(h)|\ge J/3$ for large $x$.
Expand the moment $\sum_h |T(h)|^{2k}$ with $k=500$.
At most $(2k)!\,J^k$ tuples have every multiplicity even, by
pairing the positions. These contribute $O_k(xJ^k)$.

For any other tuple the product is a primitive quadratic character
modulo $d>1$ times $\one_{(h,b)=1}$, where $d$ and $b$ are the
products of the primes of odd and positive even multiplicity,
respectively. The sum in $h$ is $O(2^{2k}\sqrt d\log(2d))$.
Indeed inclusion and exclusion over $b$ leaves intervals of
integers after scaling by divisors coprime to $d$. For the
primitive character the unnormalized finite Fourier transform
vanishes at zero and has modulus at most $\sqrt d$, by the prime
quadratic Gauss sum and the Chinese remainder theorem. Fourier
inversion and the geometric sum bound $O(d/\min(j,d-j))$ at
$1\le j<d$ give the assertion. There are at most $J^{2k}$
such tuples and $d\le(2Y)^{2k}=2^{2k}x$.
Dividing the moment bound by $(J/3)^{2k}$ gives
\[
 \#\{h:|T(h)|\ge J/3\}
 \ll_k xJ^{-k}+\sqrt x\log(2x)
 \ll_E \sqrt x(\log x)^{500}.
\]
There are at most
$2\sum_{\ell>R}\lfloor2\sqrt x/\ell^2\rfloor
\ll\sqrt x/R=x^{0.3502}$ possible traces.
Each pair $(t,h)$ determines at most one prime $p=(t^2-h)/4$.
Multiplying the two bounds proves the lemma.
\end{proof}

\subsection{A character odd in both scalar involutions}
\label{sec:shortodd}
For $v\in\mathcal Q$ and $g\in G_v$ use the line notation of
\sref{sec:mixed} and put
\[
 F_v(g)=\frac12\sum_{L\in\lineset_v:\,gL=L}
                      \one_{s_L\ne t_L}\lambda_v(s_L+t_L).
\]
This is $\lambda_v(\tr g)$ if the two eigenvalues are distinct
and in $\F_v$, and zero otherwise. It is unchanged under square
scalars and changes sign under $-I$.

\begin{lemma}[A mixed moment using one quadratic quotient]
\label{lem:shortodd}
Assume \eqref{eq:shortmixed}. Let $m\le B$ be squarefree and supported outside $S$,
and $q,r\in\mathcal Q$ distinct with $(qr,m)=1$. For the weight of
Lemma~\ref{lem:shortsphere} and $\sqrt x<X\le x$,
\begin{equation}\label{eq:shortoff}
 |\Sigma_{X,mqr}(W_m F_q F_r,W)|
 \ll_E X^{1189/2000}\log(2x)\,m A(m)(qr)^{3/2}.
\end{equation}
The product is evaluated in the three respective coordinates.
For $\Sigma_{X,mqr}$ one may first take $P'=L_{mqr}$.
We show that the product factors through $B_{m,q,r}$,
interchanging $q$ and $r$ in the field notation if necessary.
\end{lemma}
\begin{proof}
Order the primes so that $q>r$. Then $q\le2r$ and
$m\le B=2Y^{200.4}\le2r^{201}$. For large $x$ the uniform
threshold on $r$ has been crossed.

Expand $\one_{s\ne t}\lambda_v(s+t)/2$ in multiplicative characters
of the diagonal torus as in Lemma~\ref{lem:fourier}. Scaling by a
unit $z$ multiplies the function by $\lambda_v(z)$.
Thus a coefficient at $(\alpha,\eta')$ vanishes unless
$\alpha\eta'=\lambda_v$. There are at most $v-1$ choices and
Parseval bounds the sum of absolute coefficients by
$\sqrt{v-1}/2$. Each term is induced from the upper triangular
subgroup as in Proposition~\ref{prop:mixed}, of index $v+1$.
Its inducing character is trivial on square scalars and takes
value $-1$ at $-I$.

Put $P=P_{m,\{q,r\}}$. The permutation terms for $W_m$ factor
through $G_m/Z_m$. After splitting into orbits, take their
products with the two character expansions above. A product of
the three coset sums is the coset sum for the product subgroup
with the product character. This gives induced characters
on $\Gal(P/\Q)$ whose inducing subgroups
contain $C$ and whose linear characters restrict to $\chi_C$.
Each therefore descends, with the same index, to
$G=\Gal(B_{m,q,r}/\Q)$. The nonidentity element of
$N=C/\ker\chi_C$ acts as minus the identity, so the $N$-projection
vanishes. Apply Lemma~\ref{lem:shortcompare} with $P'=B_{m,q,r}$
and $(P')^N=P_{mqr}$. The sum of the degrees times the absolute
coefficients is
\[
 \ll m A(m)\prod_{v=q,r}(v+1)\sqrt{v-1}
 \ll m A(m)(qr)^{3/2}.
\]
Since $\log(2mqr)\ll\log(2x)$, this proves \eqref{eq:shortoff}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shortstrip}]
\step{1}{Reduce to a squarefree representative}
By Lemma~\ref{lem:shortmedium} it remains to count primes with a
square divisor $\ell^2$ for $\ell>R$. This upper bound also
suffices if $Z>R$. Discard $p\le\sqrt x$ and the
exceptional primes of Lemma~\ref{lem:shortsplit}. Both costs are
$O_E(x^{1999/2000})$. Write $a_p=cd^2$ with $c$ signed squarefree
and $d>0$. Then $\ell\mid d$ and $1\le |c|\le B$ by \eqref{eq:frob}.
Let $m(c)$ be the product of the prime factors of $c$ outside $S$.
Each $m$ has at most $2^{|S|+1}$ preimages.

For $p\in\primes$ with $p>2Y$ and
$\mathcal Q_c=\{q\in\mathcal Q:q\nmid c\}$ write
\[
 T_c(p)=\sum_{q\in\mathcal Q_c}\lambda_q(c)F_q(g_{q,p}).
\]
For a target prime with $a_p=cd^2$ and $q\in\mathcal Q_c$,
each summand is zero or one. Indeed it vanishes unless
$\lambda_q(a_p^2-4p)=1$, and in that case it equals
$\lambda_q(c)\lambda_q(cd^2)=\one_{q\nmid d}$.
By \eqref{eq:shortsplit} at least $J/4-O(\log x)$ terms are one,
since only prime divisors of $cd$ can be lost from that count.
Thus $T_c(p)\ge J/5$ for large $x$ since $J/\log x\to\infty$.

\step{2}{Sum the diagonal over the cofactors}
Use the same scales $\sqrt x<X=x/2^j\le x$ and the weight $W$ of
Lemma~\ref{lem:shortsphere} at each scale. Throughout its support
$p\ge e^{-1}x^{11/40}>\max(B,2Y)$ for large $x$, so all the
Frobenius classes used here are defined. A target prime in
$(X/2,X]$ satisfies $p>\sqrt x$ after the preceding exclusions,
$W(p/X)\ge1$, $m(c)\mid a_p$ and $T_c(p)^2\ge J^2/25$.
By \eqref{eq:shortW} its own cofactor therefore contributes at
least $J^2(\log x)/50$ to the double sum below. All other terms
are nonnegative. The number of remaining target primes in this
interval is at most
\[
 \frac{50}{J^2\log x}\sum_c
  \sum_{\substack{p\in\primes,\ p>\max(B,2Y)\\a_p\ne0}}
  W(p/X)(\log p)\,W_{m(c)}(g_{m(c),p})\,T_c(p)^2 ,
\]
where $c$ runs through all signed squarefree integers of absolute
value at most $B$. For the terms with equal auxiliary primes,
use $|F_q|\le1$ and $\#\mathcal Q_c\le J$. For each nonzero trace in the support, we have
\[
 \sum_c W_{m(c)}(g_{m(c),p})
 \ll_E \sum_{\substack{m\mid |a_p|\\m\text{ supported outside } S}} A(m)
 \ll_E \tau(|a_p|)^2\ll_E x^{1/4000}.
\]
For the first inequality, a squarefree $c$ with given $m(c)$
can differ only by a sign and a product of distinct primes of $S$,
so there are at most $2^{|S|+1}$ choices. The second estimate
uses $A(m)\le2^{\omega(m)}\le\tau(|a_p|)$ at these levels.
The upper support limit $p\le e X^{29/20}$ gives
$|a_p|\ll x^{29/40}$, so $\tau(n)\ll n^{1/6000}$ suffices for
the last estimate.
Equation~\eqref{eq:shortmass}, $\sum_X X\le 2x$ and
$J\asymp_E Y/\log x$ now bound the diagonal over all scales by
\[
 \ll_E \frac{Jx^{1/4000}}{J^2\log x}\sum_X X
 \ll_E x^{1+1/4000}/Y=x^{0.99925}.
\]

\step{3}{Sum the distinct pairs}
Zero traces contribute zero to every product $F_qF_r$ since
$\lambda_q(0)=0$. We can restore them and dismiss the lower
cutoff on $p$ by support. For fixed $c$ and distinct
$q,r\in\mathcal Q_c$, the prime sum is now exactly
\[
 \lambda_q(c)\lambda_r(c)\,
 \Sigma_{X,m(c)qr}(W_{m(c)}F_qF_r,W).
\]
Indeed $m(c)$ is squarefree and coprime to $qr$, and no prime of
nonzero weight divides $m(c)qr$. There are at most $J^2$
ordered pairs per cofactor. Thus the factor $J^2\log(2x)$
from their estimates \eqref{eq:shortoff} is absorbed by
$J^2\log x$ in the denominator. Using $q,r\le2Y$, summing
the geometric series in $X$ and grouping equal $m(c)$, we obtain
by Lemma~\ref{lem:averages} a total contribution
\[
 \ll_E x^{1189/2000}Y^3\sum_{m\le B}mA(m)
 \ll_E x^{1189/2000}Y^3 B^2
 \ll_E x^{0.9983}.
\]
This proves \eqref{eq:shortexist}. Finally take $Z=Y_-(x)$ of
\eqref{eq:cuts}. Dividing by $M_*(x)\sim\pi(x)$ gives an upper
bound $O_E((\mathcal L_x\mathcal H_x)^{-1/2})$ for both probabilities
in Theorem~\ref{thm:E}, since $\log Y_-(x)\asymp\mathcal H_x$
and $x^{-1/2000}\log x$ is smaller than either logarithmic error.
For $a=1/10$ the second term of $e_x$ is
$\mathcal H_x^2\mathcal L_x^{-3/10}
=o(\mathcal L_x^{-1/4}\mathcal H_x^{-3/4})$.
Theorem~\ref{thm:E} now gives \eqref{eq:shortlaw}.
\end{proof}

For either pair $P'/A$ in \eqref{eq:shortprojective} or
\eqref{eq:shortmixed} one may also impose a one-sided sufficient
condition. For $1/2\le\sigma<1$ the inequality
\[
 \mathfrak d_{P'}(j^2)-\mathfrak d_A(j^2)
      \ge -C_{P',A,\sigma}j^{2\sigma}\qquad(j\in\N)
\]
for some finite constant is equivalent to the nonvanishing of
$\zeta_{P'}/\zeta_A$ on $\sigma<\Re s<1$. Indeed both fields are
Galois over $\Q$ and Aramata--Brauer makes the quotient entire.
Subtracting the two formulas of Proposition~\ref{prop:deficit},
Step~3, leaves precisely the quotient zeros, giving the forward
estimate of Step~4 under nonvanishing. Conversely the difference
of \eqref{eq:defmellin} for the two fields has the same kernel,
logarithmic derivative of $\zeta_{P'}/\zeta_A$ with a minus sign,
and holomorphic correction $-\mathfrak h_{P'}+\mathfrak h_A$ inside
the parentheses. The interpolation costs $O((n_{P'}+n_A)\sqrt X)$
by Step~6, so Steps~7 and~8 apply unchanged. At $\sigma=11/20$
this sufficient condition concerns all heights, whereas
Theorem~\ref{thm:shortstrip} uses only the rectangle
\eqref{eq:shortstrip}.

\section{The Frobenius class at one level and its characteristic polynomial at the square}
\label{sec:toros6}

To detect a prime square dividing the trace and record its
splitting type, we can use the trace modulo the square and the
determinant modulo the prime. We count good primes with a
prescribed Frobenius conjugacy class modulo $n$ and prescribed trace
and determinant modulo $n^2$. Theorem~\ref{thm:toros6} gives a
relative error uniformly over sets of such observations.
The theorem is unconditional.
Corollary~\ref{cor:below6} applies it on the lower side of the
cutoff in Theorem~\ref{thm:E}, where it gives separate asymptotics
for the two splitting types.

Two commutative subgroups enter the proof. One controls possible
real zeros. The other contains the prescribed matrix modulo $n$,
and its inverse image admits an abelian quotient recording both
coefficients modulo $n^2$.

Here $L=\log x$ and $H=\log L$. For each positive integer $n$, put
\[
 B(n)=n^2D^\sharp(n)=n^2\prod_{\ell\mid n}(1+\ell^{-1}),\qquad
 V_n=\min\left\{\frac L{B(n)\log(2n)},\sqrt{\frac L{B(n)}}\right\}.
\]
For $g\in\Gamma_{n^2}$ consider the map
\[
 \Phi_n(g)=\big([g\bmod n]_{\Gamma_n},\tr g,\det g\big).
\]
Here $[h]_{\Gamma_n}$ denotes the conjugacy class of $h$ in $\Gamma_n$.
Both of the last two coordinates belong to $\Z/n^2\Z$.
Thus $\Phi_n$ is constant on conjugacy classes of $\Gamma_{n^2}$. Write $\mu_n$
for the law of $\Phi_n$ under uniform measure on $\Gamma_{n^2}$.
By \eqref{eq:frob}, the last two coordinates at a good prime $p\nmid n$
are $a_p$ and $p$ modulo $n^2$.

\begin{theorem}[Relative comparison at two levels]\label{thm:toros6}
There exist constants $c_1,c_2>0$ depending only on $E$ such that,
for all sufficiently large $x$, uniformly for
$B(n)\log(2n)\le c_1 L$ and all sets $D$ of triples,
\begin{equation}\label{eq:triple6}
 \#\{p\in\primes:p\le x,\ p\nmid n,\ \Phi_n(g_{n^2,p})\in D\}
 =\mu_n(D)\pi(x)\big(1+O_E(e^{-c_2V_n})\big).
\end{equation}
For every fixed $A>0$ the relative error is $O_{E,A}(L^{-A})$
if $B(n)\le c_{E,A} L/H^2$ with $c_{E,A}>0$ sufficiently small.
A set of zero mass has count zero.
\end{theorem}

For the error $O_{E,A}(L^{-A})$ one can take $n\le c\sqrt L/H$ for bounded
$\omega(n)$, and $n\le c\sqrt L/(H\sqrt{\log H})$ in general.
Indeed $D^\sharp(n)\ll\log\log(3n)$ by Mertens' product estimate up to $\log n$,
since for $n\ge3$ the larger factors contribute at most
$\exp(\omega(n)/\log n)$. The constant $c$ may depend on $E,A$
and the bound on $\omega(n)$ where applicable. Taking $A=10$ and sets defined
only by the first coordinate extends the counting range of
\eqref{eq:witcheb}, since excluding $p\le\sqrt x$ costs
$O(\sqrt x)$. Taking $A=5$, requiring the second coordinate
to be zero and restoring at most $\omega(n)$ primes extends
the range of \eqref{eq:main4}. Here the second coordinate
vanishes with probability $\nu(n^2)$. In particular, \eqref{eq:triple6} is asymptotic
for a prime $n=q=o(\sqrt{L/H})$ whenever the mass is positive.
For $q\asymp\sqrt{L/H}$ within the stated range,
$L/(B(q)\log(2q))$ stays bounded, so the relative error bound
need not tend to zero.

\subsection{Excluding a real zero by a nonsplit torus}

For any abelian extension $J/K$ inside $L_m$, write $d=[K:\Q]$ and
$\mathfrak q=\max_\chi\Nm\fcond_\chi$, where the maximum is over
the characters of $\Gal(J/K)$. The unconditional conductor bound
\eqref{eq:cond} and Lemma~\ref{lem:rd} give
\begin{equation}\label{eq:coste6}
 \log(\Delta_K\mathfrak q\,d^d 3^d)
 \le d\big(2\log\rd(J)+\log(3d)\big)
 \ll_E d\log(2m).
\end{equation}
Here $d\le m^4$. The base degree $d$ can be much smaller than
$[J:\Q]$ even when $J=L_m$.

\begin{lemma}\label{lem:ceros6}
There exists $c>0$ depending only on $E$ such that $\zeta_{L_m}$
has no real zero in
\[
  1-\frac{c}{m^2\log(2m)}<\sigma<1 .
\]
\end{lemma}
\begin{proof}
For each $\ell^e\parallel m$ lift a monic irreducible quadratic over
$\F_\ell$ to a monic polynomial over $\Z/\ell^e\Z$. The units of
the resulting quadratic algebra act by multiplication and have
order $\ell^{2(e-1)}(\ell^2-1)$, including at $\ell=2$.
Indeed reduction gives the field $\F_{\ell^2}$ and precisely the
lifts of its nonzero elements are units, since the ideal generated
by $\ell$ is nilpotent. Their index in $G_{\ell^e}$ is
$\ell^{2e}(1-1/\ell)$ by the order formula for $G_{\ell^e}$.
Intersecting the product of these groups with $\Gamma_m$
gives an abelian subgroup $T$ of index at most $m^2$, by the
injection of coset spaces. Apply \eqref{eq:coste6} with
$J=L_m$ and $K=L_m^T$. Here $d=[\Gamma_m:T]\le m^2$.
At height zero \cite[Theorem~3.1]{TZ19} allows only a simple
exceptional zero within distance
$c_0/\log(\Delta_K\mathfrak q\,d^d 3^d)$ of one on the real
axis, for an absolute $c_0>0$. By \eqref{eq:coste6} we can
choose $c$ uniformly so that the stated interval is contained
in this range and in $(1/2,1)$.

Since $L_m/\Q$ is normal, Heilbronn's theorem
\cite[Theorem~1]{Heil} puts such a zero in the zeta function of
the compositum of the quadratic subfields. By abelian factorization,
this last zeta function is the product of $\zeta_\Q$ and primitive
quadratic Dirichlet functions. Since $\zeta_\Q$ has no real zero
in $(0,1)$, some primitive quadratic character $\chi$ of conductor
$f$ has $L(\sigma,\chi)=0$. Ramification gives $f\ll_E m$
because the odd part of a fundamental discriminant is squarefree
and the dyadic part divides eight. The class number formula gives
$L(1,\chi)\gg f^{-1/2}$ and partial summation gives
$|L'(u,\chi)|\ll f$ for $1/2\le u\le1$, as in
Step~5 of Lemma~\ref{lem:descent4}. The mean value theorem gives
$1-\sigma\gg f^{-3/2}\gg_E m^{-3/2}$,
which excludes the zero after a uniform reduction of $c$.
If $L_m=\Q$, the assertion follows directly from the rational case.
\end{proof}

\subsection{An abelian quotient for both coefficients}

\begin{proof}[Proof of Theorem~\ref{thm:toros6}]
For $n=1$ the sole triple has mass one. Removing the finitely many
bad primes changes its count by $O_E(1)$, which is absorbed into
the error in \eqref{eq:triple6}.
Suppose now $n\ge2$. Put $G=\Gamma_{n^2}$, $\bar G=\Gamma_n$, let $\rho:G\to\bar G$
be reduction and put $\mathcal B=\ker\rho$. The group $\mathcal B$ is abelian
since the matrices $X\in\operatorname{Mat}_2(\Z/n\Z)$
in $I+nX$ add under multiplication modulo $n^2$.
Fix a triple in the image, choose a representative $b$ of its
first coordinate and choose $g\in G$ realizing the triple and
reducing to $b$. Indeed $\rho$ is onto, so we may lift the conjugator taking the
original reduction to $b$ and conjugate the given realization.

\step{1}{Choose a commutative algebra containing the reduction}
At each $\ell^e\parallel n$ let $b^{(\ell)}$ be the component of $b$.
If $b^{(\ell)}$ is nonscalar, write $b^{(\ell)}=zI+\ell^j A_\ell$
with $0\le j<e$ maximal among all choices of $z$. Then $A_\ell$ is nonscalar modulo $\ell$.
Here take any lift of $A_\ell$ from modulus $\ell^{e-j}$ to
modulus $\ell^e$. If $b^{(\ell)}$ is scalar, choose any $A_\ell$
nonscalar modulo $\ell$. The algebra generated by $A_\ell$ is free with basis $I,A_\ell$,
by Cayley--Hamilton and a unit minor after reduction.
Let $T^+\le G_n$ be the product of the unit groups of these algebras
and put $T=T^+\cap\bar G$. Then $b\in T$. As in
Proposition~\ref{prop:cartlift}, the three possibilities for the
residual unit count are $(\ell-1)^2,\ell^2-1,\ell(\ell-1)$ and
each residual unit has $\ell^{2(e-1)}$ lifts. In particular
the local index is at most
\[
 \frac{\ell^{4(e-1)}(\ell^2-1)(\ell^2-\ell)}
      {\ell^{2(e-1)}(\ell-1)^2}
 =\ell^{2e}(1+\ell^{-1}).
\]
Multiplying over $\ell$ and setting $U=\rho^{-1}(T)$ gives
\[
 [G:U]=[\bar G:T]\le [G_n:T^+]\le B(n).
\]

\step{2}{Keep the two additive coordinates in one quotient}
Define
\[
 N=\{I+nX\in \mathcal B:\tr X=\tr(bX)=0\bmod n\}.
\]
Conjugation on $X$ by $U$ factors through $T$, which centralizes
$b$. Both forms are preserved, since for $t\in T$ we have
$\tr(btXt^{-1})=\tr(t^{-1}btX)=\tr(bX)$, and likewise with $I$
in place of $b$. Hence $N$ is normal in $U$ and the action on
$\mathcal B/N$ is trivial.
To check the commutators between lifts of elements of $T$, lift
each $A_\ell$ to level $\ell^{2e}$. The product of the lifted unit
groups is abelian and maps onto $T^+$, since one may lift
both coefficients in the basis $I,A_\ell$ arbitrarily and a
unit modulo $\ell$ remains a unit. In $G_{n^2}$ the full inverse
image of $T^+$ is the product of this abelian group and the full
kernel $\mathcal B^+=\{I+nX\}$. Modulo the kernel $N^+$ of the same two
forms on $\mathcal B^+$, the latter factor is central. Thus the quotient
is abelian. Restricting to $U$ proves that $U/N$ is abelian
since $N=N^+\cap U$. This argument allows the exceptional
coordinates to be entangled.

For $I+nX\in \mathcal B$ we have modulo $n^2$
\[
 \tr(g(I+nX))=\tr g+n\tr(bX),\qquad
 \det(g(I+nX))=\det g\,(1+n\tr X).
\]
Every lift of $b$ in $G$ is $g(I+nX)$ for some $I+nX\in\mathcal B$.
Since $\det g$ is a unit, both coefficients agree with those of $g$
precisely for $I+nX\in N$. Thus the fibre over the exact reduction
$b$ with these coefficients is $gN$.
Let $C\subseteq G$ denote the fibre of the triple, allowing the
whole conjugacy class of $b$. For $w\in G$ we obtain
\begin{align}
 \sum_{\substack{aU\in G/U\\waU=aU}}
     \one_{gN}(a^{-1}wa)&=m_b\one_C(w),\qquad
 m_b=[C_{\bar G}(b):T],\label{eq:multip6}\\
 \frac{|C|}{|G|}&=\frac1{m_b[U:N]}.\label{eq:fibremass6}
\end{align}
Indeed the coset $gN$ is stable under $U$-conjugation because
$U/N$ is abelian. For $w\in C$, the bijection
$G/U\simeq\bar G/T$ identifies contributing cosets with
$\bar aT$ such that $\bar a^{-1}\rho(w)\bar a=b$.
All such $\bar a$ form one translate of the centralizer
$C_{\bar G}(b)$, giving $m_b$ cosets. Outside $C$ the sum
vanishes. For each fixed coset $aU$ the condition
$a^{-1}wa\in gN$ holds for exactly $|N|$ elements $w$.
Averaging \eqref{eq:multip6} over $G$ therefore gives
$m_b|C|/|G|=[G:U]|N|/|G|=1/[U:N]$.

\step{3}{Descend the real characters}
Set $K=L_{n^2}^U$, $J=L_{n^2}^N$. For a real character $\chi$ of
$U/N$, including the trivial character, the field $F=J^{\ker\chi}$
lies in $L_{2M_E n}$. Indeed, the adelic image of any element fixing
the latter field is of the form $I+2M_E nY$.
The matrix $V$ with components $I+M_E nY_\ell$ at $\ell\mid n$
and identity elsewhere is invertible and belongs to $\Gamma$ by the
definition of $M_E$. Its class in $G$ lies in $\mathcal B$ and
\[
 V_\ell^2\equiv I+2M_E nY_\ell\pmod{n^2\Z_\ell}
 \qquad(\ell\mid n).
\]
Thus the original element acts on $L_{n^2}$ by a square in
$\mathcal B\subseteq U$. Its image in $U/N$ is killed by $\chi$,
whose values lie in $\{1,-1\}$. Every element fixing $L_{2M_E n}$
therefore fixes $F$, as claimed. This also covers $\ell=2$ and
requires no divisibility between the two levels.

If the Hecke factor of $\chi$ vanishes at $1/2<\alpha<1$, so does
$\zeta_F$ by abelian factorization for $F/K$. Since $L_{2M_E n}/F$
is Galois, Aramata--Brauer \cite{Brauer} transfers the zero to
$\zeta_{L_{2M_E n}}$. Lemma~\ref{lem:ceros6} now gives
\[
  1-\alpha\gg_E \frac1{n^2\log(2n)} .
\]

\step{4}{Sum with the exact weights}
Write $d=[K:\Q]=[G:U]\le B(n)$. If $J\ne\Q$, put
$\Lambda=\log(\Delta_K\mathfrak q\,d^d)>0$ for the extension $J/K$.
For $d=1$ positivity follows from the conductor--discriminant
formula and $\Delta_J>1$ by Minkowski's discriminant bound. By \eqref{eq:coste6} with $m=n^2$,
$\Lambda\ll_E B(n)\log(2n)$. Choosing $c_1$ small enough ensures
$L\ge C_0\Lambda$ for the absolute constant $C_0$ in
\cite[Theorem~1.4]{TZ19}. Apply that theorem with the whole abelian
group $U/N$ and singleton class $\{gN\}$. For an absolute $c_0>0$
the relative error multiplying the main expression is
\[
 \ll \exp(-c_0 L/\Lambda)+\exp(-c_0\sqrt{L/d})
 \ll_E e^{-c_2 V_n}
\]
for a suitable $c_2>0$. If there is an exceptional zero $\alpha$,
it belongs to a real character and $1/2<\alpha<1$. By Step~3,
\[
 \frac{\Li(x^\alpha)}{\Li(x)}\ll x^{\alpha-1}
 \le\exp\!\left(-\frac{c'_E L}{n^2\log(2n)}\right)
 \le e^{-c_2 V_n}
\]
after decreasing $c_2$. The first bound uses
$\log(x^\alpha)\ge L/2$. Thus the count of unramified prime
ideals of $K$ of norm at most $x$ with Frobenius $gN$ in $J/K$
is $\Li(x)(1+O_E(e^{-c_2 V_n}))/[U:N]$. For $J=\Q$ the same
estimate follows from the prime number theorem with classical
error $O(x\exp(-c_0\sqrt L))$ after adjusting the constants.

Every ideal counted of residue degree at least two lies above
$p\le\sqrt x$, and at most $d$ ideals lie above any one rational
prime. Removing these ideals and those above bad primes or
divisors of $n$ costs $O_E(d(\sqrt x+\log(2n)))$.
By Lemma~\ref{lem:ind} the remaining ideals correspond to the
contributing cosets in \eqref{eq:multip6}. After division by $m_b$
the relative cost is
\[
 \ll_E d[U:N](\sqrt x+\log(2n))/\Li(x)\ll_E n^8 L/\sqrt x
\]
since $d[U:N]\le|G|\le n^8$ and $n\ll_E\sqrt L$.
This and the replacement of $\Li(x)$ by $\pi(x)$ are absorbed
in the stated error since $V_n\le\sqrt L$. The estimate for each
triple has the same relative error bound, so summing
\eqref{eq:fibremass6} over the triples in $D$ gives \eqref{eq:triple6}
without any factor depending on their number. A triple outside
the image cannot occur. Finally, if $B(n)\le c_{E,A} L/H^2$ then
$\log(2n)\le H$ for large $x$. Hence
$V_n\ge H\min(c_{E,A}^{-1},c_{E,A}^{-1/2})$,
which exceeds $AH/c_2$ if $c_{E,A}$ is small enough.
\end{proof}

\subsection{The mass just below the truncation point}

The distinction between counting prime roots and counting primes
with at least one root matters even below the endpoint of
Proposition~\ref{prop:cart}. Put $y=Y_-(x)$.
On the probability space of $\Pr_x^*$ write
\[
 N_\eta(z,y)=
   \sum_{z<q\le y}\one_{\{q^2\mid a_p,\ \lambda_q(-p)=\eta\}}
 \quad(\eta=\pm1),\qquad N(z,y)=N_+(z,y)+N_-(z,y).
\]
Here $q$ runs over primes and $z=z(x)\ge2$ tends to infinity.
Since $a_p\ne0$, \eqref{eq:frob} excludes $p^2\mid a_p$.
The two signs therefore partition the prime roots counted by
$N(z,y)$ in \sref{sec:marked}. Recall also that $\mathscr A(z)$
is the event $D_z=1$ on either probability space.

\begin{corollary}[Signed counts below the cutoff]\label{cor:below6}
Unconditionally, the following estimates hold.
\begin{align}
 \E_x^* N_\eta(z,y)&\sim\frac1{2z\log z}
                   &&\text{if } z=o(y),\label{eq:belowmean6}\\
 \Pr_x^*(N_+(z,y)>0)&\sim\frac1{2z\log z}
                   &&\text{if } z=o(y^{2/3}).\label{eq:belowsplit6}
\end{align}
If $z=o(\sqrt y)$, then for both signs
\begin{align}
 \Pr_x^*(N_\eta(z,y)>0)&\sim\frac1{2z\log z},\nonumber\\
 \Pr_x^*(\mathscr A(z),\ N_\eta(z,y)>0)&\sim\frac{\delta_E}{2z\log z}.
 \label{eq:belowatom6}
\end{align}
The two estimates for $z=o(\sqrt y)$ hold with $N$ in place
of $N_\eta$ and with twice the displayed main terms.
\end{corollary}
\begin{proof}
\step{1}{Obtain the first moment with fixed local conditions}
Suppose $z=o(y)$. Fix $t\ge2$, put $m=\prod_{\ell\le t}\ell$
and take $Z=\sqrt{yz}$. For $z<q\le Z$ we have $q>\max(t,\max S)$
eventually. Use \eqref{eq:triple6} with $n=mq$ and impose the
square avoidance at primes through $t$ and the signed square
condition at $q$ on the last two coordinates. Since
$B(mq)\ll_t Z^2=yz=o(L/H)$ and $\log(2mq)\ll_t H$,
the minimum $V_{mq}$ tends to infinity uniformly. The Haar
probability of the sign and divisibility
condition at $q$ is $1/(2q(q-\eta))$ by \eqref{eq:cartid}
and \eqref{eq:cartdeg}. It is independent of $\mathscr A(t)$
by \eqref{eq:indep}. Removing trace zero costs
$O_E(H/L)=o(Z^{-2})$ in probability for each $q$ by
Lemma~\ref{lem:descent4}, and the omitted primes dividing $mq$
cost $O_t(1/\pi(x))$. Thus the errors from these two exclusions are
$o(q^{-2})$ uniformly for $q\le Z$. Since
$\Pr_\Gamma(\mathscr A(t))\ge\delta_E>0$, summing and normalizing
by $M_*(x)\sim\pi(x)$ gives
\[
 \E_x^*\big[\one_{\mathscr A(t)} N_\eta(z,y)\big]
 \sim \frac{\Pr_\Gamma(\mathscr A(t))}{2z\log z}.
\]
Indeed the contribution from $Z<q\le y$ is $O_E(1/(Z\log Z))$
by \eqref{eq:cart}, which is negligible since $Z/z\to\infty$.
By partial summation and the prime number theorem,
\[
 \sum_{z<q\le Z}\frac1{2q(q-\eta)}
 =\frac12\sum_{q>z}q^{-2}+O(z^{-2}+(Z\log Z)^{-1})
 \sim\frac1{2z\log z},
\]
as in Step~2 of Corollary~\ref{cor:mass}. Omitting the condition throughout
gives \eqref{eq:belowmean6}. In either calculation the contribution
above any $Z'\le y$ with $Z'/z\to\infty$ is negligible.

\step{2}{Count the split event farther into the range}
Suppose $z=o(y^{2/3})$. Take $Z'=\min\{\sqrt{z y^{2/3}},z\log z\}$,
so that $Z'/z\to\infty$ and $(Z')^3 H=o(L)$.
For distinct $z<q,r\le Z'$ the argument of
Lemma~\ref{lem:splitpair}, Steps~1--3, gives
\[
 \Pr_x^*(q^2\mid a_p,\ \lambda_q(-p)=1,\ r^2\mid a_p)
 \ll_E\frac1{qr^2}.
\]
In fact, using one split digit at $q$ and both digits at $r$
requires base degree $(q+1)r(r\pm1)$. The logarithm in the
size condition is $O_E(qr^2\log(2qr))=o(L)$ by \eqref{eq:coste6}.
The corresponding relative degree is $(q-1)r(r\mp1)$.
Thus the upper bound for the prime ideal count, allowing the
exceptional term, is $O(\Li(x)/(qr^2))$ for either choice of
sign at $r$. Normalizing by $M_*(x)$ gives the claimed bound.
The sum of the pair bounds is at most
\[
 \ll_E \frac1{z\log z}\sum_{z<q\le z\log z}\frac1q
 =o\left(\frac1{z\log z}\right)
\]
since partial summation and $\pi(u)\ll u/\log u$ give
$\sum_{z<q\le z\log z}1/q\ll (1+\log\log z)/\log z$.
For any nonnegative integer $k$,
$0\le k-\one_{k>0}\le\binom{k}{2}$. Apply this with
$k=N_+(z,Z')$ and use Step~1 above $Z'$ to prove
\eqref{eq:belowsplit6}.

\step{3}{Retain the sieve at all smaller primes}
Suppose $z=o(\sqrt y)$ and take $Z'=\sqrt{z\sqrt y}$.
For distinct primes $q,r\le Z'$ the pair bound from
Proposition~\ref{prop:cartlift} is $O_E(1/(qr)^2)$ since
$qr\le (Z')^2=o(y)$. Thus on $(z,Z']$ the sum over pairs is
$O_E((z\log z)^{-2})$, whether or not signs are imposed.
This proves the unconditioned assertions and their analogues
with $\mathscr A(t)$ for fixed $t$. The additional loss on replacing
$\mathscr A(t)$ by $\mathscr A(z)$ is at most
\[
 O_E\left(\frac1{z\log z}\sum_{r>t}r^{-2}\right)
       +O_E(1/(Z'\log Z')).
\]
Indeed the additional loss requires a prime $r$ with
$t<r\le z$ and $r^2\mid a_p$. For $z<q\le Z'$ sum the same
pair bound, and for $q>Z'$ use Step~1. These bounds also
hold for the unsigned count by dropping both sign conditions.
First let $x\to\infty$ and then $t\to\infty$, using
$\Pr_\Gamma(\mathscr A(t))\to\delta_E>0$.
\end{proof}

\section{Sharp index bounds for induction from abelian quotients}
\label{sec:barrera6}

At an odd prime $q$ the inverse images of the two residual
Cartan subgroups used in \sref{sec:cart} have indices $q(q+1)$
and $q(q-1)$ for the split and nonsplit signs, respectively.
These indices enter the effective Chebotarev estimates through the
degrees of their base fields. We ask how small an index can detect
the second trace digit if several observations from abelian
quotients may be combined. Theorem~\ref{thm:indices6} gives the
minimum for each sign. Theorems~\ref{thm:allindices6}
and~\ref{thm:bloque6} determine the resulting bounds for one
prime and for a block of primes. All comparisons here concern
pointwise tests on finite groups.

For a finite group $G$ and an integer $d\ge1$ consider all tests
\begin{equation}\label{eq:testindex6}
 F(w)=\sum_{\substack{aU\in G/U\\waU=aU}}
 h\big(\theta(a^{-1}wa)\big),\qquad
 [G:U]\le d,\qquad \theta:U\longrightarrow C,
\end{equation}
where $U\le G$, $C$ is abelian, $\theta$ is a homomorphism
and $h:C\to\mathbb R$ is arbitrary. The summand is independent
of the coset representative since $\theta$ is invariant under
conjugation by $U$. Conjugating $w$ permutes the cosets in the
sum, so every test is a class function. A test on a quotient of
$G$ inflates to one of the same index by taking the inverse
image of its subgroup. Call two elements equivalent at index
bound $d$ if all these tests agree on them.
Write $\mathcal F_d(G)$ for the real functions constant on these
equivalence classes. This allows arbitrary functions of the observations,
including products of any length. We also consider the real
linear span $\mathcal V_d(G)\subseteq\mathcal F_d(G)$ of
\eqref{eq:testindex6}.

Let $q\ge5$ be prime, $e\ge2$, $R=\Z/q^e\Z$ and
$G=\GL_2(R)\times A$ for any finite auxiliary group $A$.
For $w=(g,a_0)\in G$ and $\eta\in\{1,-1\}$ put
\[
 B_\eta=\{w:q^2\mid\tr g,\ \lambda_q(-\det g)=\eta\},\qquad
 C_\eta=\{w:q\mid\tr g,\ \lambda_q(-\det g)=\eta\}
\]
where divisibility is interpreted in $R$ and the determinant
is reduced modulo $q$ to evaluate $\lambda_q$. We use $+$ and
$-$ as subscripts for $1$ and $-1$. The sign is observed at
index one by taking $\theta(w)=\lambda_q(\det g)$ and
$h(u)=\lambda_q(-1)u$.
Use uniform measure unless otherwise specified. For an event $B$,
the least majorant and greatest minorant of $\one_B$ in
$\mathcal F_d(G)$ are the indicators of
\[
 B^{\rm out}=\bigcup_{\mathcal C\cap B\ne\varnothing}\mathcal C,
 \qquad B^{\rm in}=\bigcup_{\mathcal C\subseteq B}\mathcal C ,
\]
respectively, where $\mathcal C$ runs over the equivalence classes
at the given index bound. Indeed a majorant must be at least one
on each class meeting $B$, and a minorant is at most zero on each
class meeting $B^c$.

\begin{theorem}[Exact index for the second digit]\label{thm:indices6}
For $d<q(q+\eta)$ one has
$C_\eta\subseteq B_\eta^{\rm out}$ and $B_\eta^{\rm in}=\varnothing$.
Thus any majorant of $\one_{B_\eta}$ in $\mathcal F_d(G)$ has mean
at least $1/(2(q-\eta))$, whereas the event has probability
$1/(2q(q-\eta))$. At $d=q(q+\eta)$ the indicator itself belongs
to $\mathcal V_d(G)$. The indices in \eqref{eq:cartdeg} are therefore
individually optimal even with auxiliary factors.
\end{theorem}

\begin{proof}
\step{1}{Put the principal congruence subgroup inside the inducing subgroup}
Fix a test with $[G:U]<q(q+1)$.
Project to the first factor, reduce modulo $q$ and pass to
$P=\mathrm{PGL}_2(\F_q)=G_q/Z_q$, of order $q(q^2-1)$.
Let $J$ be the image of $U$ in $P$ and put
\[
 K_i=\ker\big(\mathrm{SL}_2(R)\to
       \mathrm{SL}_2(\Z/q^i\Z)\big)\times\{1\},\qquad 1\le i\le e .
\]
For $i<e$ the map $I+q^i X\mapsto X\bmod q$ identifies
$K_i/K_{i+1}$ with the additive space $V=\mathfrak{sl}_2(\F_q)$
of traceless matrices, with conjugation action through $P$.
Indeed $2i\ge i+1$ gives addition on this quotient and
$\det(I+q^iX)\equiv1+q^i\tr X\bmod q^{i+1}$. For surjectivity,
lift any traceless matrix over $\F_q$ to $X$ over $R$.
Multiplying the first row of $I+q^i X$ by the inverse of its
determinant in $R$ corrects the determinant without changing the
matrix modulo $q^{i+1}$.
The image $W_i$ of $U\cap K_i$ in $V$ is a $J$-stable subspace
since $q$ is prime and $U$ acts on this quotient through $J$.
Factoring the index through $UK_i$ gives
\[
  [G:U]=[G:UK_i]\,[K_i:U\cap K_i]
    \ge [P:J]\,q^{\operatorname{codim}_V W_i}.
\]
Here $UK_i$ still maps to $J$, and the second index is at least
$[V:W_i]$. For $0\ne X\in V$ the matrix $X$ is nonscalar since
$q$ is odd. Choose $v$ such that $v,Xv$ form a basis, possible
since a matrix preserving every line is scalar. Every
matrix commuting with $X$ is determined by its value $av+bXv$
on $v$, hence equals $aI+bX$. The stabilizer of $X$ in $P$ is
therefore $\F_q[X]^\times/\F_q^\times$, of order at most
$(q^2-1)/(q-1)=q+1$.
If $X$ is nilpotent, the stabilizer of its span preserves $\ker X$
and has index at least $q+1$. If $\det X\ne0$, a conjugate
proportional to $X$ equals $\pm X$. The stabilizer of its span
then has order at most $2(q+1)$, hence index at least
$q(q-1)/2\ge q+1$. The invariant form $\tr(XY)$ is nondegenerate
on $V$ since its orthogonal complement in the full matrix space
is the scalar line and $q$ is odd. If $W_i$ has dimension one or two,
$J$ therefore preserves a line in $V$, directly or by duality.
This would give $[G:U]\ge q(q+1)$. If $W_i=0$ the index would
be at least $q^3$. Thus $W_i=V$ for every $i$, or equivalently
$K_i=(U\cap K_i)K_{i+1}$. Descending induction from $K_e=1$
gives $K_1\subseteq U$.

\step{2}{Show when the abelian quotient kills the kernel}
Let $V^J$ be the subspace fixed pointwise by $J$.
For $[G:U]<q(q-1)$ we have $|J|>q+1$, whence $V^J=0$ by Step~1.
For $[G:U]<q(q+1)$ and a matrix with two distinct rational
eigenvalues modulo $q$, suppose at least one coset is fixed.
Then $J$ contains a projective conjugate of this reduction.
A nonzero $X\in V^J$ would be diagonal in its eigenbasis with
two distinct eigenvalues. Its centralizer modulo scalars would
have order $q-1<|J|$. Again $V^J=0$.

The orthogonal complement of the span of $jXj^{-1}-X$ for
$j\in J$ and $X\in V$ is precisely $V^J$, since
$\tr(Y(jXj^{-1}-X))=\tr((j^{-1}Yj-Y)X)$. Thus these differences
span $V$ whenever $V^J=0$. In $K_i/K_{i+1}$ they are the images
of commutators between $U$ and $K_i\subseteq U$. Hence
$K_i=([U,U]\cap K_i)K_{i+1}$, where $[U,U]$ is the commutator
subgroup. Descending induction gives $K_1\subseteq[U,U]$.
Thus on $C_\eta$ the test is constant for fixed reduction modulo
$q$, determinant in $R$ and auxiliary coordinate, provided
$[G:U]<q(q+\eta)$. Indeed two such arguments differ by an
element of $K_1$. This preserves the fixed cosets by normality of
$K_1$ in $G$ and its inclusion in $U$. When a coset contributes,
the homomorphism $\theta$ kills the conjugated change.
If there are no fixed cosets, both values are zero.

\step{3}{Construct both lifts in each fibre}
A traceless invertible matrix modulo $q$ has distinct geometric
eigenvalues. In a cyclic basis it is the companion matrix of
$T^2+\det g\bmod q$. Lift this basis to $R$ and take the companion
matrices of $T^2+\det g$ and $T^2-qT+\det g$ in the lifted basis.
They have the same reduction and determinant as $g$, and traces
zero and $q$ in $R$. Keeping $a_0$ fixed, Step~2 makes these
equivalent to the original element for every test in the given
range. This proves both assertions on the equivalence classes.

At each residual determinant of sign $\eta$ there is one
trace-zero class in $G_q$ by the cyclic basis construction.
Its centralizer is the unit group of the split quadratic algebra
or the quadratic field, of order $(q-1)(q-\eta)$. Each such
class therefore has mass $1/((q-1)(q-\eta))$, and there are
$(q-1)/2$ allowed determinants. This gives the stated probability
of $C_\eta$. Among the $q^4$ lifts of a fixed reduction to level
$q^2$, exactly $q^3$ have trace zero there, since the sum of the
two new diagonal entries must take one specified value. All
these lifts have the same number of further lifts to $R$. Finally, take the summand of
sign $\eta$ in \eqref{eq:cartid} divided by two and inflate it
from the projective group at level $q^2$, leaving $A$ unrestricted.
The index is $q(q+\eta)$ by \eqref{eq:cartdeg}.
\end{proof}

\subsection{Exact probabilities for every index bound}

For $q\ge29$ put $d_0=q+1$, $d_1=q(q-1)/2$ and $d_\eta^*=q(q+\eta)$.
Write $b_{q,\eta}=1/(2q(q-\eta))$ and
$\sigma_q=(q+\lambda_q(-1))/(4(q+1))$.
The entries below include the determinant sign.

\begin{theorem}[All four thresholds]\label{thm:allindices6}
For $q\ge29$ the upper probabilities $u_{q,\eta}(d)=\Pr(B_\eta^{\rm out})$
are as follows.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Index bound & $u_{q,+}(d)$ & $u_{q,-}(d)$\\
\midrule
$1\le d<d_0$ & $1/2$ & $1/2$\\
$d_0\le d<d_1$ & $1/(2(q-1))$ & $\sigma_q$\\
$d_1\le d<d_{-}^*$ & $1/(2(q-1))$ & $1/(2(q+1))$\\
$d_{-}^*\le d<d_{+}^*$ & $1/(2(q-1))$ & $b_{q,-}$\\
$d_{+}^*\le d$ & $b_{q,+}$ & $b_{q,-}$\\
\bottomrule
\end{tabular}
\end{center}
The lower probabilities are
$l_{q,\eta}(d)=\Pr(B_\eta^{\rm in})=b_{q,\eta}\one_{\{d\ge d_\eta^*\}}$.
All upper and lower events in this assertion depend only on $g$.
\end{theorem}

\begin{proof}
The lower events and the last two exact detections follow from
Theorem~\ref{thm:indices6}. We first analyze an arbitrary test
with $[G:U]<d_1$. Retain $J,P,K_i$ from that proof.

\step{1}{Determine the large projective images}
We have $|J|>2(q+1)$. We claim that $J$ fixes a rational point
of $\PP^1$ or contains $P^+=\mathrm{PSL}_2(\F_q)$, the image
of $\mathrm{SL}_2(\F_q)$ in $P$.
Suppose first that $q\nmid|J|$. Each nonidentity element fixes
exactly two geometric points, since a nonscalar matrix with a
repeated eigenvalue has projective order $q$. Each geometric point
stabilizer embeds in the multiplicative group over the algebraic
closure by moving the point to infinity and taking the linear
coefficient of the affine transformations. The translation kernel
is trivial by the order assumption. This stabilizer is cyclic of
order at most $q+1$, since the eigenvalue ratio of a generator
has order dividing $q-1$ or $q+1$. Let $r_1\le\cdots\le r_k$
be the stabilizer orders for the orbits with nontrivial stabilizer.
Counting pairs of a nonidentity element and a fixed point gives
\[
 \sum_{i=1}^k(1-1/r_i)=2-2/|J|.
\]
The right side lies strictly between one and two, and each
summand lies in $[1/2,1)$. Thus there are two or three such
orbits. For two, both stabilizers
would have order $|J|$, which is impossible. For three,
$\sum_i1/r_i>1$ forces $r_1=2$ and $r_2\le3$.
If $r_2=2$, then $|J|=2r_3\le2(q+1)$. If $r_2=3$, then
$r_3\le5$ and $|J|\le60\le2(q+1)$. Both contradict the index.

Thus $q\mid |J|$. By Cauchy's theorem $J$ contains an element
of order $q$. Its eigenvalues coincide since otherwise their
ratio would have order dividing $q-1$ or $q+1$. It fixes a unique
rational point, and in coordinates taking this point to infinity
it generates the full translation group since $q$ is prime.
Unless $J$ fixes this point, it contains two such
subgroups with distinct fixed points. Moving them to $0,\infty$
gives the opposite elementary subgroups generating $P^+$.

\step{2}{Remove the auxiliary factor from the large-image case}
Suppose $P^+\subseteq J$. Put $N=\mathrm{SL}_2(R)\times\{1\}$.
The image of $U\cap N$ in $P^+$ is normalized by $J$, hence
normal in $P^+$. It is nontrivial since its index is at most
$[G:U]<|P^+|$.
For completeness, $P^+$ acts faithfully and doubly transitively
on $\PP^1(\F_q)$. Indeed it contains the inversion $z\mapsto-1/z$
and the translations, which fix infinity and act transitively on
the finite points. The orbits of a normal subgroup $D$ form an
invariant partition. If one orbit contains distinct points $x,y$,
the stabilizer of $x$ can send $y$ to any other point while
preserving that orbit. Thus every nontrivial normal subgroup is
transitive by faithfulness.
Writing $B_0$ for the stabilizer of infinity gives $P^+=DB_0$.
The translations are abelian and normal in $B_0$, so their image
is normal in $P^+/D$. Their conjugates generate $P^+$, making
this quotient abelian. To see that $\mathrm{SL}_2(\F_q)$ is perfect,
observe that conjugation by $\operatorname{diag}(t,t^{-1})$ multiplies the upper
and lower elementary parameters by $t^2$ and $t^{-2}$ respectively.
Taking $t^2\ne1$ writes every elementary matrix as a commutator.
These matrices generate by elimination. Hence $P^+$ is perfect
and $D=P^+$.

It follows that the reduction of $U\cap N$ multiplied by the
center fills $\mathrm{SL}_2(\F_q)$. This reduction is therefore
normal with abelian quotient and equals $\mathrm{SL}_2(\F_q)$.
We already have $K_1\subseteq U$ and $K_1\subseteq[U,U]$ by
Theorem~\ref{thm:indices6}, Steps~1 and~2. Thus $N\subseteq U$,
and $N\subseteq[U,U]$ by perfection of $N/K_1$. As $N$ is normal
in $G$, the test depends only on the determinant and the auxiliary
coordinate.

\step{3}{Compute the two smallest ranges}
If $d<q+1$, a rational point stabilizer is excluded by its index.
Step~2 then applies to every test. Each determinant occurs with
trace zero by the companion matrix construction. The outer event
is precisely the specified determinant sign.

For $q+1\le d<d_1$, the tests whose projective image fixes a
rational point vanish on matrices with irreducible reduction.
A fixed coset would conjugate the reduction into $J$ and hence
supply a rational eigenline. All other tests satisfy Step~2.
Thus on irreducible reductions the observations depend only on
the determinant and the auxiliary coordinate. Conversely,
irreducibility is observable at index $q+1$ by testing whether
the number of fixed rational lines is zero. The split condition
$C_+$ is detected at the same index by counting fixed lines with
diagonal ratio $-1$ and dividing by two, as in
Lemma~\ref{lem:splitpair}. Hence the outer events are $C_+$ and
\[
 I_-=\{w:\lambda_q(-\det g)=-1,\quad
            g\bmod q\text{ has irreducible characteristic polynomial}\}.
\]
Indeed every element of $I_-$ can be changed to a companion matrix
of trace zero and the same determinant without changing the tests.

For a residual determinant $a\ne0$ there are $(q-\lambda_q(a))/2$
values $t$ with $t^2-4a$ nonsquare. To see this, count the solutions
of $(t-u)(t+u)=4a$ to obtain $\sum_t\lambda_q(t^2-4a)=-1$
and observe that $1+\lambda_q(a)$ discriminants vanish.
Each such $t$ gives a single irreducible class by the companion
matrix argument. Its centralizer has order $q^2-1$, so the class
has size $q(q-1)$. In the determinant fibre of size $q(q^2-1)$
its conditional probability is $1/(q+1)$.
Reduction at fixed determinant is uniform since
$\mathrm{SL}_2(R)$ surjects onto $\mathrm{SL}_2(\F_q)$.
On the half of the determinants with $\lambda_q(-a)=-1$
we have $\lambda_q(a)=-\lambda_q(-1)$. Thus $\Pr(I_-)=\sigma_q$.

\step{4}{Detect the first nonsplit digit by reflections}
Identify $\F_q^2$ with $\F_{q^2}$. In $P$ let
$T=\F_{q^2}^\times/\F_q^\times$ act by multiplication and let
$\iota$ act by $z\mapsto z^q$. Since $\iota$ conjugates a
multiplier to its $q$th power and is itself no multiplier,
$M=T\rtimes\langle\iota\rangle$ has order $2(q+1)$ and index $d_1$.
For its inverse image in $G$ test membership in the nonidentity
coset of $M/T$ and impose $\lambda_q(-\det g)=-1$.
These conditions factor jointly through an abelian quotient,
since the quadratic character of the determinant is multiplicative
and is unchanged by scalars.

Each map $z\mapsto a z^q$ squares to multiplication by
$\Nm_{\F_{q^2}/\F_q}a=a^{q+1}$ and is nonscalar. Its minimal
and characteristic polynomials therefore both equal
$T_0^2-a^{q+1}$ in the indeterminate $T_0$. Hence it is traceless
with negative determinant equal to this norm. Both signs occur by
surjectivity of the norm. All traceless matrices of a fixed sign
give a single conjugacy class in $P$, by rescaling to the same
determinant and using a cyclic basis. Consequently the induced
test is a positive constant times $\one_{C_-}$. Its support is
exactly that class pulled back to $G$, and its value is constant
there by conjugacy invariance in $P$. This detects $C_-$ at $d_1$.
Combining the two first-digit detections with
Theorem~\ref{thm:indices6} gives all the remaining entries.
\end{proof}

\subsection{The extra cost of a linear majorant}

Restricting a majorant from $\mathcal F_d(G)$ to $\mathcal V_d(G)$
can increase its minimum mean only in the second row of the
nonsplit column. In the other entries the
corresponding outer indicators are already linear combinations
of the indicated tests.

\begin{proposition}\label{prop:linear6}
For $q\ge29$ and $q+1\le d<q(q-1)/2$ the minimum mean of a
majorant of $\one_{B_-}$ in $\mathcal V_d(G)$ equals
\[
 \sigma_q+\frac{\one_{\{q\equiv3\bmod4\}}}{q+1}.
\]
\end{proposition}
\begin{proof}
\step{1}{Construct a majorant and compute its mean}
Let $L_{\rm dist}$ and $L_{\rm rep}$ count fixed rational lines
on which the diagonal ratio is different from one and equal to one,
respectively. Here the ratio is the eigenvalue on the line divided
by that on the quotient, both taken modulo $q$. Both counts are
induced from the preimage of the upper triangular subgroup at
index $q+1$. A majorant in the linear span is
\[
 \one_{\{\lambda_q(-\det g)=-1\}}
 \left(1-\tfrac12 L_{\rm dist}-\frac{L_{\rm rep}}{q+1}\right).
\]
Indeed the determinant condition can be imposed inside each abelian
quotient by adjoining the determinant character. On the given sign
the expression is one for irreducible reductions, zero for split
regular and scalar reductions, and $q/(q+1)$ for nonscalar
reductions with a repeated eigenvalue. The latter are possible
on this sign only for $q\equiv3\bmod4$. At a fixed square
determinant their probability is $2/q$, since there are two
classes of size $q^2-1$ in a determinant fibre of size $q(q^2-1)$.
Indeed the two possible repeated roots give one nonscalar Jordan
class each, with centralizer of order $q(q-1)$. Since the chosen
sign has probability $1/2$, the mean of the majorant is
\[
 \Pr(I_-)+\one_{\{q\equiv3\bmod4\}}\frac12\,\frac2q\,\frac q{q+1}.
\]
This proves the upper bound. For $q\equiv1\bmod4$ the matching
lower bound follows from Theorem~\ref{thm:allindices6}.

\step{2}{Relate three values of every linear combination}
Suppose $q\equiv3\bmod4$. Fix $a\in R^\times$ with
$\lambda_q(-a)=-1$ and fix $a_0\in A$. The reduction of $a$
is a square, since $\lambda_q(-1)=-1$. Both square roots lift
to $R$ because the derivative of $T^2-a$ at each root is a unit.
Choose one lift $\alpha$ and consider three points with the
same determinant $a$ and auxiliary coordinate $a_0$. Let
$w_{\rm irr}$ have any irreducible reduction, for example the
companion of $T^2+a$. Let $w_{\rm sc}=(\alpha I,a_0)$ and
$w_{\rm un}=(\alpha u,a_0)$ where $u\in\mathrm{SL}_2(R)$ reduces
to a nonidentity unipotent.
We claim that every $F\in\mathcal V_d(G)$ satisfies
\begin{equation}\label{eq:unipotent6}
 (q+1)F(w_{\rm un})=F(w_{\rm sc})+qF(w_{\rm irr}).
\end{equation}
By linearity it suffices to check a single induced test with
subgroup $U$. Let $J$ be the residual projective image of $U$.
If $J$ contains $P^+$ then all three values agree by
Theorem~\ref{thm:allindices6}, Step~2.

Otherwise $J$ fixes a line $\mathfrak l$ by
Theorem~\ref{thm:allindices6}, Step~1, and $F(w_{\rm irr})=0$.
With $N=\mathrm{SL}_2(R)\times\{1\}$, the reduction of $U\cap N$
has order greater than $2(q+1)$ since its index in
$\mathrm{SL}_2(\F_q)$ is at most $[G:U]<q(q-1)/2$.
It lies in the Borel subgroup fixing $\mathfrak l$. Its projection to the
diagonal has order at most $q-1$, so it contains the entire
unipotent subgroup of this Borel, of prime order $q$.
Some element of $J$ has diagonal ratio different from one,
since the projective subgroup with ratio one has order $q$
and $|J|>2(q+1)$. If the ratio is $\lambda\ne1$, commuting a
lift in $U$ with a lift of a unipotent in $U\cap N$ sends its
residual parameter $t$ to $(\lambda-1)t$. This ranges over
$\F_q$, and the commutator lies in $[U,U]\cap N$. Since
$K_1\subseteq[U,U]$ by Theorem~\ref{thm:indices6}, Step~2,
every element of $N$ reducing to this unipotent subgroup lies
in $[U,U]$.

Map $G/U$ to the rational lines by $bU\mapsto b\mathfrak l$ using
the first component modulo $q$. A coset fixed by $w_{\rm un}$
must map to its unique fixed line. For every coset above that
line, $b^{-1}w_{\rm sc}^{-1}w_{\rm un}b=b^{-1}(u,1)b$ belongs
to $N$ and reduces to a unipotent fixing $\mathfrak l$.
It therefore lies in $[U,U]$. Thus the two arguments fix the
same cosets above that line with the same weights.
For $w_{\rm sc}$ the sum of weights over each line is the same,
since the first factor of $G$ centralizes $w_{\rm sc}$ and acts
transitively on the lines. As there are $q+1$ lines, we obtain
$F(w_{\rm sc})=(q+1)F(w_{\rm un})$, proving \eqref{eq:unipotent6}
in the remaining case.

\step{3}{Prove the lower bound}
Every matrix of determinant $a$ with a nonscalar repeated-root
reduction has the form used for $w_{\rm un}$ for one choice of
$\alpha$. A majorant has value at least one at $w_{\rm irr}$ by
the outer event in Theorem~\ref{thm:allindices6} and is nonnegative
at $w_{\rm sc}$. Thus its value at $w_{\rm un}$ is at least
$q/(q+1)$, proving optimality.
\end{proof}

\subsection{Simultaneous observations and extremal measures}

Let $\mathcal Q$ be a finite set of primes $q\ge29$, and now take
\[
 G=\prod_{q\in\mathcal Q}\GL_2(\Z/q^{e_q}\Z)\times A,\qquad e_q\ge2 .
\]
For example, if every $q\in\mathcal Q$ is outside $S$ and
$m$ is prime to all of them, \eqref{eq:indep} gives this group
at level $m\prod_{q\in\mathcal Q}q^{e_q}$ with $A=\Gamma_m$.
We allow tests from subgroups of
the entire product, without any product restriction on the subgroup.
Let $B$ be the event that $q^2\mid\tr g_q$ for some $q\in\mathcal Q$.
Set $u_q(d)=u_{q,+}(d)+u_{q,-}(d)$ and
$l_q(d)=l_{q,+}(d)+l_{q,-}(d)$. By the joint law of the tests
we mean their simultaneous distribution, equivalently the mass
of every equivalence class. Indeed, since $G$ is finite, one can
select a single distinguishing test for each pair of distinct
classes and thereby separate all classes with finitely many tests.

\begin{theorem}[Sharp bounds on a block]\label{thm:bloque6}
Among all probability measures on $G$ which give the tests
\eqref{eq:testindex6} the same joint law as uniform measure,
the possible probabilities of avoiding every square in the
block form exactly the interval
\begin{equation}\label{eq:extremal6}
 \left[\ \prod_{q\in\mathcal Q}(1-u_q(d)),\
          \prod_{q\in\mathcal Q}(1-l_q(d))\ \right].
\end{equation}
Both endpoints are attained by conjugation-invariant measures.
Each can be coupled to the uniform measure preserving every test,
all determinants and the auxiliary coordinate pointwise.
The left endpoint is also the maximum uniform mean of a minorant of
$\one_{B^c}$ in $\mathcal F_d(G)$.
\end{theorem}

\begin{proof}
At a fixed coordinate, regard all other factors as the auxiliary
group in Theorem~\ref{thm:allindices6}. Since the sign is observed,
the two outer events are disjoint and the same holds for the inner
events. Each of these events is observable on the whole product by
inflating the single-coordinate observations. Hence avoidance is
certain outside the union of the outer events and impossible on the
union of the inner events. The uniform probabilities of the two
complements are precisely the two products, by independence.
The probabilities of those observable sets are the same under every
measure having the stated joint law.

Start with a uniform point. To attain the left endpoint, visit
each coordinate lying in its outer event and replace its matrix
by one in the corresponding $B_\eta$. Use the companion of
$T^2+\det g_q$ when only the determinant or the irreducible
reduction and determinant matter. For a first-digit event use
the same companion in the lifted cyclic basis of the given
reduction. When the square is already present no change is necessary.
These operations preserve all tests for any values of the remaining
coordinates, by the proofs of Theorems~\ref{thm:indices6}
and~\ref{thm:allindices6}. They can therefore be made successively,
and avoidance then occurs exactly when the original point was
outside the union of the outer events. For the right endpoint,
remove every square outside the inner events by using the
lift of trace $q$ from
Theorem~\ref{thm:indices6}, Step~3. A square remains precisely
on the union of the inner events. Choose the lifted bases using
only the coordinate being modified. In both constructions one can
finish by independent uniform conjugation in each matrix factor.
The resulting law is also invariant under conjugation in $A$ since
the changes used no auxiliary coordinate. Each test is a class
function, so all its values are preserved. Mixtures give every
intermediate probability. Finally the indicator of the complement
of the outer union is an observable minorant. For any
$F\in\mathcal F_d(G)$ with $F\le\one_{B^c}$, the measure $\nu_-$
attaining the left endpoint satisfies
\[
 |G|^{-1}\sum_{w\in G}F(w)=\sum_{w\in G}\nu_-(w)F(w)
 \le\nu_-(B^c).
\]
This proves the optimality claim.
\end{proof}

For example, if $\mathcal Q\ne\varnothing$ and $d<\min_{q\in\mathcal Q}q(q-1)/2$,
the left endpoint is at most $(4/5)^{|\mathcal Q|}$ since
$\sigma_q\ge1/5$, and the right endpoint equals one.
Under the same bound on $d$, a single prime $q>d$ in the block makes
the left endpoint zero, so the entire interval $[0,1]$ is attained.
For arbitrary $d$, such a prime still forces the left endpoint to be
zero. The right endpoint is one precisely when $d<r(r-1)$ for
every prime $r$ in the block, by Theorem~\ref{thm:allindices6}. The uniform probability of avoidance is
$\prod_{q\in\mathcal Q}(1-1/(q^2-1))$.

Write $L=\log x$ and $H=\log L$. Consider applications of
\cite[Theorem~1.4]{TZ19} with the base degree equal to the
subgroup index. For the largest index $d$ allowed by the size
condition, the factor $d^d$ alone imposes $d\log d\ll L$.
Hence $d\ll L/H$, as is clear for $d\le\sqrt L$ and follows
from $\log d\ge H/2$ otherwise. For a growing block of primes
above $C\sqrt{L/H}$ with $C$ sufficiently large, this puts $d$
below every $q(q-1)/2$ in the block. As the cardinality tends to
infinity the best pointwise minorant based on these tests has
mean tending to zero. The uniform avoidance probability tends
to one since $\sum_{q>C\sqrt{L/H}}(q^2-1)^{-1}=o(1)$.
Theorem~\ref{thm:bloque6} concerns measures on finite groups.
Estimating the mass of the moving interval of Theorem~\ref{thm:E}
for the actual sequence of primes requires additional
information about Frobenius elements of the curve.

\section{A finite comparison of the two signs}\label{app:finite}
The signed local probabilities in \eqref{eq:jointatom} take a
particularly simple form outside $S$. Two curves illustrate how
rational torsion can change the possible signs at an exceptional
prime. We evaluate the nonsplit square-divisor count of
Corollary~\ref{cor:nonsplit} at fixed cutoffs. The proof of the
corollary applies to arbitrary fixed non-CM curves and uses no
computations on these two curves.

For $a\in\{-1,1\}$ let $E_a$ be the curve $Y^2+Y=X^3+aX^2$.
Write $b_i^{\rm W}$ for the Weierstrass invariants to distinguish
them from the local factors $b_\ell$. We have $b_2^{\rm W}=4a$,
$b_4^{\rm W}=0$, $b_6^{\rm W}=1$ and $b_8^{\rm W}=a$, so $c_4=16$ and $\Delta=-16a^3-27$.
Thus the discriminants are $-11$ and $-43$, respectively. Each
has a single prime factor of exponent one. The models are
minimal since changes of scale alter the valuation by multiples
of twelve. The only bad primes are therefore $11$ for $E_{-1}$
and $43$ for $E_1$. Both $j$-invariants $c_4^3/\Delta=4096/\Delta$
are rational and nonintegral, so the integrality of singular
moduli excludes complex multiplication.

Take $x=10^6$, $J=3$ and $R=13$. For each curve and each good
prime $p\le x$ with $a_p\ne0$, put
\begin{align*}
 n(p)&=\#\{J<q\le R:q^2\mid a_p,\ \lambda_q(-p)=-1\},\\
 C&=\sum_{\substack{p\in\primes,\ p\le x\\a_p\ne0}}
      \one_{D_J(a_p)=1}\max\{n(p)-1,0\}.
\end{align*}
Thus $C/M_*(x)$ is the statistic $\mathfrak C_x$ with $J,R$
fixed as above. The count of good primes includes zero traces.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$a$ & Good primes & Zero traces & Squarefree traces & $C$\\
\midrule
$-1$ & $78\,497$ & $98$ & $41\,339$ & $0$\\
$1$ & $78\,497$ & $82$ & $41\,712$ & $3$\\
\bottomrule
\end{tabular}
\end{center}
For odd good $p$, completing the square in $Y$ gives
\[
 a_p=-\sum_{X\in\F_p}\lambda_p\big(1+4X^2(X+a)\big).
\]
As a check, tabulating the multiplicities of $Y^2+Y$ and
subtracting the resulting affine count from $p$ gives the same
traces. At $p=2$ the four affine pairs give trace $-2$.

The zero in the last column is forced. For $a_p\ne0$,
Hasse's bound gives $D(a_p)^2\le |a_p|<2000$, so
$D(a_p)<45$. The only possible pair of distinct primes above
three dividing $D(a_p)$ is $5,7$, since $5\cdot11>45$.
In that case $D(a_p)=35$ and $a_p=\pm1225$.
On $E_{-1}$ the tangent $Y=0$ at $P=(0,0)$ gives $2P=(1,-1)$.
The line $Y=-X$ then cuts out $X(X-1)^2=0$, hence
$P+2P+2P=0$. These lines and their intersection multiplicities
give the same relation over each good residue field. The finite point
$(0,0)$ is distinct from the identity at infinity in each such fibre,
so its order is five, including at $p=5$. Over $\Q$ the same
point gives a nonzero fixed vector for $\Gamma_5$, hence
$5\in S$ by \eqref{eq:indep}. Over $\F_p$ it gives
$a_p\equiv p+1\bmod5$. Thus $5\mid a_p$ forces $-p\equiv1\bmod5$
and $\lambda_5(-p)=1$, ruling out two nonsplit divisors.

For $E_1$ the three contributions occur at
$p=858043,873667,894097$, all with $a_p=1225=5^2\,7^2$.
In this order the pairs $(-p\bmod5,-p\bmod7)$ are
$(2,3),(3,3),(3,6)$. In each pair both entries are nonsquares
in their respective fields, so each prime contributes one to $C$.

\section{The correction factor for Serre curves}\label{sec:serre}
Proposition~\ref{prop:haar} identifies the predicted density $\delta_E$ for
every non-CM curve and proves its positivity. We evaluate the finite factor in
\eqref{eq:constant} for a Serre curve. This calculation uses only
the adelic image and its local characters.
The density $\delta_E$ records all relations among the local Frobenius
conditions at the exceptional primes. For an adelic image of index
two these relations arise from a single quadratic character.
Evaluating its local averages gives the correction to
$\prod_\ell b_\ell$ in closed form. We use the character-sum method
of Brau \cite[Theorem~3.4]{Brau}.

Choose a short Weierstrass equation for $E$ over $\Q$, and let
$\Delta$ be its discriminant. Changing the model multiplies the
discriminant by a rational twelfth power, hence preserves its
square class. Let $\mathfrak d_E$ be the fundamental discriminant of
$\Q(\sqrt\Delta)$, using $\mathfrak d_E=1$ when $\Delta$ is a square.
Write $\varepsilon(g_2)$ for the sign of the permutation of the
three nonzero vectors of $\F_2^2$ induced by reduction of
$g_2\in\mathcal G_2$ modulo $2$.

For every odd prime $\ell$ dividing $\mathfrak d_E$ put
$\ell^*=(-1)^{(\ell-1)/2}\ell$. Set
\[
 \mathfrak d_{E,2}=\mathfrak d_E\bigg/\prod_{\substack{\ell\mid \mathfrak d_E\\\ell>2}}\ell^* .
\]
An odd fundamental discriminant is squarefree and congruent
to $1$ modulo $4$. An even one is $4u$ with $u$ squarefree
and $u\equiv2$ or $3\pmod4$. Each $\ell^*$ is $1$ modulo $4$.
Thus $\mathfrak d_{E,2}=1$ for $\mathfrak d_E$ odd, $\mathfrak d_{E,2}=-4$ for $v_2(\mathfrak d_E)=2$,
and $\mathfrak d_{E,2}=8$ or $-8$ for $v_2(\mathfrak d_E)=3$.
Define characters on odd units $t\in\Z_2^\times$ by
\begin{align*}
 \chi^{(2)}_1(t)&=1,&
 \chi^{(2)}_{-4}(t)&=(-1)^{(t-1)/2},\\
 \chi^{(2)}_8(t)&=(-1)^{(t^2-1)/8},&
 \chi^{(2)}_{-8}(t)&=\chi^{(2)}_{-4}(t)\chi^{(2)}_8(t).
\end{align*}
Here the exponents are evaluated on an odd integer representative
modulo $8$. Their parity is independent of that representative.
The first two nonconstant formulas are multiplicative because
$(ab-1)/2\equiv(a-1)/2+(b-1)/2\pmod2$ for odd $a,b$, and
the same expansion of $a^2b^2-1$ gives the corresponding
identity after division by $8$, since $8$ divides both $a^2-1$
and $b^2-1$.
For $t=(t_\ell)_\ell\in\widehat\Z^\times$ put
\[
 \chi_{\mathfrak d_E}(t)=\chi^{(2)}_{\mathfrak d_{E,2}}(t_2)
    \prod_{\substack{\ell\mid \mathfrak d_E\\\ell>2}}\lambda_\ell(t_\ell\bmod\ell).
\]
When $\mathfrak d_E\in\{1,-4,8,-8\}$ this is just the indicated character
on the $2$-component. Finally define
\[
 \Xi_E(g)=\varepsilon(g_2)\chi_{\mathfrak d_E}(\det g)
 \quad(g\in\mathcal G),\qquad
 \delta_{\rm gl}=\prod_{\ell}b_\ell .
\]
The product is positive by the convergence argument in
Proposition~\ref{prop:haar}. An elliptic curve is called a Serre
curve if $[\mathcal G:\Gamma]=2$.

\begin{proposition}\label{prop:serre}
For a Serre curve, let
\[
 \alpha_2(\mathfrak d_E)=
 \begin{cases}
 1/4,&v_2(\mathfrak d_E)=0,\\
 1/8,&v_2(\mathfrak d_E)=2,\\
 0,&v_2(\mathfrak d_E)=3.
 \end{cases}
\]
Then
\begin{equation}\label{eq:correction}
 \delta_E=\delta_{\rm gl}\left(1+\alpha_2(\mathfrak d_E)
        \prod_{\substack{\ell\mid \mathfrak d_E\\ \ell>2}}
         \frac{-\lambda_\ell(-1)}{\ell(\ell^2-2)}\right).
\end{equation}
\end{proposition}
\begin{proof}
\step{1}{Read the sign from the discriminant}
For the short equation $y^2=x^3+A_0x+B_0$, let $e_1,e_2,e_3$ be the
roots of the cubic. The three nonzero points of order two are
$(e_i,0)$. Put $V=\prod_{i<j}(e_i-e_j)$. Then
$V^2=-4A_0^3-27B_0^2=\Delta/16$ and the action on $V$ is the sign
of the permutation of the roots. Thus if a Galois element has
adelic image $g$, its action on $\sqrt\Delta$ is multiplication
by $\varepsilon(g_2)$. Since $\Delta/\mathfrak d_E$ is a rational square,
the same sign describes its action on $\sqrt{\mathfrak d_E}$.

\step{2}{Read the same sign from the determinant}
Let $\sigma_0$ be that Galois element. For each $n\ge2$ choose a
primitive $n$th root of unity $\upsilon_n$. The exponents in
$\sigma_0(\upsilon_n)=\upsilon_n^{t\bmod n}$ determine a compatible
unit $t\in\widehat\Z^\times$, the cyclotomic character of $\sigma_0$.
Indeed restriction to roots of order dividing $n$ reduces the
exponent accordingly. The Weil pairing on $E[n]$ takes a basis
to a primitive $n$th root, and a basis change raises this value
to the determinant power by bilinearity and alternation.
Galois equivariance of the pairing \cite{Sil} therefore gives
$t=\det g$ at every level.

To perform the following computation in $\C$ fix an embedding
$\overline{\Q}\hookrightarrow\C$. For each odd
$\ell\mid \mathfrak d_E$ put
$\mathfrak s_\ell=\sum_{a\in\F_\ell}\lambda_\ell(a)\upsilon_\ell^a$.
Multiplication of the summation index by $t_\ell\bmod\ell$
shows that $\sigma_0(\mathfrak s_\ell)=\lambda_\ell(t_\ell\bmod\ell)\mathfrak s_\ell$.
To compute its square, first use the change of variables $a=ub$
for $b\ne0$ to obtain
\[
 |\mathfrak s_\ell|^2
  =\sum_{u\in\F_\ell^\times}\lambda_\ell(u)
             \sum_{b\in\F_\ell^\times}\upsilon_\ell^{(u-1)b}
  =(\ell-1)-\sum_{u\ne0,1}\lambda_\ell(u)=\ell .
\]
The inner geometric sum is $\ell-1$ for $u=1$ and $-1$ otherwise.
The nonzero squares and nonsquares occur in equal numbers.
Complex conjugation sends $\mathfrak s_\ell$ to
$\lambda_\ell(-1)\mathfrak s_\ell$ by replacing $a$ by $-a$.
Since $\F_\ell^\times$ is cyclic of order $\ell-1$, its unique
element of order two is a square precisely when $4\mid\ell-1$.
Thus $\lambda_\ell(-1)=(-1)^{(\ell-1)/2}$, which gives
$(\mathfrak s_\ell)^2=\ell^*$.

For the dyadic factors one may take
$2\upsilon_4$ as a square root of $-4$ and
$2(\upsilon_8+\upsilon_8^{-1})$ as a square root of $8$.
The first changes sign for $t\equiv3\pmod4$. The second
changes sign for $t\equiv3,5\pmod8$ because
$\upsilon_8^4=-1$. Their product divided by $2$ is a square
root of $-8$. These actions are exactly the three nontrivial
characters defined above. Multiplying the square roots of all
the factors of $\mathfrak d_E$ now gives
$\sigma_0(\sqrt{\mathfrak d_E})=\chi_{\mathfrak d_E}(\det g)\sqrt{\mathfrak d_E}$.

\step{3}{Identify the kernel and condition Haar measure}
Steps~1 and~2 imply $\Gamma\subseteq\ker\Xi_E$ since the two
signs agree. The element whose $2$-component is
$\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$
and whose other components are identity matrices has determinant
one and exchanges two nonzero vectors modulo $2$. Thus $\Xi_E$
has image $\{1,-1\}$. Its kernel has index two, whence
$\Gamma=\ker\Xi_E$ for a Serre curve. This is the subgroup
constructed in the proof of \cite[Proposition~22, pp.~310--311]{Serre}.

Use $\Pr$ and $\E$ with a group subscript for its normalized Haar
probability and expectation. For each $\ell$ let $\mathcal B_\ell$
be the local event $\ell^2\nmid\tr g_\ell$, and let $\mathcal B$
be the event that all $\mathcal B_\ell$ hold. The two cosets
of $\Gamma$ have equal mass in $\mathcal G$. Conditional Haar
probability on $\Gamma$ is translation invariant there, and thus
equals $\Pr_\Gamma$. Since $2\one_\Gamma=1+\Xi_E$,
\[
 \delta_E=\Pr_\Gamma(\mathcal B)
 =2\Pr_{\mathcal G}(\mathcal B\cap\Gamma)
 =\E_{\mathcal G}\big((1+\Xi_E)\one_{\mathcal B}\big).
\]

\step{4}{Separate the local expectations}
For odd $\ell\mid \mathfrak d_E$ set
$\Xi_{E,\ell}(g_\ell)=\lambda_\ell(\det g_\ell\bmod\ell)$.
For other odd primes use the constant character one. At $2$ put
$\Xi_{E,2}(g_2)=\varepsilon(g_2)\chi^{(2)}_{\mathfrak d_{E,2}}(\det g_2)$.
These characters multiply to $\Xi_E$. Each odd factor with $\ell\mid \mathfrak d_E$
is nontrivial, since determinants can be arbitrary units.
The example in Step~3 proves nontriviality at $2$ as well.
Under the full product group the coordinates are independent,
and Lemma~\ref{lem:density} gives
$\Pr_{\mathcal G_\ell}(\mathcal B_\ell)=b_\ell$.
For a finite intersection containing all nontrivial coordinates,
the unsigned expectation is the product of these probabilities
and the signed expectation is the product of the corresponding
signed local expectations. Taking increasing sets of primes gives
the expectations for $\mathcal B$ by dominated convergence, since
the integrands have modulus at most one. Dividing by
$\Pr_{\mathcal G}(\mathcal B)=\delta_{\rm gl}$ cancels all factors
where $\Xi_{E,\ell}=1$ and gives
\begin{equation}\label{eq:sign}
 \frac{\delta_E}{\delta_{\rm gl}}=
 1+\prod_{\ell:\,\Xi_{E,\ell}\ne1}
       \frac{\E_{\mathcal G_\ell}(\Xi_{E,\ell}\one_{\mathcal B_\ell})}
            {\Pr_{\mathcal G_\ell}(\mathcal B_\ell)}.
\end{equation}
For each nontrivial local factor, translation by an element on which
its value is $-1$ negates the integral over the group. This integral
is therefore zero. Its integral over $\mathcal B_\ell$ is the
negative of its integral over the complement $\mathcal B_\ell^c$.

\step{5}{Evaluate the odd local integrals}
Fix an odd prime $\ell\mid \mathfrak d_E$ and $u\in\F_\ell^\times$.
A trace-zero matrix
$\left(\begin{smallmatrix}a&b\\c&-a\end{smallmatrix}\right)$
has determinant $u$ precisely when $bc=-a^2-u$. The number of
pairs $(b,c)$ is $\ell-1$ if the right-hand side is nonzero and
$2\ell-1$ otherwise. The latter case occurs for exactly
$1+\lambda_\ell(-u)$ choices of $a$. The total count is
\[
 \ell(\ell-1)+\ell(1+\lambda_\ell(-u))
     =\ell(\ell+\lambda_\ell(-u)).
\]
Multiply by $\lambda_\ell(u)$ and sum over $u\ne0$.
The constant part drops out, while each product
$\lambda_\ell(-u)\lambda_\ell(u)$ equals $\lambda_\ell(-1)$.
The signed sum is $\ell(\ell-1)\lambda_\ell(-1)$.
The sign depends only on reduction modulo $\ell$, and exactly
$1/\ell$ of the lifts of each trace-zero matrix retain trace
zero modulo $\ell^2$. Consequently
\[
 \E_{\mathcal G_\ell}(\Xi_{E,\ell}\one_{\mathcal B_\ell^c})
 =\frac{\ell(\ell-1)\lambda_\ell(-1)}
        {\ell\,|G_\ell|}
 =\frac{\lambda_\ell(-1)}{\ell(\ell^2-1)}.
\]
Negating and dividing by $b_\ell=(\ell^2-2)/(\ell^2-1)$
gives $-\lambda_\ell(-1)/(\ell(\ell^2-2))$.

\step{6}{Treat the unramified determinant character at two}
The six elements of $G_2$ act faithfully on the three nonzero
vectors, hence as the full symmetric group. The identity and the
three transpositions have trace zero. Indeed their squares are
the identity, so both eigenvalues in characteristic two are one.
The two elements of order three fix no nonzero vector, so their
characteristic polynomial is the only irreducible monic quadratic
over $\F_2$, namely $T^2+T+1$. Each trace-zero matrix modulo $2$
has mass $1/6$, and half of its lifts have trace zero modulo $4$.
For $\mathfrak d_{E,2}=1$ only the sign remains. The signed integral over
$\mathcal B_2^c$ is $(1-3)/12=-1/6$. Negating and dividing by
$b_2=2/3$ gives $1/4$.

\step{7}{Treat the determinant character of conductor four}
Now $\mathfrak d_{E,2}=-4$. For each trace-zero matrix modulo $2$ choose
an integral representative $g_0$, taking $I$ for the identity.
The lifts are $g_0+2H$ with $H$ any two-by-two matrix over
$\F_2$. Denoting the classical adjugate by $\operatorname{adj}$,
expansion of the determinant gives
\[
 \det(g_0+2H)\equiv
 \det g_0+2\tr(\operatorname{adj}(g_0)H)\pmod4 ,
\]
since the remaining term $4\det H$ vanishes modulo $4$.
The trace constraint fixes $\tr H$ modulo $2$.
For a transposition, $\operatorname{adj}(g_0)$ is nonscalar
modulo $2$ because it reduces to the inverse of the transposition.
The linear forms $\tr H$ and $\tr(\operatorname{adj}(g_0)H)$
are therefore independent. Indeed the pairing $(A,H)\mapsto\tr(AH)$
is nondegenerate, as testing on individual matrix units reads
every entry of $A$. Each value of the second form occurs equally
often on the fixed trace fibre. This gives equal numbers of
determinants $1$ and $3$ modulo $4$, so the signs cancel.
For $g_0=I$ the trace condition gives $\tr H=1\bmod2$ and
$\det(g_0+2H)=3\bmod4$. The permutation has sign one and
$\chi^{(2)}_{-4}(3)=-1$. The integral over $\mathcal B_2^c$ is then
$-1/12$, giving $(1/12)/(2/3)=1/8$.

\step{8}{Treat both determinant characters of conductor eight}
For $\mathfrak d_{E,2}=8$ or $-8$ one has $\chi^{(2)}_{\mathfrak d_{E,2}}(5)=-1$.
Left multiplication by $\operatorname{diag}(5,1)$ preserves
Haar measure and the reduction modulo $4$. It thus preserves
$\mathcal B_2^c$ and the permutation sign, but reverses the
determinant character. The signed integral equals its negative,
hence vanishes. The three dyadic values are exactly
$\alpha_2(\mathfrak d_E)$. Substitution in \eqref{eq:sign} completes
the proof of \eqref{eq:correction}.
\end{proof}

\begin{example}[The curve of conductor $37$]\label{ex:37}
Consider $E:y^2+y=x^3-x$. Completing the square gives
$(y+1/2)^2=x^3-x+1/4$. Thus
$\Delta=-16(4(-1)^3+27/16)=37$. Its adelic image has index two
\cite[\S5.5.6 and the remark following Proposition~22]{Serre},
as also recorded in \cite{LMFDB}. Since $37$ is squarefree and
$37\equiv1\pmod4$, its fundamental discriminant is $\mathfrak d_E=37$.
Hence $\alpha_2(\mathfrak d_E)=1/4$ and $\lambda_{37}(-1)=1$.
The single odd factor in \eqref{eq:correction} gives
\[
 \delta_E=\left(1-\frac{1}{4\cdot37(37^2-2)}\right)\delta_{\rm gl}
         =\frac{202315}{202316}\,\delta_{\rm gl}.
\]
Only the coordinates at $2$ and $37$ appear in $\Xi_E$.
Both characters attain both signs. Any prescribed component at
either prime can therefore be matched at the other to give
$\Xi_E=1$. Every local projection is full, and the correction
reflects the relation between the two projections.
\end{example}

\section{Auxiliary sieve bounds for individual cofactors}\label{app:cofactorcomparisons}
Two estimates complement Proposition~\ref{prop:log}. The first derives
a uniform bound directly from a general large sieve. The second
saves a factor $(\log\mathcal H_x)^{1/3}$ by controlling exceptional
zeros for products of auxiliary primes. The proof of
Lemma~\ref{lem:comun6} later uses the descent argument for those zeros.

\subsection{A first bound by the large sieve}\label{sec:large}\label{prop:large}
The thin-set estimate of Zywina \cite[Theorem~1.6]{LS} allows its
constant to depend on the thin set. Here the class may vary with
$x$. We apply his general large sieve to a quotient with local
proportions independent of that class.

For every $\epsilon>0$ one has, unconditionally,
\begin{equation}\label{eq:large}
 \sup_{c\in\Z\setminus\{0\}}N_c(x)
       \ll_{E,\epsilon}\pi(x)(\log x)^{-1/18+\epsilon}.
\end{equation}
For $0<a<1/36$ put $Z^{\rm tail}_a(x)=x^{1/4}/(\log x)^a$. Then
\begin{equation}\label{eq:largetail}
 T_E(x,Z^{\rm tail}_a(x))\ll_{E,\epsilon}
    \pi(x)(\log x)^{2a-1/18+\epsilon}=o(\pi(x))
 \qquad(0<\epsilon<1/18-2a).
\end{equation}
In both criteria of Theorem~\ref{thm:D} one may therefore restrict
the prime in \eqref{eq:escape} to $y<\ell\le Z^{\rm tail}_a(x)$.
\begin{proof}[Derivation of the large-sieve estimates]
\step{1}{Choose the representations and allowed classes}
For $q\notin S$ use $\widetilde G_q=G_q/Z_q^{(2)}$.
Since $|Z_q^{(2)}|=(q-1)/2$ we have
$|\widetilde G_q|=2q(q^2-1)\le q^{3+\eta}$ for each fixed
$\eta>0$ and all sufficiently large $q$. By \eqref{eq:indep}
the quotient representations are independent. Each is
unramified away from $S\cup\{q\}$. If $q\nmid c$,
set $\epsilon_q=\lambda_q(c)$, and otherwise set $\epsilon_q=1$.
Allow the classes $C_q$ of matrices with
$\lambda_q(\tr g)\in\{0,\epsilon_q\}$. This condition is invariant
under conjugation and multiplication by a square scalar. Whenever
$a_p=cd^2$ and $p\ne q$, it holds by \eqref{eq:frob}, including
the case $q\mid c$. A nonsquare scalar exchanges the two signs
of the nonzero trace. Thus the exact allowed proportion is
\[
 u_q=\frac{|C_q|}{|\widetilde G_q|}=\frac{1+\nu(q)}2,\qquad
 \nu(q)=\frac{q}{q^2-1}.
\]
In particular it is positive and independent of $c$.

\step{2}{Apply the unconditional large sieve}
Use \cite[Theorem~3.3(i) and Remark~3.4(ii)]{LS} over $\Q$,
indexed by the prime ideals $(q)$ for $q\notin S$, with group
growth exponent $3+\eta$ and logarithmic error parameter one.
For a sufficiently small $c_0>0$ depending on $E,\eta$,
take the sieve level
\[
 L=c_0\left(\frac{\log x}{(\log\log x)^2}\right)^{1/(6(3+\eta))}.
\]
Use every finite subset of these primes with product at most $L$,
including the empty set. Equivalently, writing $\mathscr D(L)$
for the squarefree integers $n\le L$ coprime to $B_S$, put
\[
 w_q^\circ=\frac{1-u_q}{u_q}=\frac{1-\nu(q)}{1+\nu(q)},\qquad
 w^\circ(n)=\prod_{q\mid n}w_q^\circ,\qquad
 \mathcal H(L)=\sum_{n\in\mathscr D(L)}w^\circ(n).
\]
The theorem bounds the number of primes satisfying every allowed
condition for $q\le L$, exempting $p\in S\cup\{q\}$ at coordinate
$q$, by $(\Li(x)+O_{E,\eta}(x/\log^2 x))/\mathcal H(L)$.
The uniformity in $C_q$ follows from the cited remark.
This bounds $N_c(x)$ for every $c$ by the same expression.

\step{3}{Use all squarefree products}
The number of elements of $\mathscr D(L)$ is $\gg_E L$.
Indeed, expand $\mu^2(n)=\sum_{k^2\mid n}\mu(k)$ and count integers
up to $L/k^2$ coprime to $B_S$ by complete residue blocks.
This gives
\[
 |\mathscr D(L)|=
 \frac{\varphi(B_S)}{B_S} L
   \prod_{q\notin S}(1-q^{-2})+O_E(\sqrt L).
\]
There are at most $\sqrt L$ block errors, and completing the main
sum costs $O(L\sum_{k>\sqrt L}k^{-2})=O(\sqrt L)$.
Next put $v_q^\circ=1/w_q^\circ-1=2\nu(q)/(1-\nu(q))\ll1/q$.
Expanding each product of $1+v_q^\circ$ and bounding the number of
multiples of each squarefree divisor $b$ by $L/b$ yields
\[
 \sum_{n\in\mathscr D(L)}\frac1{w^\circ(n)}
 \le L\prod_{q\notin S}(1+v_q^\circ/q)\ll L.
\]
Cauchy--Schwarz gives
$|\mathscr D(L)|^2\le\mathcal H(L)\sum_{n\in\mathscr D(L)}1/w^\circ(n)$,
hence $\mathcal H(L)\gg_E L$. For a given $\epsilon>0$ choose
$\eta$ so small that $1/(6(3+\eta))>1/18-\epsilon/2$.
The power of $\log\log x$ costs at most $(\log x)^{\epsilon/2}$
for large $x$. This proves \eqref{eq:large}.

\step{4}{Convert the cofactor bound into a tail bound}
If $d>Z^{\rm tail}_a(x)$ and $d^2\mid a_p\ne0$, the cofactor
$c=a_p/d^2$ satisfies $1\le|c|<2(\log x)^{2a}$ by Hasse.
For each fixed pair $(p,c)$ there is at most one positive $d$.
Summing \eqref{eq:large} over these cofactors proves
\eqref{eq:largetail}. A prime omitted by the proposed restriction
on $\ell$ contributes at least once to this tail, with or without
the additional small-prime condition. Dividing by $\pi(x)$ proves
the restriction on $\ell$.
\end{proof}

\subsection{A further saving from products of auxiliary primes}
We sharpen the uniform cofactor bound of Proposition~\ref{prop:log} by using products indexed by a
small squarefree integer times a larger prime. The difficulty is
that an exceptional zero in a product of three or more fields
can have the wrong sign after centering. We count the products
that cause this problem by measuring the number of fixed lines
at a second, smaller prime cutoff.

\begin{proposition}[Two prime-counting scales]\label{prop:tailgain}
Unconditionally, as $x\to\infty$,
\begin{equation}\label{eq:tailgain}
 \sup_{c\in\Z\setminus\{0\}} N_c(x)
 \ll_E\frac{\pi(x)\mathcal H_x^2}
 {\sqrt{\mathcal L_x}(\log\mathcal H_x)^{1/3}}.
\end{equation}
Consequently, uniformly for $Z\ge1$,
\begin{equation}\label{eq:tailmult}
 T_E(x,Z)\ll_E
 \frac{\pi(x)\sqrt x}{Z^2}
 \frac{\mathcal H_x^2}{\sqrt{\mathcal L_x}(\log\mathcal H_x)^{1/3}} .
\end{equation}
\end{proposition}
\begin{proof}
\step{1}{Balance the four sign classes}
In this proof write $L=\mathcal L_x$, $H=\mathcal H_x$ and
$Y=\xi\sqrt L/H$, with $\xi\in(0,1)$ a sufficiently small
constant depending only on $E$. All auxiliary primes $v$ are
outside $S$ and exceed a sufficiently large absolute constant
$v_0$. For given $c\ne0$, use a single integer $u$ satisfying
the congruences of Step~1 in the proof of
Proposition~\ref{prop:log} at \emph{all} such $v\le Y$.
We first modify $h_{v,u}$ of \eqref{eq:test}.

For each $(\epsilon_1,\epsilon_2)\in\{1,-1\}^2$ consider the
pairs $(s,t)$ in the support of $h_{v,u}$ with
$(\lambda_v(s),\lambda_v(t))=(\epsilon_1,\epsilon_2)$.
Their number is
\[
 \frac{(v-1)^2}{4}\left(b_v^*+O(1/v)\right)
             =\frac{(v-1)^2}{8}+O(v).
\]
Indeed multiply $h_{v,u}$ by
$(1+\epsilon_1\lambda_v(s))(1+\epsilon_2\lambda_v(t))/4$
and use the three coefficients in Lemma~\ref{lem:logmoment},
Step~1. The action by common square scalars is free with orbits
of size $(v-1)/2$. In an equal-sign cell the interchange of
coordinates pairs distinct orbits. An orbit fixed by interchange
would satisfy $t=zs$ and $s=zt$ for a square $z$, forcing
$t=\pm s$, excluded by the support. The two unequal-sign cells
are exchanged by interchange.

Let $k_v$ be the largest multiple of $v-1$ not exceeding the
smallest cell count. Retain exactly $k_v$ pairs in each cell,
taking pairs of orbits in each equal-sign cell, and taking
orbits in the first unequal-sign cell and their interchanges in
the second. To make the choice definite one may use increasing
least representatives in lexicographic order in each selection.
The resulting indicator $h_v^\flat$ is symmetric and invariant
under common square scalars. Each nontrivial real character has
coefficient zero, by equality of the four counts. The mean is
\[
 b_v^\flat=\frac{4k_v}{(v-1)^2}
           =\frac12+O(1/v),\qquad
 1/4\le b_v^\flat\le b_v^*<1/2
\]
after increasing $v_0$. These counts are independent of the
unit $u$, since multiplying both entries by a nonsquare permutes
the cells and exchanges the two choices of $\lambda_v(u)$.

\step{2}{Form the centered functions}
Sum $h_v^\flat$ over the stable lines as in
Lemma~\ref{lem:fourier} to obtain $B_v^\flat$ on $G_v$.
Its only values are $0,2$ and its mean is $b_v^\flat$ by
Steps~4 and~5 of that lemma. Set
\[
 t_v=\frac{b_v^\flat}{2-b_v^\flat}=\frac13+O(1/v),\qquad
 f_v^\flat=\frac{b_v^\flat-B_v^\flat}{2-b_v^\flat}.
\]
Thus $1/7\le t_v<1/3$, and $f_v^\flat$ takes values $t_v,-1$
with mean zero and mean square $t_v$. Indeed
\[
 (f_v^\flat)^2=t_v^2+\tfrac12(1-t_v^2)B_v^\flat
\]
and $b_v^\flat=2t_v/(1+t_v)$. For a target trace $a_p=cd^2$
and $p>Y$, the original test vanishes on every stable line,
by the choice of $u$. Hence $f_v^\flat(g_{v,p})=t_v$.

\step{3}{Choose the products and count their total weight}
Write $t_n=\prod_{v\mid n}t_v$ for squarefree integers supported
on the auxiliary primes, with $t_1=1$. Use
$D^\sharp(n)=\prod_{v\mid n}(1+1/v)$ as in the introduction.
Let $\mathscr D$ consist of the squarefree integers $d$ supported
on auxiliary primes with
\[
 H^{1/8}\le d\le H^{1/4},\qquad D^\sharp(d)\le2.
\]
Let $\mathscr I$ consist of the products $n=dq$ with
$d\in\mathscr D$ and $Y/(2d)<q\le Y/d$ a prime.
For large $x$ such $q$ automatically qualifies as auxiliary
and is the unique prime of $n$ exceeding $H^{1/4}$.
Put $\mathfrak W=\sum_{n\in\mathscr I}t_n$.
The prime number theorem and $t_q\ge1/7$ give
\[
 \mathfrak W\gg\frac{Y}{\log Y}\sum_{d\in\mathscr D}\frac{t_d}d .
\]
Uniformity follows from $Y/d\ge Y/H^{1/4}\to\infty$.

To bound the last sum from below, let $z_0=H^{1/64}$ and first
use all squarefree products $a$ of auxiliary primes at most
$z_0$, with no size restriction on $a$. Then
\[
 \sum_a\frac{t_a}a
 =\prod_{v\le z_0,\ v\ {\rm auxiliary}}\left(1+\frac{t_v}v\right)
 \asymp_E(\log H)^{1/3}.
\]
Taking logarithms uses $t_v=1/3+O(1/v)$ and
$\sum_{v\le z}1/v=\log\log z+O(1)$ over primes. This and
$\sum_{v\le z}(\log v)/v=\log z+O(1)$ follow by partial summation
from the prime number theorem with error $O(z/\log^4 z)$.
Normalize the weights $t_a/a$ to a probability. The probability
that $v\mid a$ is $t_v/(v+t_v)$. Consequently
\[
 \E(\log a)\le\tfrac13\log z_0+O(1),\qquad
 \E\left(\sum_{v\mid a}1/v\right)\le\sum_{j>v_0}j^{-2}.
\]
The fraction with $a>H^{1/16}$ is at most $1/12+o(1)$ by
Markov's inequality. Taking $v_0$ large makes the fraction
with $\sum_{v\mid a}1/v>(\log 2)/2$ at most $1/4$.
At least half the weight therefore satisfies both restrictions.
Append one prime $r\in(H^{1/8},H^{3/16}]$ to each such $a$.
Then $d=ar$ is in the required size interval and
$D^\sharp(d)\le\exp((\log2)/2+1/r)\le2$.
All products are distinct because $r$ is the unique factor
larger than $z_0$. By partial summation over this interval,
$\sum_r1/r=\log(3/2)+o(1)$, and $t_r\ge1/7$. We conclude
\begin{equation}\label{eq:tailweight}
 \mathfrak W\gg_E \frac{Y}{\log Y}(\log H)^{1/3}.
\end{equation}

\step{4}{Apply the explicit formula to an arbitrary subset}
For $n=dq,n'=er$ in $\mathscr I$ let $Q$ be any subset of the
prime divisors of $nn'$, and $M=\prod_{v\in Q}v$.
Use the fields $J_Q/K_Q$ defined before
Lemma~\ref{lem:logregion}. By \eqref{eq:indep} and the product action,
\[
 M\le Y^2,\qquad
 n_{K_Q}=\prod_{v\in Q}(v+1)
      \le nn'D^\sharp(n)D^\sharp(n')\le16Y^2 .
\]
Indeed $D^\sharp(d),D^\sharp(e)\le2$ and each appended prime
contributes at most two. The proof of Lemma~\ref{lem:logregion}
applies with $16Y^2$ in place of $9Y^2$ throughout, by reducing
$\xi$. In particular, for $T_0=L^4$ the logarithmic conductor
including height is bounded by $C_E Y^2H$ for a fixed $C_E$.
The rectangle with $1-30H/L<\Re s<1$, $|\Im s|\le T_0$ has
at most one zero of $\zeta_{J_Q}$, necessarily simple, real
and belonging to a real character.

Write $\alpha_Q$ for the zero of $\zeta_{K_Q}$ in this rectangle
if it exists. Since $\zeta_{K_Q}$ is the trivial factor in
$\zeta_{J_Q}$, this definition is unambiguous. Set
$\mathscr E_Q(X)=X^{\alpha_Q}\widehat w(\alpha_Q)$ in that
case and zero otherwise. For $Q=\varnothing$ it is zero.
For $\sqrt x\le X\le x$ we have
\begin{equation}\label{eq:tailmoment}
 \sum_{\substack{p\in\primes\\p>Y}} w_X(p)
             \prod_{v\in Q} B_v^\flat(g_{v,p})
 =\left(\prod_{v\in Q}b_v^\flat\right)
     \big(XI_w-\mathscr E_Q(X)\big)+O_E(XL^{-4}).
\end{equation}
In fact the expansion in Step~2 of Lemma~\ref{lem:logmoment}
is unchanged for a tuple of lines. The product Fourier norm
is at most $\prod_{v\in Q}(v-1)\le Y^2$ by Parseval and
Cauchy--Schwarz on each torus. Descent to the quotient by
diagonal squares preserves this norm. Every nontrivial real
character has a nontrivial real component, so its coefficient
vanishes by Step~1. The summed explicit-formula error is
$O_E(Y^2 XL^{-6})$. Removing powers and the primes dividing
the level costs $O_E(Y^4(\sqrt X+\log(2M))\log(2X))$ by
\eqref{eq:discard}, also $O_E(XL^{-4})$. All primes of nonzero
weight exceed $Y$ because $X\ge\sqrt x$. These estimates give
\eqref{eq:tailmoment} with a constant independent of $Q$.
In particular $\mathscr E_Q(X)\ge0$.

\step{5}{Bound how close the line-field zero can be}
Call auxiliary primes up to $H^{1/4}$ small, and call the
primes appended in Step~3 large. Each large prime is at most
$Y/H^{1/8}$. For any set $A$ of auxiliary primes write $K_A$
for the field of a tuple of lines. If $v\in A$, form also
$K_A^{(v,2)}$ and $K_A^{(v,{\rm nr})}$ by replacing the line
at $v$ by an ordered pair of distinct lines or by a nonrational
line as in Lemma~\ref{lem:logsingle}, respectively. They have
degrees $v n_{K_A}$ and $v(v-1)n_{K_A}/(v+1)$.
Multiplication of the fixed-point identity of that lemma by
the fixed-point counts in the other coordinates gives
\[
 \zeta_{K_A^{(v,2)}}\,\zeta_{K_{A\setminus\{v\}}}^{\,2}
  =\zeta_{K_A^{(v,{\rm nr})}}\,\zeta_{K_A}^{\,2}
\]
up to factors nonvanishing and holomorphic for $\Re s>0$.
Indeed products of the sets are transitive by \eqref{eq:indep}.
The identity holds for every power of Frobenius, so the cycle
argument applies verbatim after removing the finitely many
ramified factors. Thus a real zero of $\zeta_{K_A}$ in $(0,1)$
forces either a real zero of $\zeta_{K_{A\setminus\{v\}}}$
at the same point or a zero of order at least two of
$\zeta_{K_A^{(v,2)}}$ there.

Apply this implication successively, removing the small primes
first. For any field of degree $N$ arising this way at a level
at most $Y^2$ we have
\[
 \log(\Delta_K N^N3^N)\ll_E NH
\]
by Lemma~\ref{lem:rd} and $N\le16Y^3$.
By \cite[Theorem~3.1]{TZ19} a real zero with
$0<1-\alpha<c_{E,*}/(NH)$ must be simple for some fixed
$c_{E,*}>0$. We use this statement with the trivial extension.

If $Q$ contains at most one large prime, its small part
divides $de\le H^{1/2}$ and has $D^\sharp$ at most four.
While removing small primes the ordered-pair degrees are
$O(YH^{3/4})$. At the last large prime the degree is at most
$2Y^2/H^{1/4}$. Thus all these degrees are
$O(Y^2/H^{1/4})$. Since $\zeta_\Q$ has no real zero in
$(0,1)$, the preceding implication excludes all zeros with
\[
 0< (1-\alpha)L \le H^{9/8}.
\]
Indeed $L/(NH)\gg_E H^{5/4}$, which is larger than this cutoff
for sufficiently large $x$. This conclusion also holds for any
set consisting of small primes dividing $de$ and one large
prime, even if that combination is not used in
\eqref{eq:tailmoment}.

If $Q$ contains two large primes and a small prime, remove
small primes until none are left. A possible real zero could in
principle come from the final field of the two large primes.
For the moment retain this possibility. At every earlier step
the ordered-pair degree is at most $16Y^2 H^{1/4}$. Hence for
some $\eta_{E,*}>0$, whenever $0<(1-\alpha_Q)L\le\eta_{E,*} H^{3/4}$,
the same zero must persist in the field of the two large primes.

\step{6}{An auxiliary prime average with a relative error}
Fix $\kappa_0=10^{-4}$ and put $t=x^{\kappa_0/H}$.
For functions on rational primes write
\[
 \mathcal A_t(F)=\frac{1}{\Li(t)}
          \sum_{\substack{p\in\primes\\Y<p\le t}}F(p).
\]
On this range write $F_v(p)=\fix_{\lineset_v}(g_{v,p})$ and
$F_A=\prod_{v\in A}F_v$, with $F_\varnothing=1$.
For a transitive action on tuples of lines at distinct auxiliary
primes at most $Y$, or on ordered pairs of distinct lines at one
such prime, let $K$ be the field fixed by a point stabilizer and
$F_K$ the fixed-point count. Assume the level is at most $Y^2$
and $N=[K:\Q]\le16Y^2$.
Set $\Lambda_K=\log(\Delta_K N^N)$. For $N>1$ let
$\beta_K$ be the exceptional real zero of $\zeta_K$ in
$(1-1/(8\Lambda_K),1)$, if one exists.
This is the convention preceding \cite[Theorem~1.4]{TZ19}
for the trivial extension $K/K$. To verify uniqueness in
this interval, take $s=1+1/(4\Lambda_K)$ in the real-part
identity of \sref{app:zeros}, Step~2, for the trivial character.
Summing over the nontrivial zeros of $\zeta_K$ with multiplicity,
\[
 \sum_{\rho}\Re\frac1{s-\rho}
 \le \frac1s+\frac1{s-1}+\frac12\log\Delta_K
 < 1+\tfrac92\Lambda_K .
\]
Indeed $(\zeta_K'/\zeta_K)(s)\le0$, and the logarithmic derivatives
of the real gamma factors are negative here. For an argument
$0<u\le2$ of the Euler gamma function $\Gamma_{\rm Eu}$, log-convexity bounds
its logarithmic derivative by
$\log\Gamma_{\rm Eu}(u+1)-\log\Gamma_{\rm Eu}(u)=\log u<\log\pi$.
All zero terms have positive real part. Two real zeros in the
interval would contribute more than $16\Lambda_K/3$, impossible
since $\Lambda_K\ge2\log2$. Define
\[
 D_K(t)=1-\frac{\Li(t^{\beta_K})}{\Li(t)}
\]
when this zero exists, and set $D_K(t)=1$ otherwise,
including for $K=\Q$. We claim
\begin{equation}\label{eq:tailaux}
 \mathcal A_t(F_K)=D_K(t)(1+\varepsilon_K)+O_E(H^{-12}),
 \qquad |\varepsilon_K|\le1/2.
\end{equation}
Moreover, for $N\le 100Y^2/H^{1/4}$, the factor
$\varepsilon_K$ is $O_E(H^{-12})$.

Indeed the case $N=1$ follows from the prime number theorem
with its classical error. Otherwise
$\Lambda_K\ll_E NH$ and $NH\le16\xi^2 L/H$.
Apply \cite[Theorem~1.4]{TZ19} to $K/K$. Shrinking $\xi$
ensures its size condition $\log t\ge c_2\Lambda_K$ and makes
the relative error
\[
 \ll\exp(-c_3\log t/\Lambda_K)
       +\exp(-\sqrt{c_3\log t/N})
\]
at most $1/2$. This works because the first exponent in
absolute value is $\gg_E\kappa_0/\xi^2$ and the second
is $\gg\sqrt{\kappa_0 H}/\xi$. For the smaller degrees
$\log t/\Lambda_K\gg_E H^{1/4}$, proving the stronger assertion.
The count in that theorem is of prime ideals. Remove at most
$N\pi(\sqrt t)$ prime ideals of residue degree greater than
one, and at most $N(\pi(Y)+|S|)$ ideals over the remaining
excluded rational primes. These errors divided by $\Li(t)$
are $O_E(H^{-12})$, as $N,Y$ grow at most polynomially in $L$.
At the retained primes, the number of degree-one ideals
equals the fixed-point count by Lemma~\ref{lem:ind}.
This proves \eqref{eq:tailaux}.

When $\beta_K$ exists, $\beta_K>1/2$ since $\Lambda_K\ge\log2$.
By integrating $1/\log v$ from $t^{\beta_K}$ to $t$, using
$t/\log t\le \Li(t)\le2t/\log t$ for large $t$, we get
\begin{equation}\label{eq:tailnum}
 \tfrac12(1-e^{-b})\le D_K(t)\le 2(1-e^{-b}),\qquad
 b=(1-\beta_K)\log t .
\end{equation}
The lower bound on $\Li(t)$ here follows by integration by
parts. We choose $\xi$ small enough also that
$30H/L<1/(8\Lambda_K)$ for every nontrivial field in this
step. Thus every zero $\alpha_Q$ in Step~4 equals the zero
$\beta_{K_Q}$ of this step.

\step{7}{Propagate a very close zero in both directions}
Fix $n=dq,n'=er$ with $q\ne r$. For each subset $P$ of
the primes dividing $de$, write $A=P\cup\{q,r\}$. Suppose
one such field has a zero $\alpha_A$ with
$(1-\alpha_A)L\le H^{1/3}$. Step~5 transfers it to
$K_{\{q,r\}}$ for large $x$. We show that exactly this zero
occurs for \emph{every} $P$.

Suppose the zero has already been found at $K_A$, and let
$v\mid de$ be a prime not in $P$. Set $A'=A\cup\{v\}$.
By \eqref{eq:tailaux} and the upper bound in \eqref{eq:tailnum},
\[
 \mathcal A_t(F_A)\ll_E H^{-2/3},\qquad
 \mathcal A_t(F_{A'})\le(v+1)\mathcal A_t(F_A)
                                  \ll_E H^{-5/12}.
\]
For the first inequality we used
$(1-\alpha_A)\log t\le\kappa_0 H^{-2/3}$.
For the second, $v\le H^{1/4}$ and $0\le F_v\le v+1$.
Crucially, the error factor in \eqref{eq:tailaux} multiplies
$D_K(t)$ even when this term tends to zero.
Applying that formula to $K_{A'}$ gives
$D_{K_{A'}}(t)\ll_E H^{-5/12}$. Hence $\beta_{K_{A'}}$
exists. By the lower bound in \eqref{eq:tailnum},
$1-\exp(-(1-\beta_{K_{A'}})\log t)\ll_E H^{-5/12}$.
The inequality $-\log(1-z)\le2z$ for $0\le z\le1/2$ now yields
\[
 (1-\beta_{K_{A'}})L\ll_E H^{7/12}<\eta_{E,*} H^{3/4}
\]
for sufficiently large $x$. In particular this is a zero in
the rectangle of Step~4. Step~5 sends it back to the field
of the two large primes. Uniqueness in that field forces
$\beta_{K_{A'}}=\alpha_A$. Starting with $P=\varnothing$
and adjoining primes one at a time proves the claim.

\step{8}{Count the sets with an exceptional zero}
Fix the two small integers $d,e$ in $\mathscr D$, a prime
$r\in(Y/(2e),Y/e]$ and a subset $P$ of the prime divisors
of $de$. Let $\mathscr Q$ consist of the primes
$q\in(Y/(2d),Y/d]$, $q\ne r$, such that
$\alpha_{P\cup\{q,r\}}$ exists in Step~4. We prove
\begin{equation}\label{eq:tailsparse}
 |\mathscr Q|\ll_E H .
\end{equation}
The set may be empty. For $q\in\mathscr Q$ the exponent $b$
in \eqref{eq:tailnum} is at most $30\kappa_0$. Since
$1-e^{-b}\le b$, \eqref{eq:tailaux} gives
\[
 \mathcal A_t(F_q F_r F_P)
       \le 90\kappa_0+O_E(H^{-12})\le 1/10
\]
for large $x$. In contrast
$\mathcal A_t(F_r F_P)=1+O_E(H^{-12})$.
For this assertion the degree is $O(YH^{1/2})$, in the
smaller range of Step~6. Step~5 excludes any real zero
with $(1-\alpha)L\le H^{9/8}$. Any remaining exceptional
term satisfies $\Li(t^\alpha)/\Li(t)\ll
\exp(-\kappa_0 H^{1/8})$ because $\alpha>1/2$.

For each large $v$ in use, \eqref{eq:tailaux} and Step~5
likewise give $\mathcal A_t(F_v)=1+O_E(H^{-12})$.
The pointwise count $F_v(F_v-1)$ is the count for ordered
pairs, of degree $v(v+1)\le 2Y^2/H^{1/4}$. We only need
the upper bound $\mathcal A_t(F_v(F_v-1))\le1+O_E(H^{-12})$,
which follows from $D_K(t)\le1$. The same upper bound
holds for $\mathcal A_t(F_v F_{v'})$ when $v\ne v'$ are large,
using the product of line actions.

Set $G=F_P\min(F_r,2)$. The only value of $F_r$ exceeding
two is $r+1$, obtained for a scalar matrix. Hence
\[
 0\le F_r-\min(F_r,2)\le F_r(F_r-1)/r.
\]
Since $F_P\le deD^\sharp(d)D^\sharp(e)\le4H^{1/2}$ and
$r\ge Y/(2H^{1/4})$, the loss in the average on truncating
is $O_E(H^{1/2}/r)=o(1)$. It follows that
$\mathcal A_t(G)\ge 9/10$, $\mathcal A_t(G^2)\ll_E H$ and
$\mathcal A_t(GF_q)\le 1/10$ for every $q\in\mathscr Q$.

Write $J=|\mathscr Q|$ and $R=\sum_{q\in\mathscr Q}(1-F_q)$.
Then $\mathcal A_t(GR)\ge4J/5$. On expanding $R^2$ the
diagonal terms are bounded, and the off-diagonal terms are
at most $O_E(H^{-12})$ by the moment estimates above and
$\mathcal A_t(1)=1+O_E(H^{-12})$. Cauchy--Schwarz for the
positive measure in $\mathcal A_t$ yields
\[
 (4J/5)^2\le \mathcal A_t(G^2)\mathcal A_t(R^2)
                  \ll_E H(J+J^2 H^{-12}).
\]
Absorb the last term into the left side for large $H$,
and divide by $J$ if it is positive. This proves
\eqref{eq:tailsparse}.

\step{9}{Expand the second moment, including all overlaps}
For $p\in\primes$, $p>Y$, define
\[
 \mathscr F(p)=\sum_{n\in\mathscr I}
                 \prod_{v\mid n} f_v^\flat(g_{v,p}).
\]
For a fixed ordered pair $(n,n')$, multiply out the product
of the two summands. A prime occurring once contributes
$t_v-B_v^\flat/(2-b_v^\flat)$ and a prime occurring twice
contributes $t_v^2+(1-t_v^2)B_v^\flat/2$ by Step~2.
In each expression the two coefficients, of $1$ and
$B_v^\flat$, have sum of absolute values at most two. Let $C_Q$
be the coefficient of $\prod_{v\in Q}B_v^\flat$ in the expansion.
Then
\[
 \sum_Q |C_Q|\le 2^{\omega(nn')}\le4de\le4H^{1/2}.
\]
Indeed the small factors contribute at most $2^{\omega(de)}
\le de$ and there are at most two large factors. In
\eqref{eq:tailmoment}, the main term divided by $XI_w$ after
summing over $Q$ is exactly the product of the local means.
A single occurrence has mean zero and a double occurrence
has mean $t_v$. The result is $\one_{n=n'}t_n$. This includes
the case $q=r$ with $d\ne e$, where at least one small factor
occurs only once.

It remains to bound from above
\[
 -\sum_Q C_Q\left(\prod_{v\in Q}b_v^\flat\right)
                    \mathscr E_Q(X).
\]
Sets containing at most one large prime have no exceptional
term by Step~5. This covers every set if $q=r$.
Suppose $q\ne r$ and that one set containing both has a
zero with $(1-\alpha_Q)L\le H^{1/3}$. By Step~7 all sets
containing both have identical $\mathscr E_Q(X)$.
The sum of their coefficients weighted by
$\prod_{v\in Q}b_v^\flat$ equals
\[
 (-t_q)(-t_r)\,\one_{d=e}\,t_d\ge0.
\]
Indeed both large factors must contribute their $B_v^\flat$
term, giving $-b_v^\flat/(2-b_v^\flat)=-t_v$ after weighting.
The sum over the other factors is their product of means,
zero unless $d=e$. The initial minus sign and
$\mathscr E_Q(X)\ge0$ thus make the entire correction
nonpositive.

\step{10}{Sum the remaining exceptions}
For all other pairs and every contributing set,
$(1-\alpha_Q)L>H^{1/3}$. Since $\log X\ge L/2$, we have
$\mathscr E_Q(X)\ll_w X\exp(-H^{1/3}/2)$.
For a fixed $n'=er$ there are at most $H^{1/4}$ choices of
$d$, at most $de\le H^{1/2}$ choices of $P$, and at most
$O_E(H)$ choices of $q$ for each $d,P$ by \eqref{eq:tailsparse}.
Thus at most $O_E(YH^{7/4})$ ordered pairs can contribute,
using $|\mathscr I|\le Y$. The coefficient bound in Step~9
makes the total of these corrections
\[
 \ll_E XYH^{9/4}\exp(-H^{1/3}/2)=o_E(X\mathfrak W)
\]
by \eqref{eq:tailweight} and $\log Y\le H$.
The errors in \eqref{eq:tailmoment}, summed over all pairs
and all subsets with their coefficients, cost
$O_E(X L^{-4}Y^2 H^{1/2})=o(X)$.
Adding the diagonal main terms gives
\[
 \sum_{\substack{p\in\primes\\p>Y}} w_X(p)\mathscr F(p)^2
                   \le XI_w\mathfrak W+o_E(X\mathfrak W).
\]
All bounds are uniform in the residue choices for $u$.

\step{11}{Return to the target traces}
On every target prime above $\sqrt x$, the value of
$\mathscr F$ is exactly $\mathfrak W$ by Step~2.
On $(X/2,X]$ above $\sqrt x$, $w_X(p)\ge(\log x)/2$.
Nonnegativity in Step~10 therefore bounds the target count
there by $O_E(X/(L\mathfrak W))$.
Summing over $X=x/2^j>\sqrt x$, $j\ge0$, and using
\eqref{eq:tailweight} gives
\[
 N_c(x)\ll_E \sqrt x+\frac{x}{L}\,
                 \frac{\log Y}{Y(\log H)^{1/3}}.
\]
Since $Y=\xi\sqrt L/H$ and $\log Y\le H$, the prime number
theorem proves \eqref{eq:tailgain}. For $d>Z$ with $d^2\mid
a_p\ne0$, Hasse gives $1\le|a_p/d^2|<2\sqrt x/Z^2$.
There are at most $4\sqrt x/Z^2$ signed integers in this
range and each determines at most one positive $d$ at a
given prime. Summing the cofactor estimate proves
\eqref{eq:tailmult} with full multiplicity.
\end{proof}

\section{Integer sequences and corrections to the truncated law}\label{app:truncationrefinements}
The comparisons of Theorem~\ref{thm:E} leave two questions. How much
mass can remain in the middle interval under the endpoint estimates
alone? At the lower cutoff, which configurations account for the
difference between the prime and Haar laws? The first question is tested
on integer sequences. The last two subsections address the second
question for Frobenius traces.

\subsection{What the two endpoint estimates leave undetermined}
Which extra input would force the last probability in Theorem~\ref{thm:E}
to vanish? The following construction preserves the congruences at all
the specified small levels and gives a strong uniform upper bound for
each cofactor. Yet almost every term of the constructed integer
sequence has a prime square divisor in the middle interval. This
isolates a limitation of the two estimates on sequences indexed by
primes. The lower bound for traces of an elliptic curve remains open
without a zero hypothesis.

In this subsection a tilde on a count, law or event means that
$a_p$ has been replaced by an integer $\widetilde a_p$ at the
same good prime $p$. The set of good primes and all Haar
probabilities continue to refer to $E$. In particular
$\widetilde{\Pr}_x^*$ is uniform on the good $p\le x$ for which
$\widetilde a_p\ne0$. Keep the two cutoffs of \eqref{eq:cuts}.

\begin{proposition}[An obstruction at the level of integer sequences]
\label{prop:obstruction}
There exists a sequence with $0<|\widetilde a_p|<2\sqrt p$ and
$(\widetilde a_p-a_p)/\sqrt p\to0$ having the following properties.
For all sufficiently large $x$ one has, simultaneously,
\[
 \widetilde a_p\equiv a_p\pmod{s^2}
 \quad\big(\sqrt x\le p\le x,\ p\in\primes,\quad
               1\le s\le\mathcal L_x^{5/6},\ s\in\N\big).
\]
For every $\epsilon>0$ one has
\[
 \sup_{c\in\Z\setminus\{0\}}\widetilde N_c(x)
       \ll_\epsilon x^{3/4+\epsilon}.
\]
Nevertheless, only finitely many $\widetilde a_p$ are squarefree.
More precisely,
\[
 \widetilde{\Pr}_x^*(\widetilde{\mathscr W}_x)\longrightarrow1,
 \qquad
 \widetilde{\Pr}_x^*(\widetilde{\mathscr W}_x
                         \cap\widetilde{\mathscr A}_x)
                       \longrightarrow\delta_E .
\]
The law truncated at $Y_-(x)$ still satisfies \eqref{eq:growing}
with $\widetilde{\mathbb P}_{x,y}$ in place of $\mathbb P_{x,y}$,
whereas
$d_{\rm TV}(\widetilde{\mathbb P}_x,\rho_E)\to1$.
\end{proposition}

\begin{proof}
\step{1}{Prescribe all the small congruences at once}
For a sufficiently large good prime $p$ put
\[
 B_p=\lfloor(\log p)^{9/10}\rfloor,\qquad
 M_p=\operatorname{lcm}(1,\ldots,B_p)^2,\qquad
 h_p=\sqrt p\exp(-\sqrt{\log p}).
\]
Since $\log M_p\le2B_p\log B_p=o(\log p)$, we have $M_p=p^{o(1)}$.
Choose a prime $q_p$ in $(p^{1/8},2p^{1/8}]$, possible for every
sufficiently large $p$ by the prime number theorem. Then $q_p>B_p$
and $q_p$ is coprime to $M_p$. We seek a value
$\widetilde a_p=q_p^2 d$ with a nonzero, possibly negative, integer
$d$. Require this value to belong to the interval
\[
 I_p=\begin{cases}
 (a_p-h_p,a_p),&a_p>0,\\
 (a_p,a_p+h_p),&a_p\le0 .
 \end{cases}
\]
The interval lies inside $(-2\sqrt p,2\sqrt p)$ by Hasse's bound
and $h_p<\sqrt p$. In particular the construction works also
when $a_p=0$. The congruence $q_p^2 d\equiv a_p\bmod M_p$ imposes
a single residue class on $d$. The interval $q_p^{-2}I_p$ has
length $h_p/q_p^2$. Counting this residue class and removing zero
leaves at least
\[
 \frac{h_p}{q_p^2 M_p}-2
 \ \ge\ \frac{p^{1/4}\exp(-\sqrt{\log p})}{4M_p}-2
\]
choices. Thus for every $\epsilon>0$ there are at least
$p^{1/4-\epsilon}$ choices once $p$ is sufficiently large.
Every choice satisfies $|d|\le2p^{1/4}$.

\step{2}{Count distinct signed square classes}
Write $\operatorname{ker}_{\rm sf}(d)$ for the unique signed
squarefree integer $u$ with $d=uv^2$ for some $v\in\N$.
Multiplication by $q_p^2$ does not change this integer. Put
$D_p^{\rm max}=2p^{1/4}$. For each possible $u$, let $n_u$ be the number of
choices of $d$ in Step~1 having this signed squarefree part.
There are at most $\lfloor\sqrt{D_p^{\rm max}/|u|}\rfloor$ corresponding
positive integers $v$, so
\[
 \sum_u n_u^2\le 2D_p^{\rm max}\sum_{1\le j\le D_p^{\rm max}}\frac1j
      \le 2D_p^{\rm max}(1+\log D_p^{\rm max}).
\]
By Cauchy--Schwarz the number of available $u$ is at least
$(\sum_u n_u)^2/\sum_u n_u^2$. Using Step~1 with $\epsilon/4$
shows that this number is at least $p^{1/4-\epsilon}$ for every
fixed $\epsilon>0$ and all sufficiently large $p$. The logarithm
and the absolute constant are absorbed by $p^{\epsilon/2}$.

\step{3}{Distribute the choices over the classes}
In each block $P<p\le2P$ with $P$ a sufficiently large power
of two, visit the good primes in increasing order. At each prime
choose an available signed squarefree part that has been used
the fewest times so far in that block. Resolve ties by the
least integer in the finite set of minimizers, then choose the
least admissible $d$ with that part. This gives a single sequence
independent of $\epsilon$. On the finitely many earlier primes
put $\widetilde a_p=1$.

For $0<\epsilon<1/4$ and $P$ large enough the available set
has size at least $P^{1/4-\epsilon}$. Before any choice, at most
$P$ assignments have been made in this block. The minimum
occupancy among the available classes is therefore at most
$P^{3/4+\epsilon}$. Immediately after the choice the selected
class has occupancy at most $1+P^{3/4+\epsilon}$. Applying this
at the last use of each class bounds its total occupancy.
Summing over dyadic blocks meeting $[1,x]$ gives
$O_\epsilon(x^{3/4+\epsilon})$ uniformly in the class. The
condition $\widetilde a_p=cd^2$ for any fixed $c\ne0$ forces the
class $\operatorname{ker}_{\rm sf}(c)$, giving the asserted
bound. Larger $\epsilon$ follow by weakening it.

\step{4}{Check the two endpoints}
For all sufficiently large primes the construction gives
$|\widetilde a_p-a_p|/\sqrt p\le\exp(-\sqrt{\log p})$.
In particular every limiting distribution of $a_p/(2\sqrt p)$
along an infinite subsequence of good primes is preserved.
Indeed the difference of the values of any continuous test on
$[-1,1]$ tends to zero by uniform continuity, and so do the
averages of these differences.

For $\sqrt x\le p\le x$ we have
$B_p\ge\lfloor(\mathcal L_x/2)^{9/10}\rfloor\ge\mathcal L_x^{5/6}$
once $x$ is large. The congruence at $M_p$ proves the simultaneous
claim. Thus
$|\widetilde\Pi_{s^2}(x)-\Pi_{s^2}(x)|\le\pi(\sqrt x)$
throughout the indicated range, including the lower endpoint
estimates for prime and composite roots.
At the upper endpoint the same counting argument as for
\eqref{eq:logtail} gives
\[
 \widetilde T_E(x,Y_+(x))\ll_\epsilon
 x^{3/4+\epsilon}\frac{\sqrt x}{Y_+(x)^2}
       =o(\pi(x))
 \qquad(0<\epsilon<1/4).
\]
Indeed Hasse's bound for the constructed integers permits at
most $4\sqrt x/Y_+(x)^2$ signed cofactors, and a prime and its
cofactor determine at most one positive root.

\step{5}{Compare the truncated laws}
Write $y=Y_-(x)$ and set $V_x^{\circ}=\mathcal L_x^{5/6}$. For each
prime $\ell\le y$ let $j_\ell$ be the largest integer $j\ge1$
with $\ell^j\le V_x^{\circ}$. Thus $\ell^{j_\ell}>V_x^{\circ}/\ell\ge V_x^{\circ}/y$.
At $p\ge\sqrt x$ with $a_p\ne0$, the congruence modulo
$\ell^{2j_\ell}$ fixes the exponent of $\ell$ in $D_y(a_p)$
unless it is at least $j_\ell$. Consequently a difference of
the two truncated integers forces $D_y(a_p)>V_x^{\circ}/y$.
By Lemma~\ref{lem:growing} the probability of this event under
$\Pr_x^*$ is bounded by
\[
 d_{\rm TV}(\mathbb P_{x,y},\rho_{E,y})
    +\Pr_\Gamma(D_\Gamma>V_x^{\circ}/y)=o(1).
\]
Indeed $D_y(\tr g)\le D_\Gamma(g)$ and
$\rho_E(d)\le\nu(d^2)\ll_E d^{-2}$. Thus the Haar term is
$O_E(y/V_x^{\circ})=O_E(\mathcal L_x^{-1/3}\mathcal H_x^{-1/2})$,
which is smaller than the bound in \eqref{eq:growing}. The primes below $\sqrt x$ have probability
$O_E(x^{-1/2})$ by the prime number theorem. Moreover $\Pr_x^*$ is the
conditioning of $\widetilde{\Pr}_x^*$ on $a_p\ne0$, which changes
any probability by at most the proportion of zero traces. This is
$O_E(\mathcal H_x/\mathcal L_x)$ by Lemma~\ref{lem:descent4}.
The two losses are again smaller than \eqref{eq:growing}.
The coupling inequality and the triangle inequality now give
$d_{\rm TV}(\widetilde{\mathbb P}_{x,y},\rho_{E,y})
\ll_E \mathcal L_x^{-1/4}\mathcal H_x^{-3/4}$.
In particular
$\widetilde{\Pr}_x^*(\widetilde{\mathscr A}_x)\to\delta_E$
by testing the singleton $\{1\}$ and letting $y$ tend to infinity.

\step{6}{Locate the least prime whose square divides a surviving value}
For all sufficiently large $x$ and $\sqrt x\le p\le x$,
\[
 Y_-(x)<x^{1/16}\le p^{1/8}<q_p\le 2x^{1/8}<Y_+(x).
\]
The inequalities at the two ends follow because every positive
power of $x$ eventually dominates every fixed power of $\log x$.
Since $q_p^2\mid\widetilde a_p$, each such prime belongs to
$\widetilde{\mathscr W}_x$. If it also belongs to
$\widetilde{\mathscr A}_x$, the least prime whose square divides
$\widetilde a_p$ is strictly above $Y_-(x)$ and at most $q_p$.
It need not equal $q_p$. This proves both probability limits and
the finiteness of the squarefree values.
Finally $D(\widetilde a_p)\ge q_p\to\infty$. For each fixed integer
$k\ge1$, the constructed law thus assigns vanishing mass to
$\{1,\ldots,k\}$. Testing this set and then letting $k\to\infty$
gives a lower limit of at least one for the total variation
distance to $\rho_E$, which is also bounded above by one.
\end{proof}

\subsection{A signed refinement of the truncated law}\label{sec:marked}
Here and in the next subsection all estimates are unconditional.
Write $L=\mathcal L_x$, $H=\mathcal H_x$ and $y=Y_-(x)$.
Recall from \sref{sec:window} that $\mathscr A(z)=\{D_z=1\}$
on either probability space and $\mathscr A(y)=\mathscr A_x$ on the
prime space. Write
$\E_x^*$ for expectation with respect to $\Pr_x^*$ and
$w_+=\max(w,0)$ for real $w$. For $2\le z<z'$ set
\[
 P(z,z')=\frac{D_{z'}}{D_z},\qquad N(z,z')=\omega(P(z,z')) .
\]
The first variable includes all multiplicities. The second counts
distinct prime roots in $(z,z']$ whose squares divide the trace.
We ignore the Haar null set where $D_\Gamma$ is infinite.

Fix a sufficiently small constant $d>0$ depending only on $E$,
as in the proof below, and set
\begin{equation}\label{eq:markedcuts}
 v=d(L/H)^{1/3},\qquad t=\sqrt{v/H}.
\end{equation}
For large $x$, $\max S<t<v<y$.
We show that the first error beyond the independent local model
has a sign at the atom $1$. In total variation we identify exactly
which multiplicities contribute at this precision.

\begin{proposition}[A signed correction for multiple prime roots]\label{prop:marked}
Put $P=P(t,v)$ and $N=N(t,v)$. As $x\to\infty$,
\begin{align}
 \Pr_x^*(\mathscr A_x)
   &=\delta_E+\E_x^*\!\left[\one_{\mathscr A(t)}(N-1)_+\right]
                       +O_E(1/v),\label{eq:markedone}\\
 d_{\rm TV}(\mathbb P_{x,y},\rho_{E,y})
   &=\E_x^*\!\left[N\one_{\{P\ {\rm composite}\}}\right]
                       +O_E(H/v).\label{eq:markedtv}
\end{align}
In particular $\Pr_x^*(\mathscr A_x)\ge\delta_E-O_E((H/L)^{1/3})$.
This lower bound concerns passage through the sieve up to $y$.
It does not give a lower bound of this order for the full
squarefree count.
\end{proposition}
\begin{proof}
\step{1}{Keep a level-dependent relative error}
There are constants $c_0>0$ and $d\in(0,1]$, depending only on
$E$, such that for every integer $1\le s\le v$,
\begin{equation}\label{eq:radial}
 \frac{\Pi_{s^2}(x)}{\pi(x)}
 =\nu(s^2)+O_E\left(
 s^{-2}\exp\!\big(-c_0(v/s)^{3/2}\big)+L^{-5}\right).
\end{equation}
We give the details of the change of range in
Lemma~\ref{lem:descent4}. The case $s=1$ follows by removing
the bad primes. For $s\ge2$, retain the groups, characters and
fields of Steps~1 and~2 of that lemma, writing $P_{2M_Es}$ in
full to avoid confusion with the variable $P$ above.
Before substituting its upper bound on $s$, Step~3 gives
\[
  \max(\Lambda_b,\Lambda_{P_{2M_Es}})\le C_E^*s^3\log(2s),
  \qquad n_{K_b}\le s^3 ,
\]
where the subscript on the second logarithmic parameter denotes the
field used there. Since $\log(2s)\le H$ for large $x$, choosing
$c_2 C_E^* d^3\le1$ verifies the size condition in
\cite[Theorem~1.4]{TZ19}.

For a possible real zero $\alpha$ of a real character in this
calculation we claim
\[
 1-\alpha\gg_E \frac1{s^3\log(2s)}.
\]
It suffices to treat $\alpha>1/2$. If
$1-\alpha\ge c_4/(2 C_E^*s^3\log(2s))$, with $c_4$ as in
Step~4 of Lemma~\ref{lem:descent4}, this is immediate.
Otherwise Steps~2 and~4 there transfer the zero to
$\zeta_{P_{2M_Es}}$ and place it strictly in the region in
\cite[Theorem~3.1]{TZ19} where it must be simple.
The quadratic descent and class number argument of Step~5,
before imposing any restriction on $s$, give
$1-\alpha\gg_E s^{-3/2}$, which suffices as well.

Consequently the exceptional term relative to $\Li(x)$ is
$\ll_E\exp(-cL/(s^3\log(2s)))$ for some $c>0$. The two
exponential errors in Step~6 are bounded using
\[
 \frac{L}{s^3\log(2s)}\ge d^{-3}(v/s)^3,\qquad
 \sqrt{L/s^3}=d^{-3/2}H^{1/2}(v/s)^{3/2}.
\]
Since $v/s\ge1$, the three errors together are
$O_E(\exp(-c_0(v/s)^{3/2}))$ after decreasing $c_0$.
When $J_b=K_b\ne\Q$ the same argument applies to the trivial
character of $K_b$. When $J_b=\Q$ use the rational prime number
theorem with its classical error.
Upon dividing by the induction multiplicities and summing, the
relative error is multiplied by $\nu(s^2)\ll_E s^{-2}$ by
\eqref{eq:liftmass} and Lemma~\ref{lem:density}. Step~7 still
costs $o_E(\pi(x)L^{-6})$ since $s^6\le L^2$.
This proves \eqref{eq:radial}.

\step{2}{Allow one specified large prime in a short inversion}
In the next two steps $k$ ranges over $1$ and the primes in
$(t,v]$. On each probability space write $I_k$ for the indicator
of divisibility of the trace by $k^2$, so $I_1=1$.
For $|F|\le1$ on $\N$, let $\Delta_k(F)$ be the difference of
the prime and Haar expectations of $I_k F(D_t)$. Put $j=1$ for
arbitrary $F$ and allow $j=0$ when $F=\one_{\{1\}}$.
We claim
\begin{equation}\label{eq:markedtest}
 |\Delta_k(F)|\ll_E
  \frac{(1+\log(v/k))^j}{kv}
    +\frac{H}{L}\frac vk (1+\log(v/k))^j .
\end{equation}
Use the cutoff $V=v/k\ge1$ in the inversion of
Lemma~\ref{lem:short}. Only divisors $r$ supported on primes
at most $t$ occur. For such $r$, $k$ and $r$ are coprime,
so $I_k\one_{\{r\mid D_t\}}$ detects divisibility by $(kr)^2$.
Its Haar expectation is $\nu((kr)^2)$. Its prime expectation is
$(\Pi_{(kr)^2}(x)-P_0(x))/M_*(x)$. For $r\le V$ use
\eqref{eq:radial} with $s=kr$. Removing the zero traces and
changing the normalization adds $O_E(H/L)$ by
Lemma~\ref{lem:descent4}, which also absorbs $O_E(L^{-5})$.

The coefficient $b_F(r)$ has absolute value at most
$2^{j\omega(r)}$ by its M\"obius expansion, since it is
$\mu(r)$ at the singleton test. Thus the normalization error
summed over $r$ gives the second term of \eqref{eq:markedtest},
using $\sum_{r\le R}2^{j\omega(r)}\le R(1+\log R)^j$ for $R\ge1$.
On $V/2^{i+1}<r\le V/2^i$, $i\ge0$, the total exponential
error is at most a constant times
\[
 \frac{(1+\log V)^j}{k^2 V}\,
          2^i\exp(-c_0 2^{3i/2}).
\]
Indeed the denominator $r^2$ saves at least $V^2/2^{2i+2}$
and the sum of the weights is at most $(V/2^i)(1+\log V)^j$.
Empty intervals contribute zero. This series is summable, and
$k^2V=kv$.

\step{3}{Control the omitted divisors and sum the errors}
Apply \eqref{eq:crossing} to the $t$-smooth integer $D_t$
with divisor cutoff $V$, possibly smaller than $t$.
Every crossing $s$ satisfies
$V<s\le Vt$. Therefore
\[
 ks\le vt=v^{3/2}/\sqrt H=d^{3/2}\sqrt L/H\le\sqrt L/H .
\]
Since $(s,k)=1$, a crossing with $I_k=1$ implies divisibility
by $(ks)^2$. Its probability is $\ll_E(ks)^{-2}$ on both
spaces by \eqref{eq:cartlift} and Lemma~\ref{lem:density}.
The expected discarded terms on each space are bounded by
\[
 \ll_E k^{-2}\sum_{s>V}\frac{2^{j\omega(s)}}{s^2}
 \ll_E \frac{(1+\log V)^j}{k^2V}
\]
by the dyadic calculation in Lemma~\ref{lem:growing}. This proves
\eqref{eq:markedtest}. The prime number theorem and partial
summation give $\sum_{t<q\le v}1/q\ll1$ since
$\log t\sim\frac12\log v$. Also $\log v\ll H$ and
$v^2H/L=d^2(H/L)^{1/3}=o(1)$. Hence, even for a different
permitted test $F_k$ at each index,
\begin{equation}\label{eq:markedsum}
 |\Delta_1(F_1)|+\sum_{t<q\le v}|\Delta_q(F_q)|
       \ll_E H^j/v .
\end{equation}

\step{4}{Linearize the singleton event}
On either space $N=\sum_{t<q\le v} I_q$. For any nonnegative
integer $n$, $\one_{\{n=0\}}=1-n+(n-1)_+$. Hence
\[
 \one_{\mathscr A(v)}
 =\one_{\mathscr A(t)}-\sum_{t<q\le v}I_q\one_{\mathscr A(t)}
    +\one_{\mathscr A(t)}(N-1)_+ .
\]
The first two expressions on the right have combined expectation
difference $O_E(1/v)$ by \eqref{eq:markedsum} with $j=0$.
On the Haar space $(N-1)_+\le\binom N2$. Every pair of distinct
primes $q,r$ contributing to this binomial coefficient satisfies
$(qr)^2\mid\tr g$. Lemma~\ref{lem:density} gives
\[
 \E_\Gamma\binom N2\ll_E
 \left(\sum_{q>t}q^{-2}\right)^2
 \ll\frac1{t^2(\log t)^2}\ll_E \frac1{vH}.
\]
Here and below $\sum_{q>z}q^{-2}\ll1/(z\log z)$ follows from
the prime number theorem on dyadic intervals.
On primes, extending from $v$ to $y$ changes any probability
of the truncated integer by $O_E(1/(v\log v))$ by
\eqref{eq:cart} and the union bound. On the Haar space the
same bound holds even for extension to infinity. This proves
\eqref{eq:markedone}.

\step{5}{Identify the signs of the measure correction}
Put $b=D_t$. For an arbitrary set $A\subseteq\N$ write
$F=\one_A$. Define on each space
\[
 \mathfrak R_A=F(bP)-F(b)
        -\sum_{t<q\le v}I_q\big(F(qb)-F(b)\big).
\]
The correction is zero if $P=1$ or $P$ is prime.
If $P$ is composite it is
\[
 F(bP)+(N-1)F(b)-\sum_{q\mid P}F(qb).
\]
The first two terms have nonnegative coefficients adding to
$N$, and the last term has coefficient sum $-N$. All negative
terms have a prime as the part supported in $(t,v]$. The
positive terms have a composite part there or part equal to
one. Thus $|\mathfrak R_A|\le N\one_{\{P\ {\rm composite}\}}$
for all $A$, with equality and a positive sign simultaneously
for every outcome if $A$ consists of the integers whose part
supported in $(t,v]$ is not prime. This includes the case of
a repeated prime with $N=1$.

For the Haar law the expected absolute correction is
$O_E(1/v)$. Indeed for $N\ge2$ one has $N\le 2\binom N2$.
If $N=1$ and $P$ is composite, some $q>t$ satisfies
$q^4\mid\tr g$. Its union probability is
$\ll_E\sum_{q>t}q^{-4}\ll_E t^{-3}=o(1/v)$.
By \eqref{eq:markedsum} with $j=1$, applied to $F$ at $1$ and
to the functions $b\mapsto F(qb)-F(b)$ at $q$, the difference
of the two laws at $A$ equals $\E_x^*\mathfrak R_A+O_E(H/v)$
uniformly in $A$. Taking the supremum and using the attaining
set above, followed by the cutoff comparison from Step~4,
proves \eqref{eq:markedtv}.
\end{proof}
\subsection{Isolating the nonsplit collisions}\label{sec:nonsplit}
Retain $L,H,y,t,v$ from \sref{sec:marked}. For $q\notin S$
define the events on the prime space
\[
 \mathscr B_q=\{p:q^2\mid a_p\},\qquad
 \mathscr B_q^\eta=\{p\in\mathscr B_q:\lambda_q(-p)=\eta\},
                   \qquad \eta\in\{1,-1\}.
\]
For $p=q$ a nonzero trace cannot be divisible by $q^2$ by
Hasse's bound. Thus these two sign events partition $\mathscr B_q$.
The sign $1$ means that the reduced characteristic polynomial
$T^2+p$ has two distinct roots over $\F_q$, and $-1$ means it
is irreducible. On the Haar space use the same notation with
$q^2\mid\tr g$ and the sign of $-\det(g\bmod q)$.

Fix $u_E>0$ with $u_E^2<\min(c_E,b_E,1)$ as in
Lemma~\ref{lem:growing}, and put
\begin{equation}\label{eq:signcuts}
 U=u_E(L/H)^{1/4},\qquad J=U/\sqrt H,\qquad R=U\sqrt H .
\end{equation}
Then $t<J<U<R<v<y$ for all sufficiently large $x$.
The crucial point about a pair of roots is that detection of
one digit of a split trace only uses a field of degree $q+1$.

\begin{lemma}[An asymmetric bound for two roots]\label{lem:splitpair}
Uniformly for distinct primes $q,r$ in $(J,R]$,
\begin{equation}\label{eq:splitpair}
 \Pr_x^*(\mathscr B_q^1\cap\mathscr B_r)\ll_E \frac1{qr^2}.
\end{equation}
Moreover
\begin{equation}\label{eq:signedatom}
 \sum_{U<q\le R}\Pr_x^*(\mathscr A(t)\cap\mathscr B_q^{-1})
   =\frac{\delta_E}{2U\log U}+O_E\big(1/(UH^{3/2})\big).
\end{equation}
\end{lemma}
\begin{proof}
\step{1}{Detect the split condition modulo one prime}
Write $\bar G_q=G_q/Z_q$ and let $\bar B_q$ be its subgroup
fixing the line spanned by the first basis vector. The quotient
of the first diagonal entry by the second defines a surjection
$\theta_q:\bar B_q\to\F_q^\times$, since both entries are
nonzero and a common scalar cancels. Given $g\in\bar G_q$,
consider the number of fixed cosets $a\bar B_q$ for which
$\theta_q(a^{-1}ga)=-1$. Such a coset specifies a stable line
whose eigenvalue is the negative of the other diagonal entry.
The eigenvalues are distinct since $q$ is odd. Conversely a
matrix with trace zero and two eigenvalues in $\F_q$ has exactly
two eigenlines, and the ratio is $-1$ for either line.
Thus the number equals twice the indicator of split trace zero
modulo $q$. Every prime in $\mathscr B_q^1$ satisfies this
weaker condition by \eqref{eq:frob}.

\step{2}{Combine the line at $q$ with a torus at $r$}
Use the projective field $P_{qr^2}$. As $q,r\notin S$ for large
$x$, its group is $\bar G_q\times(G_{r^2}/Z_{r^2})$ by
\eqref{eq:indep} and the Chinese remainder theorem.
For each sign $\eta$ at $r$ use $H_\eta,\theta_\eta,T_\eta,h_\eta$
of Proposition~\ref{prop:cart}, with $\ell=r$.
The subgroup $\bar B_q\times H_\eta$ has the abelian quotient
$\F_q^\times\times T_\eta$ via $\theta_q\times\theta_\eta$.
Let $K$ be the field fixed by this subgroup and $J'$ the field
fixed by the kernel of the quotient map. By the count of lines
and \eqref{eq:cartdeg},
\[
 n_K=(q+1)r(r+\eta),\qquad
 [J':K]=(q-1)r(r-\eta).
\]
Cosets in the product identify with pairs of cosets. The number
of fixed cosets contributing $(-1,h_\eta)$, summed over $\eta$,
is the product of the count in Step~1 and the right side of
\eqref{eq:cartid} at $r$. In particular it equals four on the
event in \eqref{eq:splitpair}. All such primes are prime to $qr$.

\step{3}{Check uniformity at the larger mixed modulus}
By \eqref{eq:cond}, Lemma~\ref{lem:rd} and $J'\subseteq L_{qr^2}$,
the maximum absolute norm $\mathfrak q$ of the finite conductors
for $J'/K$ satisfies
\[
 \log(\Delta_K\mathfrak q n_K^{n_K})
 \ll_E qr^2\log(2qr)\ll_E R^3H=o(L),
\]
since $R^3H=u_E^3 L^{3/4}H^{7/4}$. Thus
\cite[Theorem~1.4]{TZ19} applies to each abelian extension.
Retaining the possible exceptional term as in
Proposition~\ref{prop:cart}, Step~8, gives an upper bound
$O(\Li(x)/[J':K])$ for the prime ideals with the prescribed
Frobenius. Lemma~\ref{lem:ind} identifies the fixed cosets
with the degree-one prime ideals. Including degrees above one
only increases this bound. Sum over the two signs, divide by
four, and divide by $M_*(x)\sim\pi(x)$ to obtain
\eqref{eq:splitpair}.

\step{4}{Keep the sign in the one-prime comparison}
For $q\in(U,R]$ the comparison \eqref{eq:markedtest} remains
valid with $k=q$ and $I_q$ replaced on both spaces by
$\one_{\mathscr B_q^{-1}}$. To see this, in the short sums
$s=qr'$ with $r'$ supported on primes at most $t$, impose the
sign at $q$ before summing the conjugacy classes in
\eqref{eq:liftmass}. The sign of the negative determinant is
invariant under conjugation and under scalar changes of
representative, and is already determined by reduction at
$s$. Hence each class in that sum is either wholly retained or
wholly removed. Its relative error in Step~1 of
Proposition~\ref{prop:marked} is unchanged. The sum of the
retained masses is at most $\nu(s^2)$ and is exactly the Haar
probability with the sign condition. Primes dividing $s$ are
included in the same removal bound. Removing the remaining
zero traces still costs at most $P_0(x)$. In the crossing
estimate simply drop the sign for an upper bound on the loss.
This proves the claimed signed comparison.

\step{5}{Evaluate the signed Haar mass}
By \eqref{eq:indep} the event $\mathscr B_q^{-1}$ for $q>t$
is independent of $\mathscr A(t)$ under Haar measure.
Its probability is $1/(2q(q+1))$ by \eqref{eq:cartmass}.
The signed version of \eqref{eq:markedsum} at $j=0$ therefore gives
\[
 \sum_{U<q\le R}\Pr_x^*(\mathscr A(t)\cap\mathscr B_q^{-1})
 =\Pr_\Gamma(\mathscr A(t))\sum_{U<q\le R}\frac1{2q(q+1)}
   +O_E(1/v).
\]
By the union bound
$\Pr_\Gamma(\mathscr A(t))=\delta_E+O_E(1/(t\log t))$.
Replacing $1/(q(q+1))$ by $q^{-2}$ costs $O(U^{-2})$ in total.
Partial summation and the prime number theorem give
\[
 \sum_{q>U}q^{-2}
 =-\frac{\pi(U)}{U^2}+2\int_U^\infty\frac{\pi(z)}{z^3}\,\dd z
 =\frac{1}{U\log U}+O\big(1/(U\log^2 U)\big).
\]
For the last equality insert $\pi(z)=z/\log z+O(z/\log^2z)$
and integrate $1/(z^2\log z)$ by parts. The tail above $R$
is $O(1/(R\log R))$. Since $\log U\sim\log R\sim H/4$,
$1/v=o(1/(UH^{3/2}))$ and $t$ exceeds every fixed power of $H$
for large $x$, this proves \eqref{eq:signedatom}.
\end{proof}

Let $N_-=\sum_{J<q\le R}\one_{\mathscr B_q^{-1}}$ on the
prime space. Define the nonnegative quantity
\[
 \mathfrak C_x=\E_x^*\!\left[\one_{\mathscr A(J)}(N_--1)_+\right].
\]
Thus two or more distinct nonsplit roots must occur after all
smaller prime squares through $J$ have been excluded.

\begin{corollary}[Localization of the positive correction]\label{cor:nonsplit}
Unconditionally,
\begin{align}
 \Pr_x^*(\mathscr A_x)
    &=\delta_E+\mathfrak C_x+O_E\big(1/(UH^{3/2})\big),
                           \label{eq:signloc}\\
 0\le\mathfrak C_x
    &\le\frac{\delta_E}{2U\log U}+O_E\big(1/(UH^{3/2})\big).
                           \label{eq:signconst}
\end{align}
In particular
\begin{equation}\label{eq:signupper}
 \frac{\sfcount(x)}{\pi(x)}
 \le\delta_E+\frac{\delta_E}{2U\log U}
                    +O_E\big(1/(UH^{3/2})\big).
\end{equation}
At $a=1/10$ the signed count satisfies
\begin{equation}\label{eq:signwindow}
 \frac{\sfcount(x)}{\pi(x)}
 =\delta_E-\Pr_x^*(\mathscr A_x\cap\mathscr W_x)
     +\mathfrak C_x+O_E\big(1/(UH^{3/2})\big).
\end{equation}
The value of $u_E$ in $U$ is fixed as in \eqref{eq:signcuts}.
The coefficient in \eqref{eq:signupper} is an upper bound
and is not asserted to be optimal.
\end{corollary}
\begin{proof}
\step{1}{Discard high roots and pairs with small product}
For $t<q<r\le v$ with $qr\le U^2$, we have
$\omega(qr)=2$ and $U^2<b_E\sqrt{L/H}$.
By \eqref{eq:cartlift} the probability of
$\mathscr B_q\cap\mathscr B_r$ is $\ll_E1/(q^2r^2)$.
Consequently
\[
 \sum_{\substack{t<q<r\le v\\qr\le U^2}}
 \Pr_x^*(\mathscr B_q\cap\mathscr B_r)
 \ll_E (t\log t)^{-2}\ll_E 1/(vH).
\]
The total probability sum for roots above $R$ through $v$ is
$\ll_E1/(R\log R)\ll_E1/(UH^{3/2})$ by \eqref{eq:cart}.
Since $n\mapsto(n-1)_+$ changes by at most one per root,
we may remove them from \eqref{eq:markedone} at this cost.

For the remaining range put $n_0=N(t,J)$ and $n_1=N(J,R)$.
On $\mathscr A(t)$, the condition $n_0=0$ is equivalent to
$\mathscr A(J)$. For nonnegative integers $n_0,n_1$,
\[
 0\le(n_0+n_1-1)_+-\one_{\{n_0=0\}}(n_1-1)_+
       \le\binom{n_0}{2}+n_0n_1 .
\]
This follows by separating $n_0=0$ and using
$n_0-1\le\binom{n_0}{2}$ for $n_0\ge1$.
On the right the two prime roots always have product at most
$JR=U^2$. Hence the small-product bound permits replacement of
the remaining correction by
$\E_x^*[\one_{\mathscr A(J)}(n_1-1)_+]$.

\step{2}{Bound the collisions involving a split root}
For $n_1=N_-+n_+$, where $n_+$ counts the split roots in
$(J,R]$, one has
\[
 0\le(n_1-1)_+-(N_--1)_+\le n_+N_-+\binom{n_+}{2}.
\]
Indeed if $N_-\ge1$ the difference is $n_+$, and when $N_-=0$
use $(n_+-1)_+\le\binom{n_+}{2}$. Pairs of product at most
$U^2$ have already been bounded in Step~1. For the others
orient the pair with a split root $q$ first and the second
root $r$ arbitrary. A pair with both signs split may be
counted twice. By \eqref{eq:splitpair} the total contribution
is at most a constant times
\[
 \sum_{J<r\le R}\frac1{r^2}
      \sum_{U^2/r<q\le R}\frac1q .
\]
Here $U^2/r\ge J$. For $J\le A\le R$ cover $(A,R]$ by
at most $1+\log(R/A)/\log 2$ dyadic intervals.
The prime number theorem bounds the sum of reciprocal primes
in each by $O(1/\log J)=O(1/H)$. Taking $A=U^2/r$ gives
an inner sum $\ll(1+\log(r/J))/H$.
On $2^i J<r\le 2^{i+1}J$ the sum of $r^{-2}$ is
$\ll 2^{-i}/(JH)$, again by the prime number theorem.
Summing in $i\ge0$ yields
\[
 \ll \frac1{JH^2}\sum_{i\ge0}(1+i)2^{-i}
 \ll\frac1{UH^{3/2}} .
\]
Since $1/v=o(1/(UH^{3/2}))$, this proves \eqref{eq:signloc}.

\step{3}{Charge the excess to nonsplit roots above $U$}
Let $n_2$ count nonsplit roots in $(J,U]$.
The inequality
$(N_--1)_+\le\binom{n_2}{2}+(N_--n_2)$
follows from the same unit Lipschitz bound as in Step~1.
The first term has expectation $O_E(1/(vH))$ by Step~1.
For the second, enlarge $\mathscr A(J)$ to $\mathscr A(t)$
and apply \eqref{eq:signedatom}. This proves
\eqref{eq:signconst}. Every squarefree trace counted in
$\sfcount(x)$ lies in $\mathscr A_x$ and $M_*(x)\le\pi(x)$.
Thus \eqref{eq:signloc} and \eqref{eq:signconst} give
\eqref{eq:signupper}.

\step{4}{Keep the remaining interval visible}
In Step~3 of the proof of Theorem~\ref{thm:E}, use
\eqref{eq:signloc} for $\Pr_x^*(\mathscr A_x)$ and
\eqref{eq:cutreplace} for the omitted tail. Since
$H/L=o(1/(UH^{3/2}))$, this gives, uniformly for $Z\ge y$,
\begin{equation}\label{eq:signvariable}
 \frac{\sfcount(x)}{\pi(x)}
 =\delta_E-\Pr_x^*(\mathscr A_x\cap\mathscr W_x(Z))
    +\mathfrak C_x
    +O_E\left(\frac1{UH^{3/2}}+\frac{T_E(x,Z)}{M_*(x)}\right).
\end{equation}
For $a=1/10$, \eqref{eq:logtail} gives
$T_E(x,Y_+(x))/M_*(x)\ll_E H^2 L^{-3/10}=o(1/(UH^{3/2}))$
since $H^{13/4}L^{-1/20}\to0$. This proves \eqref{eq:signwindow}.
\end{proof}

\section{Signed averages over cofactors}\label{sec:cofactores6}
Proposition~\ref{prop:branch} treats each prescribed splitting type.
Summation over cofactors gives two unconditional bounds for a short
range $1\le |c|\le B$. First average the local factors in
\eqref{eq:btotal}. Then retain the splitting signs throughout the
second moment and use a common exceptional set. The second bound also
improves the quantitative comparison in Corollary~\ref{cor:nonsplit}.

\subsection{The mean from prescribed splitting types}
We use $r(\ell)$ from \sref{sec:weighted}.

\begin{corollary}[An unconditional average and tail]\label{cor:wmean}
Uniformly for $1\le B\le\sqrt{\mathcal L_x}$,
\begin{equation}\label{eq:wmean}
 \sum_{1\le |c|\le B}N_c(x)\ll_E
 \pi(x)\frac{\mathcal H_x^2}{\sqrt{\mathcal L_x}}\,
                   \frac{B}{(\log(2B))^{1/2}} .
\end{equation}
In particular, for $Z\ge1$ and $B=2\sqrt x/Z^2$ in this range,
\begin{equation}\label{eq:wtail}
 T_E(x,Z)\ll_E
 \pi(x)\frac{\mathcal H_x^2}{\sqrt{\mathcal L_x}}\,
                   \frac{B}{(\log(2B))^{1/2}} .
\end{equation}
\end{corollary}
\begin{proof}
\step{1}{Bound a multiplicative average uniformly}
Call a prime eligible here if it is outside $S$ and at least five.
For $z\ge1$ and a positive integer $n$ let
\[
 t_z(n)=\prod_{\substack{\ell\mid n,\ \ell\le z\\
                            \ell\ {\rm eligible}}}\ell,
 \qquad R_z^{\rm wt}(n)=\prod_{\ell\mid t_z(n)}r(\ell).
\]
At eligible primes $r(\ell)=1/2+O(\ell^{-1/2})$ and
$0<r(\ell)\le1$, since $\ell\ge5$ gives
$\sqrt{\ell+1}/(2(\ell-1))\le1/2$ and $r_-(\ell)<1/2$.

Let $g$ be a nonnegative multiplicative function with
$g(\ell^k)=g(\ell)\le3$ for all $k\ge1$ and all primes $\ell$.
For $B\ge2$ we claim, with an absolute constant,
\[
 \sum_{n\le B}g(n)\ll B
     \exp\left(\sum_{\ell\le B}\frac{g(\ell)-1}{\ell}\right).
\]
Indeed $\sum_{\ell^k\le u} k\log\ell\ll u$ for $u\ge1$.
The terms with $k=1$ satisfy this by the prime number theorem.
The others contribute $O(\sqrt u(\log(2u))^2)$ by summing
$k\ll\log(2u)$ times the Chebyshev bound at $u^{1/k}$ over
$O(\log(2u))$ possible exponents. This is $O(u)$ as well.
Decomposing $\log n$ by exact prime powers gives
\[
 \sum_{n\le B}g(n)\log n
 \le3\sum_{a\le B}g(a)\sum_{\ell^k\le B/a}k\log\ell
 \ll B\sum_{a\le B}\frac{g(a)}a .
\]
We dropped the restriction $\ell\nmid a$ after using
multiplicativity. For $n>\sqrt B$ divide by $(\log B)/2$.
The smaller $n$ contribute at most $\sqrt B\sum_{a\le B}g(a)/a$.
Finally
\[
 \sum_{a\le B}\frac{g(a)}a
 \le\prod_{\ell\le B}\left(1+\frac{g(\ell)}{\ell-1}\right)
 \ll \exp\left(\sum_{\ell\le B}\frac{g(\ell)}\ell\right).
\]
The last step uses $g(\ell)\le3$ and
$\sum_\ell1/(\ell(\ell-1))<\infty$.
Since $\sum_{\ell\le B}1/\ell=\log\log B+O(1)$, this proves
the claim.

\step{2}{Compute the saving and permit an extra weight}
For $z\ge2$ the prime reciprocal sum gives
\[
 \sum_{\substack{\ell\le z\\\ell\ {\rm eligible}}}\frac1\ell
       =\log\log z+O_E(1),
\]
since the excluded primes form a fixed finite set. The ordinary
prime reciprocal sum used here and in Step~1 follows by partial
summation from $\pi(v)=\Li(v)+O(v/\log^3 v)$, as the integral of
$1/(v\log^3 v)$ from $2$ to infinity converges.
It follows that for $1\le z\le B$,
\[
 \sum_{\ell\le B}\frac{R_z^{\rm wt}(\ell)-1}{\ell}
    =-\tfrac12\log\log(2z)+O_E(1),
\]
using $\sum_\ell\ell^{-3/2}<\infty$ and adjusting the bounded
range of $z$. Hence Step~1 gives
$\sum_{n\le B}R_z^{\rm wt}(n)\ll_E B/(\log(2z))^{1/2}$.
The same bound holds for
$g(n)=R_z^{\rm wt}(n)t_v(n)^{1/\log v}$ when $2\le v\le B$.
Indeed $g(\ell)\le\exp(1)<3$ and the increase in the prime sum
is at most
\[
 \sum_{\ell\le v}\frac{\ell^{1/\log v}-1}{\ell}
 \le\frac{\exp(1)}{\log v}\sum_{\ell\le v}\frac{\log\ell}\ell
 \ll1
\]
by the mean value theorem.

\step{3}{Adapt the cutoff to each cofactor}
Take $2\le B\le\sqrt{\mathcal L_x}$, and let $z_i=B^{2^{-i}}$
for integers $i\ge0$. To each $n\le B$ assign the first index
$i$ for which $t_{z_i}(n)\le\mathcal L_x^{1/4}$. This index
exists since $z_i\to1$. Apply \eqref{eq:btotal} with
$t=t_{z_i}(n)$ and $c=\pm n$. We need the sum of $R_{z_i}^{\rm wt}(n)$
over these assignments. Those with $i=0$ cost at most
$O_E(B/(\log(2B))^{1/2})$ by Step~2.
For any nonempty group with $i\ge1$ set $v=z_{i-1}$. In this
group $v\ge2$ and
$t_v(n)>\mathcal L_x^{1/4}\ge\sqrt B$. Hence
\[
 \begin{aligned}
 \sum_{n\ {\rm assigned\ to}\ i} R_{z_i}^{\rm wt}(n)
 &\le \exp(-2^{i-2})
       \sum_{n\le B}R_{z_i}^{\rm wt}(n)t_v(n)^{1/\log v}\\
 &\ll_E \exp(-2^{i-2})\,2^{i/2}
                      \frac{B}{(\log(2B))^{1/2}} .
 \end{aligned}
\]
Indeed $(\log B)/(2\log v)=2^{i-2}$ and
$\log(2z_i)\ge2^{-i}\log(2B)$. The series of the coefficients
on the last line converges, proving \eqref{eq:wmean} after
including both signs. The range $1\le B<2$ follows from
\eqref{eq:log}.

\step{4}{Preserve multiplicity and read off the endpoint}
For $d>Z$ with $d^2\mid a_p\ne0$, the signed cofactor $a_p/d^2$
has modulus less than $B=2\sqrt x/Z^2$. Each pair consisting
of a prime and its cofactor determines $d$ uniquely. Summing
\eqref{eq:wmean} therefore proves \eqref{eq:wtail}. If $B<1$
the tail is empty.

For example, given a fixed $b>3/4$, set
$Z=x^{1/4}\mathcal L_x^{-1/4}\mathcal H_x^b$.
Then $B=2\sqrt{\mathcal L_x}\mathcal H_x^{-2b}$ and
$\log(2B)\sim\mathcal H_x/2$. Substituting in \eqref{eq:wtail}
gives $T_E(x,Z)\ll_{E,b}\pi(x)\mathcal H_x^{3/2-2b}
=o(\pi(x))$. More generally one may take
$Z=x^{1/4}\mathcal L_x^{-1/4}\mathcal H_x^{3/4}g(x)$ for any
$g(x)\to\infty$. Indeed one may replace $g(x)$ by
$\min(g(x),\mathcal H_x)$ for an upper bound by monotonicity.
Then $\log(2B)\sim\mathcal H_x/2$ still holds and the relative
bound is $O_E(\min(g(x),\mathcal H_x)^{-2})$.
\end{proof}

\subsection{A simultaneous signed test}

When the root $d$ of a square divisor of $a_p$ is large, the
cofactor $c=a_p/d^2$ is small. Summing the estimates over $c$
counts every such divisor with its multiplicity. We sharpen the
average in Corollary~\ref{cor:wmean} for $|c|$ bounded by a fixed
power of $L=\log x$. Put $H=\log L$.

For an odd prime $v\nmid a_p$, the relation $a_p=cd^2$
gives $v\nmid cd$ and $\lambda_v(a_p)=\lambda_v(c)$.
We use these quadratic characters of nonzero trace residues at several
auxiliary primes simultaneously. At the primes $\ell\mid c$, the
prescribed splitting types instead depend on $\lambda_\ell(-p)$,
as in Proposition~\ref{prop:branch}.
A test on the eigenlines has small Fourier coefficients, and a
log-free zero-density estimate lets us bound the sum over Hecke
characters in terms of the largest coefficient. The exceptional
set of primes for which too few tests contribute is independent
of $c$. This permits us to sum its contribution only once.

\begin{theorem}[An unconditional mean over cofactors]
\label{thm:cofactores6}
Fix $0<\epsilon\le 1/10$ and $A\ge 1/2$. Uniformly for
$L^\epsilon\le B\le L^A$,
\begin{equation}\label{eq:cofmean6}
 \sum_{1\le |c|\le B} N_c(x)
 \ll_{E,\epsilon,A} \pi(x)\frac{B\sqrt{H\log H}}{\sqrt L}.
\end{equation}
For $Z\ge1$ with $B=2\sqrt x/Z^2$ in this range, the same bound
holds for $T_E(x,Z)$, counting all multiplicities. In particular,
\begin{equation}\label{eq:cofend6}
 Z=x^{1/4}L^{-1/8}H^{7/8}(\log H)^{1/4}
 \quad\Longrightarrow\quad
 T_E(x,Z)\ll_E \pi(x)L^{-1/4}H^{-5/4}.
\end{equation}
\end{theorem}

Here $c$ runs over all signed integers in the indicated range,
so the same square class may occur more than once.
In the common range this saves a factor of order $H/\sqrt{\log H}$
over \eqref{eq:wmean}. The endpoint in \eqref{eq:cofend6} can
replace the upper endpoint of the event in \eqref{eq:signwindow}
with the same order of error. For convergence alone,
Proposition~\ref{prop:witness} reaches smaller endpoints.
The exceptional set matters for the average in
\eqref{eq:cofmean6}. The proof does not give the analogous gain
in the supremum over $c$.

\subsection{Balancing eight cells on the diagonal torus}

For each sufficiently large prime $v\notin S$, partition the
pairs $(s,t)\in(\F_v^\times)^2$ with $s\ne\pm t$ by the three
signs
\[
 \big(\lambda_v(s),\lambda_v(t),\lambda_v(s+t)\big).
\]
Each cell has $(v-1)^2/8+O(v)$ elements. Indeed, fixing the
third sign gives one of the two functions in Step~1 of
Lemma~\ref{lem:logmoment}, of mean $1/2+O(1/v)$ and with three
nontrivial real coefficients of size $O(1/v)$. Multiplication
by the two indicators specifying the first two signs gives the count.

In each cell retain $k_v$ elements, where $k_v$ is the largest
multiple of $v-1$ at most the smallest of the eight counts. We
choose the union $A_v$ of the retained pairs to be symmetric and
invariant under common square scalars. The orbits of these scalars
have size $(v-1)/2$. In a cell with the first two signs equal,
interchange pairs distinct orbits, since an invariant orbit would
require $s=\pm t$. The cells with unequal first two signs are
interchanged in pairs. Taking pairs of orbits in the first case
and making the selections in the second case correspond under
interchange gives the required set. Fix the choices independently
of the cofactor.

Define two functions on the diagonal torus by
\[
 h_v(s,t)=\tfrac12\one_{A_v}(s,t),\qquad
 f_v(s,t)=\lambda_v(s+t)h_v(s,t).
\]
Write $W_v^\circ$ and $F_v^\circ$ for their sums over stable lines,
respectively, using the scalars on the line and the quotient as
in Lemma~\ref{lem:fourier}. Only matrices with two distinct
eigenvalues in $\F_v$ contribute. Symmetry gives
\[
 W_v^\circ\in\{0,1\},\qquad
 F_v^\circ(g)=\lambda_v(\tr g)W_v^\circ(g),\qquad
 (F_v^\circ)^2=W_v^\circ .
\]
In particular $W_v^\circ$ vanishes at trace zero. The superscript
distinguishes this indicator from the divisibility majorant
$W_v$ of \sref{sec:perm}. We use the normalized Fourier
coefficients of \sref{sec:mixed} and write
$\|\widehat k\|_\infty=\max_\chi|\widehat k(\chi)|$ for any
function $k$ on a finite abelian group.

\begin{lemma}\label{lem:coffourier6}
The mean of $h_v$ and that of $W_v^\circ$ equal
$\mu_v=4k_v/(v-1)^2=1/2+O(1/v)$. All nontrivial real coefficients
of $h_v$ and all real coefficients of $f_v$ vanish. Moreover
\[
 \|\widehat h_v\|_\infty\le\mu_v,\qquad
 \|\widehat f_v\|_\infty\le\frac{1}{2\sqrt v}+O(1/v).
\]
Both Fourier norms in $\ell^1$ are at most $v$.
\end{lemma}
\begin{proof}
The statements for real characters follow by summing in the eight
cells, since a real character is a product of powers of the first
two signs. Induction preserves the mean. The estimate for $h_v$
follows by positivity, and the $\ell^1$ bounds by Parseval and
Cauchy--Schwarz on the torus.

For $f_v$ we may replace it by $\lambda_v(s+t)/2$ on the whole
torus with a change $O(1/v)$ in each coefficient, since the omitted
set has size $O(v)$. Write $s=ut$. At a pair of characters
$(\alpha,\beta)$ the new coefficient is
\[
 \frac{\one_{\alpha\beta=\lambda_v}}{2(v-1)}
   \sum_{u\in\F_v^\times}\lambda_v(1+u)\overline{\alpha(u)} .
\]
For completeness the squared modulus of the last sum is
$\sum_{z\ne0}\overline{\alpha(z)}C(z)$ with
\[
 C(z)=\sum_{u\ne0}\lambda_v(1+zu)\lambda_v(1+u).
\]
We have $C(1)=v-2$. For $z\ne1$ the map
$u\mapsto(1+zu)/(1+u)$ sends $\F_v\setminus\{0,-1\}$
bijectively onto $\F_v\setminus\{1,z\}$, whence
$C(z)=-1-\lambda_v(z)$. Thus the squared modulus equals
$v-(v-1)(\one_{\alpha=1}+\one_{\alpha=\lambda_v})\le v$.
This proves the last remaining assertion. The Fourier coefficients
used here also apply on the quotient by common square scalars
by invariance.
\end{proof}

\subsection{Summing the zeros before estimating the coefficients}

The next estimate permits a larger degree than
Lemma~\ref{lem:logregion}. We shall use it even when the character
at a possible exceptional zero is unknown. Let $J/K$ be an abelian
extension inside $L_m$, with $m\le L^2$, and put $n=[K:\Q]$.
For a function $k$ on $\Gal(J/K)$, let $U_k$ denote its inflation
to $\Gal(L_m/K)$ followed by induction to $\Gamma_m$.

\begin{lemma}[A bound in the maximum Fourier norm]
\label{lem:cofdensity6}
There exists $b_E^{\rm dens}>0$ such that, if
$n\le b_E^{\rm dens}L/H$, then uniformly in $m,J,K,k$ as above
and $\sqrt x\le X\le x$,
\begin{equation}\label{eq:cofdensity6}
 \left|\sum_{\substack{p\in\primes\\p\nmid m}}
      w_X(p)U_k(g_{m,p})\right|
 \ll_E X\|\widehat k\|_\infty .
\end{equation}
\end{lemma}
\begin{proof}
Put $T=L^4$ and
$\mathfrak C=n^n\Delta_K\max_\chi\Nm\fcond_\chi$ as in the proof
of Lemma~\ref{lem:logregion}. By \eqref{eq:cond} and
Lemma~\ref{lem:rd},
\[
 \log(\mathfrak C T^n)\ll_E nH .
\]
The log-free density estimate of Thorner and Zaman
\cite[Theorem~3.2 and (3-1)--(3-5)]{TZ19} gives an absolute
$c_5>0$ such that, for $0<\sigma<1$,
\[
 \sum_\chi N(\sigma,T,\chi)
       \ll (\mathfrak C T^n)^{c_5(1-\sigma)} .
\]
The sum is over the primitive Hecke characters associated
with $J/K$. The counting function includes multiplicity,
$\sigma<\Re\rho<1$ and $|\Im\rho|\le T$. We only use the
estimate without the zero repulsion factor, as in the first
display of the proof of the cited theorem. The possible simple
exceptional zero can also be counted separately at cost one,
absorbed since $\mathfrak C T^n\ge1$. The bound at $\sigma=0$
follows by a limit. Choose $b_E^{\rm dens}$ small enough that
$c_5\log(\mathfrak C T^n)\le L/4\le(\log X)/2$.
Grouping the low zeros by $j\le(1-\Re\rho)\log X<j+1$,
$j\ge0$ integral, gives
\[
 \sum_\chi\sum_{\substack{\rho\\|\Im\rho|\le T}}
        |X^\rho\widehat w(\rho)|
 \ll_w X\sum_{j\ge0}\exp(-j+(j+1)/2)\ll_w X .
\]
Here the density bound uses $\sigma=\max(0,1-(j+1)/\log X)$.
In particular an exceptional zero, if present, has already
been counted.

The remaining zeros for each character contribute
$\ll_w XT^{-3}(\log Q_\chi+n)\ll_E XL^{-11}$ by
\eqref{eq:zeros} at height zero and the decay
$|\widehat w(\rho)|\ll_w(1+|\Im\rho|)^{-5}$. Indeed
$Q_\chi=\Delta_K\Nm\fcond_\chi$ has logarithm $O_E(L)$.
There are at most $[L_m:\Q]\le m^4\le L^8$ characters.
In \eqref{eq:shift} the pole at one occurs only once.
The residue at zero and the vertical integral cost
$O_w(n+X^{-1/2}(\log Q_\chi+n))$ per character.
The degree-one comparison in Lemma~\ref{lem:ind} and
\eqref{eq:discard} costs
$O_E(n(\sqrt X+1+\log m)\log(2X))$ per character.
Even after multiplication by $L^8$ these latter errors are
$o_E(X)$ since $X\ge\sqrt x$. Fourier inversion now gives
\eqref{eq:cofdensity6}. Only the unconditional formula
\eqref{eq:shift}, before any zero hypothesis is inserted, was used.
\end{proof}

\subsection{A common exceptional set}

Fix $\epsilon$ as in Theorem~\ref{thm:cofactores6} and put
\[
 a_0=\epsilon/1000,\qquad R=H^{100/\epsilon}.
\]
For $p\in\primes$, $p\ne v$, abbreviate
$W_v^\circ(g_{v,p})$ to $W_v^\circ(p)$, and use the same
convention for $F_v^\circ$. Set both values to zero at $p=v$.
For a squarefree integer $n$ with all prime factors greater than $R$, put
$W^\circ(n,p)=\prod_{v\mid n}W_v^\circ(p)$.
All those factors lie outside $S$ for large $x$.

\begin{lemma}\label{lem:comun6}
For all sufficiently large $x$, all but
$O_{E,\epsilon}(\pi(x)L^{-1/2+\epsilon/4})$ good primes $p$
in $(\sqrt x,x]$ satisfy
\begin{equation}\label{eq:cofsupport6}
 \sum_{\substack{Y/2<n\le Y,\ n\ {\rm squarefree}\\
                      v\mid n\ \Rightarrow\ v>R}} W^\circ(n,p)
 \gg_{\epsilon} \frac{Y}{\sqrt{H\log H}}
\end{equation}
simultaneously for
$L^{1/2-2a_0}\le Y\le L^{1/2}$.
The variable $v$ in divisibility conditions runs over primes.
\end{lemma}
\begin{proof}
\step{1}{A comparison for products of the indicators}
Throughout the proof take $\sqrt x\le X\le x$. For a finite
set $P$ of primes greater than $R$ let $K_P$ be the field of a
tuple of lines and $J_P/K_P$ the abelian extension of
\sref{sec:logtail}. Its base degree is $\prod_{v\in P}(v+1)$.
If this degree is at most $L^{1-a_0}$, the proof of
Lemma~\ref{lem:logregion} applies for sufficiently large $x$.
Indeed the logarithmic conductor parameter including height
$L^4$ is $O_E(L^{1-a_0}H)=o(L/H)$.
The proof there uses only the degree bound and the logarithm
of the level. By Lemma~\ref{lem:coffourier6}, the product test
$\prod_{v\in P}h_v$ has zero coefficient at every nontrivial
real character and Fourier norm in $\ell^1$ at most
$\prod_{v\in P}v$. Thus the error $O_E(XL^{-6})$ per character costs
$O_{E,\epsilon}(XL^{-5})$ after multiplication by
$\prod_{v\in P}v\le L^{1-a_0}$.
Removing higher powers and degrees costs less by
\eqref{eq:discard}. Thus
\begin{equation}\label{eq:cofone6}
 \frac1X\sum_{p\in\primes} w_X(p)\prod_{v\in P} W_v^\circ(p)
 \le I_w\prod_{v\in P}\mu_v+O_{E,\epsilon}(L^{-5}).
\end{equation}
The only possible correction has a minus sign and comes from
$\zeta_{K_P}$.

We have equality up to the displayed error if the primes can
be removed successively so that
$v\prod_{u\in P'}(u+1)\le L^{1-a_0}$ at each removal
of $v$ from the current set $P'$. Indeed the identity in Step~5
of Proposition~\ref{prop:tailgain}, obtained by taking products
in \eqref{eq:permid}, forces a real zero of $\zeta_{K_{P'}}$
in $(1-30H/L,1)$ to persist in
$\zeta_{K_{P'\setminus\{v\}}}$ or to have multiplicity at least
two in the ordered-pair field of degree
$v\prod_{u\in P'}(u+1)$. The latter is excluded by simplicity
in Lemma~\ref{lem:logregion} with the degree bound just given.
The former cannot persist to $\Q$.
The empty product in \eqref{eq:cofone6} satisfies the equality
by the prime number theorem, or by the same argument for $\Q$.

\step{2}{High moments on the small blocks}
For each $V=2^jR$, $j\ge0$, with $2V\le L^{2a_0}$, take
\[
 \mathcal U_V(p)=\sum_{V<v\le2V}\frac{W_v^\circ(p)-\mu_v}{v},\qquad
 k=2\left\lfloor\frac{(1/2-\epsilon/20)H}{\log(2V)}\right\rfloor .
\]
This even integer is positive. Each tuple in the $k$th power
has product at most $(2V)^k\le L^{1-\epsilon/10}$.
The line degree for any subset of its distinct prime factors
is at most $(2V)^k(1+1/V)^k\le2L^{1-\epsilon/10}$,
since $k\le H$ and $H/V=o(1)$ uniformly.
Each ordered-pair degree at a removal is at most
$2L^{1-\epsilon/10+2a_0}\le L^{1-a_0}$ for large $x$.
Equality in \eqref{eq:cofone6}
therefore applies. To treat repetitions use, for each $i\ge1$,
\[
 (W_v^\circ-\mu_v)^i=(-\mu_v)^i+
 \big((1-\mu_v)^i-(-\mu_v)^i\big)W_v^\circ .
\]
The absolute coefficient sum is at most three. There are at
most $(2V)^k\le L$ tuples, and $3^k=L^{o(1)}$. Comparison with
independent Bernoulli variables $B_v$ of means $\mu_v$ yields
\[
 \frac1X\sum_{p\in\primes}w_X(p)\mathcal U_V(p)^k
 = I_w\,\E\left(\sum_{V<v\le2V}\frac{B_v-\mu_v}{v}\right)^k
      +O_{E,\epsilon}(L^{-3}).
\]
Every prime with nonzero weight exceeds $L^2$, so these sums
are defined on the entire support, including the portion outside
$(\sqrt x,x]$.

Any tuple with an index occurring once has expectation zero.
The remaining tuples have at most $k/2$ distinct indices. There
are at most $k^{k+1}(2V)^{k/2}$ possibilities, by choosing the
indices and assigning the positions, each with weight at most
$V^{-k}$. By Markov's inequality the sum of $w_X(p)/X$ over
$|\mathcal U_V(p)|>H^{-2}$ is
\[
 \ll_{E,\epsilon} H^{2k}\big(k^{k+1}(2/V)^{k/2}+L^{-3}\big)
 \ll_{E,\epsilon} L^{-1/2+\epsilon/8}.
\]
In fact
\[
 \frac{k}{2}\log V
 \ge \big((1/2-\epsilon/20)H-\log(2V)\big)
            \frac{\log V}{\log(2V)}
 \ge (1/2-0.06\epsilon)H
\]
for large $x$, since $\log(2V)\le2a_0 H$.
The logarithm of $H^{2k}k^{k+1}2^{k/2}$ is at most
$4k\log H\le0.04\epsilon H$, using $\log V\ge(100/\epsilon)\log H$.
The first term thus costs at most $L^{-1/2+\epsilon/10}$,
and $H^{2k}L^{-3}\le L^{-3+0.02\epsilon}$.

\step{3}{A lower bound on the number of large prime factors available}
Take the geometric grid
$V=(5/4)^j L^{1/2-10a_0}$, $j\ge0$, with $5V/4\le L^{1/2-a_0}$,
and write $Q_V$ for the primes in $(V,5V/4]$.
For one prime $q\in Q_V$ the ordered-pair degree is
$q(q+1)\le 2L^{1-2a_0}$. Hence we have equality in
\eqref{eq:cofone6} for singletons. For distinct $q,r\in Q_V$,
the line degree is $\le4L^{1-2a_0}\le L^{1-a_0}$, and the upper bound there
suffices for the product. Expanding the square and using
$|W_q^\circ-\mu_q|\le1$ on the diagonal gives
\[
 \frac1X\sum_{p\in\primes}w_X(p)
 \left(\sum_{q\in Q_V}(W_q^\circ(p)-\mu_q)\right)^2
 \ll_{E,\epsilon} |Q_V|+|Q_V|^2L^{-5}.
\]
Since $\mu_q\ge1/3$ and $|Q_V|\asymp V/H$, the sum of
$w_X(p)/X$ where fewer than $|Q_V|/6$ of these indicators
equal one is $\ll_{E,\epsilon} H L^{-1/2+10a_0}$.

For both steps, sum over the $O(H)$ intervals and over
$X=x/2^i>\sqrt x$, $i\ge0$. On $(X/2,X]\cap(\sqrt x,x]$
we have $w_X(p)\ge L/2$, and $\sum_X X\le2x$. The prime
number theorem thus gives a single exceptional set of the
asserted size. This set depends on the grid and the choices of
$A_v$, and is independent of $Y$ and the cofactor.

\step{4}{Construct products in the required interval}
Fix $p$ outside this set. Let $\mathcal V$ consist of the
small blocks of Step~2 wholly contained in $(R,L^{a_0/10}]$,
and $\mathcal S$ of those wholly contained in
$(L^{a_0},L^{2a_0}]$, in each case taking the primes of the blocks.
Summing the block estimates, using $\mu_v=1/2+O(1/v)$ and
partial summation from the prime number theorem, gives
\[
 \sum_{v\in\mathcal V}\frac{W_v^\circ(p)}v
 =\tfrac12\log\frac{(a_0/10)H}{\log R}+O(1),\qquad
 \sum_{s\in\mathcal S}\frac{W_s^\circ(p)}s
 =\tfrac12\log2+o(1).
\]
The omitted end blocks in the second sum cost $O_\epsilon(1/H)$.
The product $\prod_{v\in\mathcal V}(1+W_v^\circ(p)/v)$ is
$\asymp_\epsilon\sqrt{H/\log H}$. Normalizing its expansion to
a probability distribution on squarefree products $u$, we have
$\E\log u\le\sum_{v\le L^{a_0/10}}(\log v)/v\le a_0 H/10+O(1)$.
At least half the weight has $u\le L^{5a_0}$ by Markov's inequality.

Append one prime $s\in\mathcal S$ with $W_s^\circ(p)=1$.
Each resulting $d=us$ uniquely determines $s$, and
$L^{a_0}<d\le L^{7a_0}$. For any $Y$ in the statement,
$Y/(2d)>L^{1/2-10a_0}$ and $Y/d\le L^{1/2-a_0}$ for large $x$.
The interval $(Y/(2d),Y/d]$ contains a full block from Step~3,
since $(5/4)^2<2$. It thus supplies $\gg Y/(dH)$ primes $q$
with $W_q^\circ(p)=1$. Each product $n=dq$ is squarefree
and $q$ is its unique largest prime. Summing over $u$ and $s$
with $W^\circ(u,p)W_s^\circ(p)=1$ gives
$\gg_\epsilon(Y/H)\sqrt{H/\log H}$ distinct products as
claimed.
\end{proof}

\subsection{The cost of common factors}

Let $\mathcal I(Y)$ consist of the squarefree integers in
$(Y/2,Y]$ with all prime factors greater than $R$.
For a product of two signed tests, a shared prime removes the
saving of one inverse square root in each test. The resulting
greatest common divisor can be summed at the following cost.

\begin{lemma}\label{lem:cofgcd6}
Uniformly for $L^{1/2-2a_0}\le Y\le L^{1/2}$,
\[
 \sum_{n,n'\in\mathcal I(Y)}
       \frac{\gcd(n,n')}{2^{\omega(nn')}}
 \ll_\epsilon \frac{Y^2}{\sqrt{H\log H}} .
\]
\end{lemma}
\begin{proof}
Let $b(u)=2^{-\omega(u)}$ for squarefree $u$ with all prime
factors above $R$, and zero otherwise, with $b(1)=1$.
For $U\ge R$ Step~1 of Corollary~\ref{cor:wmean} gives
\begin{equation}\label{eq:cofaux6}
 B_0(U):=\sum_{u\le U}b(u)\ll\frac{U}{\sqrt{\log U\log R}}.
\end{equation}
Indeed the multiplicative majorant constant on prime powers
has value zero at primes up to $R$ and $1/2$ above $R$. Its
exponent in that step is
$-\tfrac12\log\log U-\tfrac12\log\log R+O(1)$.
For $1\le U<R$ we have $B_0(U)=1$.

Writing $h=\gcd(n,n')$ gives three pairwise coprime factors
$h,n/h,n'/h$. On dropping the coprimality and lower size
restrictions, the required sum is bounded by
\[
 \sum_{h\le Y}h b(h) B_0(Y/h)^2 .
\]
The terms $h>Y/R$ cost at most $Y B_0(Y)$, which suffices by
\eqref{eq:cofaux6}. The rest are bounded by a constant times
\[
 \frac{Y^2}{\log R}\sum_{h\le Y/R}\frac{b(h)}{h\log(Y/h)} .
\]
For $h\le\sqrt Y$ the sum here is
$\ll H^{-1}\sqrt{H/\log R}$, using the Euler product
$\prod_{R<v\le\sqrt Y}(1+1/(2v))$ for the sum of $b(h)/h$.
For $\sqrt Y<h\le Y/R$ use intervals
$Ye^{-j-1}<h\le Ye^{-j}$. By \eqref{eq:cofaux6}, in every
nonempty interval the sum of $b(h)/h$ is
$\ll 1/\sqrt{H\log R}$ since $\log(Ye^{-j})\gg H$.
The remaining weights $1/j$ sum to $O(\log H)$.
As $\log R=(100/\epsilon)\log H$, the claim follows.
\end{proof}

\subsection{The signed second moment with a prescribed splitting type}

Retain only primes $p\in(\sqrt x,x]$ outside the exceptional
set of Lemma~\ref{lem:comun6}, denoting the resulting counts
by a superscript $\circ$. Let $t=t_+t_-\mid c$ be as in
Proposition~\ref{prop:branch}, with $t\le L^{a_0}$. Recall that
\[
 e=\prod_{\ell\mid t_+}(\ell+1)\prod_{\ell\mid t_-}\ell(\ell-1),
 \qquad
 \eta=\prod_{\ell\mid t_+}\frac1{2(\ell-1)}
             \prod_{\ell\mid t_-}\frac1{2(\ell+1)} .
\]
\begin{proposition}\label{prop:ramas6}
Uniformly in the above parameters,
\[
 N_c^\circ(x;t_+,t_-)
    \ll_{E,\epsilon}\pi(x)\eta\sqrt e\,
                      \frac{H\sqrt{\log H}}{\sqrt L}.
\]
\end{proposition}
\begin{proof}
\step{1}{Use the base and the auxiliary products}
In Steps~1--3 of Proposition~\ref{prop:branch} the function
$U_\circ$ is induced from an abelian quotient over $K_\circ$
of degree $[K_\circ:\Q]=e\le t^2$. It is nonnegative and at
least one on the prescribed splitting type with trace zero
modulo $t$. The function $k_\circ$ on the quotient has
$\|\widehat k_\circ\|_\infty\le2\eta$. This last inequality uses
the single subgroup of order at most two in the product.

For a sufficiently small fixed $\xi>0$ depending only on $E$, put
\[
 Y=\xi\sqrt{\frac L{eH}},\qquad M=\frac Y{\sqrt{H\log H}},
 \qquad
 \mathcal I_t=\{n\in\mathcal I(Y):(n,t)=1\}.
\]
The range in Lemma~\ref{lem:comun6} holds for all sufficiently
large $x$, since $e\le L^{2a_0}$. Set $\sigma_v=\lambda_v(c)$
if $v\nmid c$ and $\sigma_v=1$ otherwise. Use the sum
\[
 S_c(p)=\sum_{n\in\mathcal I_t}\prod_{v\mid n}
                         \big(\sigma_v F_v^\circ(p)\big).
\]
At $a_p=cd^2$ we have $\sigma_v F_v^\circ(p)=W_v^\circ(p)$,
including $v\mid cd$, when both sides vanish. Deleting products
with $(n,t)>1$ removes only zero terms on these primes, since
$t\mid c$. Hence $S_c(p)\gg_\epsilon M$ for every prime counted
by $N_c^\circ(x;t_+,t_-)$.

\step{2}{Estimate one pair of products}
For $n,n'\in\mathcal I_t$, write $h=\gcd(n,n')$ and $m_0=nn'/h$.
The factors of the product of the two summands in $S_c$ are
$W_v^\circ$ at $v\mid h$ and $\sigma_v F_v^\circ$ at $v\mid m_0/h$.
With $U_\circ$ included, this product is induced from the tensor
product of $k_\circ$ and the corresponding torus functions.
Indeed \eqref{eq:indep} gives a direct product at level $tm_0$
and the fixed cosets are independent choices in the separate
coordinates. The upper and base fields are the composita of
$J_\circ,K_\circ$ with the respective fields for the tuple of
lines at the primes dividing $m_0$.

The level satisfies $tm_0\le tY^2\le L^2$ and the base has degree
\[
 e\prod_{v\mid m_0}(v+1)\le 2eY^2=2\xi^2L/H .
\]
Here $\omega(m_0)=O(H)$ and $v>R$, so
$\prod_{v\mid m_0}(1+1/v)\le2$ for large $x$.
Choose $2\xi^2\le b_E^{\rm dens}$ from Lemma~\ref{lem:cofdensity6}.
By Lemma~\ref{lem:coffourier6}, the largest absolute Fourier
coefficient of the product is bounded by
\begin{align*}
 &2\eta
 \prod_{v\mid h}\left(\frac12+O(1/v)\right)
 \prod_{v\mid m_0/h}\frac{1/2+O(v^{-1/2})}{\sqrt v}\\
 &\hspace{20mm}\ll \eta\,2^{-\omega(nn')}\frac{h}{\sqrt{nn'}}
 \ll \frac{\eta}{Y}\,\frac{h}{2^{\omega(nn')}} .
\end{align*}
The implied constant is uniform since the product of the
relative error factors is $\exp(O(H/\sqrt R))$.
This bound includes the case $n=n'$.

\step{3}{Sum the estimates}
Apply \eqref{eq:cofdensity6} and
Lemma~\ref{lem:cofgcd6} to obtain
\[
 \sum_{\substack{p\in\primes\\p\nmid t}} w_X(p)U_\circ(g_{t,p})S_c(p)^2
 \ll_{E,\epsilon} \frac{\eta X}{Y}
       \sum_{n,n'\in\mathcal I(Y)}
                 \frac{\gcd(n,n')}{2^{\omega(nn')}}
 \ll_{E,\epsilon} \eta XM .
\]
Every prime of nonzero weight exceeds $L^2$ and is therefore
coprime to each level $tm_0$ used in the expansion. All summands
on the left are nonnegative, so the lower bound in Step~1 yields an upper
bound for the retained target primes on each dyadic interval.
Dividing by a constant times $LM^2$ and summing over
$X=x/2^i>\sqrt x$ gives $\ll_{E,\epsilon}\pi(x)\eta/M$.
Substitution of $Y$ proves the proposition.
\end{proof}

\subsection{Averaging and counting multiplicities}
\begin{proof}[Proof of Theorem~\ref{thm:cofactores6}]
\step{1}{Choose a divisor for each cofactor}
Summing the proposition over splitting types replaces
$\eta\sqrt e$ by $\prod_{\ell\mid t}r(\ell)$ with $r$ as in
\sref{sec:weighted}. Use $t_z(n)$ and $R_z^{\rm wt}(n)$ from
Corollary~\ref{cor:wmean}. Steps~1 and~2 there give
\[
 \sum_{n\le B}R_z^{\rm wt}(n)t_u(n)^{1/\log u}
       \ll_E B/\sqrt{\log(2z)}
       \qquad (1\le z\le B,\ 2\le u\le B)
\]
and the same estimate without the extra factor. These are
multiplicative estimates for arbitrary $B\ge2$, before the
size restriction of Step~3 there.

For $z_i=B^{2^{-i}}$, assign $n=|c|$ to the first index $i$
with $t_{z_i}(n)\le L^{a_0}$ and use $t=t_{z_i}(n)$.
For $i\ge1$ a nonempty group has $u=z_{i-1}\ge2$ and
$t_u(n)>L^{a_0}\ge B^{a_0/A}$. Its contribution to the sum of
$R_{z_i}^{\rm wt}(n)$ is
\[
 \ll_E \frac{B}{\sqrt{\log(2B)}}\,
   2^{i/2}\exp\big(-(a_0/A)2^{i-1}\big).
\]
Together with the unweighted bound for $i=0$ this gives
$O_{E,\epsilon,A}(B/\sqrt H)$ since $\log B\ge\epsilon H$.
Applying Proposition~\ref{prop:ramas6} for both signs proves
\eqref{eq:cofmean6} on the retained primes.

\step{2}{Restore the exceptional primes only once}
For a fixed prime with $a_p\ne0$ write $a_p=c_0D^2$ with $c_0$
signed and squarefree. Every possible cofactor is $c_0u^2$
where $u\mid D$ and $u\le\sqrt B$. By the common exceptional
set in Lemma~\ref{lem:comun6} the total omitted contribution is
\[
 \ll_{E,\epsilon}\sqrt B\big(\sqrt x+\pi(x)L^{-1/2+\epsilon/4}\big)
 \ll_{E,\epsilon}\pi(x)B L^{-1/2}
\]
since $\sqrt B\ge L^{\epsilon/2}$. This proves
\eqref{eq:cofmean6}. Hasse's bound gives
$|a_p/d^2|<2\sqrt x/Z^2$ for $d>Z$, and each cofactor determines
at most one positive $d$ at a fixed prime. The bound for $T_E$
follows. Finally $B=2L^{1/4}H^{-7/4}(\log H)^{-1/2}$ in
\eqref{eq:cofend6}, so we may take $\epsilon=1/10$ and $A=1/2$.
This proves the stated rate. Here $Z>y=Y_-(x)$ and
$T_E(x,Z)/M_*(x)\ll_E L^{-1/4}H^{-5/4}\asymp_E1/(UH^{3/2})$
for the $U$ in \eqref{eq:signcuts}. Substituting this bound
in \eqref{eq:signvariable} proves the assertion about
\eqref{eq:signwindow}.
\end{proof}

\section{Other power cutoffs and the squarefree upper bound}\label{app:power-refinements}
The two endpoint estimates in the proof of Theorem~\ref{thm:stripnew}
have different sources. Inequality~\eqref{eq:powerbottom} uses
divisibility by medium squares. Inequality~\eqref{eq:powertop} sums
the large-square cofactor bound. Keeping the two exponents variable gives
the following corollary. The final proposition of this appendix uses only
the projective hypothesis.

\begin{corollary}[Other powers]\label{cor:powergeneral}
Assume \eqref{eq:H} at $\beta=\gamma=\sigma$ and fix
\[
 0<u<\frac{1-\sigma}{3},\qquad \frac{\sigma}{4}<v<\frac14.
\]
Then \eqref{eq:powerTV} and \eqref{eq:powerA} hold at
$y=x^u$, $Z=x^v$ with some positive exponent in place of
$\eta_0$, depending on $\sigma,u,v$. In particular the boundary
$7/8$ of \cite[Theorem~1.1]{Hu} permits every fixed
$0<u<1/24$ and $7/32<v<1/4$.
\end{corollary}
\begin{proof}
Choose $b$ strictly between zero and $\min(u,(1-\sigma)/6)$
and use $T=x^b$ in the proof of Theorem~\ref{thm:stripnew}. All three exponents of
\eqref{eq:powerinv}
are negative before the $\epsilon$ loss. Take $\epsilon$ smaller
than their absolute values. The two terms of
\eqref{eq:powerbottom} tend to zero with a power saving since
$1-\sigma-3u>0$. At the upper end take the loss in
\eqref{eq:cofactor} smaller than both $(1-\sigma)/2$ and
$2(v-\sigma/4)$. The bound \eqref{eq:powertop} now saves a
fixed power upon normalization. Step~4 of the proof of Theorem~\ref{thm:stripnew}
gives both statements after decreasing the exponent to absorb
logarithms. If $Z\le y$, the same argument bounds all of
$\mathscr T_y$ by the upper tail and the interval event is empty.
\end{proof}

\subsection{A sharper upper bound by separating prime pairs}

To sharpen \eqref{eq:powerupper}, we test for prime squares
through the prime cutoff $U$ and invert up to a larger bound $V$.
When we multiply the prime factors of a divisor in decreasing
order, the first partial product exceeding $V$ can exceed
$V^{3/2}$ only if it consists of two primes.

\begin{proposition}\label{prop:pairpower}
Assume only the projective hypothesis at $\beta=\sigma<1$.
For $\alpha=(1-\sigma)/7$ and $U=x^\alpha$,
\begin{equation}\label{eq:pairpowertv}
 d_{\rm TV}(\mathbb P_{x,U},\rho_E)\asymp_{E,\sigma}\frac{1}{U\log x}.
\end{equation}
In particular, under the projective hypothesis at $\sigma=0.8734$
as suggested by \cite[Theorem~1.1]{LiuSel} and
\cite[Theorem~7.33]{LiuMix}, one has the one-sided estimate
\begin{equation}\label{eq:pairpowerupper}
 \sfcount(x)\le\delta_E\pi(x)
       +O_E\left(\frac{x^{34367/35000}}{(\log x)^2}\right).
\end{equation}
\end{proposition}
\begin{proof}
\step{1}{Use a longer inversion}
In this proof implicit constants may depend on the fixed $\sigma$.
Put $V=U(\log x)^2$. We compare $F^{\le V}$ on $D_U(a_p)$ and
$D_U(\tr g)$ for arbitrary $|F|\le1$. Only $r\le V$ with all prime
factors at most $U$ enter the two sums. For these $r$ the relevant
conditions are $r^2\mid a_p$ and $r^2\mid\tr g$, respectively.
Since $V^2\le x^2$ for large $x$, as in Step~2 of the proof of
Lemma~\ref{lem:powerinversion}, the discrepancy in the two
expectations, multiplied by $M_*(x)$, is
\[
 \ll_E (x^\sigma V^5+x^{(1+\sigma)/2}V)(\log x)^3
       =\frac{x(\log x)^{13}}{U^2}+\frac{x(\log x)^5}{U^{5/2}}
       \ll_E \frac{x}{U(\log x)^2}.
\]
Here $x^\sigma=x/U^7$ and $x^{(1+\sigma)/2}=x/U^{7/2}$,
and $U$ grows faster than every fixed power of $\log x$.
This bound includes the change of main term from $\Li(x)$
to $M_*(x)$, since $\sum_r\tau(r)\nu(r^2)<\infty$.
On the Haar side, summing over the omitted divisors gives
an expected absolute loss
$\ll_E\sum_{r>V}\tau(r)/r^2\ll(1+\log V)/V\ll 1/(U\log x)$.
Restoring the primes above $U$ to the Haar variable costs at
most $2\sum_{\ell>U}\nu(\ell^2)\ll_E1/(U\log x)$.

\step{2}{Sum the first crossings on primes}
Apply \eqref{eq:crossing} to $D_U(a_p)$ with $j=1$.
Every crossing index is
$s=nq$ with $n\le V$, $q$ the smallest prime of $s$ and
$V<s\le VU$. Since $V>U$, $n>1$. The expected loss multiplied
by $M_*(x)$ is at most the sum of $2^{\omega(s)}\Pi_{s^2}(x)$
over all such $s$ supported on primes through $U$. Indeed, for
a fixed trace the crossing products are distinct, and each
divides $D_U(a_p)$, so its square divides $a_p$.
Now $VU\le x^{1/4}$ for large $x$ since $\alpha\le1/14$.
By \eqref{eq:modupper}, absorbing the $\sqrt x$ term into
$x^\sigma s^2 A(s^2)$, the contribution from the first main
term is
\[
 \ll_E \frac{x}{\log x}\sum_{s>V}
           \frac{2^{\omega(s)}A(s^2)}{s^2}
 \ll_E \frac{x(1+\log V)}{V\log x}.
\]
For the last inequality, define the nonnegative multiplicative
function $f(s)=2^{\omega(s)}A(s^2)$. Let $h$ be multiplicative,
supported on squarefree integers, with $h(2)=18$ and
$h(\ell)=4/(\ell-1)$ at odd primes. For $k\ge1$ we have
\[
 f(\ell^k)=2+4/(\ell-1)\le (k+1)+kh(\ell)\quad(\ell>2),
 \qquad f(2^k)=6(1+2k)\le(k+1)+18k .
\]
Thus $f(s)\le\sum_{d\mid s}h(d)\tau(s/d)$. Summing first over
$s/d$ gives, for $t\ge1$,
\[
 \sum_{s\le t}f(s)
 \le t(1+\log t)\sum_{d\le t}\frac{h(d)}d\ll t(1+\log t),
\]
since $\prod_{\ell}(1+h(\ell)/\ell)$ converges.
Summing this bound over $(2^iV,2^{i+1}V]$ with weights at most
$(2^iV)^{-2}$ proves the claimed tail estimate.

\step{3}{Separate the two types of index in the error term}
If $n$ is prime, the index is the product of two primes through
$U$, possibly equal. The weight $f(s)$ is bounded on these
products, so their contribution to the error is
\[
 \ll_E x^\sigma\left(\sum_{\ell\le U}\ell^2\right)^2
 \ll_E \frac{x^\sigma U^6}{(\log U)^2}
 \ll_E \frac{x}{U(\log x)^2}.
\]
If $n$ is composite, $q$ is no larger than its least prime factor,
so $q\le\sqrt n$ and $s\le V^{3/2}$. These indices contribute
$\ll_E x^\sigma V^{9/2}(1+\log V)$ by the preceding mean bound.
This is $o(x/(U(\log x)^2))$ since $x^\sigma=x/U^7$.
After division by $M_*(x)\asymp x/\log x$, both types of index
together contribute $O_E(1/(U\log x))$. Combining with Step~1
and taking indicator tests proves the upper bound in
\eqref{eq:pairpowertv}.

\step{4}{Test for an omitted prime and for the atom at one}
For the lower bound, $D_U(a_p)$ cannot equal a prime in
$(U,2U]$. For each such prime $\ell$ outside $S$,
Equation~\eqref{cor:outside} gives
$\rho_E(\ell)=\delta_E/(\ell^2 b_\ell)\ge\delta_E/\ell^2$.
The total Haar mass of these primes is at least
$\delta_E(\pi(2U)-\pi(U))/(4U^2)$ for $U>\max S$, which is
$\gg_E1/(U\log x)$ by the prime number theorem and $\delta_E>0$.
Testing this set gives the other direction of \eqref{eq:pairpowertv}.
The event $D_U(a_p)=1$ contains every squarefree trace of good
reduction. Multiply its upper bound by $M_*(x)\le\pi(x)$ and
use $\pi(x)\ll x/\log x$ and $1-(1-0.8734)/7=34367/35000$ to obtain
\eqref{eq:pairpowerupper}.
\end{proof}

\section{High prime powers in the trace}\label{sec:highpowers}

As $k$ increases, the range of primes $\ell$ for which we still
need to control $\ell^k\mid a_p$ shrinks. We obtain the joint
distribution of the $k$th-power parts for all $k\ge11$ and a
positive lower density of $k$th-power-free traces for each
$7\le k\le10$. Throughout this section we assume
$\mathcal Z(K,8749/10000)$ for every number field $K$, as in
\cite[Theorem~17.1 and Corollary~19.2(1)]{Liu}, and write
$\sigma=8749/10000$. For powers of order $j>2$ the test below
uses the full diagonal group at the auxiliary primes and may
require fields beyond the families in \eqref{eq:fields}.

\subsection{A cofactor estimate for powers of any fixed order}

For a fixed integer $j\ge2$ and $c\in\Z\setminus\{0\}$, put
\[
 N_{c,j}(x)=\#\{p\in\primes:p\le x,\ a_p=cd^j
                     \text{ for some }d\in\N\},\qquad
 m=m(c)=\prod_{\ell\notin S}\ell^{v_\ell(c)} .
\]
We keep the full signed $c$ in the power residue test, but require
divisibility only by $m$. This separates the cost of primes in $S$
when adding the bounds.

\begin{lemma}\label{lem:powercofactor}
Assume $\mathcal Z(K,0.8749)$ for all number fields $K$.
If $0<\epsilon<(1-\sigma)/2$, then uniformly in $c\ne0$ with
$m=m(c)\le x^{(1-\sigma)/2-\epsilon}$,
\begin{equation}\label{eq:powercofactor}
 N_{c,j}(x)\ll_{E,j,\epsilon}
       \frac{A(m)}{\sqrt m}\,x^{(3+\sigma)/4}.
\end{equation}
Consequently, for fixed $\eta>0$ and $R\ge x^{\sigma/(2j)+\eta}$,
\begin{equation}\label{eq:powertail}
 \sum_{\substack{p\in\primes,\ p\le x\\a_p\ne0}}
      \ \sum_{\substack{d>R\\d^j\mid a_p}}1
 \ll_{E,j,\eta} \frac{x^{1+\sigma/4}}{R^{j/2}} .
\end{equation}
The inner sum runs over positive integers, including composite ones.
\end{lemma}
\begin{proof}
\step{1}{Test the power residue class}
Use primes $v\ge5$ outside $S$ with $v\nmid c$ and $v\equiv1\pmod j$.
For $(s,t)\in\mathcal T_v=\F_v^\times\times\F_v^\times$ put
\[
 h^{(j)}_{v,c}(s,t)
 =\one_{s\ne t}\one_{s+t\ne0}
    \one_{(s+t)/c\notin(\F_v^\times)^j},\qquad
 b^{(j)}_v=\left(1-\frac1j\right)\frac{v-3}{v-1}.
\]
For every prescribed nonzero sum there are $v-3$ ordered pairs of
distinct nonzero summands. Exactly $(v-1)/j$ of the nonzero sums
belong to $c(\F_v^\times)^j$, so the mean is $b^{(j)}_v\ge1/4$.
An allowed Fourier character $(\alpha,\xi)$ has $\alpha\xi$
trivial on $j$th powers by invariance under common $j$th power
scalars. For each of the $v-1$ choices of $\alpha$, the character
$\alpha\xi$ factors through the quotient of order $j$ and has
at most $j$ choices. Cauchy--Schwarz on this support and Parseval,
using $|h^{(j)}_{v,c}|\le1$, give
$\|\widehat h^{(j)}_{v,c}\|_1\le\sqrt{j(v-1)}$.

For $g\in G_v$ and a $g$-stable line $L$, let $s_L,t_L$ be the
scalars induced by $g$ on $L$ and $\F_v^2/L$, respectively.
As in \sref{sec:mixed}, put
\[
 B^{(j)}_{v,c}(g)=\sum_{L:\,gL=L} h^{(j)}_{v,c}(s_L,t_L),
 \qquad V^{(j)}_{v,c}(g)=b^{(j)}_v-B^{(j)}_{v,c}(g).
\]
Given that a uniform $g$ fixes a specified line, its two diagonal
entries in an adapted basis are uniform on $\mathcal T_v$.
Each of the $v+1$ lines is fixed with probability $1/(v+1)$.
Thus $V^{(j)}_{v,c}$ has mean zero.
Only matrices with two distinct eigenvalues can contribute to
$B^{(j)}_{v,c}$, with at most two lines, so $|V^{(j)}_{v,c}|\le2$.
If $\tr g=cu^j$ in $\F_v$, every term of $B^{(j)}_{v,c}$ vanishes
since $s_L+t_L=\tr g$. Thus $V^{(j)}_{v,c}(g)=b^{(j)}_v$ even
when $u=0$. Write $\mathcal V^{(j)}_{v,c}(p)$ for
$V^{(j)}_{v,c}(g_{v,p})$ at good primes $p\ne v$, and set
$\mathcal V^{(j)}_{v,c}(v)=0$.

\step{2}{Estimate a pair of distinct tests}
For $X\ge2$, $m,q,r\le X^2$ and distinct eligible primes $q,r$,
we have
\begin{equation}\label{eq:powerpair}
 \left|\sum_{\substack{p\in\primes\\p\nmid m}}w_X(p)W_m(g_{m,p})
     \mathcal V^{(j)}_{q,c}(p)\mathcal V^{(j)}_{r,c}(p)\right|
 \ll_{E,j} X^\sigma m A(m)(qr)^{3/2}\log(2X).
\end{equation}
To verify this bound, fix one orbit of size $e$ and stabilizer
$H\le\Gamma_m$ in the expansion of $W_m$ in \eqref{eq:W}.
For $Q\subseteq\{q,r\}$ put $M=m\prod_{v\in Q}v$. The primes
in $Q$ are outside $S$ and coprime to $m$, so \eqref{eq:indep}
allows us to use the fields
\[
 K_Q=L_M^{H\times\prod_{v\in Q}\mathbf B_v},\qquad
 J_Q=L_M^{H\times\prod_{v\in Q}\mathbf U_v}.
\]
Here $\mathbf B_v$ and $\mathbf U_v$ are the upper triangular
and upper unitriangular groups. The diagonal map has kernel
$\mathbf U_v$ and the index of $\mathbf B_v$ in $G_v$ is $v+1$.
Thus $[K_Q:\Q]=e\prod_{v\in Q}(v+1)$ and
$\Gal(J_Q/K_Q)\simeq\prod_{v\in Q}\mathcal T_v$ is abelian.
For $Q=\varnothing$ we have $J_Q=K_Q=L_m^H$.
Our hypothesis gives $\mathcal Z(J_Q,\sigma)$ in every case.

Let $\Sigma_Q^{(j)}$ be the sum over $p\in\primes$, $p\nmid mqr$,
of $w_X(p)\fix_{\Gamma_m/H}(g_{m,p})\prod_{v\in Q}B^{(j)}_{v,c}(g_{v,p})$.
As in the proof of \eqref{eq:product}, the fixed cosets at each
auxiliary coordinate are exactly the stable lines. Therefore
\eqref{eq:ind} identifies the unweighted test with the degree-one
sum of $\prod_{v\in Q}h^{(j)}_{v,c}$ on $\Gal(J_Q/K_Q)$.
Its trivial coefficient is $\prod_{v\in Q}b_v^{(j)}$ and its
Fourier norm is at most $\prod_{v\in Q}\sqrt{j(v-1)}$.
Since $M\le X^6$, Lemma~\ref{lem:rd} gives
$\log(2\rd(J_Q))\ll_E\log(2X)$. The excluded primes number
$O_E(1+\omega(mqr))\ll_E\log(2X)$, so \eqref{eq:discard}
costs $O_E([K_Q:\Q]\sqrt X\log(2X))$ per character.
Consequently \eqref{eq:smooth} gives
\[
 \Sigma_Q^{(j)}
 = XI_w\prod_{v\in Q}b_v^{(j)}
 +O_E\left(eX^\sigma\log(2X)
             \prod_{v\in Q}\big((v+1)\sqrt{j(v-1)}\big)\right).
\]
All four sums make the same exclusions, including when $Q$ is
empty. Expanding the centered product multiplies the common
main term $XI_w b_q^{(j)}b_r^{(j)}$ by $1-1-1+1=0$.
The errors are $\ll_{E,j}eX^\sigma(qr)^{3/2}\log(2X)$. Summing with absolute orbit
coefficients replaces $e$ by $O(mA(m))$ by \eqref{eq:W}, proving
\eqref{eq:powerpair}.

\step{3}{Choose the scale and sum the cofactors}
Take $Y=x^{(1-\sigma)/4}/\sqrt m\ge x^{\epsilon/2}$.
All prime divisors of $c$ outside $S$ divide $m$, so at most
$O_\epsilon(1)$ primes above $Y$ outside $S$ are excluded by $c$.
The prime number theorem in the fixed progression $1\bmod j$
gives $J\asymp_{E,j,\epsilon}Y/\log Y$ eligible primes in $(Y,2Y]$.
Every prime $p>\sqrt x$ counted by $N_{c,j}(x)$ satisfies
$p>m$ and $p>2Y$ for large $x$, hence $W_m(g_{m,p})\ge1$ and
the sum of the $J$ tests $\mathcal V^{(j)}_{v,c}(p)$ is at least
$J/4$. On each interval $(X/2,X]\cap(\sqrt x,x]$ with
$X=x/2^i>\sqrt x$, $i\ge0$ integral, the contribution of a
candidate to
\[
 w_X(p)W_m(g_{m,p})\left(\sum_v\mathcal V^{(j)}_{v,c}(p)\right)^2
\]
is at least $J^2\log x/32$. Here $v$ runs over the $J$ eligible
primes. The expression is nonnegative on every good $p\nmid m$,
so the second moment bounds the count as in \eqref{eq:moment}.
The levels satisfy $m,q,r\le x<X^2$ for large $x$.
By $|\mathcal V^{(j)}_{v,c}|\le2$, the $J$ diagonal terms
are bounded using \eqref{eq:diag}. The $J(J-1)$ other terms
satisfy \eqref{eq:powerpair}, with $(qr)^{3/2}\le8Y^3$. After
division by $J^2\log x$ the count on this interval is
\[
 \ll_{E,j} A(m)\left(
 \frac{X}{mJ\log x}+\frac{X^\sigma m}{J}+X^\sigma mY^3\right).
\]
Here $J\log x\gg_{E,j,\epsilon}Y$ and $1/J\le Y^3$.
Summing both geometric series and including $p\le\sqrt x$ gives
\[
 N_{c,j}(x)\ll_{E,j,\epsilon} \sqrt x+
  A(m)\left(\frac{x}{mY}+x^\sigma mY^3\right).
\]
Both terms inside the parentheses are $x^{(3+\sigma)/4}/\sqrt m$,
which is at least $x^{(1+\sigma)/2}$ by the size bound on $m$.
This absorbs $\sqrt x$ since $A(m)\ge1$. For bounded $x$ the
trivial bound $N_{c,j}(x)\le\pi(x)$ suffices uniformly in $c$
because $m$ is bounded. This proves \eqref{eq:powercofactor}.

For \eqref{eq:powertail} take $B=2\sqrt x/R^j$.
If $B<1$ the sum is empty. Otherwise $B\le2x^{(1-\sigma)/2-j\eta}$
is in the range of \eqref{eq:powercofactor} for fixed
$0<\epsilon<\min(j\eta,(1-\sigma)/2)$ and large $x$.
Each pair $(p,d)$ determines
$c=a_p/d^j$, with $1\le|c|\le B$, and $(p,c)$ determines $d$.
Writing $|c|=sm$ with all prime factors of $s$ in $S$, we have
by \eqref{eq:av}
\[
 \sum_{1\le |c|\le B}\frac{A(m)}{\sqrt m}
 \ll\sum_{\substack{s\le B\\\ell\mid s\Rightarrow\ell\in S}}
                 \sqrt{B/s}
 \le\sqrt B\prod_{\ell\in S}(1-\ell^{-1/2})^{-1}.
\]
Multiplication by $x^{(3+\sigma)/4}$ proves the assertion.
\end{proof}

\subsection{An exact record of the high valuations}

For $n\in\Z\setminus\{0\}$ and real $u\ge1$ define
\[
 H(n)=\prod_{v_\ell(n)\ge2}\ell^{v_\ell(n)},\qquad
 H_u(n)=\prod_{\substack{\ell\le u\\v_\ell(n)\ge2}}\ell^{v_\ell(n)} .
\]
Use the same definitions for $\tr g$ on the full measure set of
Proposition~\ref{prop:haar}. These variables retain the full
exponent, including its parity. Fix
\[
 u_0=\frac{809}{20000},\qquad R=x^{u_0},\qquad
 H_x^*(n)=H_R(n)\prod_{\substack{\ell>R\\v_\ell(n)\ge11}}
                            \ell^{v_\ell(n)} .
\]

\begin{theorem}[Joint distribution of high valuations]\label{thm:highpowers}
Assume $\mathcal Z(K,0.8749)$ for all number fields $K$.
Uniformly for all $F:\N\to\C$ with $|F|\le1$,
\begin{equation}\label{eq:highpowers}
 \sum_{\substack{p\in\primes,\ p\le x\\a_p\ne0}} F(H_x^*(a_p))
   =\Li(x)\,\E_\Gamma F(H(\tr g))+O_E(x^{797/800}).
\end{equation}
In particular the two laws on the nonzero traces and on $\Gamma$
have total variation distance $O_E(x^{-3/800}\log x)$.
\end{theorem}
\begin{proof}
\step{1}{Separate the large prime powers}
Put $U=x^{1/200}$ and $V=U^3$. If $H_x^*(a_p)\ne H_U(a_p)$
then some prime $U<\ell\le R$ satisfies $\ell^2\mid a_p$, or some
$\ell>R$ satisfies $\ell^{11}\mid a_p$.
By Lemma~\ref{lem:medium} and \eqref{eq:powertail} with $j=11$,
the number of these primes $p$ is
\[
 \ll_E \frac{x}{U\log x}+x^\sigma R^3+
       \frac{x^{1+\sigma/4}}{R^{11/2}} \ll_E x^{797/800}.
\]
Indeed $u_0=(4-3\sigma)/34>\sigma/22$, so the last estimate
applies with $\eta=u_0-\sigma/22$, and
$\sigma+3u_0=1+\sigma/4-11u_0/2=797/800$.
On the Haar side the probability that $H(\tr g)\ne H_U(\tr g)$
is $O_E(1/U)$ by Lemma~\ref{lem:density}.

\step{2}{Invert on the original trace}
Put $f(n)=F(H_U(n))$ for $n\in\N$ and
use $b_f(r)=\sum_{d\mid r}\mu(r/d)f(d)$ as in
Lemma~\ref{lem:short}. Thus $|b_f(r)|\le\tau(r)$.
If $r$ has a prime factor greater than $U$ or a prime of
exponent exactly one, pairing the two possible exponents in
$\mu(r/d)$ gives $b_f(r)=0$. Indeed the paired divisors
give the same value of $H_U(d)$ and opposite M\"obius signs.
In particular, any contributing $r\mid n$ divides $H_U(n)$. Hence
\[
 f(n)=\sum_{r\mid n}b_f(r)=\sum_{\substack{r\mid n\\r\le V}}b_f(r)
 \qquad\text{if }H_U(n)\le V .
\]
For every $e\ge2$ one has $e\le3\lfloor e/2\rfloor$, so
$H_U(a_p)\le D_U(a_p)^3$. Consequently an inversion error
at $n=|a_p|$ requires $D_U(a_p)>V^{1/3}=U$. Multiplying
the prime factors of $D_U(a_p)$ one at a time, with repetitions,
then produces a divisor $d\in(U,U^2]$
with $d^2\mid a_p$. Lemma~\ref{lem:medium} bounds the number of
these primes $p$ by $O_E(x/(U\log x)+x^\sigma U^6)$.
The error at each such prime is at most
$1+\tau(|a_p|)^2\ll x^{1/2000}$ by \eqref{eq:frob} and the
divisor bound at the end of \sref{sec:perm}.
Both $1-1/200+1/2000$ and $\sigma+6/200+1/2000$ are less than
$797/800$, so the total error is $O_E(x^{797/800})$.

\step{3}{Compare the finite sums}
Using \eqref{eq:small} and Corollary~\ref{lem:zero} to subtract the
zero traces, and $\sum_{r\le V}\tau(r)\le V(1+\log V)$,
the sum of the truncated tests on primes equals
\[
 \Li(x)\sum_{r\le V} b_f(r)\nu(r)
 +O_E\!\left(
     \big(x^\sigma V^2\log^2(2x)+x^{(1+\sigma)/2}\big)
                    V(1+\log V)\right).
\]
Both exponents $\sigma+9/200$ and $(1+\sigma)/2+3/200$ are
strictly less than $797/800$. For Haar measure,
\[
 \sum_{r\ge1}\frac{|b_f(r)|}{r^{2/3}}
 \le \prod_\ell\left(1+\sum_{i\ge2}\frac{i+1}{\ell^{2i/3}}\right)
 \ll1 .
\]
The inner sum is $O(\ell^{-4/3})$ by summation of a geometric
series and its derivative. Since $\nu(r)\ll_E1/r$ and
$r^{-1}\le V^{-1/3}r^{-2/3}$ for $r>V$, it follows from
Lemma~\ref{lem:density} that the sum
$\sum_r b_f(r)\nu(r)$ converges absolutely and its tail beyond $V$
is $O_E(V^{-1/3})=O_E(1/U)$. Its value is
$\E_\Gamma F(H_U(\tr g))$ by inversion, since $b_f(r)\ne0$ implies
$r\mid\tr g$ exactly when $r\mid H_U(\tr g)$.
This proves \eqref{eq:highpowers}. The test $F=1$ gives the
normalization, and taking indicator tests gives the assertion on
total variation.
\end{proof}

For each integer $k\ge2$ put
\[
 D^{(k)}(n)=\prod_\ell\ell^{\lfloor v_\ell(n)/k\rfloor},
 \quad B_{S,k}=\prod_{\ell\in S}\ell^k,\quad
 \delta_{E,k}=\Pr_\Gamma(D^{(k)}(\tr g)=1).
\]
As for $H$, these products are defined on nonzero integers and
almost surely for the Haar trace. By \eqref{eq:indep} and
\eqref{eq:full},
\[
 \delta_{E,k}=
 \frac{\#\{g\in\Gamma_{B_{S,k}}:
     \tr g\not\equiv0\pmod{\ell^k}\ \text{for every }\ell\in S\}}
      {|\Gamma_{B_{S,k}}|}
 \prod_{\ell\notin S}\left(1-\frac{\ell^{-k}}{1-\ell^{-2}}\right)
 \ge\delta_E>0,
\]
where the inequality follows by inclusion of the squarefree event.

\begin{corollary}[$k$th-power-free traces]\label{cor:kfree}
Assume $\mathcal Z(K,0.8749)$ for all number fields $K$.
The joint law of $(D^{(k)}(a_p))_{k\ge11}$ under $\Pr_x^*$ has
total variation distance $O_E(x^{-3/800}\log x)$ from its Haar
counterpart. In particular, uniformly in integers $k\ge11$,
\[
 \#\{p\in\primes:p\le x,\ a_p\ne0,\ D^{(k)}(a_p)=1\}
    =\delta_{E,k}\Li(x)+O_E(x^{797/800}).
\]
\end{corollary}
\begin{proof}
The same map $n\mapsto(D^{(k)}(n))_{k\ge11}$ applied to
$H_x^*(a_p)$ and $H(\tr g)$ recovers the two vectors exactly.
Indeed every omitted exponent is less than eleven. Both vectors
are almost surely eventually equal to one, so their state space
may be taken to be countable. Taking inverse images of events
shows that total variation cannot increase under this map. For
the count, use $F(n)=\one_{D^{(k)}(n)=1}$
directly in \eqref{eq:highpowers}.
\end{proof}

\subsection{The valuations still needed for squarefreeness}

With the cutoff $y=x^{1/24}$ of Theorem~\ref{thm:stripnew},
the event of a prime square above $y$ on a nonzero trace may be
restricted, with error $O_E(x^{-1/40000}\log x)$ in probability,
to the union over $2\le j\le10$ of the events
\[
 \left\{\exists\ \ell\text{ prime}:\quad
      y<\ell\le x^{7/(16j)},\quad v_\ell(a_p)=j\right\},
            \qquad 2\le j\le10 .
\]
Indeed, an omitted prime has valuation $j\in[2,10]$ and exceeds
$x^{7/(16j)}$, or it has valuation at least eleven and exceeds
$y$. Apply \eqref{eq:powertail} at $R=x^{7/(16j)}$ to each
of the nine orders, using $7/(16j)-\sigma/(2j)=1/(20000j)>0$,
and at $R=y$ to order eleven. The exponent for the former
bounds is $1+\sigma/4-7/32=1-1/40000$ and the latter is smaller.
The same restriction holds after intersection
with any further event, in particular $D_y(a_p)=1$.

For this argument to cover all $k$th powers, the sufficient
inequalities on a cutoff $x^b$ from \eqref{eq:medium} and
\eqref{eq:powertail} are $3b<1-\sigma$ and
$2kb>\sigma$. They admit a common $b$ exactly when
$k>3\sigma/(2(1-\sigma))$, which lies strictly between ten and
eleven here. Thus the argument leaves the orders two through ten
open. This limitation concerns the two estimates used in this
proof.

\subsection{A lower bound for orders seven through ten}

We can control one digit of the trace past the range where we
control two. This gives a positive lower density for four
additional orders. It also bounds the part of the squarefree
discrepancy that can arise at the lower end of the remaining
interval.

Put $y=x^{1/24}$ throughout this subsection. For fixed
$1/24\le u<v<(1-\sigma)/2$ and any integer $k\ge2$ let
\[
 J_{u,v}(n)=\sum_{x^u<q\le x^v}\one_{q\mid n},
 \qquad
 \mathscr B_{u,v}^{(k)}
   =\{p:\exists\ q\text{ prime},\ x^u<q\le x^v,\ q^k\mid a_p\}.
\]
Here $q$ runs over primes, and all prime events are on the
space with law $\Pr_x^*$. On nonzero traces $J_{u,v}(a_p)\le12$
for large $x$, since a product of thirteen such primes exceeds
$x^{13/24}>2\sqrt x$, contradicting \eqref{eq:frob}. The next assertion allows
any bounded function of the exact valuations at the primes
$\ell\le y$ with $v_\ell(a_p)\ge2$. Its uniformity includes
filters depending on $x$.

\begin{proposition}[One digit beyond the square sieve]\label{prop:firstdigit}
Assume $\mathcal Z(K,0.8749)$ for all number fields $K$.
Uniformly for $F:\N\to\C$ with $|F|\le1$,
\begin{equation}\label{eq:firstdigit}
 \E_x^*\left[F(H_y(a_p))J_{u,v}(a_p)\right]
  =\log(v/u)\,\E_\Gamma F(H(\tr g))
         +O_{E,u,v}\big(1/\log x\big).
\end{equation}
Moreover $\E_x^*F(H_y(a_p))=\E_\Gamma F(H(\tr g))
+O_E(x^{-1/10000}\log x)$.
\end{proposition}

\begin{proof}
\step{1}{Insert any finite congruence filter}
Let $1\le m\le x$ and let $C\subseteq\Gamma_m$ be a union of
conjugacy classes with proportion $\alpha$. For $q\notin S$,
$q\le x$, $q\nmid m$, we claim that
\begin{align}
 &\sum_{\substack{p\in\primes,\ p\le x\\p\nmid mq}}
        \one_C(g_{m,p}) W_q(g_{q,p})\notag\\
 &\hspace{10mm}
  =\frac{\alpha}{q-1}\Li(x)
     +O_E\big(m^4 q x^\sigma\log^2(2x)\big).
 \label{eq:firstdigitfilter}
\end{align}
To see this, let $h$ represent one class in $C$,
$A_h=\langle h\rangle$ and $C_{\Gamma_m}(h)$ its centralizer in $\Gamma_m$.
The class indicator is induced from the function
$(|A_h|/|C_{\Gamma_m}(h)|)\one_{\{h\}}$ on $A_h$.
Indeed, at a conjugate of $h$ exactly $|C_{\Gamma_m}(h)|/|A_h|$ cosets send
it to $h$ under conjugation by an inverse representative. At
all other elements the count is zero. The normalized Fourier
coefficients of this function have modulus $1/|C_{\Gamma_m}(h)|$, so their
absolute sum times $[\Gamma_m:A_h]$ equals the size of the class. This is also the
coefficient calculation in \eqref{eq:cyclic}, which holds for a
representative of any order.

By \eqref{eq:indep}, a product of this induced function and
one of the two transitive fixed point counts in \eqref{eq:odd}
is induced from $A_h\times T_q$ in $\Gamma_m\times G_q$,
where $T_q$ is the corresponding stabilizer. Take
$K=L_{mq}^{A_h\times T_q}$ and $J=L_{mq}^{\{1\}\times T_q}$, so $J/K$ is abelian with group
$A_h$. Because $\mathcal Z(J,\sigma)$ holds for this field,
we may apply \eqref{eq:sharp} for each character and use
Lemmas~\ref{lem:rd} and~\ref{lem:ind} as in
Proposition~\ref{prop:mixed}. The error in the sum weighted by
$\log p$ to any $2\le X\le x$ is
$O_E([K:\Q] X^\sigma\log^2(2x))$ per character, including
the removal of higher powers, bad primes and divisors of $mq$
by \eqref{eq:discard}. The main term is $X$ times the mean
of the induced test. Summing the costs over classes gives
$|C|\le m^4$ in the first coordinate. The second coordinate
has total degree $2qA(q)\ll q$ by \eqref{eq:odd} and mean
$1/(q-1)$. Partial summation gives \eqref{eq:firstdigitfilter}.

For odd $q$, \eqref{eq:odd} counts interchanged lines divided
by $q-1$. A matrix interchanging two lines has zero trace in
a basis adapted to them. Conversely a trace-zero element of
$G_q$ has scalar square and either two eigenlines or none
over $\F_q$. The remaining $q-1$ or $q+1$ lines are interchanged
in pairs. Thus for $p\nmid q$ we have
\[
 0\le W_q(g_{q,p})-\one_{q\mid a_p}
 \le \frac{2}{q-1}W_q(g_{q,p}).
\]
Applying \eqref{eq:firstdigitfilter} with $m=1$ to this majorant
shows that replacing $W_q$ by $\one_{q\mid a_p}$ adds at most
$O(\Li(x)/q^2)$ to the error already displayed, up to its
implicit constant. The result extends to any complex class function
of modulus at most one in the first coordinate, replacing
$\alpha$ by its mean. Indeed one sums class by class with the
absolute costs just proved, and uses the unfiltered estimate for
the replacement of $W_q$.

\step{2}{Transfer to the growing filter}
Let $\lambda=(1-\sigma)/2-v>0$, $t=(\lambda/24)\log x$,
$e_\ell=\lceil 2\log t/\log\ell\rceil$ for $\ell\le t$ and
$m=\prod_{\ell\le t}\ell^{e_\ell}$. For large $x$ we have
$\log m\le3\pi(t)\log t\le6t$, so $m\le x^{\lambda/4}$.
In particular $q>x^u>t$ is coprime to $m$.
Use the class function at level $m$ obtained by retaining
only primes $\ell\le t$ in $H_y$ and capping their valuations
at $e_\ell$, then applying $F$. A trace congruent to zero modulo
$\ell^{e_\ell}$ receives the capped exponent $e_\ell$. Its mean is
$\E_\Gamma F(H(\tr g))+O_E(1/t)$ by Lemma~\ref{lem:density},
since $\sum_{\ell>t}\ell^{-2}\ll1/t$ and
$\sum_{\ell\le t}\ell^{-e_\ell}\le\pi(t)/t^2$.

For the prime comparison, the probability of losing a square
at $t<\ell\le y$ is $O_E(1/t+x^{-1/10000}\log x)$ by
Lemma~\ref{lem:medium}. For the capped primes use
\eqref{eq:small} at $\ell^{e_\ell}\le t^3$ and sum over
$\ell\le t$. Indeed, dividing by $M_*(x)\asymp x/\log x$ and
using $\nu(\ell^{e_\ell})\ll_Et^{-2}$ gives
\[
 \sum_{\ell\le t}\Pr_x^*(\ell^{e_\ell}\mid a_p)
 \ll_E\frac{\pi(t)}{t^2}+x^{\sigma-1}t^7\log^3(2x)
 \ll_{E,v}1/t .
\]
The primes dividing $m$ are negligible, and all these errors
remain $O_{E,v}(1/t)$ after multiplication by $J_{u,v}(a_p)$.
For the unweighted assertion of the proposition, compare
$H_y(a_p)$ directly to $H_x^*(a_p)$ in Theorem~\ref{thm:highpowers}.
A difference requires a square at $R<\ell\le y$ or an eleventh
power at $\ell>y$, so Lemma~\ref{lem:medium} and
\eqref{eq:powertail} bound the probability of a difference by
\[
 \ll_E R^{-1}
   +\big(x^{\sigma-1+3/24}+x^{\sigma/4-11/48}\big)\log x
 \ll_E x^{-1/10000}\log x.
\]
A bounded test changes by at most twice this probability in
expectation.

\step{3}{Sum over the first digits}
In \eqref{eq:firstdigitfilter}, summed over $x^u<q\le x^v$,
the character errors total
$O_E(x^{\sigma+\lambda+2v}\log^2(2x))=
O_E(x^{1-\lambda}\log^2(2x))$.
After replacing $W_q$ by the divisibility indicator, removing
zero traces costs $O_E(x^{v+(1+\sigma)/2})=O_E(x^{1-\lambda})$
by Corollary~\ref{lem:zero}. Restoring the nonzero traces at
$p=q$ or $p\mid m$ costs $O(x^v(1+\omega(m)))$.
The additional terms $\Li(x)/q^2$ sum to $O(\Li(x)/x^u)$.
Finally
\[
 \sum_{x^u<q\le x^v}\frac1{q-1}
      =\log(v/u)+O_{u,v}(1/\log x)
\]
by Mertens' estimate $\sum_{q\le z}1/q=\log\log z+C+O(1/\log z)$
over primes, since the sum of $1/(q(q-1))$ over $q>x^u$ is
$O(x^{-u})$.
Divide by $M_*(x)=\Li(x)+O_E(x^{797/800})$ from
\eqref{eq:highpowers} and use Step~2. This proves
\eqref{eq:firstdigit}.
\end{proof}

\begin{corollary}[Survival of a small-prime filter]\label{cor:powerlower}
Assume $\mathcal Z(K,0.8749)$ for all number fields $K$.
Let $\mathscr C_x=\{p:H_y(a_p)\in C_x\}$ for any
$C_x\subseteq\N$. Uniformly in these sets and in $k\ge2$,
\begin{equation}\label{eq:survivepower}
 \Pr_x^*(\mathscr C_x\cap\mathscr B_{u,v}^{(k)})
 \le \log(v/u)\,\Pr_x^*(\mathscr C_x)+O_{E,u,v}(1/\log x).
\end{equation}
In particular
\begin{equation}\label{eq:squarelowerpartial}
 \Pr_x^*(D_{x^{1/16}}(a_p)=1)
 \ge (1-\log(3/2))\delta_E-O_E(1/\log x).
\end{equation}
For $7\le k\le10$ we have
\begin{align}
 \delta_{E,k}\left(1-\log\frac{3\sigma}{2k(1-\sigma)}\right)
 &\le\liminf_{x\to\infty}\Pr_x^*(D^{(k)}(a_p)=1)\notag\\
 &\le\limsup_{x\to\infty}\Pr_x^*(D^{(k)}(a_p)=1)
 \le\delta_{E,k}.\label{eq:orderlower}
\end{align}
The first expression is positive in each of these four cases.
The same inequalities hold for any fixed atom $D^{(k)}(a_p)=d$
with $\delta_{E,k}$ replaced by
$\Pr_\Gamma(D^{(k)}(\tr g)=d)$.
\end{corollary}
\begin{proof}
The indicator of $\mathscr B_{u,v}^{(k)}$ is bounded by
$J_{u,v}(a_p)$. Apply Proposition~\ref{prop:firstdigit} to
$F=\one_{C_x}$ and use its unweighted comparison to replace
the Haar mean by $\Pr_x^*(\mathscr C_x)$. This proves
\eqref{eq:survivepower}. For \eqref{eq:squarelowerpartial} take
$u=1/24$, $v=1/16$ and the filter $D_y(a_p)=1$, whose probability
is $\delta_E+O_E(x^{-1/100000})$ by Theorem~\ref{thm:stripnew}.
The event $D_y(a_p)=1$ is exactly $H_y(a_p)=1$. Subtracting
the intersection with $\mathscr B_{1/24,1/16}^{(2)}$ leaves
$D_{x^{1/16}}(a_p)=1$ and costs at most $\log(3/2)$ times
the initial probability, up to the stated error.

For \eqref{eq:orderlower}, first take the filter
$D^{(k)}(H_y(a_p))=1$. Its probability tends to $\delta_{E,k}$
by Proposition~\ref{prop:firstdigit}, giving the upper bound.
Choose fixed $u,v$ with
\[
 1/24<u<(1-\sigma)/3<\sigma/(2k)<v<(1-\sigma)/2 .
\]
Such a choice is possible because
$\sigma/20>(1-\sigma)/3>1/24$ and $\sigma/14<(1-\sigma)/2$.
The interval $y<q\le x^u$ costs $o(1)$ in probability by
Lemma~\ref{lem:medium}, and $q>x^v$ costs $o(1)$ by
\eqref{eq:powertail} with $j=k$. Apply \eqref{eq:survivepower}
to what remains. After taking the lower limit in $x$, let $u$
increase to $(1-\sigma)/3$ and $v$ decrease to $\sigma/(2k)$.
This proves \eqref{eq:orderlower}. The ratio inside the logarithm
is at most $3\sigma/(14(1-\sigma))<3/2$, so the lower bound is
positive. For the last assertion take
the filter $D^{(k)}(H_y(a_p))=d$. Once $y>d$, the desired event
is exactly this filter with all $q^k\mid a_p$, $q>y$, excluded.
The same proof applies.
\end{proof}

The bound \eqref{eq:squarelowerpartial} stops at $x^{1/16}$.
It does not give a positive lower density for squarefree traces,
since a prime square with larger root can still remove a trace
from that event.

\section{Trace multiplicities and the limits of local data}\label{app:collision-models}
For the multiplicities $r_x(t)$ of \sref{sec:concnew}, inequality
\eqref{eq:costcol} converts a bound on a second moment into a bound on
the contribution of traces with large square factors. At power cutoffs,
the first trace digit in Proposition~\ref{prop:firstdigit} controls an
additional range and quantifies how much density can be lost. We give
the estimate for Frobenius traces first. We then construct integer
sequences that exhibit losses while preserving the local tests
specified in each construction.

\subsection{A quantitative estimate for the deficit}
\begin{corollary}[Size of a possible deficit]\label{cor:massdef}
Assume $\mathcal Z(K,\sigma)$ for every number field $K$
at $\sigma=0.8734$ and put
$a=0.0422$. Fix $a\le b<(1-\sigma)/2$. If
\[
 \sum_{t\ne0,\ D_{x^{1/24}}(t)=1} r_x(t)^2\le x^{3/2+b+o(1)},
\]
then
\begin{equation}\label{eq:massdef}
 \limsup_{x\to\infty}
   \left(\delta_E-\frac{\sfcount(x)}{\pi(x)}\right)
       \le \delta_E\log(b/a).
\end{equation}
With the sum over all traces, the upper limit of the full
variation distance is at most $\log(b/a)$. Both statements allow
discarding $o(\pi(x))$ primes in the moment bound.
\end{corollary}
\begin{proof}
Fix $1/24<u<a\le b<v<(1-\sigma)/2$. The proof of
Proposition~\ref{prop:firstdigit} works with this $\sigma$ and
these endpoints. Indeed the hypothesis implies the one at
$0.8749$ used for the unweighted comparison at $y=x^{1/24}$.
In \eqref{eq:firstdigitfilter} and the zero-trace estimate we
use $0.8734$, so $\lambda=(1-\sigma)/2-v$ is still positive.
The loss from $y$ to $x^u$ is $o(1)$ by Lemma~\ref{lem:medium}.
Any square with root in $(x^u,x^v]$ forces $J_{u,v}\ge1$.
Thus the loss on the event $D_y=1$ in this range is at most
\[
 \E_x^*[\one_{D_y(a_p)=1}J_{u,v}(a_p)]
  =\delta_E\log(v/u)+o(1)
\]
by \eqref{eq:firstdigit} with $F=\one_{\{1\}}$, since $D_y=1$
and $H_y=1$ are equivalent. Beyond $x^v$ use \eqref{eq:costcol}.
The latter error is $x^{(b-v)/2+o(1)}$ plus the discarded
proportion. Let $u$ increase to $a$ and $v$ decrease to $b$.
For the full law the same proof with the constant filter gives
$\log(v/u)+o(1)$, since the initial variation distance at $y$ is
$o(1)$ by \eqref{eq:powerlocal} and changing a random variable
costs at most the probability of a change.
\end{proof}

\subsection{A model preserving congruence data at power levels}
The construction below transfers part of the mass at a first digit
to a second digit. For actual traces, a fixed positive mass on a single dyadic
interval of prime roots near $x^a$ would contradict Step~2 of the proof of
Theorem~\ref{thm:colnew}. We use an interval of
exponents of positive width.

For a sequence of nonzero integers $t_p$ indexed by good primes,
write $\widetilde{\Pr}_x$, $\widetilde{\E}_x$ for uniform probability
and expectation on the good primes $p\le x$. Write
$\widetilde{\mathbb P}_x$ for the law of $D(t_p)$ under that
probability. A tilde on $\Pi_m$, $N_c$, $r_x$ or $\sfcount$
replaces $a_p$ by $t_p$ in the count. In the construction below,
$\Pr$ and $\E$ without subscripts refer to the random choices
made in constructing the sequence.

\begin{theorem}[A limitation of the local estimates]\label{thm:barnew}
Set $\sigma=0.8734$, $a=0.0422$ and fix $a<b<0.046$.
Assume $\mathcal Z(\Q(\zeta_h),\sigma)$ for every $h\in\N$,
where $\zeta_h$ is a primitive $h$th root of unity. This is the cyclotomic instance of the zero hypothesis discussed in \sref{sec:stripnew}.
For each image $\Gamma$ as in \sref{sec:local}
there exist integers $0<|t_p|<2\sqrt p$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The normalized values $t_p/(2\sqrt p)$ have the Sato--Tate
distribution of density $(2/\pi)\sqrt{1-u^2}$ on $[-1,1]$. At every $m\le x^{1/100}$, the law of
$(t_p,p)\bmod m$ agrees with the law of $(\tr g,\det g)\bmod m$
in total variation up to $O_E(x^{-1/20})$.
\item Uniformly for $1\le m\le \sqrt x$,
\begin{equation}\label{eq:tildebound}
 \widetilde\Pi_m(x)\ll_{E,b} A(m)
      \left(\frac{x}{m\log x}+x^\sigma m\right).
\end{equation}
Moreover $\sup_{c\ne0}\widetilde N_c(x)\le x^{3/4+b+o(1)}$,
and $\sum_t\widetilde r_x(t)^2\le x^{3/2+b+o(1)}$.
\item The law of $D_{x^{0.0421}}(t_p)$ has total variation distance
$O_{E,b}(x^{-1/100000})$ from $\rho_E$. The first-digit comparison \eqref{eq:firstdigit}
holds with $\widetilde{\E}_x$ and $t_p$ in place of
$\E_x^*$ and $a_p$, retaining $y=x^{1/24}$ in the filter, for
$1/24\le u<v<(1-\sigma)/2$ and all the indicated filters, with
the implied constant allowed to depend on $b$.
\item Put $\lambda_{a,b}=\frac1{11}\log(b/a)$. For every fixed $d\ge1$,
\begin{equation}\label{eq:modelatoms}
 \lim_{x\to\infty}\widetilde{\Pr}_x(D(t_p)=d)=(1-\lambda_{a,b})\rho_E(d),
 \qquad \lim_{x\to\infty}d_{\rm TV}(\widetilde{\mathbb P}_x,\rho_E)
      =\lambda_{a,b} .
\end{equation}
In particular
\begin{equation}\label{eq:modelloss}
 \lim_{x\to\infty}\frac{\widetilde{\sfcount}(x)}{\pi(x)}
       =\delta_E\big(1-\tfrac1{11}\log(b/a)\big).
\end{equation}
\end{enumerate}
The comparison in (i) concerns trace and determinant data.
The integers need not arise from a common Galois representation.
\end{theorem}
\begin{proof}
\step{1}{Prepare the local densities}
Partition the primes into dyadic blocks $P<p\le2P$,
$P$ a power of two. Work independently at each good prime.
Put $R=\operatorname{lcm}(1,\ldots,\lfloor P^{0.012}\rfloor)$ and
take $P$ large enough that $M_E\mid R$. We first describe the
target trace law of a uniform matrix in $\Gamma_R$ with determinant
$p\bmod R$. The determinant map is surjective by the Weil pairing.
Choose $g_0$ uniformly in the fibre of $p\bmod M_E$ in $\Gamma_{M_E}$.
For $\ell^r\parallel R$ put $e=v_\ell(M_E)$. Given $g_0$, take
independent uniform lifts of its local components from level
$\ell^e$ to $\ell^r$ with determinant $p\bmod\ell^r$. For $e=0$
only the determinant is prescribed. Indeed $\Gamma_R$ is the full
preimage of $\Gamma_{M_E}$. Any invertible lift $A$ at a positive level
with the right determinant at the preceding level can be corrected
by left multiplication by $\operatorname{diag}(p/\det A,1)$,
which preserves its reduction. The fibres of this reduction
at fixed determinant have equal size by translation. This gives
the stated conditional law. We will use $g_0$ and these conditional
densities to sample an integer in Step~3.

Fix $p,g_0$. Densities of trace residues below are taken relative
to uniform additive measure. Write $f_{\ell,j}$ for the density
modulo $\ell^j$, $0\le j\le r$, with $f_{\ell,0}=1$.
Thus $f_{\ell,j}(t)$ is $\ell^j$ times the conditional probability
of trace $t$ modulo $\ell^j$. View each density as a function
on $\Z/\ell^r\Z$ by reduction. The conditional expectation of
$f_{\ell,j}$ given $t\bmod\ell^{j-1}$ is $f_{\ell,j-1}$.
Call $\ell$ unrestricted when $e=0$ and restricted otherwise.
At an unrestricted prime put
\[
 n_i(t)=\#\{u\bmod\ell^i:u(t-u)\equiv p\pmod{\ell^i}\},
\]
with $n_0=1$. Counting the off-diagonal entries of a matrix with
diagonal $(u,t-u)$ gives
\[
 f_{\ell,j}(t)=\frac{1}{1-\ell^{-2}}
  \left((1-\ell^{-1})\sum_{i=0}^{j-1}\ell^{-i}n_i(t)
                    +\ell^{-j}n_j(t)\right) \qquad(j\ge1).
\]
Indeed, for first off-diagonal entry of valuation $i<j$,
there are $(1-\ell^{-1})\ell^{j-i}$ choices for that entry
and $\ell^{j-i} n_i(t)$ possible values of $u$. For each such
pair the second off-diagonal entry has $\ell^i$ choices by
division by $\ell^i$ in the congruence for the determinant.
The zero first entry yields the last term. Divide the resulting
count by $\ell^{3j}(1-\ell^{-2})$ and multiply by $\ell^j$.
The mean of $n_i$ is at most one since $u$ must be a unit and then
determines $t$. Also $n_i\ll\ell^{\lfloor i/2\rfloor}$, by completing
the square. For odd $\ell$, a zero square modulo $\ell^i$ has
$\ell^{\lfloor i/2\rfloor}$ roots and for valuation $2h<i$ there are
at most $2\ell^h$ roots. At two, use the square of $2u-t$ modulo
$2^{i+2}$ and at most four unit roots, which costs an absolute factor.
The first term in the formula for $f_{\ell,j}$ is at least $2/3$
and the sum is bounded by a convergent geometric series.
Subtracting the formula one level lower gives
\[
 f_{\ell,j}-f_{\ell,j-1}
   =\frac{\ell^{-j}(n_j-n_{j-1})}{1-\ell^{-2}}\quad(j\ge2).
\]
Consequently for $j\ge2$
\[
 \|f_{\ell,j}-f_{\ell,j-1}\|_\infty\ll\ell^{-\lceil j/2\rceil},
 \qquad \|f_{\ell,j}-f_{\ell,j-1}\|_1\ll\ell^{-j}.
\]
At $j=1$ the difference from one is $O(1/\ell)$. All norms here
use uniform additive measure.

At a restricted prime $\|f_{\ell,j}\|_\infty\ll_E1$ by
conditioning on the prescribed matrix modulo $\ell^e$, an event
of probability $1/|\mathrm{SL}_2(\Z/\ell^e\Z)|$ in the full
determinant fibre. For $j>2e+2$ put $s=\lfloor j/2\rfloor$.
Among matrices nonscalar modulo $\ell^s$, the last trace digit
is uniform given the lower trace digits. Indeed let $i<s$ be
the largest integer such that $A$ is scalar modulo $\ell^i$,
allowing $i=0$. One can choose a traceless $B$ satisfying
$v_\ell(\tr(AB))=i$ by testing the two off-diagonal matrix units and
$\operatorname{diag}(1,-1)$. Right multiplication by $I+\ell^{j-1-i}B$
preserves the determinant modulo $\ell^j$ since $2(j-1-i)\ge j$.
Since $j-1-i\ge\max(i+1,e)$ this is a permutation in each
class modulo $\ell^{\max(i+1,e)}$. Choose $B$ once on each such
class. The trace changes by $\ell^{j-1-i}\tr(AB)$, a fixed nonzero
multiple of $\ell^{j-1}$ modulo $\ell^j$ there. Iteration gives
all $\ell$ possible last digits equally often.
The scalar exception has probability $O_E(\ell^{-3s})$ since a unit
has at most four square roots and the determinant fibre has size
$\asymp_E\ell^{3s}$. The part of the density from the
nonscalar classes cancels upon subtracting successive levels.
The exceptional part and its projection each have $L^1$ norm at
most the exceptional probability, and each point mass becomes
a density by multiplication by at most $\ell^j$.
Thus the $L^1$ and supremum norms of
$f_{\ell,j}-f_{\ell,j-1}$ are $O_E(\ell^{-3s})$ and
$O_E(\ell^{j-3s})$, respectively.

\step{2}{A nonnegative approximation}
Put $h_\ell=\sqrt{f_{\ell,r}}$. Write $h_{\ell,0}$ for its mean
and $h_{\ell,j}$ for the difference of its conditional averages
modulo $\ell^j$ and $\ell^{j-1}$ for $j\ge1$. These terms are
orthogonal and $0<h_{\ell,0}\le1$. Indeed each difference has mean zero conditional on the preceding
residue, and $\|h_\ell\|_2=1$. Write $P_j$ for conditional averaging
modulo $\ell^j$ at this prime. Then
\[
 h_{\ell,j}=(P_j-P_{j-1})(h_\ell-\sqrt{f_{\ell,j-1}}).
\]
Both averages are contractions in all the norms used here.
At unrestricted primes the square root is Lipschitz on the range
of the densities. Telescoping $f_{\ell,r}-f_{\ell,j-1}$ and
summing the bounds of Step~1 from $j$ to $r$ gives
\begin{align*}
 \|h_{\ell,j}\|_\infty&\ll \ell^{-\lceil j/2\rceil}\quad(j\ge1),&
 \|h_{\ell,j}\|_1&\ll \ell^{-j}\quad(j\ge1),\\
 \|h_{\ell,1}\|_2^2&\ll\ell^{-2},&
 \|h_{\ell,j}\|_2^2&\ll\ell^{-j-\lceil j/2\rceil}\quad(j\ge2).
\end{align*}
The second line follows by multiplying the two bounds above it.
At restricted primes the inequality
$|\sqrt u-\sqrt v|^2\le |u-v|$ for $u,v\ge0$ gives, for $j>2e+2$,
\begin{align*}
 \|h_{\ell,j}\|_2^2
 &\le4\|f_{\ell,r}-f_{\ell,j-1}\|_1
 \ll_E\sum_{k\ge j}\ell^{-3\lfloor k/2\rfloor}
 \ll_E\ell^{-3\lfloor j/2\rfloor},\\
 \|h_{\ell,j}\|_\infty^2
 &\le4\|f_{\ell,r}-f_{\ell,j-1}\|_\infty
 \ll_E\sum_{k\ge j}\ell^{k-3\lfloor k/2\rfloor}
 \ll_E\ell^{-j/2}.
\end{align*}
All smaller indices at those finitely many primes cost $O_E(1)$.

By the Chinese remainder theorem the density on $\Z/R\Z$ is
$f=\prod_{\ell\mid R}f_{\ell,v_\ell(R)}$ and the coordinates are
independent under uniform additive measure.
Let $\psi_d=\prod_{\ell\mid R}h_{\ell,v_\ell(d)}$ for $d\mid R$.
On $\Z/R\Z$ the $\psi_d$ are orthogonal and their sum is the square
root of the conditional trace density $f$. The estimates imply
\[
 \sum_{d\mid R}d^{0.88}\|\psi_d\|_2^2\ll_E1,\qquad
 \sum_{d\mid R}\|\psi_d\|_\infty\ll_E(\log P)^{C}
\]
for a constant $C$. In the first Euler product at an unrestricted
prime the contributions at $j=1,2$ are
$O(\ell^{-1.12}+\ell^{-1.24})$. Those at $j\ge3$ sum to
$O(\sum_{j\ge3}\ell^{-0.62j})=O(\ell^{-1.86})$.
At restricted primes the series with terms
$\ell^{0.88j-3\lfloor j/2\rfloor}$ converges.
For the second product the local sum is
$1+O(1/\ell)$ at unrestricted primes, so Mertens' bound suffices.
Use the weight
\[
 V(t)=\left(\sum_{\substack{d\mid R\\d\le P^{0.133}}}\psi_d(t)\right)^2.
\]
By orthogonality, the squared norm of the omitted sum is
$\ll_E P^{-0.133\cdot0.88}$. The full and truncated sums have
$L^2$ norms at most one, since $\|\sqrt f\|_2=1$. Factoring the
difference of squares and applying Cauchy's inequality now gives
$\|V-f\|_1\ll_E P^{-0.05852}$. Since $\psi_d$ depends only on
$t\bmod d$, the term $\psi_d\psi_{d'}$ has period
$\operatorname{lcm}(d,d')\mid R$, at most $P^{0.266}$.
The sum of the supremum norms of these terms is $P^{o(1)}$.

\step{3}{Redistribute the first digit}
Let $\mathcal Q_P$ consist of the primes $P^a<q\le P^b$, and set
\[
 B(t)=1+\frac1{11}\sum_{q\in\mathcal Q_P}
                  (q\one_{q^2\mid t}-\one_{q\mid t}).
\]
For $0<|t|<2\sqrt p$ at most eleven primes in this range divide $t$
for large $P$, since $12a>1/2$. Hence $B(t)\ge0$. Each summand has zero average
and zero conditional average given the residue modulo $q$.
Choose $t_p$ in this interval of nonzero integers with probabilities
proportional to
\[
 V(t) B(t)\sqrt{1-t^2/(4p)}.
\]
The choices for different primes, including those of $g_0$, are
independent. The finitely many initial blocks can use $t_p=1$.

Write $w_p(t)=\sqrt{1-t^2/(4p)}$ on the Hasse interval and zero
elsewhere. For an interval $I$ and a function $G$ of period $n$,
let $\av{G}$ denote its mean over a period. For every $d\ge1$,
\[
 \sum_{\substack{0\ne t\in I\cap\Z\\d\mid t}}G(t)w_p(t)
 =\av{G\one_{d\mid t}}\int_I w_p(u)\,\dd u
       +O(n\|G\|_\infty).
\]
Indeed each class modulo $n$ intersected with the multiples of
$d$ is empty or one progression of step $\operatorname{lcm}(n,d)$.
The discrepancy from the integral divided by this step is $O(1)$
on each progression, by bounded variation, including the omission
of zero. If $(d,n)=1$, the periodic mean is $\av{G}/d$.
The integral over the full interval is $\pi\sqrt p$.

Take a test $G$ modulo $m\le P^{0.011}$ of supremum norm at most
one. Its products with the terms of $V$ have periods dividing $R$
and at most $m P^{0.266}$, since $m\mid R$. These periods are
coprime to every $q\in\mathcal Q_P$. Each difference in $B$
therefore cancels in the mean. As
$1+\sum_{q\in\mathcal Q_P}(q+1)\ll P^{2b}$, we obtain
\[
 \frac{1}{\pi\sqrt p}\sum_{0\ne t\in\Z}G(t)V(t)B(t)w_p(t)
  =\av{GV}+O_E(P^{-1/2+0.266+0.011+2b+o(1)}).
\]
The error is $O_E(P^{-0.12})$, and
$|\av{GV}-\av{Gf}|\le\|V-f\|_1\ll_E P^{-0.05852}$.
Taking $G=1$ proves that the normalizing sum divided by $\pi\sqrt p$
is $1+O_E(P^{-0.058})$, in particular positive for large $P$.
Division gives a conditional error $O_E(P^{-0.058})$ for every
test modulo $m$ against the projection of $f$.
Restricting $t/(2\sqrt p)$ to an interval and substituting
$u=2\sqrt p\,z$ in the integral gives the semicircle law in
expectation uniformly in the endpoints.

Average over $g_0$. For $p>x^{0.92}$ and $m\le x^{0.01}$ this
comparison holds for large $x$. Put $h=\operatorname{lcm}(m,M_E)$.
Projection to level $h$ is uniform in the determinant fibre.
Indeed, for any lift $g$ of a prescribed element of determinant
$p\bmod h$, the matrix $\operatorname{diag}(p/\det g,1)$ modulo
$R$ is the identity modulo $h$ and hence belongs to $\Gamma_R$.
Multiplying by it gives the required determinant. The fibres
are of equal size by translation by determinant-one matrices.

For each character $\chi$ modulo $h$ use \eqref{eq:sharp} for
$\Q(\zeta_h)/\Q$. The Weil pairing gives $\Q(\zeta_h)\subseteq L_h$,
so $\log(2\rd(\Q(\zeta_h)))\ll_E\log(2h)$ by Lemma~\ref{lem:rd}.
Discarding higher
prime powers costs $O(\sqrt x\log^2 x)$ in the weighted sum,
and removing bad primes and primes dividing $h$ costs
$O_E(\log(2h))$ for the prime terms. Partial summation gives
\[
 \sum_{\substack{p\le x,\ p\in\primes\\p\nmid h}}\chi(p)
 =\one_{\chi=1}\Li(x)+O_E(x^\sigma\log^2 x).
\]
Here $h\ll_E x^{0.01}$. Character orthogonality gives the same
error in each reduced class, with main term $\Li(x)/\varphi(h)$.
Summing over the classes and normalizing by the number of good
primes (using the same estimate at $h=1$) costs
$O_E(hx^{\sigma-1}\log^3 x)$ in total variation, including the
primes dividing $h$. The determinant under Haar measure is uniform
on units, so averaging the conditional laws gives the desired
joint comparison up to this error and the errors above.
The earlier primes cost $O(x^{-0.08})$ and $0.92\cdot0.058>0.05$.
This proves the asserted comparison in expectation.

\step{4}{Divisibility at arbitrary levels}
Write $\langle V\rangle_{m\mid t}$ for the mean over multiples
of $m$ modulo $\operatorname{lcm}(m,R)$. We show that this mean
is $\ll_E A(m)$. Write $d=uv$ in the sum being squared in $V$,
where $u$ is supported on primes dividing $m$ and $(v,m)=1$.
For each $u$ factor out $\prod_{\ell\mid(R,m)}h_{\ell,v_\ell(u)}$.
The remaining sum over the allowed $v$ has squared $L^2$ norm at
most
\[
 \prod_{\substack{\ell\mid R\\\ell\nmid m}}
    \sum_{j=0}^{v_\ell(R)}\|h_{\ell,j}\|_2^2=1,
\]
because these coordinates are unaffected by the condition $m\mid t$
and distinct $v$ give orthogonal terms. Taking the triangle
inequality over $u$ now gives
\[
 \langle V\rangle_{m\mid t}^{1/2}\le
 \prod_{\ell\mid(R,m)}
   \sum_{j=0}^{v_\ell(R)}\sup_{\ell\mid t}|h_{\ell,j}(t)|.
\]
At any odd unrestricted prime and $t=0\bmod\ell$ the discriminant
$t^2-4p$ is a unit. Thus the root count is constant from level one
onwards by simple lifting. Hence $f_{\ell,j}(t)=f_{\ell,1}(0)$ for all $j\ge1$ there,
$h_{\ell,1}(t)=\sqrt{f_{\ell,1}(0)}-h_{\ell,0}$ and
$h_{\ell,j}(t)=0$ for $j\ge2$.
The local sum is at most $1+1/(2\ell)+O(1/\ell^2)$, since
$f_{\ell,1}(0)=1\pm1/\ell+O(1/\ell^2)$ and
$h_{\ell,0}=1+O(1/\ell^2)$ by Taylor expansion about one.
For the latter expansion use $\int(f_{\ell,r}-1)=0$ and
$\|f_{\ell,r}-1\|_\infty\ll1/\ell$. The squared local sum is
at most $1+1/\ell+O(1/\ell^2)\le(\ell+1)/(\ell-1)$ for all
sufficiently large $\ell$. The finitely many other primes cost
a constant by Step~2. Multiplying proves the bound.

For $m\le P^{1-\sigma}$ the periodic mean is
\[
 \av{VB\one_{m\mid t}}
 =\frac{\langle V\rangle_{m\mid t}}m
 \left(1+\frac1{11}\sum_{\substack{q\in\mathcal Q_P\\q^2\mid m}}
 (q-1)\right).
\]
Indeed $q\nmid R$, so conditioning on $m\mid t$ leaves the
$q$-coordinate independent of $V$. If $q^2\nmid m$, at most one
digit is fixed and the difference in $B$ still has mean zero.
If $q^2\mid m$, that difference is identically $q-1$.
Apply the progression estimate of Step~3 to each term of $V$
with $d=m,\operatorname{lcm}(m,q)$ or $\operatorname{lcm}(m,q^2)$.
The normalized summation error is $O_E(P^{-1/2+0.266+2b+o(1)})$,
which is $o(1/m)$ since $-1/2+0.266+2b<-0.142<\sigma-1$.
Hence
\[
 \Pr(m\mid t_p)\ll_E \frac{A(m)}m
       \left(1+\sum_{\substack{q\in\mathcal Q_P\\q^2\mid m}}q\right)
 \ll_E A(m)\left(\frac1m+P^{\sigma-1}m\right).
\]
Indeed $q^3>P^{3a}=P^{1-\sigma}$ and $q^2\mid m$ imply
$q<q^4P^{\sigma-1}\le m^2P^{\sigma-1}$. There is at most one
such $q$ because $m\le P^{3a}$.
For $m>P^{1-\sigma}$ the last bound is trivial. Sum over dyadic
blocks using $\pi(2P)\ll P/\log P$ to get \eqref{eq:tildebound}
in expectation.

\step{5}{Select a single realization}
For each prime the probability of any particular $t$ is at most
$P^{-1/2+b+o(1)}$, since $V\le P^{o(1)}$ and $B(t)\ll P^b$ on
the support. Thus the expected multiplicity is at most
$x^{1/2+b+o(1)}$. We use Hoeffding's bound for any sum $U$ of at
most $x$ independent indicators and any $s>0$,
\[
 \Pr(|U-\E U|\ge s)\le2\exp(-2s^2/x).
\]
Indeed for one indicator $Z$ the function
$\log\E\exp(t(Z-\E Z))$ and its derivative vanish at zero.
Its second derivative is a Bernoulli variance, hence at most
$1/4$. Thus $\E\exp(t(U-\E U))\le\exp(xt^2/8)$ by independence.
Markov's inequality with $t=\pm4s/x$ gives the bound.

Take $s=\sqrt x\log x$. For each integer $x$ take a union over
all possible trace values, all $m\le\lceil\sqrt{x+1}\rceil$
in the divisibility test,
and all residue pairs for $m\le\lceil(x+1)^{0.01}\rceil$.
There are polynomially many tests per $x$, so Borel--Cantelli applies.
For the joint laws even summing the deviations over all $m^2$ pairs
costs $o(x^{-1/20})$ after normalization. For \eqref{eq:tildebound}
the deviation is absorbed by the second term. Apply the same
argument separately to the countably many rational endpoints in
the semicircle law and intersect the events of probability one.
The second moment is bounded by the largest multiplicity times
$\pi(x)$. For a cofactor $c\ne0$, the relation $t=cd^2$ forces
$d\le\sqrt2\,x^{1/4}/\sqrt{|c|}$, so there are $O(x^{1/4})$
possible values of $t$, uniformly in $c$. This proves (i) and (ii).

To prove the first assertion of (iii), take $U=x^{1/6400}$,
$y_1=x^{0.0421}$ and $n=D_U(t_p)$. If $n>U$, multiplying prime
factors of $n$ until first exceeding $U$ gives $U<r\le U^2$ with
$r^2\mid t_p$. By \eqref{eq:tildebound} and \eqref{eq:av2},
\[
 \widetilde{\Pr}_x(n>U)
 \ll_{E,b}\sum_{U<r\le U^2}A(r^2)(r^{-2}+Lx^{\sigma-1}r^2)
 \ll U^{-1}+Lx^{\sigma-1}U^6 .
\]
For $|F|\le1$ the error of $F^{\le U}(n)$ from
Lemma~\ref{lem:short} is zero for $n\le U$ and otherwise at most
$1+\tau(n)^2\ll x^{1/40000}$ by the divisor bound, since
$n\le\sqrt2\,x^{1/4}$. In the truncated expectation each event
$r\mid n$ means $r^2\mid t_p$ and $r^2\le x^{0.01}$.
Thus (i) replaces its probability by $\nu(r^2)$ at total cost
$\ll_E x^{-1/20}\sum_{r\le U}\tau(r)\ll_E U^2x^{-1/20}$.
The Haar tail costs $\ll_E(1+\log U)/U$ as in
Lemma~\ref{lem:powerinversion}. Finally, summing
\eqref{eq:tildebound} over $m=\ell^2$ for $U<\ell\le y_1$ gives
\[
 \widetilde{\Pr}_x(D_{y_1}(t_p)\ne n)
 \ll_{E,b} U^{-1}+Lx^{\sigma-1}y_1^3.
\]
Here $\sigma-1+3(0.0421)=-0.0003$, so all errors, including the
first bound multiplied by $x^{1/40000}$, are $O_{E,b}(x^{-1/100000})$.
Taking $F$ to be arbitrary indicators proves the claim.

\step{6}{Preserve a first digit beyond the local levels}
At fixed $p,g_0$ and with $p>x^{0.92}$, let $m\le x^{0.01}$
and take any test $G$ modulo $m$ of norm at most one. For
$x^{1/24}<\ell\le x^{0.0633}$ prime we have, conditionally,
\[
 \E[G(t_p)\one_{\ell\mid t_p}\mid g_0]
   =\ell^{-1}\E[G(t_p)\mid g_0]+O_E(P^{-0.12}).
\]
Indeed $\ell\nmid Rm$ and in the periodic mean from Step~3
the extra condition divides the contribution of $V G$ by $\ell$.
Every difference in $B$ still has zero mean, including that
for $q=\ell$ by conditional cancellation. The normalized
summation error is $O_E(P^{-1/2+0.266+0.011+2b+o(1)})$ as before,
since the additional divisibility fixes at most one progression
for each original residue. In the case $q=\ell$ use the two
conditions $\ell^2\mid t$ and $\ell\mid t$ separately. There is
no need to replace the normalizer in this comparison.

Apply Hoeffding and the same polynomial union bound as in Step~5
to the individual residues modulo $m$ and the added tests
$\ell\mid t$, also counting each residue without the added test.
For real $x$ take the union at $\lfloor x\rfloor$ using the upper
cutoffs evaluated at $\lfloor x\rfloor+1$.
Average the conditional estimate over $g_0$. For the random
deviations expand $G$ in residue indicators with coefficients
of absolute value at most one. The sum of the normalized
deviations over all $\ell$ and all residues of any one $m$ is
$O(x^{0.0633+0.01-1/2}\log^2 x)$. The sum of the conditional
errors is $O_E(x^{0.0633-0.92\cdot0.12})$ and even the crude cost
of the early primes is $O(x^{0.0633-0.08})$. It follows that,
uniformly for $G$,
\[
 \widetilde{\E}_x[G(t_p)J_{u,v}(t_p)]
  =\widetilde{\E}_x[G(t_p)]\sum_{x^u<\ell\le x^v}\frac1\ell
         +O_E(x^{-0.01}).
\]
Choose $t_0=10^{-3}\log x$ and cap valuations through $t_0$
as in Step~2 of Proposition~\ref{prop:firstdigit}. The resulting
modulus is at most $x^{0.006}$. The error from the caps is
$O_E(1/t_0)$ by (i) and Lemma~\ref{lem:density}. The sum of
the probabilities for squares from $t_0$ through $x^{1/24}$
is $O_{E,b}(1/t_0)$ by \eqref{eq:tildebound}, since
$\sigma+3/24<1$. The boundedness of $J_{u,v}$ allows these
errors in the weighted average as well. Apply (i) to the
capped test and sum the reciprocals of the primes to get
\eqref{eq:firstdigit} for the model.

\step{7}{Compute the missing mass}
Fix $d\ge1$ and $z>d$. Write $I_{z,d}(t)=\one_{D_z(t)=d}$,
a congruence test modulo
$\prod_{\ell\le z}\ell^{2v_\ell(d)+2}$. For all sufficiently
large $P$ this modulus divides $R$ and the primes in
$\mathcal Q_P$ exceed $z$. Thus on the
event $D(t)=d$ the factor $B(t)$ agrees with
\[
 B_0(t)=1-\tfrac1{11}\sum_{q\in\mathcal Q_P}\one_{q\mid t},
 \qquad 0\le B_0(t)\le1\quad(0<|t|<2\sqrt p).
\]
Let $\E_V$ denote normalized expectation at fixed $p,g_0$ using
only the semicircle and $V$. We first estimate the probability
under this measure that some $\ell>z$ satisfies $\ell^2\mid t$.
For $\ell\le P^{0.005}$, Step~3 with $B=1$ compares this single
divisibility test with the conditional matrix law with error
$O_E(P^{-0.058})$. By Step~1 the local density is bounded, so
the main term is $O_E(\ell^{-2})$. For larger $\ell$ there are
at most $4\sqrt p/\ell^2$ nonzero multiples in the support. Using
$V\le P^{o(1)}$ and the normalizer for $V$ from Step~3 gives
\[
 \E_V\one_{\exists\,\ell>z:\ \ell^2\mid t}
 \ll_E\sum_{\ell>z}\ell^{-2}+P^{0.005-0.058}+P^{-0.005+o(1)}.
\]
It follows, uniformly in $p,g_0$, that
\begin{align*}
 \Pr(D(t_p)=d\mid p,g_0)
 &=\frac{\E_V[B_0\one_{D(t)=d}]}{\E_V[B]}\\
 &=\frac{\E_V[B_0 I_{z,d}]}{\E_V[B]}
       +O_E\left(\sum_{\ell>z}\ell^{-2}\right)+o(1),\\
 \E_V[B_0 I_{z,d}]
 &=\left(1-\tfrac1{11}\sum_{q\in\mathcal Q_P}\frac1q\right)
                   \E_V[I_{z,d}]+o_{z,d}(1).
\end{align*}
Indeed $\E_V[B]=1+o(1)$ by the two normalizations of Step~3.
In the last line imposing $q\mid t$ divides each periodic mean
by $q$ since $q\nmid R$ and the test has fixed modulus supported
on primes through $z$. The errors sum to
$O_{z,d}(P^{-1/2+0.266+b+o(1)})$ by the progression estimate
in Step~3.

By Mertens' estimate $\sum_{q\in\mathcal Q_P}1/q\to\log(b/a)$.
Averaging $\E_V[I_{z,d}]$ over $g_0$ and the primes through $x$
gives $\Pr_\Gamma(D_z=d)+o_{z,d}(1)$ by Step~3 with $B=1$.
The uniform errors tending to zero with $P$ also tend to zero
in this average, including a partial final block. Let $x$ and
then $z$ tend to infinity. The Haar events $D_z=d$ decrease to
$D_\Gamma=d$. Thus the expected proportion tends to
$(1-\lambda_{a,b})\rho_E(d)$. Apply the concentration argument of
Step~5 and intersect the probability-one events over $d$.
Finally $1-d_{\rm TV}$ is the sum of the smaller of the two masses
at each integer. Dominated convergence with majorant $\rho_E(d)$
gives the second limit in \eqref{eq:modelatoms}. Taking $d=1$
and using the finite number of bad primes gives \eqref{eq:modelloss}.
\end{proof}

The model thus realizes one eleventh of each loss bound in
Corollary~\ref{cor:massdef} throughout $a<b<0.046$, while
retaining the first moment of the additional digits.
Since $b$ may approach $a$ from above, the exponent in
Theorem~\ref{thm:colnew} cannot be increased by a fixed positive
amount on the basis of these estimates. This limitation concerns
trace and determinant marginals, the stated divisibility estimates,
the truncated law and the size of the multiplicities. In particular,
an upper bound for the number of occurrences of each cofactor can
coexist with a positive loss at the squarefree atom.

\subsection{Arbitrary losses at logarithmic levels}
Here we dispense with the fixed zero-free half-plane. At shorter
levels a stronger conclusion is possible concerning the shape of
the discrepancy. Put $y=Y_-(x)$, $K=y\log y$, so that
$K\asymp_E\sqrt{\log x\log\log x}$. For a sequence $s_p$
of nonzero integers indexed by the good primes write
$\widetilde r_x(t)$ for the number with $p\le x$, $s_p=t$, and
$\widetilde N_c(x)=\sum_{d\ge1}\widetilde r_x(cd^2)$ for $c\ne0$.
Write $\pi_E(x)=\#\{p\le x:p\in\primes\}$ and define
\[
 \widetilde{\mathcal C}(x)=
 \frac{\sqrt x}{\pi_E(x)^2}\sum_t\widetilde r_x(t)^2.
\]
In this construction $\Pr$ denotes the probability over the
independent choices made at the primes. The empirical laws use
uniform sampling of the $\pi_E(x)$ indices.

\begin{theorem}[Pointwise limits at the logarithmic cutoff]\label{thm:logmodel}
Suppose that for every fixed $m$ the empirical law of $s_p\bmod m$
converges to the law of $\tr g\bmod m$ on $\Gamma$.
Then any pointwise limit $\nu_\infty(d)$ of the laws of $D(s_p)$
satisfies $0\le\nu_\infty(d)\le\rho_E(d)$. Conversely, let
$0\le\alpha_d\le1$ be arbitrary. There are integers
$0<|s_p|<2\sqrt p$ with $\nu_\infty(d)=\alpha_d\rho_E(d)$ for every $d$,
with Sato--Tate distribution after division by $2\sqrt p$,
and with the following additional properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $n\le y$ the total variation distance between the laws
of $(s_p,p)\bmod n^2$ and $(\tr g,\det g)\bmod n^2$ is
$O_{E,A}((\log x)^{-A})$ for every $A>0$.
\item For every $\epsilon>0$ we have uniformly
\[
 \max_t\widetilde r_x(t)\ll_E\frac{\pi(x)K}{\sqrt x},\qquad
 \sup_{c\ne0}\widetilde N_c(x)\ll_{E,\epsilon}x^{1/2+\epsilon},
 \qquad \widetilde{\mathcal C}(x)\ll_E K .
\]
If $\sum_d\alpha_d\rho_E(d)<1$, then
$\widetilde{\mathcal C}(x)\gg K$, with a constant depending
on $E$ and the missing mass.
\end{enumerate}
\end{theorem}
\begin{proof}
\step{1}{The necessary inequalities}
For fixed $z\ge d$ the event $D=d$ implies $D_z=d$.
The latter is a fixed congruence test requiring at most
$2v_\ell(d)+2$ digits per prime through $z$. Take an upper
limit and then let $z$ increase. The corresponding Haar events
decrease to $D_\Gamma=d$.

\step{2}{Select the branch at each prime}
For a large dyadic block $P<p\le2P$ put
\[
 Y=\lceil3Y_-(2P)\rceil,\quad
 m=\operatorname{lcm}(1,\ldots,Y)^2,\qquad
 \mathcal Q=\{q\text{ prime}:Y<q\le2Y\}.
\]
Then $\log m\ll Y\log Y=o(\log P)$ and
$|\mathcal Q|\asymp Y/\log Y$. Choose independently at every
good prime a uniform $g\in\Gamma_m$ of determinant $p\bmod m$,
which is possible since $p>Y$ and the determinant is surjective
by the Weil pairing. Write $r=\tr g$ and
\[
 d_0=\prod_{\ell\le Y}
 \ell^{\min(\lfloor v_\ell(r)/2\rfloor,\lfloor\log Y/\log\ell\rfloor)}.
\]
Here $r$ in each valuation can be any integer representative,
since $v_\ell(m)=2\lfloor\log Y/\log\ell\rfloor$. With probability
$\alpha_{d_0}$ choose the free branch, otherwise the forced branch.
In both cases require $0<|t|<2\sqrt p$ and $t\equiv r\bmod m$.
In the free branch forbid every $\ell^2\mid t$ for $\ell>Y$.
In the forced branch choose $q$ uniformly from $\mathcal Q$,
impose $q^2\mid t$, $q^4\nmid t$, and exclude the other prime
squares with root above $Y$. Choose $s_p=t$ among the allowed
integers with weights $\sqrt{1-t^2/(4p)}$. Set $s_p=1$ in
the finitely many initial blocks.

Before exclusions the progression has step $M=m$ or $mq^2$
and weight $\pi\sqrt p/M+O(1)$ by bounded variation.
The removed weight is at most
\[
 O\left(1+P^{1/4}+\frac{\sqrt P}{M}
                \left(Y^{-2}+\sum_{\ell>Y}\ell^{-2}\right)\right).
\]
Indeed, only $\ell\ll P^{1/4}$ can occur for $t\ne0$. For
$\ell>Y$ coprime to $M$, the additional condition $\ell^2\mid t$
gives a progression of step $M\ell^2$ and hence removes at most
$O(1+\sqrt P/(M\ell^2))$ terms. In the forced branch the
forbidden fourth power gives step $Mq^2$. The total bound is
$o(\sqrt P/M)$ uniformly since $M=P^{o(1)}$. In particular
the eligible set in each branch has positive total weight.
Each eligible integer thus
has conditional probability $O(M/\sqrt P)$. The same comparison
on subintervals gives the semicircle law in expectation.

\step{3}{Read the local data and the point masses}
For $\sqrt x<p\le x$ the block satisfies $Y\ge y$ for large $x$,
since $Y_-$ is eventually increasing and
$Y_-(\sqrt x)/Y_-(x)\to1/\sqrt2$.
For $n\le y$ project first to $h=\operatorname{lcm}(M_E,n^2)$,
which divides $m$. The projection is uniform in the corresponding determinant
fibre. Indeed a lift $g'$ to level $m$ with the prescribed
determinant modulo $h$ can be multiplied by the diagonal
matrix with entries $p/\det g',1$ modulo $m$. This matrix is
the identity modulo $h$ and belongs to $\Gamma_m$ since $M_E\mid h$.
Translation by determinant-one matrices then identifies the fibres.
Since $h\ll_E\log x$, the Siegel--Walfisz theorem
\cite[Corollary~5.29]{IK} gives
\[
 \#\{p\le x:p\in\primes,\ p\equiv a\bmod h\}
   =\frac{\Li(x)}{\varphi(h)}
        +O_{E,A}\big(x(\log x)^{-A-3}\big)
 \quad ((a,h)=1).
\]
The same estimate at $h=1$ supplies the normalization.
Summing the errors over at most $h$ classes and allowing
$O(\log(2h))$ primes dividing $h$ gives the required error in
total variation for the determinant.
Averaging the conditional distributions and projecting to $n^2$
proves (i) in expectation. The earlier primes contribute
$O(\pi(\sqrt x)/\pi_E(x))$. Hoeffding's bound with deviation
$x^{3/4}$ for each residue pair is summable over integer $x$
even after a union over $n\le\lceil Y_-(x+1)\rceil$ and all pairs.
Borel--Cantelli gives (i) almost surely. Apply the same argument
to each rational endpoint for the semicircle law.

For any $B\subseteq\Gamma_m$ the expected number in the block
with $g\in B$ is
\[
 \ll\frac P{\log P}\frac{|B|}{|\Gamma_m|}.
\]
Indeed the Brun--Titchmarsh inequality \cite[Chapter~6]{IK}
bounds the count in each reduced residue class by
$O(P/(\varphi(m)\log(P/m)))$, with $\log(P/m)\sim\log P$.
For each class $a$ the conditional probability of $B$ is
$|B\cap\det^{-1}(a)|\varphi(m)/|\Gamma_m|$. Summing their
contributions gives the bound. By Lemma~\ref{lem:density}
the expected proportion with some prime $\ell>z$ dividing $d_0$
is therefore
$\ll_E\sum_{\ell>z}\ell^{-2}+o(1)$ after summation over blocks,
using the whole last block for an upper bound.
Fix $z\ge d$. In all sufficiently large blocks the cap at
each $\ell\le z$ exceeds $v_\ell(d)$. Then the part of $d_0$
supported on primes through $z$ equals $d$ exactly when
$D_z(s_p)=d$, by $s_p\equiv r\bmod m$. The expected frequency
of this event tends to $\Pr_\Gamma(D_z=d)$ by (i), choosing
$n=\prod_{\ell\le z}\ell^{v_\ell(d)+1}$ there. Letting $z$ tend
to infinity and using the tail bound proves that the expected
frequency of $d_0=d$ tends to $\rho_E(d)$.
For fixed $d$ in sufficiently large blocks, $D(s_p)=d$ is
equivalent to $d_0=d$ and selection of the free branch.
Indeed a saturated cap contributes a prime power at least
$\sqrt Y>d$ since $\lfloor u\rfloor\ge u/2$ for $u\ge1$.
A forced prime also exceeds $d$. With no saturated cap,
the congruence modulo $m$ determines $D_Y(s_p)=d_0$ exactly.
Multiplying the limiting frequency for $d_0=d$ by $\alpha_d$
therefore proves the assertion on each mass in expectation.
Concentration and a countable intersection give it almost
surely for every $d$.

\step{4}{Control repetitions}
For a given residue $t\bmod m$, the Haar proportion of matrices
of trace $t$ is $O_E(1/m)$. Over $\F_\ell$ a zero trace has
probability $\ell/(\ell^2-1)$. A nonzero trace gives
$\ell(\ell+1)$ singular matrices, by choosing the ordered
eigenlines for the distinct eigenvalues zero and $t$.
The remaining $\ell^3-\ell(\ell+1)$ give probability below
$1/\ell$ in the invertible group. Each higher digit costs
$1/\ell$. The product loses at most $\zeta(2)$ and the fixed
adelic index on restriction to $\Gamma_m$.

An eligible $t$ in the forced branch identifies the only possible
$q$. Consequently
\[
 \Pr(s_p=t\mid g)\ll
 \one_{r=t\bmod m}\frac m{\sqrt P}
                    \left(1+\frac{4Y^2}{|\mathcal Q|}\right).
\]
Taking $B=\{g:\tr g=t\bmod m\}$ in Step~3 bounds the expected
multiplicity in this block by
$V=C_E\sqrt P\,Y\log Y/\log P$ for some $C_E>0$.
For a sum $U$ of independent
indicators of mean at most $V$, the exponential moment gives
$\Pr(U\ge3V)\le\exp((e-4)V)$. Indeed, if the success
probabilities are $p_i$, then
$\E e^U=\prod_i(1+(e-1)p_i)\le e^{(e-1)V}$, and Markov's
inequality contributes $e^{-3V}$. A union bound over $O(\sqrt P)$ values
and summation over blocks show that the bound holds almost
surely for all sufficiently large blocks. Geometric summation
gives (ii) for multiplicities. If $s_p=cd^2$, every prime
dividing $d$ is at most $2Y$. There are at most
$(1+C\log P)^{2Y}=P^{o(1)}$ possibilities for $d$ by counting
exponents. For each $c$ the number of occurrences in the block
is thus at most $3V P^{o(1)}=P^{1/2+o(1)}$, uniformly in $c$.
Summing over blocks proves the cofactor assertion.

The upper bound on $\widetilde{\mathcal C}$ follows by taking out
the largest multiplicity. The mean empirical law of $d_0$
converges in total variation to $\rho_E$, since it converges
pointwise and $\sum_d\rho_E(d)=1$. Indeed for any $\epsilon>0$
one can truncate to a fixed finite set of Haar mass $>1-\epsilon$.
Testing against $d\mapsto1-\alpha_d$ and applying the same
concentration bound as in Step~3 shows that the frequency of
the forced branch tends almost surely to $1-\sum_d\alpha_d\rho_E(d)$.
For $p>\sqrt x$ every forced value has a prime square above $y$.
Let $\mathcal B$ be the nonzero integers in the Hasse interval
$[-2\sqrt x,2\sqrt x]$ divisible by some prime square with root
above $y$. Partial summation using $\pi(t)\ll t/\log t$ gives
$|\mathcal B|\le4\sqrt x\sum_{\ell>y}\ell^{-2}\ll\sqrt x/K$.
If the forced branch has positive limiting mass, then
\[
 \pi_E(x)^2\ll
 \left(\sum_{t\in\mathcal B}\widetilde r_x(t)\right)^2
 \le|\mathcal B|\sum_t\widetilde r_x(t)^2,
\]
which rearranges to the lower bound in (ii).
\end{proof}

The last inequality shows that $\widetilde{\mathcal C}=o(K)$
forces the proportion with a prime square above $y$ to vanish.
The construction shows that $\widetilde{\mathcal C}=O(K)$ alone
allows a positive missing mass even under the local comparisons
in (i). Taking $\alpha_1=1$ and
$\alpha_d=0$ for $d>1$ gives the correct squarefree density with
loss of every other fixed atom. The two formulations of the tail
problem are therefore genuinely different for integer sequences.

\section{The multiplicity of a trace relative to its neighbours}
\label{sec:ventanas6}

The moment in \eqref{eq:colnew} measures repetitions of the
same trace throughout the Hasse interval. We now compare each
multiplicity $r_x(t)$ with those of the integers close to $t$.
Here we use the original multiplicities, without discarding
any prime. Thus $r_x(0)=0$ and $\sum_t r_x(t)=M_*(x)$.
For a positive integer $N$ write
\[
 C_N(t)=\sum_{|j|\le N}r_x(t+j),\qquad
 R_N(t)=
 \begin{cases}
 (2N+1)r_x(t)/C_N(t),& C_N(t)>0,\\
 0,& C_N(t)=0 .
 \end{cases}
\]
This ratio compares the multiplicity of one trace with the mean
multiplicity per integer in a neighbourhood of that trace. The mean
includes integers that never occur. We give a sufficient condition
for the full law using only this ratio. It is a condition on the
original primes, even though the proof also considers a uniformly
chosen integer in an interval.

\begin{theorem}[A local multiplicity criterion]\label{thm:umbralventanas6}
Fix $\theta<1/2$ and take an integer $N=N(x)$ with
$x^\theta\le N\le\sqrt x$. Either of the following two ranges
is admissible.
\begin{enumerate}
\item $y=Y_-(x)$ as in \eqref{eq:cuts} and
$\theta>1/10-1/90935$. This uses Lemma~\ref{lem:growing}.
\item $y=x^{1/24}$ and $\theta>49/312$. This uses the
truncated estimate of Theorem~\ref{thm:stripnew}.
\end{enumerate}
The first range is unconditional. In the second range we assume
$\mathcal Z(K,0.8749)$ for every number field $K$, as in
Theorem~\ref{thm:stripnew}. In either range, if
\begin{equation}\label{eq:wincrit6}
 \frac{R_N(a_p)}{y\log y}\longrightarrow0
       \qquad\text{in probability under }\Pr_x^*,
\end{equation}
then $d_{\rm TV}(\mathbb P_x,\rho_E)\to0$ and
$\sfcount(x)\sim\delta_E\pi(x)$. In particular it suffices that
$\E_x^*\log^+R_N(a_p)=o(\log y)$, where
$\log^+r=\max(0,\log r)$ for $r>0$.
\end{theorem}

The second range permits greater concentration of the traces.
It requires decay of the probability that their local multiplicity
exceeds any fixed positive multiple of $x^{1/24}\log x$.
The integer estimates for this range are proved below by elementary
exponential sums. There is also a shorter argument when
$\theta>5/24$. We do not prove \eqref{eq:wincrit6} for an arbitrary
fixed curve.

\subsection{The distribution of square parts in an integer interval}

For this section only, set $D(0)=0$ on the integers and extend
laws on $\N$ by zero at zero. Define
\[
 \rho_{\rm nat}(d)=\frac{1}{\zeta(2)d^2}\qquad(d\ge1).
\]
This is the natural distribution for uniform integers. The target
law for the weighted traces remains $\rho_E$.

\begin{lemma}\label{lem:intventanas6}
Let $I=[t-N,t+N]$ with $t\in\Z$, $|t|\le2\sqrt x$ and
$1\le N\le\sqrt x$ integral. Let $U$ be uniform on the $W=2N+1$
integers in $I$. Uniformly in $t,N$, for any $\varepsilon>0$,
\begin{equation}\label{eq:winpower6}
 d_{\rm TV}\big(\operatorname{Law}(D(U)),\rho_{\rm nat}\big)
 \ll_\varepsilon x^\varepsilon
       \left(\frac{x^{3/26}}{W}+x^{-3/26}\right).
\end{equation}
If $N\ge x^\theta$ for fixed $\theta>1/10-1/90935$, the same
distance is $O_\theta(x^{-c})$ for some $c=c(\theta)>0$.
The latter assertion for the shortest intervals uses a result
of Pandey.
\end{lemma}

\begin{proof}[Proof of the qualitative power saving for short intervals]
Fix $0<\varepsilon\le1/90935$ so that
$\alpha=1/5-2/90935+\varepsilon<2\theta$. For $T$ sufficiently
large in terms of $\varepsilon$, Pandey \cite[Theorem~1.1]{Pandey}
gives
\[
 \sum_{T\le m\le T+T^\alpha}\mu(m)^2
  =T^\alpha/\zeta(2)+O_\varepsilon(T^{\alpha-\lambda}),
 \qquad \lambda=\varepsilon/10^{25}.
\]
Only positivity of $\lambda$ is needed.

Choose $\eta>0$ with $\vartheta=\theta-2\eta>\alpha/2$.
For $1\le d\le x^\eta$, the nonzero integers $n\in I$ with
$D(n)=d$ are precisely $d^2m$ with $m\in I/d^2$ and $|m|$
squarefree. The length of $I/d^2$ is at least $2x^\vartheta$.
Reflect the negative part, counting the two signs separately,
and discard integers of absolute value below $x^{\vartheta/2}$.
On each remaining interval, starting at its
least integer $T$, form a block ending at $\lfloor T+T^\alpha\rfloor$
and repeat from the next integer, stopping at an incomplete block.
There are at most two incomplete blocks. Since
$T\ge x^{\vartheta/2}$, each full block has relative error
$O_\theta(x^{-\vartheta\lambda/2}+x^{-\vartheta\alpha/2})$, since its
cardinality differs from $T^\alpha$ by $O(1)$.
The incomplete blocks have total length $O(x^{\alpha/2})$
as $|m|\le3\sqrt x$. Dividing the combined cost of discards,
remainders and the $O(1)$ rounding in $|I/d^2\cap\Z|$ by
$W/d^2$ gives
$O_\theta(x^{-\vartheta/2}+x^{\alpha/2-\vartheta})$. It follows that,
for some $c_1>0$ independent of $d,t,N$,
\[
 \#\{n\in I:D(n)=d\}
  =\frac{W}{\zeta(2)d^2}+O_\theta\big((W/d^2)x^{-c_1}\big).
\]
The absolute errors after normalization sum to $O_\theta(x^{-c_1})$.
The mass of $\rho_{\rm nat}$ beyond $x^\eta$ is $O(x^{-\eta})$.
By subtraction the observed mass outside the tested set, including
zero, is $O_\theta(x^{-\eta}+x^{-c_1})$. This proves the assertion.
\end{proof}

\subsection{An elementary estimate with an explicit power of the length}

We first give the shorter bound, then improve the exponent for
use at $y=x^{1/24}$. Write $A_m$ for the number of nonzero
integers $n\in I$ with $m^2\mid n$. We have
$A_m=W/m^2+O(1)$, and for $d\ge1$,
\[
 \Pr(D(U)=d)=\frac1W\sum_{k\ge1}\mu(k)A_{dk},\qquad
 \rho_{\rm nat}(d)=\sum_{k\ge1}\frac{\mu(k)}{(dk)^2}.
\]
The first identity follows from
$\sum_{k\mid D(n)/d}\mu(k)=\one_{D(n)=d}$ when $d\mid D(n)$,
and the second from the Euler product for $1/\zeta(2)$.
Summing the absolute errors and truncating at $dk\le V$ gives,
for $2\le V\le x^{1/4}$,
\begin{equation}\label{eq:wininv6}
 d_{\rm TV}\big(\operatorname{Law}(D(U)),\rho_{\rm nat}\big)
 \ll_\varepsilon x^\varepsilon
   \left(\frac VW+\frac1V+\frac1W\sum_{m>V} A_m\right).
\end{equation}
Indeed, grouping pairs by $m=dk$, the sum of the absolute
errors for $d\ge1$ is at most a constant times
\[
 \frac1W\sum_{m\le V}\tau(m)
    +\sum_{m>V}\frac{\tau(m)}{m^2}
    +\frac1W\sum_{m>V}\tau(m) A_m.
\]
The bound $\sum_{m\le u}\tau(m)\le u(1+\log u)$ controls the
first term and, by dyadic summation, the second. In the last
term use $\tau(m)\ll_\varepsilon m^\varepsilon$ and $A_m=0$
for $m>\sqrt3 x^{1/4}$. A possible zero costs $1/W$.

For $n=bm^2\in I$, $b\ne0$, $m>V$, we have
$|b|\le3\sqrt x/V^2$. At fixed $b$ the spacing is at least
$2|b|V$. Thus
\[
 \sum_{m>V} A_m\ll\sqrt x/V^2+W\log x/V.
\]
Taking $V=x^{1/6}$ in \eqref{eq:wininv6} gives the bound
$O_\varepsilon(x^\varepsilon(x^{1/6}/W+x^{-1/6}))$ after
decreasing the initial $\varepsilon$. This already gives
$o(1/(y\log y))$ for $y=x^{1/24}$ and $\theta>5/24$.

To sharpen this argument we record the elementary estimates on
fractional parts that we need. Write $\|z\|$ for distance to the
nearest integer and $\mathrm e(z)=\exp(2\pi i z)$.

\begin{lemma}[Two derivative tests]\label{lem:windiff6}
Let $J$ be an interval of length at most $C D$, $D\ge2$.
For a smooth real function $f$ write
$P(f,\delta)=\#\{m\in J\cap\Z:\|f(m)\|\le\delta\}$.
Constants may depend on $C$ and the comparison constants for
the derivatives. For any $\delta\ge0$ the following bounds hold.
\begin{align}
 |f''|\asymp\lambda,\quad 0<\lambda\le1
 &\ \Longrightarrow\
 P(f,\delta)\ll D\delta+D\lambda^{1/3}+\lambda^{-1/2},
 \label{eq:windiff26}\\
 |f'''|\asymp\lambda,\quad D^{-2}\le\lambda\le1
 &\ \Longrightarrow\
 P(f,\delta)\ll D\delta+D\lambda^{1/7}
                        + D^{3/4}\log(2D).
 \label{eq:windiff36}
\end{align}
\end{lemma}
\begin{proof}
\step{1}{Pass to exponential sums}
Write $S_h=\sum_{m\in J\cap\Z}\mathrm e(h f(m))$.
For every positive integer $K$ we have
\[
 P(f,\delta)\ll D(\delta+1/K)+\sum_{1\le h<K}|S_h|/h.
\]
Indeed convolve the indicator of $\|z\|\le\delta+1/(2K)$ on
the circle with the Fej\'er kernel
$K^{-1}|\sum_{j=0}^{K-1}\mathrm e(jz)|^2$. The result majorizes
a positive absolute constant on $\|z\|\le\delta$, because the
kernel is $\gg K$ on $\|z\|\le1/(2K)$ by the sine formula.
Its mean is $O(\delta+1/K)$, and the nonconstant coefficients
are $O(1/|h|)$ for $0<|h|<K$ and zero outside that range.

\step{2}{Prove the second derivative estimate}
For a phase $g$ with $|g''|\asymp u>0$ on $J$ we use
\[
 \left|\sum_{m\in J\cap\Z}\mathrm e(g(m))\right|
 \ll D\sqrt u+u^{-1/2}.
\]
The trivial bound suffices for $u\ge1/16$. Otherwise $g'$ is
monotone and has range of length $O(Du)$. Around each integer
in or within $\sqrt u$ of this range remove the inverse image
under $g'$ of its $\sqrt u$-neighbourhood. There are $O(Du+1)$
such intervals of length $O(u^{-1/2})$ each. On each remaining
interval $g'$ lies in $[j+\sqrt u,j+1-\sqrt u]$ for some
integer $j$. The successive differences $g(m+1)-g(m)$ are
monotone and lie in the same interval. Summation by parts
using
\[
 \mathrm e(g(m))=
 \frac{\mathrm e(g(m+1))-\mathrm e(g(m))}
      {\mathrm e(g(m+1)-g(m))-1}
\]
costs $O(u^{-1/2})$ on that interval. Indeed the reciprocal
denominator has this bound in supremum and total variation,
the latter by integration of $O(\|z\|^{-2})$ between the two
endpoints. The last summand costs at most one. This proves the
estimate. Applying it with $u=h\lambda$ gives
\[
 \sum_{1\le h<K}\frac{|S_h|}{h}
 \ll D\sqrt{\lambda K}+\lambda^{-1/2}.
\]
Taking $K=\lceil\lambda^{-1/3}\rceil$ in Step~1 yields
\eqref{eq:windiff26}.

\step{3}{Difference once for the third derivative estimate}
For $g=hf$ set $u=h\lambda$. We claim that if $u\ge D^{-2}$,
\[
 |S_h|\ll D u^{1/6}+D^{3/4}.
\]
It suffices to consider $u<1$. Choose an integer
$J_0\asymp\max(u^{-1/3},(Du)^{-1})$ in $[1,D]$, possible since
$u\ge D^{-2}$. Extend the summands by zero and sum their
$J_0$ consecutive translates. Cauchy--Schwarz over the $O(D)$
positions of these translates, followed by expansion, gives
\[
 |S_h|^2\ll \frac{D^2}{J_0}+\frac D{J_0}
     \sum_{1\le j<J_0}
       \left|\sum_{m\in J\cap(J-j)\cap\Z}
               \mathrm e(g(m+j)-g(m))\right|.
\]
The second derivative of the difference has size $\asymp ju$,
by integration of $g'''$ of constant sign. Step~2 bounds the
right side by
\[
 \ll D^2/J_0+D^2\sqrt{J_0u}+D/\sqrt{J_0u}
 \ll D^2u^{1/3}+D^{3/2}.
\]
For the last inequality use $J_0\gg u^{-1/3}$ for the first
term, $J_0u\ll u^{2/3}+D^{-1}$ for the second and
$J_0u\gg D^{-1}$ for the third. Taking square roots proves the
claim. With $K=\lceil\lambda^{-1/7}\rceil$ we have
\[
 \sum_{1\le h<K}\frac{|S_h|}{h}
 \ll D(\lambda K)^{1/6}+D^{3/4}\log(2K)
 \ll D\lambda^{1/7}+D^{3/4}\log(2D)
\]
since $\lambda\ge D^{-2}$. Step~1 gives \eqref{eq:windiff36}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:winpower6}]
Take $V=x^{3/26}$ and $x$ large enough that $V\ge2$.
If $|t|\le2N$, every contributing $m$
satisfies $m\le\sqrt{3N}$. The estimate $A_m\le W/m^2+O(1)$
gives $\sum_{m>V}A_m\ll W/V+\sqrt N\ll W/V+V$.
Otherwise reflect the interval if necessary to take $T=|t|>2N$
as its positive centre. Each contributing pair $(m,b)$ satisfies
$|bm^2-T|\le N$, $b\ge1$. On a block $D<m\le2D$, $D\ge V$,
we show that its number is
\begin{equation}\label{eq:windy6}
 \ll N/D + T^{3/13}\log(2T).
\end{equation}
We have $m\ll\sqrt T$ and $b\asymp T/D^2$.

\step{1}{The ranges counted using $m$}
At each $m$ the number of $b$ is
$\ll N/D^2+\one_{\{\|T/m^2\|\le N/D^2\}}$.
For $D\le T^{3/13}$ the trivial bound suffices.
If $T^{3/13}<D\le T^{4/13}$, apply \eqref{eq:windiff36}
to $f(u)=T/u^2$, with $\lambda=T/D^5$. We have
$D^{-2}\le\lambda\le1$ since $D^3\le T\le D^5$.
The two error terms are
\[
 (T D^2)^{1/7}\le T^{3/13},\qquad
 D^{3/4}\log(2D)\ll T^{3/13}\log(2T).
\]
If $T^{4/13}<D\le T^{1/3}$, apply \eqref{eq:windiff26}
with $\lambda=T/D^4$. The errors are
$(T/D)^{1/3}\le T^{3/13}$ and $D^2/\sqrt T\le T^{1/6}$.

\step{2}{The ranges counted using $b$}
Suppose $D>T^{1/3}$ and write $B=T/D^2$. From
$T/2<bm^2<3T/2$ we have $B/8\le b\le 3B/2$ and
$|m-\sqrt{T/b}|\ll ND/T$ by the difference of squares.
At fixed $b$ the bound is
$\ll ND/T+\one_{\{\|\sqrt{T/b}\|\le CND/T\}}$
with an absolute constant $C$. The first terms sum to $O(N/D)$.
For $D>T^{5/13}$ the number of possible $b$ is $O(T^{3/13})$.
For $T^{1/3}<D\le T^{5/13}$ apply \eqref{eq:windiff26} to
$f(u)=\sqrt{T/u}$ on $[B/8,3B/2]$, with length parameter $B$
and $\lambda=D^5/T^2\le1$. The errors satisfy
\[
 B\lambda^{1/3}=(T/D)^{1/3}\le T^{2/9},\qquad
 \lambda^{-1/2}=T/D^{5/2}\le T^{1/6}.
\]
This proves \eqref{eq:windy6} in all ranges.
Summing over the $O(\log x)$ blocks and using $T\le2\sqrt x$
gives $\sum_{m>V}A_m\ll W/V+x^{3/26}(\log x)^2$.
Substitution in \eqref{eq:wininv6}, with a smaller initial
$\varepsilon$, proves the claim.
\end{proof}

\subsection{Transferring the interval estimates to prime weights}

For $y\ge2$, write $B_y$ for the nonzero integers divisible by
some $q^2$ with $q>y$ prime. Write $B_y^0$ for those in $B_y$
divisible by no prime square up to the cutoff, meaning
$q^2\nmid n$ for every prime $q\le y$. Define
\[
 A_y^0=\prod_{q\le y}(1-q^{-2}),\qquad
 \xi_y=1-\prod_{q>y}(1-q^{-2}).
\]
For any integer $m\ge1$ the measure $\rho_{\rm nat}$ assigns
mass $\sum_{j\ge1}1/(\zeta(2)m^2j^2)=m^{-2}$ to the multiples
of $m$. Taking products of distinct primes shows that the
events $q\mid d$ are independent with probabilities $q^{-2}$.
Passing to increasing finite sets of primes gives,
for $U$ as in Lemma~\ref{lem:intventanas6},
\begin{equation}\label{eq:winfreq6}
 \Pr(U\in B_y)=\xi_y+O(\mathcal E),\qquad
 \Pr(U\in B_y^0)=A_y^0 \xi_y+O(\mathcal E),
\end{equation}
where $\mathcal E$ is any uniform upper bound for the total
variation distance there. These are tests on $D(U)$, defined to
vanish at zero. Partial summation from the prime number theorem
gives $\sum_{q>y}q^{-2}\sim1/(y\log y)$. Replacing this sum by
$\xi_y$ changes it by at most its square. Thus
$A_y^0\to1/\zeta(2)$ and $\xi_y\sim1/(y\log y)$.
In both ranges of Theorem~\ref{thm:umbralventanas6} we may take
\[
 \mathcal E=o(1/(y\log y)).
\]
In the first range $y\log y\asymp_E\sqrt{\log x\log\log x}$,
so any power saving suffices. In the second, \eqref{eq:winpower6}
applies since
$3/26+1/24=49/312$ and $3/26>1/24$. The choice of
$\varepsilon$ can depend on the strict gap above $49/312$.
This argument does not use the estimate of Pandey at that cutoff.

\begin{proposition}[A bound for the low multiplicities]
\label{prop:costeventanas6}
For $1\le N\le\sqrt x$, $y\ge2$, $T_0\ge1$ and with the
uniform error of \eqref{eq:winfreq6},
\begin{align*}
 \Pr_x^*(a_p\in B_y,\ R_N(a_p)\le T_0)
       &\le T_0 \xi_y+O(T_0\mathcal E),\\
 \Pr_x^*(a_p\in B_y^0,\ R_N(a_p)\le T_0)
       &\le T_0 A_y^0 \xi_y+O(T_0\mathcal E).
\end{align*}
\end{proposition}
\begin{proof}
For $B=B_y$ or $B_y^0$, the definition of $R_N$ gives
$r_x(t)\le T_0 C_N(t)/W$ on the restricted set. This holds
also when $C_N(t)=0$. Interchanging two finite sums yields
\[
 \frac1{M_*(x)}\sum_{\substack{t\in B\\R_N(t)\le T_0}}r_x(t)
 \le\frac{T_0}{M_*(x)}\sum_s r_x(s)
                \frac{\#(B\cap[s-N,s+N])}{W}.
\]
Hasse gives $|s|\le2\sqrt x$ whenever $r_x(s)>0$, so
\eqref{eq:winfreq6} gives the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:umbralventanas6}]
Write $K=y\log y$. For the first cutoff, \eqref{eq:growing}
and the almost sure finiteness of $D_\Gamma$ give
$d_{\rm TV}(\mathbb P_{x,y},\rho_E)=o(1)$ by coupling the Haar
truncation with the full variable. For the second cutoff use
Theorem~\ref{thm:stripnew}, which gives this comparison with
error $O_E(x^{-1/100000})$.
On the prime space $D_y(a_p)$ differs from $D(a_p)$ exactly
when $a_p\in B_y$. By coupling and Proposition~\ref{prop:costeventanas6}
with $T_0=\delta_0 K$ for fixed $\delta_0>0$, we therefore obtain
\[
 d_{\rm TV}(\mathbb P_x,\rho_E)
 \le \Pr_x^*(R_N(a_p)>\delta_0 K)+\delta_0+o(1).
\]
Here $K\xi_y\to1$ and $K\mathcal E\to0$.
Under \eqref{eq:wincrit6} the upper limit is at most $\delta_0$,
which may tend to zero. The atom at one gives the squarefree
asymptotic since $\rho_E(1)=\delta_E$ and $M_*(x)\sim\pi(x)$.
The logarithmic moment condition implies \eqref{eq:wincrit6} by
Markov's inequality since $\log(\delta_0 K)\sim\log y$.
\end{proof}

There is a corresponding necessary concentration if the
squarefree asymptotic fails by a fixed deficit. Suppose along a
subsequence that $\delta_E-\sfcount(x)/\pi(x)\ge\eta>0$.
By the comparison of truncated laws in the proof,
\[
 \Pr_x^*(a_p\in B_y^0)=
 \mathbb P_{x,y}(1)-\sfcount(x)/M_*(x)\ge\eta-o(1).
\]
For either cutoff under its stated hypotheses, uniformly in all
permitted $N$, Proposition~\ref{prop:costeventanas6} with
$T_0=(\eta/3)y\log y$ bounds the part with $R_N(a_p)\le T_0$
by $\eta/3+o(1)$ since $A_y^0\le1$. Subtracting gives, eventually
on this subsequence,
\[
 \Pr_x^*\big(a_p\in B_y^0,\
        R_N(a_p)>(\eta/3)y\log y\big)\ge\eta/2 .
\]
For each admissible $N$ the primes exhibiting this concentration
may differ. Thus a positive deficit would force exceptional local
multiplicities at every such scale. Determining their frequency
for the traces of a fixed curve remains the arithmetic question.

\section*{Code and reproducibility}
The Frobenius traces for the curves 11.a3 and 43.a1 at all good primes
$p\le 10^6$, together with the code for Appendix~\ref{app:finite}, are
archived on Zenodo (\doi{10.5281/zenodo.25174922}).
A Python script reproduces the table from the trace data. Independent
C++ and CUDA programs regenerate the traces from the curve equations.
The proofs of the main theorems are independent of these computations.


\begin{thebibliography}{99}
\setlength{\baselineskip}{10.5pt}

\bibitem{ADHT} S. Akhtari, C. David, H. Hahn and L. Thompson.
\emph{Distribution of squarefree values of sequences associated with elliptic curves}.
Contemp. Math. \textbf{606} (2013), 171--188.
\doi{10.1090/conm/606/12146}.

\bibitem{Family} S. Pineda Montoya.
\emph{Squarefree Frobenius traces in the family of integral $j$-invariants}.
\href{https://hexagonmath.org/2612.01882v1}{HexagonMath 2612.01882v1}, 2026.

\bibitem{Serre} J.-P. Serre.
\emph{Propri\'et\'es galoisiennes des points d'ordre fini des
courbes elliptiques}. Invent. Math. \textbf{15} (1972), 259--331.
\doi{10.1007/BF01405086}.

\bibitem{Sil} J. H. Silverman.
\emph{The Arithmetic of Elliptic Curves}. Second edition.
Graduate Texts in Mathematics \textbf{106}, Springer, Dordrecht, 2009.
\doi{10.1007/978-0-387-09494-6}.

\bibitem{OAI} OpenAI. \emph{The extended Riemann hypothesis for Dedekind zeta functions}.
Preprint, December 11, 2026.
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026/paper.pdf}{Theorem~1.1}.
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ExtendedRiemannHypothesis/FormalConjectures.lean}{Formal statement}.

\bibitem{LS} D. Zywina.
\emph{The large sieve and Galois representations}. Preprint, 2008.
\arxiv{0812.2222}.

\bibitem{Zyw} D. Zywina.
\emph{Bounds for the Lang--Trotter conjectures}.
Contemp. Math. \textbf{655} (2015), 235--256.
\arxiv{1508.07682}. \doi{10.1090/conm/655/13206}.

\bibitem{CM} A. C. Cojocaru and M. Meyer.
\emph{Non-CM elliptic curves with infinitely many almost prime Frobenius traces}.
J. Number Theory \textbf{252} (2023), 74--117.
\doi{10.1016/j.jnt.2023.05.002}.

\bibitem{HB} D. R. Heath-Brown.
\emph{The square sieve and consecutive square-free numbers}.
Math. Ann. \textbf{266} (1984), 251--259. \doi{10.1007/BF01475576}.

\bibitem{CFM} A. C. Cojocaru, \'E. Fouvry and M. R. Murty.
\emph{The square sieve and the Lang--Trotter conjecture}.
Canad. J. Math. \textbf{57} (2005), 1155--1177.
\doi{10.4153/CJM-2005-045-7}.

\bibitem{CF} A. C. Cojocaru and M. Fitzpatrick.
\emph{The absolute discriminant of the endomorphism ring of most reductions of a non-CM elliptic curve is close to maximal}.
Preprint, 2020. \arxiv{2003.01253}.

\bibitem{Bell} J. Bella\"iche.
\emph{Th\'eor\`eme de Chebotarev et complexit\'e de Littlewood}.
Ann. Sci. \'Ec. Norm. Sup\'er. (4) \textbf{49} (2016), no.~3.
\doi{10.24033/asens.2291}.

\bibitem{Brau} J. Brau.
\emph{Character sums for elliptic curve densities}. Preprint, 2017.
\arxiv{1703.04154}.

\bibitem{LiuSel} B. Liu.
\emph{Selected character moments, zero-free half-planes for Hecke $L$-functions over number fields, and Quasi-Riemann Hypothesis}.
Preprint, 2026. \href{https://hexagonmath.org/2611.00082v1}{HexagonMath 2611.00082v1}.

\bibitem{LiuMix} B. Liu.
\emph{Mixed character moments and a zero-free half-plane for unitary Hecke $L$-functions}.
Preprint, 2026. \href{https://hexagonmath.org/2611.00741v1}{HexagonMath 2611.00741v1}.

\bibitem{Liu} B. Liu.
\emph{Zero-free half-planes for Hecke $L$-functions over number fields and Quasi-Riemann Hypothesis}.
Preprint, 2026. \arxiv{2610.26835v2}.

\bibitem{Neu} J. Neukirch.
\emph{Algebraic Number Theory}. Translated by N. Schappacher.
Grundlehren der mathematischen Wissenschaften \textbf{322},
Springer, Berlin, 1999. \doi{10.1007/978-3-662-03983-0}.

\bibitem{Brauer} R. Brauer.
\emph{A note on zeta-functions of algebraic number fields}.
Acta Arith. \textbf{24} (1973), 325--327. \doi{10.4064/aa-24-3-325-327}.

\bibitem{GM} L. Greni\'e and G. Molteni.
\emph{An explicit Chebotarev density theorem under GRH}.
J. Number Theory \textbf{200} (2019), 441--485.
\arxiv{1709.07609}. \doi{10.1016/j.jnt.2018.12.005}.

\bibitem{LMFDB} The LMFDB Collaboration.
\href{https://www.lmfdb.org/EllipticCurve/Q/37/a/1}{\emph{Elliptic curve 37.a1 over $\Q$}}.
The L-functions and modular forms database, accessed December 13, 2026.

\bibitem{TZ19} J. Thorner and A. Zaman.
\emph{A unified and improved Chebotarev density theorem}.
Algebra Number Theory \textbf{13} (2019), 1039--1068.
\arxiv{1803.02823}. \doi{10.2140/ant.2019.13.1039}.

\bibitem{dSE} B. de Smit and B. Edixhoven.
\emph{Sur un r\'esultat d'Imin Chen}. Math. Res. Lett.
\textbf{7} (2000), 147--154. \arxiv{math/9911271}.

\bibitem{Heil} H. Heilbronn. \emph{On real zeros of Dedekind $\zeta$-functions}.
Canad. J. Math. \textbf{25} (1973), 870--873. \doi{10.4153/CJM-1973-090-3}.

\bibitem{Gor} O. Gorodetsky.
\emph{A Kubilius model for sieve-theoretic sequences}.
Anal. Math. \textbf{52} (2026), 999--1022. \arxiv{2608.14190}. \doi{10.1007/s10476-026-00178-w}.

\bibitem{CDSS} A. C. Cojocaru, R. Davis, A. Silverberg and K. E. Stange.
\emph{Arithmetic properties of the Frobenius traces defined by a rational abelian variety}
(with two appendices by J.-P. Serre). \arxiv{1504.00902}.

\bibitem{Wong} P.-J. Wong.
\emph{Zeros of Dedekind zeta functions and holomorphy of Artin $L$-functions}.
J. Ramanujan Math. Soc. \textbf{34} (2019), 253--261.
\href{https://www.mathjournals.org/jrms/2019-034-002/2019-034-002-007.html}{Journal record}.

\bibitem{Hu} B. Hu.
\emph{A seven-eighths zero-free half-plane for unitary Weil $L$-functions}.
Preprint, 2026. \href{https://hexagonmath.org/2610.00216v2}{HexagonMath 2610.00216v2}.
\bibitem{IK} H. Iwaniec and E. Kowalski.
\emph{Analytic Number Theory}. American Mathematical Society
Colloquium Publications \textbf{53}, Providence, RI, 2004.
\doi{10.1090/coll/053}.

\bibitem{Pandey} M. Pandey.
\emph{Squarefree numbers in short intervals: explicit and formalized}.
Preprint, 2026. \arxiv{2608.06682}.

\bibitem{LOS} R. J. Lemke Oliver and A. Smith.
\emph{Faithful Artin induction and the Chebotarev density theorem}.
Preprint, 2024. \arxiv{2405.08383v1}.

\bibitem{Vershynin} R. Vershynin.
\emph{Two friendly proofs of the Berry--Esseen theorem}.
Preprint, 2026. \arxiv{2602.06234v2}.

\end{thebibliography}
\end{document}